\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,longtable}
\usepackage[margin=1in]{geometry}
\allowdisplaybreaks[2]
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\NN}{\mathbb N}
\newcommand{\N}{\mathrm N}
\newcommand{\OO}{\mathcal O}
\newcommand{\A}{\mathbb A}
\newcommand{\Btwo}{B_2}
\newcommand{\Bone}{B_1'}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Joint marked moments and optimized zero-free half-planes for unitary Hecke L-functions}}
\title{Joint marked moments and optimized zero-free half-planes\texorpdfstring{\\}{ }for unitary Hecke $L$-functions}
\makeatletter
\newcommand{\address}[1]{\gdef\@address{#1}}
\newcommand{\email}[1]{\gdef\@email{#1}}
\let\paper@author\author
\renewcommand{\author}[2][]{\paper@author{#2}}
\newcommand{\printauthorcontact}{\par\bigskip
  \begin{flushleft}\small
  \@address\\
  \href{mailto:\@email}{\texttt{\@email}}
  \end{flushleft}}
\makeatother
\author[Baiying Liu]{Baiying Liu}
\address{Department of Mathematics,
Purdue University, 
West Lafayette, IN, 47907, USA}
\email{liu2053@purdue.edu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every number field $K$ and continuous unitary Hecke character $\omega$
we prove $L_K(s,\omega)\ne0$ for
$\Rea s>B_*=0.8733458561067185768\ldots$, with the possible
norm-character pole permitted. The same bound holds for
finite-dimensional continuous unitary Weil representations, with
pole orders equal to the multiplicities of their norm-character
constituents. We prove joint inverse and ordinary moments in the
paired character family. The second-correlation terms of the
ordinary moment are grouped by their Kummer parameter before
applying the moment estimate. A divisor-weighted bound for the
groups supplies the original scalar induction at all stages.
We determine $B_*$ as an algebraic number of degree nine and as the
infimum of the specified positive comparison, allowing unequal
ordinary moments and variable comparison lengths.
\end{abstract}
\tableofcontents

\section{Introduction}
\label{sec:scope}
We improve the uniform zero-free bound for Hecke $L$-functions over number
fields. The proof combines joint moments for inverse and ordinary character
sums with the unitary theta and moment estimates of \cite{Gao,Hu}.
At the second correlation, individual divided frequencies can have
lower parameter exponents than the first side. In
Subsection~\ref{subsec:ordinary} we estimate their combined moment
by grouping labels at the same Kummer parameter. Appendix~\ref{sec:ordinary-analytic}
proves the reference, packing and prime-refinement estimates used in
this step. The resulting moments give the limiting comparison at $B_*$.

\subsection{The main theorem}
In this subsection, we state the zero-free theorems proved in
Sections~\ref{sec:transfer} and~\ref{sec:unitary}.

\begin{theorem}[One-stage bound]\label{thm:intro-unconditional}
Let $K$ be a number field, $\chi$ a ray class character of $K$ and $t\in\RR$. Then
\[
 L_K(s,\chi(N_K\cdot)^{it})\ne0\qquad(\Rea s>\Bone=0.87336475),
\]
with the simple pole at $s=1+it$ permitted when $\chi$ is principal. The same holds for
$L_K(s,\rho\otimes(N_K\cdot)^{it})$, $\rho$ an Artin representation, with pole order
$\dim\rho^{\mathrm{Gal}(\bar K/K)}$ at $1+it$; in particular $\zeta_K(s)\ne0$ for
$\Rea s>\Bone$.
\end{theorem}
This improves $\Btwo=0.8733819666\ldots$ of \cite[Theorem~1.1]{LiuB2}:
$\Btwo-\Bone>1.72\cdot10^{-5}$. It is Theorem~\ref{thm:unconditional} and
Corollary~\ref{cor:unconditional-artin}. Its proof uses
the joint moment induction of Theorem~\ref{thm:joint-fields} for one stage
$191/250\to37/50$ starting from the initial estimates, with the line of that stage in
the comparison in place of $G$; the limit of this route, about $0.87336473$, is
discussed in Remark~\ref{rem:unconditional-limit}.

Let
\begin{equation}\label{eq:intro-boundary}
 B_*=0.8733458561067185768011847960650723567704\ldots.
\end{equation}
The exact value is defined by \eqref{eq:r-star} and
\eqref{eq:whole-optimum}. It is an algebraic number of degree nine;
its minimal polynomial is given in Section~\ref{sec:whole-positive}.

\begin{theorem}[Main theorem]\label{thm:intro-main}
Let $K$ be a number field and let $\omega$ be a continuous unitary Hecke
character of $K$. Then
\[
 L_K(s,\omega)\ne0\qquad(\Rea s>B_*),
\]
with the simple pole at $s=1+it$ permitted when
$\omega=(N_K\cdot)^{it}$. The boundary $B_*$ is independent of
$K$ and $\omega$.
\end{theorem}

In particular, $\zeta_K(s)\ne0$ for $\Rea s>B_*$, with its pole
at $s=1$ permitted. The finite-order and norm-twist case is
Theorem~\ref{thm:all-fields}. Theorem~\ref{thm:unitary} treats general
unitary characters by restricting the detector to Hu's oriented family.
Both use Theorem~\ref{thm:joint-fields}. The zero-free half-plane is open;
constants and thresholds in the estimates may depend on the fixed field
and character.

Corollary~\ref{cor:weil} gives the corresponding conclusions for every
finite-dimensional continuous unitary representation $r$ of $W_K$:
\[
 L_K(s,r)\ne0\quad(\Rea s>B_*),\qquad
 \operatorname{ord}_{s=1+it}L_K(s,r)
 =-\dim\operatorname{Hom}_{W_K}((N_K\cdot)^{it},r),
\]
where the possible poles are permitted in the nonvanishing statement.

\subsection{Earlier bounds and the joint moments}
In this subsection, we compare the earlier bounds with the joint
moment estimates of Sections~\ref{sec:anchor} and~\ref{sec:transfer}.

For finite-order Hecke characters over arbitrary number fields,
\cite{LiuB2} gives the boundary
\[
 \Btwo=\frac{777-\sqrt{1081}}{852}
       =0.873381966613207519929\ldots.
\]
Our method starts from the marked moment induction and Dirichlet
comparison of \cite{Sil137}, which gives the rational value
\[
 B_{137}=\frac{2183367}{2500000}=0.8733468.
\]
We adapt this induction to ideal-character sums over number fields
and extend it to the paired unitary families. Sections~\ref{sec:finite}--\ref{sec:whole-positive}
refine the finite construction and determine the infimum of the
resulting positive comparison.

For the fixed construction in Section~\ref{sec:finite},
Theorem~\ref{thm:exact-infimum} gives the comparison infimum
$\theta_{240}$, where
\[
 \theta_{240}=0.8733466968679481026286\ldots,\qquad
 B_*<\theta_{240}<B_{137}<\Btwo.
\]
The limiting comparison in Section~\ref{sec:whole-positive}
then gives \eqref{eq:intro-boundary}.

The resulting joint estimates treat inverse and ordinary sums simultaneously.
For the normalized sums and character families of
Section~\ref{sec:anchor}, each constructed pair $(R,z_R)$ gives
\[
 \begin{gathered}
 \sum_{Nu\ll Z}|M_P(u)Q(u)|^2\ll Z^{1+\eps},\\
 \sum_{Nu\ll Z}^{*}|S_{n_1,1}(u)S_{n_2,2}(u)Q(u)|^2
       \ll Z^{1+\eps},\qquad n_1+n_2=P,\\
 P<R,\qquad S<(1-R)/2+z_R.
 \end{gathered}
\]
Here $S$ is the total exponent of the prime lengths in $Q$, and
the star denotes the ordinary inducing-character exclusions.
For each $\eps>0$, the original prime factors are sufficiently short;
the mesh is fixed before the varying characters and actual primes.
Test-function seminorms and polynomial height factors are suppressed
here, with the conventions of Section~\ref{sec:anchor}.
The inverse estimate is used
in zero detection; the ordinary estimate improves both zero
detection and the averaged Mellin numerator.

Theorem~\ref{thm:joint-fields} proves the inductive enlargement of
these ranges, retaining the original prime coefficients through
selection, Poisson summation and Euler restoration.
Proposition~\ref{prop:unitary-joint} verifies these inputs for the
paired unitary family.

\subsection{The method and the comparison infimum}
In this subsection, we describe the induction and the comparison
used in Sections~\ref{sec:frontier}--\ref{sec:unitary}.

The induction begins with the moment estimates of
\cite{NF3,LiuB2}. Given earlier joint moment bounds and a supporting
line, put
\[
 H=r/R,\qquad u=(1-H)/6,\qquad
 Y(r)=Hz_R+(1/k-2)u,
 \qquad 2/3<r<R\le7/9,\quad 0<k<1/2.
\]
Under the hypotheses of Theorem~\ref{thm:joint-fields}, including
the strict inequalities of Subsection~\ref{subsec:stage}, the new
bounds hold on
\[
 P<r-\delta_0,\qquad
 S<(1-r)/2+Y(r)-\Delta-\delta_0,
 \qquad\delta_0,\Delta>0.
\]
The positive decrements are retained in each finite construction.
Section~\ref{sec:transfer} proves this step with arbitrarily small
fixed positive margins. Proposition~\ref{prop:unitary-joint} gives
the paired unitary version. The number of steps and the prime mesh
are fixed before the asymptotic scale tends to infinity.

Section~\ref{sec:frontier} determines an algebraic upper bound
$G$ for the descending induction and approximates it by finite
rational constructions. The tangent to $G$ at the optimizing point
$r_*$ determines $B_*$. The exact comparison inequalities in
Subsection~\ref{subsec:sufficiency} give every fixed boundary
$B>B_*$ sufficiently close to $B_*$. The Mellin argument then
proves Theorem~\ref{thm:intro-main} in the open half-plane stated
above.

Theorem~\ref{thm:whole-positive} identifies $B_*$ as the infimum
for the comparison class of Definition~\ref{def:whole-system}.
This class allows unequal ordinary moments, variable comparison
lengths and repeated use of earlier moment estimates. The lower
bound concerns these specified positive inequalities; it does not
exclude stronger arithmetic estimates using additional cancellation.

We use the earlier theta, moment and continuation theorems of
\cite{NF3,LiuB2}, together with the unitary results of
\cite{Gao,Hu}. Their normalizations and the estimates needed below
are recalled in Sections~\ref{sec:anchor} and~\ref{sec:unitary}.
The new joint moment estimates and their compatibility with the
paired unitary families are proved in Sections~\ref{sec:transfer}
and~\ref{sec:unitary}.

Here is the structure of the paper.
Section~\ref{sec:anchor} fixes the arithmetic notation and joint
moment ranges. Section~\ref{sec:proof-outline} describes the main
steps of the proof, and Section~\ref{sec:detector} optimizes the
zero-detection estimate. Section~\ref{sec:finite} gives a finite
rational construction. Sections~\ref{sec:frontier}
and~\ref{sec:whole-positive} determine the limiting comparison
and its infimum.
Section~\ref{sec:transfer} proves the joint moments and the
finite-order zero-free theorem. Subsection~\ref{subsec:unconditional}
gives the separate calculation from one stage of the induction.
Section~\ref{sec:unitary} treats continuous unitary characters,
abelian descent and unitary Weil representations.

\subsection*{Acknowledgments}
OpenAI Codex (GPT 6.1 Sol Medium-Ultra) and Anthropic Claude
(Opus 5.5 Medium) assisted with drafting, checking
references, the search for improved bounds, and auditing. The Lean
formalization is in progress, based on the Lean files in
\cite{LeanExtension} and in \cite{CTLean}.

\section{Arithmetic notation and joint moment estimates}
\label{sec:anchor}
In this section, we fix the arithmetic notation, recall the earlier
estimates, define the joint moment ranges and collect the comparison
and unitary parameters. Section~\ref{sec:proof-outline} then outlines
the argument. Section~\ref{sec:detector}
uses these ranges in zero detection, and Section~\ref{sec:transfer}
proves their inductive enlargement.

\subsection{Arithmetic notation and earlier estimates}
\label{subsec:notation}
In this subsection, we fix the notation and recall the estimates
used in Sections~\ref{sec:finite} and~\ref{sec:transfer}.

The letter $K$ denotes an arbitrary number field. For the moment
and theta arguments we work over a fixed field $F\supset\mu_{12}$.
Let $r_F$ be its number of complex places. Thus
\[
 \mu_m=\{z\in\CC:z^m=1\},\qquad \zeta_m=e^{2\pi i/m},\qquad
 n_F=[F:\QQ]=2r_F,\qquad F_\infty=F\otimes_\QQ\RR\simeq\CC^{r_F}.
\]
Write $\OO_F$ for its ring of integers. Unless stated otherwise,
$a,b,d,g,n,p$ denote nonzero integral ideals, with $p$ prime;
fraktur letters are used interchangeably. Put
\[
 N\mathfrak a=|\OO_F/\mathfrak a|,\qquad
 \operatorname{rad}(\mathfrak a)=\prod_{p\mid\mathfrak a}p,\qquad
 \tau(\mathfrak a)=\sum_{d\mid\mathfrak a}1,
\]
\[
 \mu_F(\mathfrak a)=
 \begin{cases}(-1)^j,&\mathfrak a=p_1\cdots p_j,\ p_i\text{ distinct},\\
 0,&p^2\mid\mathfrak a\text{ for some }p.
 \end{cases}
\]
The notation $(a,b)$ means the ideal greatest common divisor;
$(a,b)=1$ means coprimality. The symbol $1_E$ is the indicator of
$E$, and $g\sqcup a$ means the product of coprime squarefree ideals
when their prime factors are partitioned. Arithmetic indices in
allowed-generator presentations are taken modulo the unit relations
of \cite{NF3}; their displayed norms are those of the corresponding
ideals.

Let $\A_F$ be the adele ring, $C_F=F^\times\backslash\A_F^\times$
the idele class group, and $W_F$ the global Weil group. Hecke
characters are continuous characters of $C_F$; they are unitary
when their values have absolute value one. For a character $\chi$,
$\mathfrak f_\chi$ denotes its finite conductor. Its ideal values
are extended by zero:
\[
 (\mathfrak a,\mathfrak f_\chi)\ne1\quad\Longrightarrow\quad
 \chi(\mathfrak a)=0.
\]
The fixed finite set $S$ of excluded places contains the
archimedean places and the fixed primes required by the theta,
ray-class and Poisson constructions of \cite{NF3}. It may be enlarged
for a fixed coefficient character. Ramification of a varying
character is retained through its zero extension.

We write $L_F(s,\chi)$ for the full Hecke $L$-function and
$L_F^S(s,\chi)$ for the function with Euler factors at the finite
places in $S$ omitted; $\zeta_F^S$ has the same convention. The
superscript $(\mathfrak r)$ omits the primes dividing an ideal
$\mathfrak r$. Our norm-character convention is
\[
 L_F(s,\chi(N_F\cdot)^{it})=L_F(s-it,\chi),\qquad t\in\RR.
\]
Thus the pole of $(N_F\cdot)^{it}$ is at $1+it$. The order
$\operatorname{ord}_{s=s_0}$ is positive at a zero and negative at
a pole. We use the same norm character on $W_F$ through class field
theory. The dual $\widehat{\operatorname{Gal}(F/K)}$ denotes the
character group in abelian base change.

Fix a finite group $\Theta$ of ray-class characters: the subgroup
generated by the coefficient ray-class characters of the earlier moment
estimates, the fixed finite characters arising in the
transformations, and the unit characters
\begin{equation}\label{eq:Xi}
 \Xi=\{n\mapsto\chi_n(\varsigma)^{\pm1}:\ \varsigma\in\mathcal O_F^\times\}.
\end{equation}
$\Xi$ is finite and unramified outside $6\infty$ (Lemma~\ref{lem:D2}), so
$\Theta$ is a fixed finite group from the outset; all moment estimates
below, including the earlier-stage ones and the exceptional
inducing-character gap of Proposition~\ref{prop:ordinary-assembly}, whose
exponents do not depend on the finite group, are used with this
$\Theta$. Over
$F\supset\mu_{12}$, $\chi_a(b)$ denotes the zero-extended sextic
residue character in the ideal-class and ray presentations of
\cite{NF3}; $\chi_u$ is the corresponding varying character.
In imprimitive residue presentations, zeros at primes of the original
modulus are retained after primitive induction.
A star on an ordinary moment sum retains the inducing-character
exclusions of that estimate. In the paired unitary presentation
$\lambda_u=\omega_0\xi_u$, this exclusion is imposed on the
finite-order factor $\xi_u$ as in
\eqref{eq:unitary-native-mixed}.

For the finite-order comparison, write
\[
 \beta_*(F)=\sup\bigl(\{1/2\}\cup
 \{\Rea\rho:L_F(\rho,\eta)=0,\ 0<\Rea\rho<1,
                  \ \eta\text{ finite order}\}\bigr).
\]

The fixed exponent is permitted since
\[
 13/18<\kappa_1=374887/500000<3/4,\qquad
 \beta_*(F)\le\Btwo<\frac{1+\kappa_1}{2}=0.874887;
\]
see \cite[Lemma 12.7 and Theorems 10.7 and 11.2]{NF3} for the
corresponding finite-order prime and inverse estimates.
We use reciprocity, the theta construction and radial reflection
from \cite[Sections 3--5]{NF3}, and Poisson summation and the
transformed inverse families from [loc. cit., Sections 8 and 10--11].
The initial moments and common-divisor estimates are those of
[loc. cit., Sections 10--12] and \cite{LiuB2}.

Zero detection, the Mellin comparison and continuation are treated in
\cite[Sections 13--14]{NF3}. Their general-field formulations are
[loc. cit., Sections 17--19]. The joint moment estimates are proved
in Section~\ref{sec:transfer}; their paired unitary versions are
proved in Section~\ref{sec:unitary}, using \cite{Gao,Hu}.

\subsection{Length exponents and test functions}
\label{subsec:length-notation}
In this subsection, we fix the scale and uniformity conventions used
in Subsection~\ref{subsec:joint-ranges} and in the induction of
Section~\ref{sec:transfer}.

The asymptotic scale is $Z\ge2$. An exponent $x$ denotes ideal norm
length $Z^x$. For the original prime factors and their product, write
\[
 Np\asymp Z^{z_i}\quad(p\in\mathcal P_i),\qquad
 Q=\prod_iQ_i,\qquad S=\sum_i z_i,\qquad 0<z_i\le\eta.
\]
Here $\eta>0$ is the prime mesh. The sets $\mathcal P_i$ may overlap;
the original coefficients $b_i(p)$ are fixed before amplitude
selection. A complete-factor selection retains or removes an entire
$Q_i$. For a finite set $I$ of original positions, the injective mark
is
\begin{equation}\label{eq:notation-mark}
 M_I(n)=\sum_{\substack{(p_i)_{i\in I}\ {\rm distinct}\\p_i\mid n\ (i\in I)}}
                   \prod_{i\in I}b_i(p_i),\qquad M_\varnothing(n)=1,
\end{equation}
where $b_i$ is extended by zero outside $\mathcal P_i$.

\begin{definition}[The $\Theta$-character class]\label{def:theta-class}
Let $j_{\max}\in\mathbb N$ and let $\Psi$ be the completely multiplicative
coefficient of Subsection~\ref{subsec:second-poisson}. The original
coefficients $(\mathcal P_i,b_i)_{i\in I_0}$, together with $\Psi$, lie in
the \emph{$\Theta$-character class} (with exponent bound $j_{\max}$) if
$\#I_0$, the widths $z_i$, the exponents $j_i$, the coefficients
$c_{i,\theta}$ and $\Psi$ are fixed before $Z$ and are independent of the
summation parameter, and
\begin{equation}\label{eq:theta-class}
 \begin{gathered}
 \mathcal P_i=\{p\notin S:\ C_0^{-1}Z^{z_i}\le Np\le C_0Z^{z_i}\},\qquad
 b_i(p)=\omega_0(p)^{-j_i}\sum_{\theta\in\Theta}c_{i,\theta}\,\theta(p)
 \quad(p\in\mathcal P_i),\\
 j_i\in\mathbb Z,\quad |j_i|\le j_{\max},\qquad
 \sum_{\theta\in\Theta}|c_{i,\theta}|\le1,
 \end{gathered}
\end{equation}
\begin{equation}\label{eq:psi-class}
 \Psi\in\mathcal F_\omega\quad\text{(eq.~\eqref{eq:unitary-working-family})},\qquad
 \omega=1\ \text{for finite-order presentations}.
\end{equation}
The displayed sets $\mathcal P_i$ are the complete parent windows.
We also use their fixed disjoint refinements from
Lemmas~\ref{lem:anc-prime-refinement} and~\ref{lem:anc-refined-native}, retaining the smooth parent profiles.
For finite-order presentations $\omega_0=1$ and $j_i=0$.
In the canonical paired family the fixed factor is in
$\Theta\cup\psi\Theta$, with $\psi\in\mathcal F_\omega$ as in
\eqref{eq:oriented-canonical-class}. Each live mark has relative
coefficient $\omega_0^{-1}$ times its finite coefficient, where
$\omega_0\in\{1,\psi\}$ is its block anchor. Conjugation changes both the
relative coefficient and the block anchor together.
The exponent bound $j_{\max}$ allows the formal coefficient powers
in the decomposition. A repeated prime consumed by a collision
contributes a scalar (Lemma~\ref{lem:theta-class-closure}(i)).
Ray-class restrictions are expanded in $\Theta$.
Thus $|b_i(p)|\le1$, and each component twists the summation character
by $\omega_0^{-j_i}\theta$, $\theta\in\Theta$; this is the coefficient class of
\cite[Lemma~12.7 and Subsection~13.4]{NF3}.
\end{definition}

For a dual parameter $y$ and $\Psi'\in\Theta\Psi$ put
$\psi_y(n)=\Psi'(n)\overline{\chi_n(y)}$. By Artin reciprocity for the
Kummer extension $F(y^{1/6})/F$, $n\mapsto\chi_n(y)$ is a finite-order
Hecke character of conductor norm $\ll_F Ny$. Hence, by
\eqref{eq:psi-class},
\begin{equation}\label{eq:psi-y-hecke}
 \psi_y\in\mathcal F_\omega,\qquad
 \omega_0^{j}\theta\psi_y^{\pm1}\ \text{unitary Hecke},\ \ N\mathfrak f_{\omega_0^{j}\theta\psi_y^{\pm1}}\ll_{F,\Theta,\omega_0,\Psi} Ny
 \quad(\theta\in\Theta,\ |j|\le j_{\max}).
\end{equation}

Let $n_0$ be the number of collision and conjugation operations
performed along the finite induction; $n_0$ is fixed with the induction,
before $Z$. Theorem~\ref{thm:joint-fields} and Proposition~\ref{prop:unitary-joint}
use the finite-order or synchronized paired live coefficients.
Inside the induction the formal powers in
Lemma~\ref{lem:theta-class-closure} are covered by
\begin{equation}\label{eq:jmax}
 j_{\max}=2^{n_0}.
\end{equation}

\begin{lemma}[Operations preserving the class]\label{lem:theta-class-closure}
Let $(\mathcal P_i,b_i)$ and $\Psi$ satisfy \eqref{eq:theta-class} and
\eqref{eq:psi-class} with exponent bound $J$. Then:
\begin{itemize}
\item[(i)] (collisions) for $i\ne j$ and $Z>C_0^{2/|z_i-z_j|}$,
 $\mathcal P_i\cap\mathcal P_j=\varnothing$ if $z_i\ne z_j$.
 If $z_i=z_j$, the complete parent windows coincide and we use
 the intersection of the actual lists.
 \[
  b_ib_j=\omega_0^{-(j_i+j_j)}\sum_{\theta,\theta'}c_{i,\theta}c_{j,\theta'}\,\theta\theta',
  \qquad \theta\theta'\in\Theta,\quad |j_i+j_j|\le2J,\quad
  \sum|c_{i,\theta}c_{j,\theta'}|\le1,
 \]
 so the coefficient lies in the class with bound $2J$. The collision
 prime enters as
 \[
  Z^{-z_i}\sum_{p\in\mathcal P_i\cap\mathcal P_j}
  b_i(p)b_j(p)\lambda_u(p)^2W_iW_j(Np/Z^{z_i})
  \ll1 ,
 \]
 which is not a factor of the form $Q_k$; it is a collision component of
 the decomposition in Subsection~\ref{subsec:joint-ranges};
\item[(ii)] (complete-factor selection) a selection retains or removes
 whole factors $Q_i$ (Proposition~\ref{prop:selection-transfer}) and
 keeps $\Psi$, so the retained family is a subfamily of
 $(\mathcal P_i,b_i)$ with the same $\Psi$;
\item[(iii)] (second Poisson summation) the retained marks in
 \eqref{eq:earlier-normalized} carry the original $b_i$; the factor
 $\Psi'(p)\overline{\chi_p(y)}$ is part of the summation character
 $\psi_y$ and does not change $b_i$;
\item[(iv)] (conjugation) $\overline{b_i}=\omega_0^{j_i}\sum_\theta
 \overline{c_{i,\theta}}\,\bar\theta$ with $\bar\theta\in\Theta$, that is
 $j_i\mapsto-j_i$, and $\bar\Psi\in\mathcal F_\omega$.
\end{itemize}
Excluded-ideal restoration \eqref{eq:excluded-restoration},
\eqref{eq:marked-restoration} changes only scalar coefficients.
Consequently, a coefficient produced from top-level coefficients by
$n\le n_0$ operations (i)--(iv) lies in the class with bound
$2^{n}\le j_{\max}$.
\end{lemma}
\begin{proof}
For $z_i>z_j$, $C_0Z^{z_j}<C_0^{-1}Z^{z_i}$ once $Z^{z_i-z_j}>C_0^2$.
$\Theta$ is a group, $\omega_0$ is unitary and $\mathcal F_\omega$ is
closed under conjugation and under multiplication by $\Theta$; this gives
(i) and (iv). The collision sum is bounded by
$Z^{-z_i}\#\{p:Np\le C_0Z^{z_i}\}\|W_iW_j\|_\infty\ll1$.
(ii) is the definition of complete-factor selection; (iii) is the form of
the earlier bound in Subsection~\ref{subsec:second-poisson}, where
$M_{I\setminus J}(n)$ is built from the original $b_i$ by
\eqref{eq:notation-mark}. Each operation (i) at most doubles the
exponent bound and (ii)--(iv) do not increase it; induction on $n$ gives
the last assertion.
\end{proof}

Norm test functions $W,W_i$ lie in fixed smooth families, usually
$C_c^\infty((0,\infty))$; Schwartz functions occur in Poisson
summation. We use
\[
 \widehat W(s)=\int_0^\infty W(x)x^s\,\frac{dx}{x},\qquad
 e(t)=e^{2\pi it},\qquad
 \widehat f(y)=\int_{F_\infty}f(x)e(-\operatorname{Tr}(xy))\,dx,
\]
with self-dual additive measure. At a complex place
$|z|_v=|z|^2$. A fractional-ideal lattice $L\subset F_\infty$ has
trace-dual $L^*$ and additive covolume $\operatorname{covol}(L)$.
The notation $\mathcal S(F_\infty)$ denotes the Schwartz space.

The symbols $p_J(W)$ and $\mathfrak S_J$ denote finite homogeneous
seminorms of the specified test functions; $H_{\rm in}$ denotes their
incoming norm-twist heights. For these prescribed families, an
abbreviated moment estimate suppresses factors of the form
\[
 \mathfrak S_J(\mathcal W,\mathbf W)(1+H_{\rm in})^{J'},
 \qquad J,J'<\infty,
\]
where $\mathcal W\ge0$ is a common parameter weight. Implied constants
may depend on $F$, the fixed excluded places and coefficient
characters, the test supports, and the requested $\eps>0$.

Fix the field, the numerical length margins and the finite induction
before choosing the prime mesh. The mesh is then uniform in all later
data: for every $\eps>0$ there is $\eta_0=\eta_0(F,\eps,\text{margins})>0$
such that for all $0<\eta\le\eta_0$, all supports of the test functions
$W,W_j,W_i$ of Subsection~\ref{subsec:joint-ranges} in a compact subset
of $(0,\infty)$, all character presentations $\lambda_u$, all constants
$C_0$ in
\[
 C_0^{-1}Z^{z_i}\le Np\le C_0Z^{z_i}\qquad(p\in\mathcal P_i),
\]
and all prime sets and coefficients $(\mathcal P_i,b_i)$ in the
$\Theta$-character class \eqref{eq:theta-class}, there are $J,J',C,Z_0$ for which the moment bounds hold
for $Z\ge Z_0$. For each fixed character presentation, common Fourier and
Mellin measures are chosen before the summation and divisor indices;
seminorm orders, polynomial height degrees and thresholds may depend on
that presentation.

\subsection{The joint moment ranges}
\label{subsec:joint-ranges}
In this subsection, we define the two moment bounds enlarged in
Theorem~\ref{thm:joint-fields} and used in the zero-detection estimate
of Section~\ref{sec:detector}.

With $Nu\ll Z$, the joint moment bounds at $(R,z_R)$ have
polynomial length exponent $P$ and total prime length exponent $S$ in
\[
 P<R,\qquad S<\frac{1-R}{2}+z_R.
\]
For the inverse sum, $P$ is its length exponent; for the ordinary
product, $P$ is the sum of the two length exponents.
For one common character presentation $\lambda_u$, extended by zero
at ramified ideals, set
\[
 M_r(u)=Z^{-r/2}\sum_n\mu_F(n)\lambda_u(n)W(Nn/Z^r),\qquad
 S_{n,j}(u)=Z^{-n/2}\sum_a\lambda_u(a)W_j(Na/Z^n),
\]
\[
 Q_i(u)=Z^{-z_i/2}\sum_{p\in\mathcal P_i}
 b_i(p)\lambda_u(p)W_i(Np/Z^{z_i}),\qquad Q=\prod_iQ_i,\qquad S=\sum_i z_i.
\]
The joint moment bounds at $(R,z_R)$ are
\[
 \sum_{Nu\ll Z}|M_P(u)Q(u)|^2\ll Z^{1+\eps},\qquad
 \sum_{Nu\ll Z}^{*}|S_{n_1,1}(u)S_{n_2,2}(u)Q(u)|^2
       \ll Z^{1+\eps},\quad n_1+n_2=P,
\]
with the ordinary inducing-character exclusions of the earlier theorem,
finitely many test-function seminorms and polynomial height losses understood.
Inverse positions have the original coefficients in the $\Theta$-character
class (Definition~\ref{def:theta-class}), independent of the summation
parameter, and the original sets of primes. Ordinary positions are the original
complete smooth prime ranges with fixed finite ray-character
coefficients; in the unitary case they have the paired relative
coefficient \eqref{eq:unitary-pairing}. Ray-class restrictions are
expanded as finite linear combinations of characters. The original prime sets may
overlap; their collision decomposition retains whole original factors
and natural zeros before creating injective marked components.

These bounds hold uniformly with an excluded ideal. For an integral
ideal $\mathfrak r$ let $M_P^{(\mathfrak r)}$ and $S_{n,j}^{(\mathfrak r)}$
denote the sums above restricted to $(n,\mathfrak r)=1$, respectively
$(a,\mathfrak r)=1$. Since $\lambda_u$ is completely multiplicative,
Lemma~\ref{lem:reciprocal-restoration} and the M\"obius expansion of
$1_{(a,\mathfrak r)=1}$ give
\begin{equation}\label{eq:excluded-restoration}
 \begin{gathered}
 M_P^{(\mathfrak r)}(u)=\sum_{\operatorname{rad}(d)\mid\mathfrak r}
 \frac{\lambda_u(d)}{\sqrt{Nd}}\,M_{P-\log_ZNd}(u),\qquad
 S_{n,j}^{(\mathfrak r)}(u)=\sum_{d\mid\mathfrak r}
 \frac{\mu_F(d)\lambda_u(d)}{\sqrt{Nd}}\,S_{n-\log_ZNd,j}(u),\\
 \sum_{\operatorname{rad}(d)\mid\mathfrak r}\frac1{\sqrt{Nd}}
 +\sum_{d\mid\mathfrak r}\frac1{\sqrt{Nd}}\ll_{F,\eps}(N\mathfrak r)^{\eps}.
 \end{gathered}
\end{equation}
Every length on the right is at most the original one, and terms with
$Nd$ beyond the support of $W$ vanish. Cauchy's inequality with the
weights $(Nd)^{-1/2}$ gives
\[
 \sum_{Nu\ll Z}|M_P^{(\mathfrak r)}(u)Q(u)|^2
 \ll(N\mathfrak r)^{2\eps}\max_{P'\le P}\sum_{Nu\ll Z}|M_{P'}(u)Q(u)|^2
 \ll(N\mathfrak r)^{2\eps}Z^{1+\eps},
\]
and the same bound for the ordinary product, with $(N\mathfrak r)^{4\eps}$
and $n_1'+n_2'\le P$. Hence the joint bounds at $(R,z_R)$ hold for every
$\mathfrak r$ with
\[
 N\mathfrak r\le Z^{\varrho_0},\qquad P<R,\qquad S<\frac{1-R}{2}+z_R,
\]
for any fixed $\varrho_0$; the loss $Z^{4\varrho_0\eps}$ is absorbed by
decreasing $\eps$. No condition coupling $\log_ZN\mathfrak r$ with $P$ or
$S$ is needed. Here $Q$ is unrestricted; when marked prime factors lie
inside the restricted variable, the coprimality of the marked primes to
$\mathfrak r$ is removed by \eqref{eq:marked-restoration}, with the same
loss $(N\mathfrak r)^{\eps}$. The excluded ideals below are those of the first
canonical reduction (Subsection~\ref{subsec:selection},
\cite[proof of Theorem~11.2]{NF3}), of the
coprimality conditions in Proposition~\ref{prop:selected-poisson} and of
the small cores in Subsection~\ref{subsec:high}. Each divides a product
of a fixed ideal and of the variables of one block on the bounded
exponent box $N'+V\le2$, $K'\le4$ of Subsection~\ref{subsec:second-poisson};
hence $N\mathfrak r\le Z^{\varrho_0}$ with $\varrho_0$ depending only on
that box.

No arbitrary new bounded ordinary prime coefficient is introduced.
The Fourier and Mellin measures are fixed before the arithmetic indices.

The induction gives the recursion
\begin{equation}\label{eq:propagation}
 H=\frac rR,\qquad u=\frac{1-H}{6},\qquad
 Y(r)=Hz_R+\left(\frac1k-2\right)u.
\end{equation}
For $2/3<r<R$ and $0<k<1/2$, we have $Y(r)>Hz_R$.
Theorem~\ref{thm:joint-fields}
proves the two new moment estimates
under the strict induction inequalities, using selection, Poisson
summation and restoration of Euler factors.

\subsection{Comparison and transformation parameters}
\label{subsec:parameter-notation}
In this subsection, we collect the parameters used in
Sections~\ref{sec:detector}--\ref{sec:unitary}. Their precise ranges
and hypotheses are stated with the corresponding results.

\begin{longtable}{@{}p{.24\textwidth}p{.72\textwidth}@{}}
\toprule
Notation&Meaning\\\midrule
\endfirsthead
\toprule
Notation&Meaning\\\midrule
\endhead
$P,S$&Polynomial length exponent and total prime length exponent. For
an ordinary product, $P=n_1+n_2$.\\[3pt]
$(R,z_R)$&Joint moment parameters, giving
$P<R$ and $S<(1-R)/2+z_R$.\\[3pt]
$H,u,Y(r)$&Relative parameter scale $H=r/R$, selected length
$u=(1-H)/6$, and improvement in \eqref{eq:propagation}.\\[3pt]
$k,\nu,e$&Prime-amplitude cutoff, zero slope and prime-product slope in
Subsection~\ref{subsec:high}; there $k-16e_b\le\nu\le2\Btwo-1$ and
$e\le\nu+16e_b$ \eqref{eq:D1}.\\[3pt]
$g(r),\lambda(w)$&Affine bounds for earlier moment improvements,
written $g_0-g_1r$ and $a_0-a_1w$.\\[3pt]
$R_o,R_n,R_g$&Count exponents, with positive denominators
$J_o,J_n,J_g$, in Subsection~\ref{subsec:comparisons}.
The notation $R(\delta,x)$ denotes their permitted minimum.\\[3pt]
$B_C,B_P,L_C,L_P$&Moment parameters for the count and numerator
comparisons, specified in Section~\ref{sec:finite}.\\[3pt]
$\delta,x$&Amplitude parameters of the comparison in
Section~\ref{sec:finite}; $V=5/6-\delta$ in zero detection.\\[3pt]
$\theta,B,h$&Proposed zero-free boundary and outer parameter length;
$Nu\ll Z^h$. The letters $\theta$ and $B$ are used in the fixed and
limiting comparisons, respectively.\\[3pt]
$l_x,l_y,\ell$&Comparison length exponents and total exponent of the
original prime factors in the Mellin comparison;
see \eqref{eq:geometry}.\\[3pt]
$B_2,B_{137}$&Earlier comparison values recalled in the introduction.\\[3pt]
$\theta_{240},B_*$&Fixed-comparison and full positive-comparison
infima, defined by \eqref{eq:theta240} and~\eqref{eq:whole-optimum}.\\[3pt]
$G,\widehat S,\mathcal G$&Limiting improvement, upper bound for all
earlier prime lengths, and convex improvement majorant;
see \eqref{eq:G}, \eqref{eq:pool-ceiling} and~\eqref{eq:convex-pool-gain}.\\[3pt]
$\mathcal C(P),C(P)$&The initial prime-length bound $(1-P)/2$.
These functions are distinct from the Gauss coefficient $C(n)$.\\[3pt]
$M_{\rm ref},\nu_{\rm ref}$&Reference total-length bound and its
cutoff in Proposition~\ref{prop:reference-pool}.
The radii $R_c,R_+$ delimit the cases of $\widehat S$.\\[3pt]
$L_0,L_K$&Direct comparison bounds in
Subsection~\ref{subsec:dual}; the additional numerator bounds are
defined in Subsection~\ref{subsec:geometry}.\\[3pt]
$r_*,\delta_*,h_*$&Optimizing point and limiting parameters in
\eqref{eq:r-star} and~\eqref{eq:ideal-parameters}.\\[3pt]
$m_D,c_*,R_*$&Lower-bound parameters
$m_D=r_*/2$, $c_*=m_D+G(r_*)$ and
$R_*=1-\delta_*(1/2+c_*)$.\\[3pt]
$N,V,M,z$&In a transformed inverse sum: total polynomial, auxiliary
ideal, parameter and remaining prime length exponents. The free
exponent is $N-z$ and $F_0=N+V$.\\[3pt]
$N',K',H_c$&Exponents after selection and the second Poisson
summation: $N'=N-u'$, $K'=M+4u'$ and
$H_c=2(N'+V)-K'+\kappa_{\rm P}$.\\[3pt]
$C(n),\Lambda,\gamma_2$&Normalized cubic Gauss coefficient and its
presentation $C=\bar\Lambda\gamma_2$, used in
Sections~\ref{sec:transfer} and~\ref{sec:unitary}.\\[3pt]
$p(P,s,M)$&Excess exponent defined in Subsection~\ref{subsec:stage}
for the sixth-power summation and ordinary induction.\\[3pt]
$a$&Lower integration limit in Subsection~\ref{subsec:floor},
where $1/2<a\le51/100$.\\[3pt]
$\beta,\Delta,\gamma$&Locally specified positive endpoint decrements
and exponent reductions. The zero supremum $\beta$ in
Section~\ref{sec:unitary} is separately defined below.\\[3pt]
\bottomrule
\end{longtable}
The symbol $S$ denotes a set when it specifies excluded places and
a real exponent in a length inequality. Likewise, $u$ and $k$ denote
ideal parameters, in their fixed presentations, in $Nu,Nk$ and real
parameters in the induction
formulas. Letters such as $M,R,V,C$ are reused locally with the
displayed definitions above; all auxiliary coefficients and margins
are defined where they enter the argument. In the continuation
argument, $\eta$ denotes an exponent reduction rather than the
prime mesh, and $H$ denotes the external height cutoff rather than
$r/R$. The polynomial $Q(\theta,\delta,x)$ in
\eqref{eq:exact-Q} is distinct from the prime product $Q$.

\subsection{Unitary families and angular parameters}
\label{subsec:unitary-notation}
In this subsection, we fix the unitary-family notation used in
Section~\ref{sec:proof-outline} and in the continuation argument of
Section~\ref{sec:unitary}.

For a fixed continuous unitary Hecke character $\omega$ of $F$, put
\begin{equation}\label{eq:unitary-working-family}
 \mathcal F_\omega=\{\theta\omega^j(N_F\cdot)^{it}:
     j\in\{-1,0,1\},\ \theta\text{ finite order},\ t\in\RR\},
\end{equation}
\begin{equation}\label{eq:unitary-zero-supremum}
 \beta_\omega=\sup\bigl(\{1/2\}\cup
 \{\Rea\rho:L_F(\rho,\vartheta)=0,\ \vartheta\in\mathcal F_\omega,
                       \ 0<\Rea\rho<1\}\bigr).
\end{equation}
In the unitary contradiction argument, $\beta=\beta_\omega$.
The finite-order supremum $\beta_*(F)$ above is distinct.
The paired inverse class $\mathcal X_u$ is defined in
\eqref{eq:oriented-unitary-family}; its fixed factors are
$\xi\in\Theta\cup\psi\Theta$. For ordinary factors,
$\lambda_u=\omega_0\xi_u$ has $\xi_u$ finite order and paired
relative coefficients given by \eqref{eq:unitary-pairing}.

At a complex place, write
\[
 \psi_v(z)=(z/|z|)^{k_v}|z|_v^{i\tau_v},\qquad
 k_v\in\mathbb Z,\quad\tau_v\in\RR.
\]
The fixed theta character has angular vector
$\boldsymbol\lambda\in\{1,-1\}^{r_F}$; $\boldsymbol k=(k_v)_v$
is the angular vector of the target. The notation
$\operatorname{CT}$ denotes a theta constant term and $w$ in
$wv$ the Weyl action on a test vector. The multiplier
$\mathcal K_{m,\tau}$ of \eqref{eq:angular-hankel} uses angular
mode $m$ and radial unitary parameter $\tau$.

\section{Outline of the proof}
\label{sec:proof-outline}
In this section, we describe the moment induction, the limiting
comparison and the passage to unitary characters used to prove
Theorem~\ref{thm:intro-main}. The analytic estimates are proved in
Sections~\ref{sec:transfer} and~\ref{sec:unitary}. We first work over
a fixed number field $F\supset\mu_{12}$.

\paragraph{Joint inverse and ordinary moments.}
The two estimates of Section~\ref{sec:anchor} are proved together.
Given their validity at $(R,z_R)$, an earlier supporting line and
the strict inequalities of Subsection~\ref{subsec:stage}, put
\[
 H=r/R,\qquad u=(1-H)/6,\qquad
 Y(r)=Hz_R+(1/k-2)u,\qquad 2/3<r<R\le7/9,\quad 0<k<1/2.
\]
For these parameters, we have $Y(r)>Hz_R$.
Theorem~\ref{thm:joint-fields} gives both moments for
\[
 P<r-\delta_0,\qquad
 S<(1-r)/2+Y(r)-\Delta-\delta_0,
 \qquad\delta_0,\Delta>0.
\]
The positive decrements are fixed at each step.
Proposition~\ref{prop:ordinary-assembly} supplies the ordinary terminal
at the packed parameter radius. Proposition~\ref{prop:unitary-joint}
verifies closure of the paired unitary family.

\paragraph{Selection and Poisson summation.}
The first inverse transformation gives $M\le2(N+V)-1$.
Enlarging the positive parameter sum allows
$M=2(N+V)-1+O(\eta)$. Here $N,V,M$ are the exponents of the
polynomial length, auxiliary ideal length and parameter range.
Selecting complete prime factors of total length
$u'=u+O(\eta)$ gives
\[
 \begin{aligned}
 N'&=N-u',& K'&=M+4u',\\
 H_0&=2(N'+V)-K'=1-6u'+O(\eta),&
 H_c&=H_0+\kappa_{\rm P},\quad\kappa_{\rm P}>0.
 \end{aligned}
\]
The fourth power comes from sextic reciprocity on coprime squarefree ideals:
\[
 C(dn)=C(d)C(n)\chi_n(d)^4\omega(d,n),\qquad(d,n)=1,
\]
where $C$ is the normalized cubic Gauss coefficient and $\omega$
is a finite linear combination of ray-class characters.

The second Poisson summation converts the cubic Gauss coefficients
to M\"obius coefficients. Coprimality expansion and
\eqref{eq:marked-restoration} retain the remaining prime
coefficients. The normalization satisfies
\[
 (K'-N'-V)+(H_c+u')=N+V+\kappa_{\rm P}.
\]
For a fixed reduction $\gamma>0$ and requested loss $\eps>0$,
choose the auxiliary parameters so that
\[
 \kappa_{\rm P}+C\eta+2\eps_1
 <\min\{\gamma/4,\eps\},\qquad
 \kappa_{\rm P},\eta,\eps_1>0,
\]
as in \eqref{eq:full-child-budget}. If the prime length is insufficient
for the selection, the initial inverse estimate applies.

For the ordinary moment we group the second-correlation frequencies
at $y=V_Cj$. The label multiplicities at each $y$ have subpower total
weight. This gives a single bound at the first-side cap
$M_C=2a-k_C+q_C\ge H-O(\eta)$.
The two sides can then be estimated with the previous-stage moments
and the detector at their own respective packed caps
(Proposition~\ref{prop:ordinary-assembly}).

\paragraph{The limiting comparison.}
For descending sequences beginning with $z_0=0$ and
$2/3<R_0<7/9$, Proposition~\ref{prop:frontier} gives the upper bound
\[
 G(R)=\frac{11R}{16}-\frac7{24}
 -\frac5{16}\{7R^4(R-2/3)\}^{1/5},\qquad 2/3<R\le7/9.
\]
It satisfies
\[
 G(7/9)=0,\qquad
 G'(R)=\frac{(45R-24)G(R)+9R-7}{R(45R-30)},\qquad G''(R)>0.
\]
Proposition~\ref{prop:reference-pool} allows earlier estimates to
be used in any order. Its bound $\widehat S$ agrees with
$(1-R)/2+G(R)$ for $R_+\le R\le7/9$, and
\[
 R_+<367/500<r_*<7/9.
\]
Proposition~\ref{prop:scalar-attainment} approximates $G$ by finite
rational sequences on every compact subinterval of
$(367/500,7/9)$. Subsection~\ref{subsec:sufficiency} supplies the
short extension below $367/500$ by truncating the last moment range.

For an affine bound $g(R)=g_0-g_1R$ valid for both moment classes,
the reductions in the zero-detection exponents, on their respective
moment ranges, are
\[
 \begin{gathered}
 \delta(A+Kr),\qquad\delta(A+2Km),\\
 A=x(1+2g_0),\qquad K=1-x(1+2g_1).
 \end{gathered}
\]
They agree at $r=2m=2t/3$, where $r+m=t$, provided both moment
ranges permit this split. For $\delta>0$, $K>0$ and
$V=5/6-\delta>0$, Proposition~\ref{prop:minimax} minimizes
\[
 \max\{1-\delta(A+2Kt/3),\,1/6+Vt\},\qquad a\le t\le b,
\]
at
\[
 t=\min\left\{b,\max\left\{a,
       \frac{5/6-\delta A}{V+2\delta K/3}\right\}\right\}.
\]
The tangent at $r_*$ gives
\[
 B_*=\frac{99r_*-14}{12(9r_*-1)}.
\]
Subsection~\ref{subsec:sufficiency} proves the full comparison
for each fixed nearby $B>B_*$. Subsections~\ref{subsec:unequal}
and~\ref{subsec:geometry} prove the matching lower bound within
Definition~\ref{def:whole-system}.

\paragraph{The unconditional stage.} One stage from $(R_0,z_0)=(191/250,0)$ to
$R_1=37/50$, with $k=460859/10^6$, gives
\[
 Y(r)=c\Bigl(1-\frac r{R_0}\Bigr),\qquad c=\frac{1/k-2}6=\frac{13047}{460859},
\]
from (I1)--(I4). The comparison with $g=Y-10^{-9}$ on $[37/50,7/9]$,
using the initial estimates beyond $R_0$, holds at
$\Bone=0.87336475$ with strict margins (Theorem~\ref{thm:unconditional}).

\paragraph{Unitary characters and Mellin continuation.}
For a fixed unitary twist $\omega_0$, write
$\lambda_u=\omega_0\xi_u$, where $\xi_u$ is finite order.
Include the ramified places of $\omega_0$ in the fixed set $S$.
For $p\notin S$, the paired coefficients satisfy
\[
 b_i(p)=\omega_0(p)^{-1}\sum_jc_{ij}\vartheta_{ij}(p),\qquad
 b_i(p)\lambda_u(p)=\xi_u(p)\sum_jc_{ij}\vartheta_{ij}(p).
\]
The characters $\vartheta_{ij}$ belong to the fixed finite
ray-class family. Thus the prime estimates still concern
finite-order characters. Up to coefficient two the mixed ordinary
moment \eqref{eq:unitary-native-mixed} of \cite{Gao} uses
$(\omega_1,\omega_2)=(\omega_0,\omega_0)$ for detection and $(1,1)$
for the finite-order numerator. Larger marked widths use the
preceding joint rectangles. Subsection~\ref{subsec:angular} checks the character
orientations, vanishing theta constant terms and transformations
needed for the new moments.

Fix $\omega$ and let
\[
 \mathcal F_\omega=
 \{\theta\omega^j(N\cdot)^{it}:j\in\{-1,0,1\},\
       \theta\text{ finite order},\ t\in\RR\}.
\]
Let $\beta$ be the supremum of its nontrivial zero real parts,
with $1/2$ adjoined. The theorem of \cite{Gao} gives $\beta\le\Btwo$.
If $\beta>B_*$, choose $B_*<B'<B<\beta$, with $B'$ sufficiently
close to $B_*$. The finite construction at $B'$ and the Mellin
comparison give an $\eta>0$, independent of
$\psi\in\mathcal F_\omega$, such that
\[
 e^{(s-5/6)^2}\frac{H_\psi^S(s)}{L_F^S(s,\psi)}
 \quad\text{is holomorphic for }\Rea s>\sigma_0,
 \qquad \sigma_0=\max\{B,\beta-\eta\}<\beta.
\]
The numerator is nonzero there. The omitted finite Euler factors
have no zero or pole in $\Rea s>0$. Consequently
\[
 L_F(s,\psi)\ne0\ (\Rea s>\sigma_0)
 \quad\text{for every }\psi\in\mathcal F_\omega
 \quad\Longrightarrow\quad\beta\le\sigma_0<\beta.
\]
This contradiction proves the unitary bound over $F$ with the possible
norm-character poles permitted. Constants and thresholds may
depend on $\psi$; the exponent reduction $\eta$ is common to the family.

\paragraph{Descent and Weil representations.}
For an arbitrary number field $K$, take $F=K(\zeta_{12})$.
Theorem~\ref{thm:unitary-descent} applies abelian base change
with all ramified local factors retained. For a finite-dimensional
continuous unitary representation $r$ of $W_K$, unitary induction
gives finite extensions $E_j/K$ and unitary Hecke characters
$\omega_j$ such that
\[
 [r]=\sum_jn_j[\operatorname{Ind}_{W_{E_j}}^{W_K}\omega_j],\qquad
 L_K(s,r)=\prod_jL_{E_j}(s,\omega_j)^{n_j},\qquad n_j\in\mathbb Z.
\]
Each Hecke factor is zero-free away from its norm-character pole
in $\Rea s>B_*$. Frobenius reciprocity gives
\[
 \operatorname{ord}_{s=1+it}L_K(s,r)
 =-\dim\operatorname{Hom}_{W_K}((N_K\cdot)^{it},r)\le0.
\]
This also excludes zeros at the possible poles and proves
Corollary~\ref{cor:weil}. For an Artin representation, Brauer induction
gives $\omega_j$ of finite order.

\section{Zero detection from an affine moment bound}
\label{sec:detector}
In this section, we optimize the zero-detection estimate supplied by
the joint moments of Section~\ref{sec:anchor}. The resulting count is
used in the comparisons of Sections~\ref{sec:finite} and~\ref{sec:whole-positive}.

Let $g(r)=g_0-g_1r$ and set
\[
 A=x(1+2g_0),\qquad K=1-x(1+2g_1),\qquad
 V=\frac56-\delta,\qquad D=V+\frac{2\delta K}{3}.
\]
The inverse and ordinary detector savings at widths $r$ and $m$ are
respectively
\[
 \delta(A+Kr),\qquad \delta(A+2Km).
\]
At the common split $r+m=t$ they agree at $r=2m=2t/3$.

\begin{proposition}[Exact two-branch minimax]\label{prop:minimax}
Suppose $\delta>0$, $K>0$, $V>0$, and $a\le b$. Put
\[
 f(t)=1-\delta\left(A+\frac{2K}{3}t\right),\qquad
 q(t)=\frac16+Vt,\qquad
 t_* =\frac{5/6-\delta A}{D}.
\]
Then
\[
 \operatorname*{argmin}_{a\le t\le b}\max\{f(t),q(t)\}
 =\{\min(b,\max(a,t_*))\}.
\]
If $a\le t_*\le b$, the minimum equals
\begin{equation}\label{eq:count-optimum}
 C_* =\frac16+V\frac{5/6-\delta A}{D}.
\end{equation}
\end{proposition}
\begin{proof}
$f'=-2\delta K/3<0$ and $q'=V>0$. Their unique crossing is $t_*$.
To its left the maximum is $f$; to its right it is $q$.
\end{proof}

\begin{corollary}[Sensitivity at an interior crossing]
Under the hypotheses of Proposition~\ref{prop:minimax}, with
$\delta,x$ fixed and $a<t_*<b$,
\[
 \frac{\partial C_*}{\partial g_0}=-\frac{2\delta xV}{D},\qquad
 \frac{\partial C_*}{\partial g_1}=\frac{4\delta xVt_*}{3D}.
\]
Thus $\partial C_*/\partial g_0<0$ when $x>0$. These derivatives hold on the open region where the moment bounds
and the zero-detection inequalities used in
Proposition~\ref{prop:minimax} hold.
\end{corollary}
\begin{proof}
Differentiate \eqref{eq:count-optimum}, using
$\partial_{g_0}A=2x$ and $\partial_{g_1}K=-2x$.
\end{proof}

\begin{lemma}[Detector savings]\label{lem:detector-savings}
Let $g(R)=g_0-g_1R$ with $g_1>-1/2$, and suppose that joint moments hold for every
$R\in[a_-,b]$ with prime width $z(R)=(1-R)/2+g(R)$, decreased by an arbitrarily
small amount. Let $U=Z^d$, let $\ell$ be the comparison length of
\eqref{eq:geometry}, and fix a buffered class $\delta=2a-1$ with prime-amplitude
ratio $x$. Assume
\begin{equation}\label{eq:saving-ranges}
 \text{(S1) }1\le t\le\tfrac32,\qquad
 \text{(S2) }a_-\le\tfrac{2t}3,\qquad
 \text{(S3) }\tfrac{1-a_-}2+g(a_-)<\frac\ell d .
\end{equation}
Then, for $a_-\le r\le b$ and $a_-/2\le m\le b/2$, the inverse and ordinary
detectors save $\delta(A+Kr)$ and $\delta(A+2Km)$, and the class has count
$\ll U^{\max\{f(t),q(t)\}+\eps}$ in the notation of Proposition~\ref{prop:minimax}.
\end{lemma}
\begin{proof}
By \cite[Lemma~13.7, (13.14)]{NF3} every nonfloor class has a pair with
$r\le t$, $r+m\ge t$, $r\ge t-1/2$, $m\le1/2$ and
$|M_r|^2\ge U^{\delta r-\eps}$, $|S_m|^2\ge U^{\delta m-\eps}$. Selecting
original primes in decreasing amplitude order gives $|Q|^2\ge U^{2\delta xz-o(1)}$
for every $z\le\ell/d$ \cite[after (6.6)]{LiuB2}. Since $z'(R)=-1/2-g_1<0$, (S3)
gives $z(R)<\ell/d$ for $R\ge a_-$. Chebyshev's inequality with
$\sum|M_rQ|^2\ll U^{1+\eps}$ and $\sum|S_m^2Q|^2\ll U^{1+\eps}$ (joint moment at
$R=2m$; \cite[(6.17)]{LiuB2}) gives the savings $\delta(r+2xz(r))$ and
$\delta(2m+2xz(2m))$, where
\[
 \begin{aligned}
 r+2xz(r)&=r+x(1-r)+2x(g_0-g_1r)=A+Kr,\\
 2m+2xz(2m)&=2m+x(1-2m)+2x(g_0-2g_1m)=A+2Km .
 \end{aligned}
\]
If $2t/3\le r\le b$, the inverse saving is at least $\delta(A+2Kt/3)$, by $K>0$.
If $r<2t/3$ and $2m\le b$, then $m\ge t-r>t/3$ and $2m>2t/3\ge a_-$ by (S2), so the
ordinary saving is at least the same. Pairs with $r>b$ or $2m>b$ are covered by
the range conditions (I6)--(I9) of Theorem~\ref{thm:scalar}. For $r\ge1$,
\cite[Lemma~10.10]{NF3} gives $e(r)-\delta r=1/6+Vr\le q(t)$
\cite[proof of Lemma~6.2]{LiuB2}. The split $r=2m=2t/3$ satisfies $r\ge t-1/2$ and
$m\le1/2$ precisely when $t\le3/2$; this is (S1).
\end{proof}

\section{A finite rational construction and its comparison}
\label{sec:finite}
In this section, we give a finite rational moment construction and
determine the infimum of its comparison inequalities. The construction
uses Section~\ref{sec:detector}; Sections~\ref{sec:frontier}
and~\ref{sec:whole-positive} then allow the moment ranges and the
comparison lengths to vary.\footnote{All numerical assertions in
Sections~\ref{sec:finite}--\ref{sec:whole-positive} are finite comparisons of
rational numbers, or sign conditions for polynomials with rational coefficients on
closed intervals with rational endpoints. Each sign condition is proved by
subdividing the interval finitely many times and checking that all coefficients in
the Bernstein basis of every subinterval have the required sign; every quantity is
computed exactly in $\mathbb Q$.}

Write $\theta$ for a proposed boundary and use $x$ for the amplitude
ratio. The comparison lengths are denoted by $l_x,l_y$:
\begin{equation}\label{eq:geometry}
 \ell=\frac{11}{3}-4\theta,\quad l_x=1+\ell-h,\quad l_y=h-2\ell,
 \quad \kappa=2\theta-1.
\end{equation}
Subsection~\ref{subsec:sufficiency} uses the independently known
parameter $\kappa_1$ in the analytic application.
The comparison parameters and fixed losses are
\[
 B_C=B_P=1-10^{-12},\quad L_C=L_P=2+10^{-11},\quad
 c_C=\frac3{20},\quad c_P=\frac3{25},\quad
 c_N=\frac3{40},\quad \rho=10^{-5}.
\]
These parameters agree with the finite comparison in \cite{Sil137}.
The construction uses the coefficient families of Section~\ref{sec:anchor}.

\subsection{The rational moment induction}
\label{subsec:chain}
In this subsection, we specify the finite rational induction used in
Subsection~\ref{subsec:comparisons}. Its comparison infimum is computed
in Subsection~\ref{sec:exact-infimum}.

Set
\[
 \begin{gathered}
 R_j=\frac{311}{400}-j\Delta R\quad(0\le j\le240),\qquad
 R_{240}=\frac{1467}{2000},\qquad \Delta R=\frac{11}{60000},\\
 H_j(r)=r/R_j,\qquad u_j(r)=(1-H_j(r))/6,\qquad
 \Delta_z=\frac1{25000000},\quad p=10^{-7}.
 \end{gathered}
\]
Start with $z_0=a_{0,0}=a_{1,0}=0$. At stage $j$ put
\begin{align}
 w_j&=\frac{R_j/2+z_j-a_{0,j}}{1/2-a_{1,j}},\\
 k_j&=\max\left\{\frac{45457}{125000},\
 10^{-6}\left\lceil10^6\left(
 \frac{5w_j/4-5/6}{3w_j/2-(1+R_j)/2-z_j}
       +\frac{18}{10^5}\right)\right\rceil\right\},\label{eq:retuned-cut}\\
 Y_j(r)&=\frac r{R_j}z_j+
       \frac{1/k_j-2}{6}\left(1-\frac r{R_j}\right),\\
 z_{j+1}&=10^{-10}\left\lfloor10^{10}
                 (Y_j(R_{j+1})-\Delta_z)\right\rfloor,\\
 a_{1,j+1}&=-\frac{Y_j(R_j)-Y_j(R_{j+1})}{\Delta R},\\
 a_{0,j+1}&=Y_j(R_{j+1})-\Delta_z-2p+a_{1,j+1}R_{j+1}.
\end{align}
All constants are rational. The explicit lower cutoff in
\eqref{eq:retuned-cut} is essential: without it the final stage
violates the lower cutoff in the induction inequalities.

\begin{proposition}[The finite moment sequence]\label{prop:chain}
The 240-stage chain satisfies all fourteen inequalities of
Subsection~\ref{subsec:stage}, including both branches of its thirteenth condition,
at both endpoints of every stage. It also satisfies
\[
 u_j(R_{j+1})\le10^{-4},\quad R_j\le w_j,\quad
 \frac{45457}{125000}\le k_j<\frac12,\quad z_{j+1}\ge0.
\]
Each incoming line is strictly below every preceding stage improvement with
the required margin. The lowered line of every stage is a global
minorant of all 240 stage improvements. Precisely, with
$\lambda_j(w)=a_{0,j}-a_{1,j}w$ and $c_\lambda=\Delta_z+p=1.4\cdot10^{-7}$,
\begin{equation}\label{eq:chain-margins}
 \begin{gathered}
 \min_{1\le j\le239}\ \min_{0\le i<j}\ \min_{r\in\{R_{i+1},R_i\}}
 \bigl(Y_i(r)-c_\lambda-\lambda_j(r)\bigr)=p=10^{-7},\\
 0\le a_{1,j}\le0.166,\qquad
 \lambda_j(R_0)\le-2.4\cdot10^{-7}\le-c_\lambda\qquad(1\le j\le239),
 \end{gathered}
\end{equation}
the minimum being attained at $j=1$, $i=0$, where
$\lambda_{j+1}=Y_j-\Delta_z-2p$ identically. Thus \eqref{eq:minorant} holds
with $c_\lambda=\Delta_z+p$ and $0\le a_1\le2/5$.
\end{proposition}
\begin{proof}
Apply the rational recursion to the inequalities of
Subsection~\ref{subsec:stage}.
Each condition is evaluated at both endpoints.
For each incoming or supporting line $\lambda_j$, evaluate its difference
from $Y_i-\Delta_z-p$, $0\le i<j$, at both endpoints of $[R_{i+1},R_i]$, and
evaluate $a_{1,j}$ and $\lambda_j(R_0)$; exact rational arithmetic gives
\eqref{eq:chain-margins}.
These differences are affine in $r$, so endpoint positivity suffices.
The chain enters the scalar Theorem~\ref{thm:exact-infimum}.
\end{proof}

\subsection{The complete comparison inequalities}
\label{subsec:comparisons}
In this subsection, we combine the moment sequence of
Subsection~\ref{subsec:chain} with the count of
Section~\ref{sec:detector}. We verify the comparison at all four
conductor boundaries; Subsection~\ref{subsec:necessary} gives the
corresponding lower bound.

For a count exponent $R(\delta,x)$ and conductor exponent $d$, set
\begin{align}
 E(d,C;\delta,x)
 &=\frac12+\frac{13h}{75}-\frac{l_y}{2}-\frac\ell2-
       \frac{9d}{100}+\frac\delta2+\delta x\left(\ell-\frac C2\right),\\
 C_{\rm old}(d)&=\frac{\min(d,2l_y-d)}{6\kappa},\\
 C_{\rm new}(d)&=\min\left(\frac{3d}{40},
                    \frac{2l_y-(2-B_P)d}{L_P}\right).
\end{align}
The four conductor edges are
\[
 (d,C)=\left(\frac1{200},C_{\rm old}(\frac1{200})\right),\quad
 (\frac{19}{25},C_{\rm old}(\frac{19}{25})),\quad
 (\frac{19}{25},C_{\rm new}(\frac{19}{25})),\quad
 (h+10^{-10},C_{\rm new}(h+10^{-10})).
\]
The marked-length bound $C_{\rm old}$ is that of \cite[Proposition~14.3]{NF3}:
for $d>l_y$ it is case~(2) there, with numerator shift $\delta x/(6\kappa)$,
which requires the gate \cite[(14.15)]{NF3}
\begin{equation}\label{eq:cold-gate}
 R(\delta,x)\le(6\kappa-2\delta x)\frac{\ell}{d}.
\end{equation}
For $d\le6\kappa\ell$ case~(2) coincides with case~(1) there, and
\eqref{eq:cold-gate} is not needed; this includes $d\le19/25$.
Lemma~\ref{lem:cold-gate} verifies \eqref{eq:cold-gate} for $\delta\ge1/8$
up to the top edge; for $\delta<1/8$ and $d>19/25$ it replaces $C_{\rm old}$
by the bound $C_{\rm aff}$ of case~(1).
The bound $C_{\rm new}$ is justified by
Proposition~\ref{prop:reflected-numerator}; its additional inequalities
are verified in Proposition~\ref{prop:numerator-scalar}.
Put $V=5/6-\delta$. The old and initial count functions are
\[
 \begin{aligned}
 D_o&=3-x-2x/(3\kappa),& C_o&=2(1-x)(1-x/(3\kappa)),\\
 J_o&=VD_o+\delta C_o,& R_o&=1-\delta+\frac{\delta VC_o}{2J_o},\\
 D_n&=3-x-4x/L_C,& A_n&=2-4x/L_C,\\
 C_n&=1-2xB_C/L_C,& J_n&=VD_n+\delta(1-x)A_n,\\
 &&R_n&=1-\delta+\frac{\delta V(1-x)C_n}{J_n}.
 \end{aligned}
\]
For an affine improvement $g(r)=g_0-g_1r$, Section~\ref{sec:detector} gives
\[
 \begin{aligned}
 J_g&=3V+2\delta\{1-x(1+2g_1)\},\\
 R_g&=1-\delta+
 \frac{\delta V\{1-x(1+6g_0-4g_1)\}}{J_g}.
 \end{aligned}
\]
The symbols $J_{\rm old}$ and $R_{\rm old}$ below mean $J_o$ and $R_o$.
Each branch is used only where its range conditions hold. With
$c_0=27/1000$, $\nu_0=(1-\tfrac92c_0)/2$, $\eta_0=10^{-7}$,
$U_n=(1-x)C_n$, $U_g=1-x(1+6g_0-4g_1)$, $K=1-x(1+2g_1)$,
\[
 t_n=1+\frac{\delta U_n}{J_n},\quad
 r_n=\frac{A_nt_n+x(2B_C/L_C-1)}{D_n},\quad m_n=t_n-r_n,\qquad
 t_g=1+\frac{\delta U_g}{J_g},
\]
\[
 m_-=\max\{\tfrac3{10},\tfrac{B_C-L_C(c_C-\eta_0)}2\}+\eta_0,\quad
 m_+=\min\{\tfrac{11}{25},\nu_0,\tfrac{B_C-L_C(c_0+\eta_0)}2\}-\eta_0,
\]
these conditions are as follows:
\begin{enumerate}
\item[(O)] $J_o>0$;
\item[(N)] on the initial range: $D_n,A_n,C_n,J_n>0$; $1<t_n<1.2499$;
 $23/37<r_n<1$; $m_-<m_n<m_+$;
 $R_n\ge1-2\delta\nu_0-2\delta xc_0$; $\partial_x(U_n/J_n)<0$;
 $11/25-\nu_0>\eta_0$ and $B_C-2\nu_0-L_C(c_0+\eta_0)>2\eta_0$;
\item[(I)] on the improved range, for a line with domain $[a_-,b]$:
 (I1) $K>0$; (I2) $J_g>0$; (I3) $t_g>1$; (I4) $t_g<1.2499$;
 (I5) $2t_g/3>a_-+10^{-6}$; (I6) $R_g\ge1-\delta(x+(1-x)b)$;
 (I7) $R_g\ge1-\delta(b+2(B_C-b)x/L_C)$; (I8) $R_g\ge1-\delta(b+2(c_C-\eta_0)x)$;
 (I9) $R_g\ge1-2\delta\nu_0-2\delta xc_0$;
 (I10) $(1+6g_0-4g_1)J_g-2\delta(1+2g_1)U_g>0$.
\end{enumerate}
Here (I3)--(I5), and $t_n$, $r_n$, $m_n$ in (N), are \eqref{eq:saving-ranges}
at the interior minimax point (Lemma~\ref{lem:detector-savings}). (N), with
$m_\pm$, keeps the ordinary prime width $(B_C-2m)/L_C$ in $[c_0,c_C]$. (I6)--(I9)
and the $R_n$-condition say that detected lengths outside the line's domain,
namely $r>b$, $2m>b$, or an ordinary length at the cap $\nu_0$, give a count at
most the branch value. (I10) and $\partial_x(U_n/J_n)<0$ fix the sign of the
$x$-derivative. The constants $c_0$, $\nu_0$, $\eta_0$, $23/37$ and $1.2499$ are
fixed choices of the present scalar model; they are not taken from \cite{NF3}
or \cite{LiuB2}. In (A), $b=311/400$, $a_-=1467/2000$, $B_C=1-10^{-12}$,
$L_C=2+10^{-11}$; in (B), $b\uparrow7/9$, $B_C=1$, $L_C=2$.

The count envelope is the minimum of the old count, the initial
count range, and the improved ranges supplied by the lowered own
lines of stages 132, 133 and 134. Each branch is used only inside its
range of validity. The improved range is
\[
 [189/512,15/32]\times[15/32,1/2],
\]
and the initial range is
$[15/64,9/16]\times[9/32,1/2]$.

\begin{theorem}[A rational comparison bound]\label{thm:scalar}
With
\[
 \theta_+=\frac{873346697}{10^9},\qquad
 h_+=\frac{81449508391}{10^{11}},
\]
all four edge inequalities
\begin{equation}\label{eq:edge}
 E(d,C;\delta,x)+\frac{3d}{4}R(\delta,x)
 <\theta_+-10^{-12}
\end{equation}
hold throughout $[0,3/4]\times[0,1/2]$.
All $45$ conditions (O), (N), (I) hold strictly: one, fourteen, and ten for each
of the three lines.
The comparison geometry and its floor margin also hold.
\end{theorem}
\begin{proof}
For a branch $R=N/J$, multiply the margin in \eqref{eq:edge} by its
positive denominator $J$. This gives a bivariate polynomial over
$\QQ$. On a box, positivity of every tensor Bernstein coefficient
implies positivity of the polynomial. Successive dyadic subdivisions
use respectively $1,2,2,57$ subrectangles for the four edges, with maximal
depth 25. The conditions on the parameter ranges are strict without subdivision on
their respective ranges.

The floor margin is
\begin{equation}\label{eq:floor-margin}
 \theta-\frac{51}{100}-\frac h3-\frac{53\ell}{100}
       -\frac{67}{100}10^{-256}\ge\rho.
\end{equation}
Indeed $h_+=(234\theta_+-184)/25-3\rho-10^{-11}$, giving margin
$\rho+10^{-11}/3-(67/100)10^{-256}>\rho$.
The geometry in \eqref{eq:geometry} also gives
\[
 \begin{gathered}
 1/6<\ell<1/5,\qquad \ell<l_x<l_y<1/2,\\
 2l_x-l_y-\ell>0,\qquad 2(l_x+l_y)-1-3\ell>0,\\
 l_y/2-13h_+/75-1/50>7/100.
 \end{gathered}
\]
The additional numerator inequalities of
Proposition~\ref{prop:numerator-scalar}\,(A) hold at the same parameters.
At the edges $(1/200,C_{\rm old}(1/200))$ and $(19/25,C_{\rm old}(19/25))$,
$d<6\kappa\ell$ by Lemma~\ref{lem:cold-gate}\,(i), so case~(2) of
\cite[Proposition~14.3]{NF3} is case~(1) and \eqref{eq:cold-gate} is not needed;
for $19/25<d\le d_{\rm top}$ and $\delta<1/8$ the comparison with
$C_{\rm aff}$ holds by Lemma~\ref{lem:cold-gate}\,(iii).
\end{proof}

\subsection{A lower bound for the fixed comparison}
\label{subsec:necessary}
In this subsection, we bound the infimum of the fixed comparison of
Subsection~\ref{subsec:comparisons} from below. The exact infimum is
determined in Subsection~\ref{sec:exact-infimum}.

Let $\mathcal S_{240}$ be precisely the preceding scalar system, allowing
all 240 lowered supporting lines in its detector envelope and allowing $h$ to
vary, but retaining the displayed parameter ranges, numerator estimate,
four-edge requirements, floor margin, and
$0.873\le\theta\le0.873347$. No other moment or signed comparison is
included. Let $B(\mathcal S_{240})$ be its infimum.

\begin{theorem}[Bounds for the fixed comparison]\label{thm:near-optimal}
\begin{equation}\label{eq:near-optimal}
 0.87334669685<B(\mathcal S_{240})\le0.873346697.
\end{equation}
This interval has length $1.5\cdot10^{-10}$.
\end{theorem}
\begin{proof}
The upper bound is Theorem~\ref{thm:scalar}. For the lower bound,
fix $\delta_0=42767/10^5$, $x=1/2$. Allow every supporting line without
its restrictions on the parameters. Exact rational comparison gives the
smallest supplied count $q_0$ at stage 133. Both the initial count and
the old count at $\kappa=0.746$ exceed $q_0$; the old count increases
with $\kappa$ on the permitted range. Hence $R\ge q_0$ even in this
optimistic relaxation. Put
\[
 s_0=\frac5{12}+\frac{\delta_0}{8}-\frac{3q_0}{4}>0.
\]
Remove the positive additional error exponent and extension of the parameter range, and enlarge the
numerator marked-length bound to $(2l_y-h)/2$. The resulting necessary endpoint
inequality is
\[
 (3+4\delta_0)\theta-\frac73-\frac{25\delta_0}{6}+hs_0\ge0.
\]
The floor condition implies
$h\le(234\theta-184)/25-3\rho$. Therefore
\begin{equation}\label{eq:dual-bound}
 \theta\ge
 \frac{7/3+25\delta_0/6+(184/25+3\rho)s_0}
      {3+4\delta_0+(234/25)s_0}
 =0.8733466968582541\ldots>0.87334669685.
\end{equation}
\end{proof}

\subsection{The exact algebraic infimum}
\label{sec:exact-infimum}
In this subsection, we determine the algebraic infimum of the fixed
comparison in Subsection~\ref{subsec:comparisons}. Section~\ref{sec:whole-positive}
treats the larger class with variable moment ranges and comparison lengths.

Let $(g_0,g_1)$ be the lowered supporting line of stage 133 in the
240-stage recursion. Define
\begin{align}
 H(\theta)&=\frac{234\theta-184}{25}-3\rho
                                  -\frac{201}{100}10^{-256},\\
 J(\delta,x)&=3(5/6-\delta)+2\delta\{1-x(1+2g_1)\},\\
 U(x)&=1-x(1+6g_0-4g_1),\\
 N(\delta,x)&=(1-\delta)J(\delta,x)+(5/6-\delta)\delta U(x).
\end{align}
In the following definitions use $h=H(\theta)$ and the geometry
\eqref{eq:geometry}. Put
\[
 d_\theta=H(\theta)+10^{-10},\qquad
 C_\theta=\frac{2l_y-(2-B_P)d_\theta}{L_P},
\]
and
\begin{equation}\label{eq:exact-Q}
 Q(\theta,\delta,x)=J(\delta,x)
 \{\theta-10^{-12}-E(d_\theta,C_\theta;\delta,x)\}
                     -\frac{3d_\theta}{4}N(\delta,x).
\end{equation}
At $x=1/2$ this is a quadratic in $\delta$:
\[
 Q(\theta,\delta,1/2)=A(\theta)\delta^2+
                             B(\theta)\delta+C(\theta),
\]
whose coefficients are affine rational functions of $\theta$.
The polynomial $\mathfrak D(\theta)=B(\theta)^2-4A(\theta)C(\theta)$
has degree two. Let $\theta_{240}$ be its unique root in
\begin{equation}\label{eq:theta240}
 0.8733466968<\theta_{240}<0.8733466970.
\end{equation}
The rational recursion and \eqref{eq:exact-Q} define this algebraic
number without a rounded input. Numerically,
\[
 \boxed{\theta_{240}=0.8733466968679481026286377687338288472\ldots.}
\]

\begin{theorem}[The infimum of the fixed comparison]
\label{thm:exact-infimum}
For the system $\mathcal S_{240}$ defined above,
\[
 B(\mathcal S_{240})=\theta_{240}.
\]
Every fixed $\theta>\theta_{240}$ sufficiently close to it supplies
strict comparison inequalities, with $h=H(\theta)$. At the infimum, the
only zero margin among the four comparison inequalities is a double contact at
\[
 x=1/2,\qquad
 \delta=\delta_{240}:=-\frac{B(\theta_{240})}{2A(\theta_{240})}
                     =0.4276734\ldots.
\]
At $\theta=\theta_{240}$, the strict inequality
\eqref{eq:edge} fails at this contact; the floor inequality
\eqref{eq:floor-margin} holds with equality.
\end{theorem}
\begin{proof}
On the interval \eqref{eq:theta240}, $A(\theta)>0$, the discriminant
has one root by Sturm's theorem, and
\[
 27/64<\delta_{240}<57/128,\qquad
 (\delta_{240},1/2)\in\mathcal C
 :=[27/64,57/128]\times[31/64,1/2].
\]
Thus
\[
 Q(\theta_{240},\delta,1/2)
       =A(\theta_{240})(\delta-\delta_{240})^2.
\]
Exact Bernstein bounds give, throughout $\mathcal C$ and the entire
$\theta$ interval in \eqref{eq:theta240},
\[
 \partial_xQ<0,\qquad\partial_\theta Q>0.
\]
Hence the stage-133 branch is nonnegative on $\mathcal C$ at the
endpoint, vanishing only at the displayed contact, and is strictly
positive there whenever $\theta>\theta_{240}$.

Outside $\mathcal C$, a uniform three-variable Bernstein cover in
$(\theta,\delta,x)$ proves strict positivity. It has respectively
$1,2,2,41$ ordinary subrectangles on the four edges, and one further subrectangle
on the fourth edge treated by the contact argument. The old
branch's denominators are cleared by the positive factor
$(2\theta-1)^2$. All range conditions (O), (N), (I) remain the same as before.
The branches of the marked-length bound and parameter geometry are valid on the whole
$\theta$ interval. This proves attainability arbitrarily close above
$\theta_{240}$.

For necessity, evaluate at $(\delta_{240},1/2)$. Exact interval
polynomial comparisons show that all other 239 counts from the supporting lines,
even with their restrictions on the parameters removed, exceed the stage-133
count $R_{133}$. The initial count does also. The old count at
$\kappa=0.746$ exceeds it, and its derivative for $x=1/2$ is
\[
 \partial_\kappa R_{\rm old}
 =\frac{\delta(5/6-\delta)^2}{24\kappa^2J_{\rm old}^2}>0.
\]
Thus the full supplied count is at least $R_{133}$ for every
$\theta\ge0.873$. The affine upper bound for the numerator marked length grants at least as
much as the actual minimum defining that bound. The corresponding margin has
positive coefficient of $h$:
\[
 \frac5{12}+\frac{\delta_{240}B_P}{4L_P}
                       -\frac34R_{133}>0.
\]
The floor inequality gives $h\le H(\theta)$. Therefore the actual
top-comparison margin is no larger than
$Q(\theta,\delta_{240},1/2)/J(\delta_{240},1/2)$.
The latter is affine and strictly increasing in $\theta$, and is zero
at $\theta_{240}$. No $\theta\le\theta_{240}$ supplies the required
strict comparison.
\end{proof}

\section{The limiting moment range}
\label{sec:frontier}
In this section, we determine an algebraic upper bound for the
moment recursion of Section~\ref{sec:anchor}. We also treat repeated
use of earlier estimates and prove finite approximation on the
interval needed in Section~\ref{sec:whole-positive}.

Define, for $2/3<R\le7/9$,
\begin{equation}\label{eq:G}
 G(R)=\frac{11R}{16}-\frac7{24}
      -\frac5{16}\left(7R^4(R-2/3)\right)^{1/5}.
\end{equation}
The fifth root is positive. We first bound the recursion from above.
Subsection~\ref{subsec:approximation} constructs finite moment ranges
approaching this bound on the required interval.

\begin{lemma}[Differential identity and convexity]\label{lem:G}
We have $G(7/9)=0$ and
\[
 G'(R)=\frac{(45R-24)G(R)+9R-7}{R(45R-30)},\qquad G''(R)>0.
\]
\end{lemma}
\begin{proof}
Put $H(R)=R^{4/5}(R-2/3)^{1/5}$. Then
\[
 \frac{H'}H=\frac4{5R}+\frac1{5(R-2/3)},\qquad
 \frac{H''}H=-\frac{16}{25R^2(3R-2)^2},\qquad
 G''(R)=\frac{7^{1/5}}{45R^{6/5}(R-2/3)^{9/5}}>0.
\]
Substitution gives the differential equation and $G(7/9)=0$.
\end{proof}

\begin{proposition}[An upper bound for the moment recursion]
\label{prop:frontier}
Suppose a moment sequence starts at $2/3<R_0\le7/9$ with $z_0\le G(R_0)$.
For a step $R\mapsto r<R$, assume
\[
 w\ge R,\quad 0<k<1/2,\quad
 \frac56-\left(\frac54-\frac{3k}{2}\right)w
             -k\frac{1+R}{2}-kz\ge0,
\]
and $2/3<r<R\le R_0\le7/9$.
If $z\le G(R)$, every resulting improvement no larger than
\eqref{eq:propagation} satisfies $z_{\mathrm{new}}\le G(r)$.
\end{proposition}
\begin{proof}
Since $5/4-3k/2>0$, replace $w$ by $R$ to obtain
\[
 k(R-1/2-z)\ge5R/4-5/6>0.
\]
Consequently $k\ge k_*(R,z):=(5R/4-5/6)/(R-1/2-z)$.
The propagated improvement decreases with $k$. At $k=k_*$ it is
\[
 Y_*(r;R,z)=z+(r-R)\{a(R)z+b(R)\},\quad
 a(R)=\frac{45R-24}{R(45R-30)},\quad
 b(R)=\frac{9R-7}{R(45R-30)}.
\]
The expression is increasing in $z$, since
\[
 (R-r)a(R)<(R-2/3)a(R)=1-\frac8{15R}<1.
\]
Lemma~\ref{lem:G} and convexity therefore give
\[
 Y(r)\le Y_*(r;R,z)\le
 G(R)+(r-R)G'(R)\le G(r).
\]
Positive decrements and downward rounding can only decrease the resulting improvement.
\end{proof}

\begin{proposition}[An upper bound for all earlier moment ranges]
\label{prop:reference-pool}
Allow arbitrary reuse of proved moment bounds, nonlinear reference boundaries,
and every cutoff admitted by the short- and long-sum exponents for large values.
Allow every positive finite step $0<u<1/6$, remove the cutoff
floor, and enlarge the prime-length bound for the new estimate to $c=1/6$. Start with all initial joint rectangles
$0<R\le1$, $S\le C(R):=(1-R)/2$. Put
\[
 M_{\mathrm{ref}}=\frac{48+\sqrt{909}}{90}=0.86832918737069634234\ldots,
 \qquad \nu_{\mathrm{ref}}=\frac1{6M_{\mathrm{ref}}-1},\qquad R_c=M_{\mathrm{ref}}-1/6.
\]
There is a unique $R_+\in(0.7286,0.7287)$ on the increasing branch
of $F_G(R)=(1+R)/2+G(R)$ with $F_G(R_+)=M_{\mathrm{ref}}$.
Every available joint marked length is at most
\begin{equation}\label{eq:pool-ceiling}
 \widehat S(R)=
 \begin{cases}
 C(R),&0\le R\le2/3,\\
 1/6,&2/3\le R\le R_c,\\
 M_{\mathrm{ref}}-R,&R_c\le R\le R_+,\\
 C(R)+G(R),&R_+\le R\le7/9,\\
 C(R),&7/9\le R\le1.
 \end{cases}
\end{equation}
In particular the limiting moment bound is unchanged throughout the
critical interval for zero detection $R\ge0.734$. The conclusion is preserved by
free-width truncations of any proved rectangle.
\end{proposition}
\begin{proof}
The defining equations and rational interval arithmetic give
\[
 0.7016<R_c<0.7017,\quad 0.7286<R_+<0.7287,
 \quad G'(0.728)>-1/4,\quad F_G(R_c)<M_{\mathrm{ref}}.
\]
Thus $\widehat S$ is continuous and nonincreasing. Its total-length
bound $F(R)=R+\widehat S(R)$ is nondecreasing, is constant $M_{\mathrm{ref}}$ on
$[R_c,R_+]$, and has derivative at least $1/4$ above $R_+$.
Convexity of $F_G$ gives $F_G(R)\le M_{\mathrm{ref}}$ on $[R_c,R_+]$.

Put $A_\nu=5/4-3\nu/2$. The quadratic identity
$180M_{\mathrm{ref}}^2-192M_{\mathrm{ref}}+31=0$ gives
\begin{equation}\label{eq:resource-fixed-point}
 A_{\nu_{\mathrm{ref}}}R_c+\nu_{\mathrm{ref}}M_{\mathrm{ref}}=5/6,\qquad 1+1/\nu_{\mathrm{ref}}=6M_{\mathrm{ref}}.
\end{equation}
For a stage write $r=HR$, $H=1-6u$, let $S'$ be its proposed
marked length, and put $s=S'-u$. If $S'<u$, then
$S'<C(r)$ since $C(r)\ge3u$, so the initial moment domain suffices. We may
therefore assume $s\ge0$.

Here is a general envelope argument which removes every small-step
restriction. Suppose a previous total-length bound is $F(R)$ and
$\nu_0\in(0,3/4]$ satisfies
\begin{equation}\label{eq:envelope-price}
 A_{\nu_0}R+\nu_0F(R)\ge5/6.
\end{equation}
Then every admitted stage obeys
\begin{equation}\label{eq:finite-step-envelope}
 r+S'\le H F(R)+u(1+1/\nu_0).
\end{equation}
If $k>\nu_0$, this is immediate from propagation and the previous
bound. If $k\le\nu_0$, use its class of large amplitudes and write $F'=r+S'$.
Its short and long inequalities imply, since
$\min\{s/H,\sigma\}\le\sigma$,
\[
 \nu_0H(w+\sigma)\ge\nu_0F'-u(1+\nu_0),\qquad
 A_{\nu_0}Hw+\nu_0F'\le5H/6+u(1+\nu_0).
\]
For $w\le R$, monotonicity of the total-length bound gives
$w+\sigma\le F(R)$, proving \eqref{eq:finite-step-envelope} by
the first inequality. For $w>R$, use the second inequality and
\eqref{eq:envelope-price} to obtain
\[
 \nu_0F'\le H\{5/6-A_{\nu_0}w\}+u(1+\nu_0)
 \le H\nu_0F(R)+u(1+\nu_0).
\]
Thus the same bound holds for all cutoffs. This argument also includes
endpoint decrements, since they only decrease the advertised $S'$.

Induct on the number of completed stages. Initial rectangles satisfy
\eqref{eq:pool-ceiling}. If $r\le R_c$, the enlarged mark cap proves
the ceiling directly. For a previous $R\in[R_c,R_+]$, use
$\nu_0=\nu_{\mathrm{ref}}$. The identity
$A_{\nu_{\mathrm{ref}}}R_c+\nu_{\mathrm{ref}}M_{\mathrm{ref}}=5/6$ and $R\ge R_c$ prove
\eqref{eq:envelope-price}, while
\eqref{eq:finite-step-envelope} gives $r+S'\le M_{\mathrm{ref}}$.
If $R\ge7/9$, use $\nu_0=1/2$. Indeed
\[
 A_{1/2}R+F(R)/2=3R/4+1/4\ge5/6,
\]
and the resulting bound is
$H(1+R)/2+3u=(1+r)/2\le r+\widehat S(r)$.
For $R\in[R_+,7/9]$, put
\[
 \nu_0=k_*(R,G(R))=
       \frac{5R/4-5/6}{R-1/2-G(R)}\in(0,1/2].
\]
The denominator is positive because
$R-1/2-G(R)=R/2-\widehat S(R)>1/5$. The upper bound follows from
$9R+6G(R)\le7$, since its derivative
is positive on this interval and its value at $7/9$ is $7$.
Here \eqref{eq:envelope-price} is an equality and the ODE gives
\[
 1+1/\nu_0=6\{F_G(R)-RF_G'(R)\}.
\]
If $r<R_c$, the marked-length bound gives the conclusion directly.
For $r\ge R_c>2/3$, the finite-step inequality is
\[
 r+S'\le F_G(R)+(r-R)F_G'(R)\le F_G(r).
\]
For $r\ge R_+$ this is the bound for the limiting moment range. For
$R_c\le r\le R_+$, use $F_G(r)\le M_{\mathrm{ref}}$.
This closes the induction for arbitrary finite step sizes.
Finally
$\widehat S$ is nonincreasing, which proves preservation under
free-width truncation.
\end{proof}

For the simultaneous ordinary obstruction we need a convex improvement
majorant rather than the exact ceiling. Define
\begin{equation}\label{eq:convex-pool-gain}
 \mathcal G(P)=
 \begin{cases}
 M_{\mathrm{ref}}-(1+P)/2,&2/3\le P\le R_+,\\
 G(P),&R_+\le P\le7/9,\\
 0,&7/9\le P\le1.
 \end{cases}
\end{equation}
It is continuous and convex: its successive derivatives are
$-1/2$, $G'(P)\ge G'(R_+)>-1/4$, and zero.
Moreover $\widehat S(P)\le C(P)+\mathcal G(P)$ and
$\widehat S(P)\le\max\{C(P),1/6\}$.
Thus the repeated use of the shorter moment ranges is
included without changing the critical improvement at $r_*$.

For the descending chains used below, Proposition~\ref{prop:frontier}
applies at every finite step with $r>2/3$. These chains start with $z_0=0$,
while $G(311/400)>0$. Thus $G$ is an upper bound for those
chains. The upper bound for all earlier estimates above also covers arbitrary reuse
and large steps, with the same $G$ on the critical interval for zero detection. The infimum of the resulting comparison is determined in
Section~\ref{sec:whole-positive}, with a variable lower integration
limit in place of the fixed choice of Section~\ref{sec:finite}.

\subsection{Finite approximation of the limiting moment range}
\label{subsec:approximation}
In this subsection, we approximate the algebraic bound of
Section~\ref{sec:frontier} by finite rational moment sequences.
Subsection~\ref{subsec:sufficiency} uses these sequences at each fixed
boundary above the limiting infimum.

Here the margins in the scalar inequalities are parameters: the
large-value exponent margin, supporting-line padding, endpoint decrement, and rounding
mesh may be arbitrarily small positive numbers. This is a larger
scalar system than $\mathcal S_{240}$.

\begin{proposition}[Finite approximation]\label{prop:scalar-attainment}
Put $a=367/500$. For every compact interval
$I\subset(a,7/9)$ and every $\eps>0$, there is a finite rational
chain with $R_0=b<7/9$, $z_0=0$, $R_n=a$, and $I\subset[a,b]$, such that
\[
 |G(R)-z^{(n)}(R)|<\eps\qquad(R\in I),
\]
where $z^{(n)}$ is its polygonal interpolation. The first condition is
$HF_{\mathrm{high}}>0$; conditions 2--14 retain their displayed
strict margins. The cutoff $k\ge45457/125000$ is retained. The supporting
lines $\lambda_j$ satisfy \eqref{eq:minorant} with $c_\lambda=2q^3$, and
$0\le a_{1,j}\le2/5$.
\end{proposition}
\begin{proof}
Write $a_1,b_1$ for the coefficients in the differential equation of
Lemma~\ref{lem:G}. On $I_0=[a,7/9]$, set
\[
 C_0=1+\max_{I_0}(|a_1|+|a_1'|+|b_1'|+|G''|),\qquad
 c_0=\min_{I_0}G''>0.
\]
Choose rational $b\in(\max I,7/9)$ and $q=(b-a)/n$.
For $R_j=b-jq$, choose positive supporting-line separations, rounding
errors and total endpoint decrements $d_j\in[q^3,2q^3]$, and a positive
large-value margin comparable to $q^2$. Choose the cutoff above its exact threshold with rounding
$O(q^2)$. The incoming line then gives
\[
 w_j-R_j=O_{I_0}(q^3),\qquad
 k_j-k_*(R_j,z_j)=O_{I_0}(q^2).
\]
The propagation formula therefore becomes
\[
 z_{j+1}=z_j-q\{a_1(R_j)z_j+b_1(R_j)\}+O_{I_0}(q^3).
\]
Write $d_j$ for the total downward error, so that
$z_{j+1}=Y_j(R_{j+1})-d_j$. If
$e_j=G(R_j)-z_j$, Taylor's formula gives
\[
 0\le e_{j+1}\le(1-q a_1(R_j))e_j+C_1 q^2,
 \qquad
 \max_j e_j\le G(b)+C_1(b-367/500)q.
\]
Here $C_1$ is independent of $b$ and $n$. Choose
\[
 G(b)<\eps/3,\qquad
 C_1(b-a)q+C_0q^2<2\eps/3.
\]
Linear interpolation on each interval gives
\[
 \sup_{[a,b]}|G-z^{(n)}|
 \le\max_j e_j+(q^2/8)\max_{I_0}|G''|<\eps.
\]

For completeness the supporting-line condition is stable under this
construction. Put $v(R,z)=a_1(R)z+b_1(R)$. Along the graph of $G$,
\[
 v_R+v_zv=G''\ge c_0.
\]
In a sufficiently small neighbourhood it is at least $c_0/2$.
Consequently, for sufficiently small $q$,
\[
 v(R_{j+1},z_{j+1})
       \le v(R_j,z_j)-c_0q/4.
\]
Choose the rational supporting lines
\[
 \lambda_j(R)=Y_j(R)-d_j-4q^3.
\]
For small enough $q$, consecutive slopes differ by at least
$c_0q/8$, whereas $d_j\le2q^3$. Hence
\[
 Y_\ell(R)-d_\ell-\lambda_j(R)\ge2q^3
 \quad(R\in[R_{\ell+1},R_\ell],\ 0\le j,\ell<n).
\]
Indeed, at the next junction the difference is $4q^3-d_{j+1}$;
across each further interval it increases by at least
$c_0q^2/8-2q^3>0$. In the opposite direction both the slope
difference and the junction increment are positive. Affineness
reduces each interval to its endpoints. At the next entry,
\[
 z_{j+1}-\lambda_j(R_{j+1})=4q^3,
 \qquad w_{j+1}-R_{j+1}=O_{I_0}(q^3).
\]
Moreover,
\[
 \sup_{R\in[R_{j+1},R_j]}|G(R)-\lambda_j(R)|
 \le\max_\ell e_\ell+C_0q^2+6q^3.
\]
This tends to zero after choosing $b\uparrow7/9$ and then $q\downarrow0$.
The first incoming line is zero.

The slopes satisfy $0\le a_{1,j}\le2/5$. Indeed $Y_j(R_j)=z_j$ and
$Y_j(R_{j+1})=z_j-qv(R_j,z_j)+O_{I_0}(q^3)$, so
$a_{1,j}=-v(R_j,z_j)+O_{I_0}(q^2)$, and
$|v(R_j,z_j)-G'(R_j)|\le C_0e_j\le C_0(G(b)+C_1q)$. Since $G''\ge c_0$,
$|G''|\le C_0$ and $G(7/9)=G'(7/9)=0$,
\[
 -G'(R_j)\ge-G'(b)\ge c_0\Bigl(\frac79-b\Bigr),\qquad
 G(b)\le C_0\Bigl(\frac79-b\Bigr)^2,\qquad -G'(R_j)<\frac16 .
\]
Hence, for $7/9-b<c_0/(2C_0^2)$ and then $q$ small,
\[
 0<\frac{c_0}2\Bigl(\frac79-b\Bigr)-O(q)\le a_{1,j}
 \le\frac16+C_0^2\Bigl(\frac79-b\Bigr)^2+O(q)<\frac25 .
\] Since $b<7/9$, its cutoff is strictly below
$1/2$ once $q$ is small enough.

The other conditions have uniform strict limiting margins. On
$367/500\le R\le7/9$,
\[
 0\le G(R)<31/10^4,\quad
 -1/6<G'(R)\le0,\quad
 k_*(R,G(R))>0.3644>45457/125000,
\]
Indeed, $G''>0$, $G'(7/9)=0$, and exact endpoint bounds give
$G(a)<31/10^4$ and $G'(a)>-1/6$. Furthermore,
\[
 \frac{d}{dR}k_*(R,G(R))
 =\frac{33R-48G(R)-14}
 {72R\{R-1/2-G(R)\}^2}>0,
\]
so the cutoff lower bound follows from its value at $a$. Also
\[
 S=(1-R)/2+G(R)<0.1361<0.137,
 \quad R+S<0.892,
 \quad R-0.7-G(R)>0.0309.
\]
The limiting expressions in conditions 2--14 have the following
strict rational lower bounds:
\[
 \begin{array}{c|rrrrrrr}
 j&2&3&4&5&6&7&8\\\hline
 L_j&0.0009&0.0039&0.008&0.018&0.015&0.243&0.0309\\[2pt]
 j&9&10&11&12&13&14&\\\hline
 L_j&0.130&0.039&0.067&0.012&0.147&0.012&
 \end{array}
\]
These follow from the preceding bounds with $H=1$, $u=0$,
$w(k)=w_+=R$, and $s=S$. Continuity supplies all
strict inequalities for sufficiently small $q$. Rational rounding preserves
them. The analytic estimate permitting these variable margins is
Proposition~\ref{prop:high-parametric}.
\end{proof}

\subsection{An algebraic lower bound for the comparison}
\label{subsec:dual}
In this subsection, we derive a lower bound for the comparison from
the algebraic function in \eqref{eq:G}. Section~\ref{sec:whole-positive}
extends the argument to unequal ordinary moments and variable
comparison lengths.

Let $r_*$ be the unique root in
\[
 \frac{7523220538}{10^{10}}<r_*<\frac{7523220539}{10^{10}}
\]
of
\begin{equation}\label{eq:r-star}
 \left\{\frac{19(3r-2)(9r+2)}{3(45r-14)}\right\}^{5}
       =7r^4(r-2/3).
\end{equation}
Define
\begin{equation}\label{eq:relaxed-barrier}
 \delta_* =\frac{45r_*-14}{6+54r_*},\qquad
 B_{\mathrm{rel}}=\frac{14+25\delta_*}{18+24\delta_*}
                  =0.8733458561067\ldots.
\end{equation}
Clearing denominators in \eqref{eq:r-star} and removing the factor
$3r-2$ gives a degree-nine polynomial. Sturm's theorem isolates
$r_*$ in the displayed interval. The expression inside the fifth
power is positive there.

\begin{proposition}[A lower-bound identity]\label{prop:relaxed-dual}
Let $M,\ell\in\RR$, set $\delta=\delta_*$, and put
\[
 L_0=\frac56+\frac M{12}-\frac\ell6,\quad
 L_K=\frac13+\frac{7M}{12}+\frac\ell3,\quad
 H=1+\frac{3\delta}{4}
       -\left(\frac12+\frac\delta4\right)M+\frac{3\delta\ell}{4}.
\]
If a comparison requires $B\ge L_0,L_K,H$, then $B\ge B_{\mathrm{rel}}$.
\end{proposition}
\begin{proof}
The positive weights
\[
 u=\frac{25\delta+8}{6(4\delta+3)},\quad
 v=\frac{4-\delta}{6(4\delta+3)},\quad
 w=\frac1{4\delta+3}
\]
satisfy $u+v+w=1$ and the exact identity
\[
 uL_0+vL_K+wH=\frac{14+25\delta}{18+24\delta}.
\]
\end{proof}

The connection with the relaxed detector is explicit. Put
$F(r)=(1+r)/2+G(r)$ and $t_*=3r_*/2$. Equations
\eqref{eq:G}--\eqref{eq:r-star} give
\[
 1-\delta_*F(r_*)
 =\frac16+\left(\frac56-\delta_*\right)t_*
 =\frac{10+3\delta_*}{18}=:R_*.
\]
Thus
\[
 \frac5{12}+\frac{\delta_*}{8}-\frac{3R_*}{4}=0.
\]
This is the amplitude at which the optimistic endpoint comparison loses
its dependence on $h$. It produces the plane $H$ of
Proposition~\ref{prop:relaxed-dual} when the numerator retains its
coefficient-two fourth-moment/H\"older estimate.

This obstruction has a specified scope: the limiting moment range of
Proposition~\ref{prop:frontier}, the supplied short/long detector
alternatives, and the unchanged positive numerator estimate. It does not
exclude an improved long inverse estimate, a new mixed moment, a signed
comparison, or a numerator estimate beyond those inequalities. Section~\ref{sec:whole-positive} proves finite attainability and the
lower bound allowing unequal ordinary moments.

\section{The infimum of the positive comparison}
\label{sec:whole-positive}
In this section, we determine the infimum of the positive comparison
using the moment ranges of Section~\ref{sec:frontier}. We prove the
upper bound by finite constructions in Subsection~\ref{subsec:sufficiency}
and the lower bound for unequal ordinary moments and variable lengths
in Subsections~\ref{subsec:unequal} and~\ref{subsec:geometry}.

We now allow the whole limiting moment range and all unequal two-ordinary
moments, rather than retaining only the numerator estimate used in
Section~\ref{sec:frontier}.

\begin{definition}[The positive comparison class]\label{def:whole-system}
Let $\mathcal S_{\mathrm{pos}}$ consist of the positive comparisons
using the earlier direct majorant, pointwise amplitude bounds,
ordinary reflection, H\"older's inequality and the long inverse exponent
\[
 e(r)=\max\{1,(1+5r)/6\}.
\]
The comparison parameters satisfy
\[
 l_x,l_y>0,\qquad\ell\ge0,\qquad b=l_y-l_x\ge0,\qquad
 1/2<a\le51/100.
\]
Allow every finite joint moment construction satisfying the fourteen
strict inequalities of Subsection~\ref{subsec:stage}, every permitted
zero-detection cutoff and all unequal two-ordinary moments supplied
by these constructions. Earlier moment estimates may be used in
any order, with nonlinear or piecewise reference boundaries.
The short- and long-sum estimates for large values and the bounds
for small values are retained. Only the auxiliary positive margins,
supporting-line and cutoff decrements, endpoint decrements and
rounding errors may tend to zero, after fixing a strict target.

For the lower bound, enlarge the ordinary prime-length bound to
$S<1/6$ and the new reference prime-length bound to $1/6$.
Also allow every finite step $0<u<1/6$, remove the
reference cutoff floor, and omit the restrictions on the number of
available prime factors and on reflection.
Proposition~\ref{prop:reference-pool} bounds these enlarged ranges
by $\widehat S$ and the corresponding convex majorant $\mathcal G$.
Allow the initial range
\[
 S\le\mathcal C(P):=(1-P)/2,\qquad 0\le P\le1,
\]
and every improvement permitted by $\widehat S$ and $\mathcal G$,
with the same bounds for independent fixed unitary twists.
\end{definition}

\begin{theorem}[The comparison infimum]\label{thm:whole-positive}
With $r_*$ defined by \eqref{eq:r-star}, the infimum for
Definition~\ref{def:whole-system} is
\begin{equation}\label{eq:whole-optimum}
 \boxed{B_* =\frac{99r_*-14}{12(9r_*-1)}
 =0.87334585610671857680118479606507235677\ldots.}
\end{equation}
The lower bound allows arbitrary finite step sizes and repeated use of earlier estimates,
reference mark cap $1/6$, removal of the cutoff floor, and all granted
unequal ordinary moments. In particular $\theta_{240}$ is not the infimum of this larger
comparison class. The obstruction includes positive interpolation of all
unequal two-ordinary moments and arbitrary $b\ge0$; it does not apply to a new mixed estimate using cancellation
between inverse and ordinary sums.
\end{theorem}

The number $B_*$ has algebraic degree nine. Its primitive minimal
polynomial is
\begin{align*}
 \mathcal P(B)={}&487371101862528 B^9-4126408710053184 B^8\\
 &+15517896164111592 B^7-34020380857037616 B^6\\
 &+47916748658170215 B^5-44964545308854309 B^4\\
 &+28111661257098222 B^3-11291220876239226 B^2\\
 &+2643837682856883 B-274959111914881.
\end{align*}
It is obtained from the degree-nine polynomial for $r_*$ by
$r=(12B-14)/(108B-99)$. Exact bisection isolates the indicated root
to more than $70$ decimal places. Irreducibility follows modulo $11$:
if $f\in\mathbb F_{11}[X]$ is the monic reduction, then
\[
 X^{11^9}\equiv X\pmod f,\qquad
 \gcd(f,X^{11^3}-X)=1.
\]
These are the Rabin conditions for degree nine.

\subsection{The limiting inequalities and finite constructions}
\label{subsec:sufficiency}
In this subsection, we combine the finite approximation of
Subsection~\ref{subsec:approximation} with the exact comparison
inequalities. This proves the upper bound for the infimum in
Theorem~\ref{thm:whole-positive}.

Set
\begin{equation}\label{eq:ideal-parameters}
 \begin{aligned}
 \delta_*&=\frac{45r_*-14}{6(9r_*+1)},&
 h_*&=\frac{2(9r_*+2)(45r_*-14)}{(9r_*-1)(117r_*-14)},\\
 g_0&=\frac{17-18r_*}{3(45r_*-14)},&
 g_1&=\frac{135r_*^2-42r_*-38}{6r_*(45r_*-14)}.
 \end{aligned}
\end{equation}
Then $g_0-g_1r$ is the tangent to $G$ at $r_*$, and
\[
 h_*=0.8153245038586475907797655975\ldots,\qquad
 \delta_*=0.4258300474448933414321123951\ldots.
\]
Use the expressions of Theorem~\ref{thm:scalar}, with
\[
 \kappa=\kappa_1=374887/500000,\qquad
 B_C=B_P=1,\qquad L_C=L_P=2.
\]
Here $\kappa$ is fixed independently of $B$ in the old count and
old numerator estimate; all auxiliary losses tend to zero. Use the original initial
range and also
\begin{equation}\label{eq:wide-window}
 [15/64,17/32]\times[1/4,1/2].
\end{equation}
Conditions (N) are strictly positive on this larger
range. The ideal tangent satisfies conditions (I1)--(I10) with $b=7/9$; since
(I6)--(I8) are strict at $b=7/9$, they persist for $b<7/9$ close to $7/9$.

We verify the limiting comparison as follows.
Clear positive denominators and write $Q_j$ for its numerator.
At the top parameter and $x=1/2$,
\begin{equation}\label{eq:ideal-double-contact}
 Q_3(\delta,1/2)=A_*(\delta-\delta_*)^2,\qquad A_*>0.
\end{equation}
On the contact rectangle
$[27/64,57/128]\times[31/64,1/2]$,
$-\partial_xQ_3>0$. Away from this rectangle an exact rational
Bernstein cover gives strict positivity on all four boundary segments:
\[
 \begin{array}{c|rrrr}
 \text{edge}&0&1&2&3\\\hline
 \text{ordinary subrectangles}&1&2&2&37\\
 \text{contact subrectangles}&0&0&0&1
 \end{array}
\]
The maximum subdivision depth is $13$. The coefficients are uniform
on a rational interval of width less than $10^{-35}$ isolating $r_*$.
Thus the limiting comparison margin is nonnegative, with its only possible
zero at $(\delta_*,1/2)$ on the top edge.
The inequalities of Proposition~\ref{prop:numerator-scalar}\,(B) other
than $\Sigma_N-\mathcal E_0\ge0$ have strictly positive margins on
compact subrectangles, and $\Sigma_N-\mathcal E_0$ is bounded below by
the third and fourth edge margins. They therefore persist for the
perturbed lines and for $B>B_*$ close to $B_*$
(Corollary~\ref{cor:cnew-edges}).

For $B>B_*$ close to $B_*$, fix $h=h_*$ and the tangent line. At the
top parameter,
\[
 \partial_B\{J(B-E)-3hN/4\}=J(3+8\delta x)>0.
\]
The denominator and range inequalities have strict margins.
Compactness, the finite cover and Proposition~\ref{prop:scalar-attainment}
therefore give a finite rational chain with positive edge margins
for every such fixed target. The direct inequalities are made strict
by using an intermediate boundary $B'\in(B_*,B)$, as in
Theorem~\ref{thm:all-fields}. Put $a_-=1467/2000$, $a=367/500$, and
$\lambda_*(R)=g_0-g_1R$. Exact endpoint bounds give
\[
 \lambda_*(a_-)<G(a)-(a-a_-)/2.
\]
Since $R\mapsto(1-R)/2+\lambda_*(R)$ is decreasing,
\[
 \frac{1-R}{2}+\lambda_*(R)
 <\frac{1-a}{2}+G(a)\qquad(a_-\le R\le a).
\]
Choose the finite approximation error smaller than this strict gap.
Truncating the free length of its last moment range supplies this extension.
On $[a,b]$, choose the supporting-line approximation with
$|\lambda_j-G|<\varepsilon$. Then
\[
 \lambda_*-2\varepsilon\le\lambda_j-\varepsilon
 \qquad(R\in[R_{j+1},R_j]).
\]
Choose rational coefficients for a line $\lambda_{\mathbb Q}$ with
\[
 \lambda_*-3\varepsilon\le\lambda_{\mathbb Q}
 \le\lambda_*-2\varepsilon\qquad(R\in[a_-,b]).
\]
The denominators in the earlier estimates have a positive minimum on their compact
ranges. All count functions are therefore uniformly continuous in
the line coefficients. Choosing $\varepsilon$ after the strict
comparison margin proves the finite rational assertion.

The floor imposes no limiting restriction after retuning. Its general
exponent at scale $Nu\asymp Z^v$ is
\begin{equation}\label{eq:variable-floor}
 E_a(v)=\frac4{25}l_x+a-\frac{33}{50}-a l_y
             +(a+4/25)v+(a-33/50)\ell.
\end{equation}
Let $C(B)=B-(4+l_y-l_x)/6$ be the principal Mellin exponent.
Using \eqref{eq:geometry},
\[
 \begin{aligned}
 C(B)&=B-1/2-h/3+\ell/2,\\
 E_{51/100}(h)&=1/100+(103/100)\ell,\\
 E_a(h)-E_{51/100}(h)&=(a-51/100)(1+3\ell),\\
 C(B)-E_a(h)&=B-51/100-h/3-(53/100)\ell\\
 &\quad+(51/100-a)(1+3\ell).
 \end{aligned}
\]
At the limiting parameters, $a=509/1000$ gives a floor margin greater
than $10^{-3}$ by rational interval bounds.
Proposition~\ref{prop:floor-analytic} gives the corresponding
integration path and the estimate for the compensated cubic product.

\subsection{Amplitudes satisfying all unequal ordinary moments}
\label{subsec:unequal}
In this subsection, we give simultaneous amplitudes satisfying the
permitted unequal ordinary moments. Subsection~\ref{subsec:geometry}
uses these amplitudes to prove the lower bound in
Theorem~\ref{thm:whole-positive}.

For the necessary direction put
\[
 m_D=r_*/2,\quad z_*=G(r_*),\quad c_*=m_D+z_*,\quad
 R_*=1-\delta_*(1/2+c_*).
\]
Use the convex majorant for all earlier estimates $\mathcal G$ of
\eqref{eq:convex-pool-gain}, which agrees with $G$ throughout
$[R_+,7/9]$. For the necessary direction, allow every marked length up to
$Z(P):=\widehat S(P)$, including the initial rectangles. Then
\begin{equation}\label{eq:capacity-upper}
 Z(P)\le\mathcal C(P)+\mathcal G(P)\quad(2/3<P\le1),\qquad
 Z(P)=\mathcal C(P)\quad(0\le P\le2/3).
\end{equation}
For the enlarged class used in the obstruction, the granted marked
cap gives the global bound
\begin{equation}\label{eq:uniform-gain-cap}
 Z(P)\le\max\{\mathcal C(P),1/6\}\le\mathcal C(P)+1/6\qquad(0\le P\le1).
\end{equation}
This necessary direction grants mark cap $1/6$, removes the
cutoff floor, and allows every finite step $0<u<1/6$. Proposition~\ref{prop:reference-pool} includes arbitrary
repeated use of earlier estimates and free-width truncation. It therefore grants more
reference marked length than the original fourteen-condition construction.

On a set of $\lfloor U^{R_*}\rfloor\asymp U^{R_*}$ parameters, give every prime
subproduct squared amplitude $U^{\delta_*z}$ and put
\begin{equation}\label{eq:new-saturation-model}
 s(y)=\begin{cases}
 0,&0\le y<1/3,\\
 \displaystyle\min\left\{\frac{\delta_*y}{2},
       \frac{\delta_*}{4}\bigl(y+c_*-\mathcal G(2y)\bigr)\right\},
       &1/3\le y\le1/2.
 \end{cases}
 \qquad |S_y|=U^{s(y)}.
\end{equation}
On $[1/3,R_+/2]$,
$y+\mathcal G(2y)=M_{\mathrm{ref}}-1/2<c_*$.
On $[R_+/2,m_D]$,
\[
 \frac{d}{dy}\{y+G(2y)\}=1+2G'(2y)>0,\qquad
 m_D+G(2m_D)=c_*.
\]
Therefore $s(y)=\delta_*y/2$ for $1/3\le y\le m_D$. If both factors are at least $1/3$,
convexity gives
\[
 \mathcal G(y_1+y_2)\le\frac{\mathcal G(2y_1)+\mathcal G(2y_2)}2,
\]
and hence
\begin{equation}\label{eq:all-new-unequal}
 R_*+2s(y_1)+2s(y_2)+\delta_*Z(y_1+y_2)\le1.
\end{equation}
If one factor is below $1/3$, the excess is at most
\[
 -\delta_*\{c_*/2+\min(y_1,y_2)/2-1/6\}<0.
\]
If both are below $1/3$, it is at most $-\delta_*c_*<0$.
Thus every unequal ordinary moment is respected simultaneously.
Assigning the same length-dependent amplitude to every fixed unitary twist
also respects all ordinary moments with two fixed unitary twists at these
bounds on marked length.
Pointwise ordinary bounds hold by construction. For $1/2<y\le1$
use the reflected amplitude at $1-y$; for $y>1$ assign zero amplitude
to the empty-dual limiting model. For $0\le y_i\le1$, put $\widetilde y_i=\min(y_i,1-y_i)$.
Then $\widetilde y_1+\widetilde y_2\le y_1+y_2$, and
\[
 Z(y_1+y_2)\le Z(\widetilde y_1+\widetilde y_2).
\]
Thus the inequalities already proved apply to every reflected pair.
Set $Z(P)=0$ for $P>1$. The pointwise and unmarked estimates are
also preserved. Apply
the same extension to the small-numerator amplitude below.

The inverse amplitudes may be assigned as in the known obstruction:
$|M_{r_*}|^2=U^{\delta_*r_*}$,
$|M_r|^2=U^{\delta_*r}$ for $3r_*/2\le r\le3/2$,
and $1$ elsewhere. At the two critical splits,
\[
 R_*+\delta_*r_*+\delta_*Z(r_*)=1,\qquad
 R_*+\delta_*\frac{3r_*}{2}
       =\frac{1+5(3r_*/2)}6.
\]
The other short inverse inequalities are strict; the long inverse
margin is $(5/6-\delta_*)(r-3r_*/2)\ge0$.
Put $t_0=3r_*/2$. For any split $r+m=t$,
\[
 t\le t_0\ \Longrightarrow\ r\le r_*\ \text{or}\ m\le m_D,
 \qquad
 t\ge t_0\ \Longrightarrow\
 \frac16+(5/6-\delta_*)t\ge R_*.
\]
The short-moment endpoint equalities and the long inverse inequality
therefore permit count exponent $R_*$ for every supplied cutoff.
The selected
operators inherited from the earlier paper have prime-amplitude
thresholds above $1/2$; all positions in this model have squared
amplitude slope $\delta_*<1/2$, so those operators impose no additional
saving. The same observation applies to the $\delta_0=37/100$ model below. These are
models of inequalities, not assertions that arithmetic parameters realize
the assigned amplitudes.

\subsection{Variable comparison lengths and the numerator estimate}
\label{subsec:geometry}
In this subsection, we allow the comparison lengths to vary and
complete the lower bound in Theorem~\ref{thm:whole-positive}.
The proof uses the amplitudes of Subsection~\ref{subsec:unequal}
and separates the possible numerator lengths.

Since $8741/10000>B_*$, it suffices to consider $B\le8741/10000$.
Let $l_x,l_y>0$ and $\ell\ge0$, and put
\[
 M=l_x+l_y,\quad b=l_y-l_x\ge0,\quad
 h=1-(M-b)/2+\ell,\quad n=1-l_y/h.
\]
The direct majorant \cite[Proposition~6.1(4), (6.13)]{LiuB2} gives the three planes
\cite[(6.51)]{LiuB2} (its $h=1-l_x+\ell$ agrees with $h$ here, since $M-b=2l_x$):
\[
 B\ge L_0,\quad B\ge L_K,\quad
 B\ge L_0+G_0,\qquad G_0=2b/3-M/4.
\]
For $\mu=37/100$, the identity \cite[(6.52)]{LiuB2} is
\begin{align*}
 h-l_y-\mu h={}&\frac{11(4-3\mu)}6
 -\left(\frac{22}3-\frac{25\mu}4\right)L_0
 -\left(\frac23+\frac\mu4\right)L_K
 -\frac{3\mu}4(L_0+G_0).
\end{align*}
All three subtracted coefficients are positive. If $B\le0.8741$,
the right side is at least $41671/12000000>0$. Also
$M\le(12/7)(B-1/3)<1$ and $h\ge1-M+\ell>0$.
Hence $n>0.37$.
If $7/18\le n<1/2$, then $\mathcal G(2n)=0$ and
$c_*<19/50<7/18\le n$.
Consequently \eqref{eq:new-saturation-model} gives
\[
 R_*+s(n)=\frac{3R_*+1-\delta_*\mathcal C(2n)}4.
\]
Thus all the additional unequal moments permit the same adverse
numerator value as the earlier fourth-moment estimate. The plane $H$ in
Proposition~\ref{prop:relaxed-dual} is necessary, proving $B\ge B_*$.
For $n\ge1/2$ the estimate from the approximate functional equation uses its
half-length endpoint. The same model has
$R_*+4s(1/2)=1$ and therefore permits exactly the unmarked
endpoint value $(3R_*+1)/4$ of the no-prime fourth moment
\cite[proof of Lemma~6.3]{LiuB2}. The unmarked endpoint obstruction gives
the stronger bound. Explicitly, put $\delta=\delta_*$,
\[
 H_{1/2}=1+5\delta/8-(1/2+\delta/16)M
                  +\delta b/16+5\delta\ell/8,
 \qquad D_e=h-2l_y\ge0,
\]
\[
 q_e=19-21\delta/2,\quad
 v_e=13/q_e,\quad u_e=(6-21\delta/2)/q_e,\quad
 w_e=u_e/3+5\delta v_e/8,\quad z_e=\delta v_e/16+w_e/2.
\]
The exact dual identity is
\[
 B-v_e=u_e(B-L_K)+v_e(B-H_{1/2})+w_eD_e+z_eb.
\]
All weights are positive since $21/50<\delta_*<1/2$. Therefore
\[
 B\ge\frac{13}{19-(21/2)\delta_*}>0.89.
\]

It remains to exclude $0.37<n<7/18$, where the new numerator
moments may genuinely be stronger. Set $c=1/250$. At
$\delta_0=37/100$ its balanced contact is rational:
\[
 r_0=\frac{24257}{33000},\quad m_0=r_0/2<0.37,\quad
 R_0=\frac{4471723}{6600000}.
\]
Use $\lfloor U^{R_0}\rfloor$ parameters, prime squared amplitudes
$U^{\delta_0z}$, and the inverse assignment above with
$(r_*,\delta_*,R_*)$ replaced by $(r_0,\delta_0,R_0)$. The endpoint identities are
\[
 R_0+\delta_0\{r_0+\mathcal C(r_0)+c\}=1,\qquad
 R_0+\delta_0(3r_0/2)=\{1+5(3r_0/2)\}/6.
\]
To respect even the stronger limiting moment estimates at shorter lengths,
use the convex majorant
\[
 \widetilde G_0(P)=
 \begin{cases}
 \mathcal G(P)+c-\mathcal G(r_0),&2/3\le P\le r_0,\\
 c,&r_0\le P\le1.
 \end{cases}
\]
Here $0<\mathcal G(r_0)=G(r_0)<c$, and $\mathcal G'(r_0)<0$, so the function is convex and
majorizes the whole available improvement. Use the amplitude function
\[
 s_0(y)=\min\{\delta_0 y/2,
       \delta_0[y+m_0+c-\widetilde G_0(2y)]/4\}
\]
for $1/3\le y\le1/2$, and zero below $1/3$; extend by reflection
for $1/2<y\le1$ as in Subsection~\ref{subsec:unequal}.
The same convexity calculation
as in \eqref{eq:all-new-unequal} proves all unequal moment bounds.
For a single shorter factor, the inequality is strict because
$(m_0+c)/2>1/6$. The endpoint inequality $m_0+G(r_0)>M_{\mathrm{ref}}-1/2$ ensures
$s_0(y)=\delta_0y/2$ for $1/3\le y\le m_0$. At the detector length
$s_0(m_0)=\delta_0m_0/2$;
at every numerator length $n>0.37>m_0$,
$s_0(n)=\delta_0(n+m_0)/4$. Thus its adverse numerator value is
precisely that obtained from the marked-length bound $\mathcal C(2n)+c$.
Its necessary numerator plane is
\[
 H_c=\frac{1+\delta_0}{2}-\frac{l_y}{2}
 +h\left(\frac{3R_0+1}{4}-\frac16\right)
 +\frac{\delta_0-1}{2}\ell
 -\frac{\delta_0(2l_y-h)}8-\frac{h\delta_0c}{4}.
\]
Set $q=7/18$ and define the nonnegative differences
\[
 A=B-L_0,\quad B'=B-L_K,\quad C=B-H_c,\quad
 D=qh-(h-l_y).
\]
Exact coefficient comparison gives
\begin{align*}
 B-\frac{72703411}{83204812}
 ={}&\frac{57303411}{83204812}A
   +\frac{10501401}{83204812}B'\\
 &+\frac{3850000}{20801203}C
   +\frac{3553203}{166409624}D.
\end{align*}
All coefficients are positive. Hence this entire range forces
\[
 B\ge\frac{72703411}{83204812}
      =0.87378853761486775548\ldots>B_*.
\]
Together with the preceding cases, this proves the lower bound in
Theorem~\ref{thm:whole-positive}. The limiting comparison inequalities
and finite approximation prove the upper bound.

Theorem~\ref{thm:whole-positive} concerns the stated positive
inequalities. Section~\ref{sec:transfer} proves the analytic
induction and the choice of the lower integration limit, yielding
Theorem~\ref{thm:all-fields}.

\section{The joint moment induction over number fields}
\label{sec:transfer}
In this section, we prove the joint moment induction underlying the
constructions of Sections~\ref{sec:finite}--\ref{sec:whole-positive}.
The argument combines Gauss-sum identities, Poisson summation,
complete-factor selection and the reference ordinary moment estimate.
Subsection~\ref{subsec:all-fields} applies these estimates to the
finite-order zero-free theorem.

Let $F\supset\mu_{12}$ be fixed and totally complex. All implied
constants below may depend on $F$, the excluded places $S$, and fixed
coefficient characters. Polynomial height exponents must remain finite,
and the prime mesh depends only on $F$, $\eps$ and the numerical
margins, uniformly in the test supports, characters and the constant
$C_0$ of Subsection~\ref{subsec:length-notation}.

\subsection{Gauss sums and ideal sums}
\label{subsec:identities}
In this subsection, we record the Gauss-sum and ideal-sum identities
used in Subsections~\ref{subsec:conversion}--\ref{subsec:selection}.
The identities hold over the fixed number field without a restriction
on its residue degrees.

\begin{lemma}[Fourth-power Gauss identity]\label{lem:gauss}
Let $k$ be a finite field of order $q$, $\psi$ a nontrivial additive
character, and $\chi$ a character of exact order three. Extend $\chi$
by zero and put
\[
 \tau=\sum_{a\in k}\chi(a)\psi(a),\qquad
 J=\sum_{a\in k}\chi(a)\chi(1-a),\qquad g=\tau/\sqrt q.
\]
Then
\[
 \tau^3=qJ,\quad |J|=\sqrt q,\quad
 g^4=\frac J{\sqrt q}\,g.
\]
\end{lemma}
\begin{proof}
The change of variables $a+b=t$ and Gauss conjugation give
\[
 \tau(\chi)^2=J\tau(\chi^2),\qquad
 \tau(\chi)\tau(\chi^2)=\chi(-1)q=q,\qquad
 |\tau(\chi)|=|\tau(\chi^2)|=\sqrt q.
\]
Consequently
\[
 \tau^3=qJ,\qquad |J|=\sqrt q,\qquad
 g^4=\tau^4/q^2=(J/\sqrt q)g.
\]
\end{proof}

This is the local power identity used to select remaining prime positions. For a
number field, its phase $J/\sqrt q$ must be retained in the actual
coefficient character; it cannot be replaced by its absolute value
before the transformed polynomial is identified.

\begin{lemma}[Ideal sums and injective marking]\label{lem:columns}
Let $\{\mathfrak p_i\}$ be distinct nonzero prime ideals outside $S$.
The map
\[
 U\longmapsto\prod_{i\in U}\mathfrak p_i
\]
is injective on finite subsets. For $X\ge1$, its image of norm at most $X$ has
$O_F(X)$ elements, and
\[
 \sum_{N\mathfrak a\le X}\frac1{N\mathfrak a}\ll_F1+\log X.
\]
Fixed-degree divisor multiplicities are $O_{F,\eps}(X^\eps)$.
\end{lemma}
\begin{proof}
Unique factorization of nonzero ideals proves injectivity. The ideal
counting bound and partial summation prove the second and third
assertions. The last is the usual fixed-degree ideal-divisor bound.
\end{proof}

\begin{lemma}[Norm-scaled archimedean Poisson homogeneity]
Let $n=[F:\QQ]$, $Y>0$, and let $f$ be a Schwartz function on $F\otimes\RR$.
For $f_Y(v)=f(Y^{-1/n}v)$, with self-dual additive measure,
\[
 \widehat f_Y(\xi)=Y\widehat f(Y^{1/n}\xi).
\]
\end{lemma}
\begin{proof}
Substitute $v=Y^{1/n}w$ in the $n$-dimensional Fourier integral.
The real Jacobian is $(Y^{1/n})^n=Y$.
\end{proof}

The lemma explains why the leading norm-volume exponent need not grow
with the degree. It does not by itself prove the required dual-parameter
estimate. In higher degree, unit orbits and the full archimedean shape
must be included. Replacing $N\alpha$ by one complex embedding would
be invalid when the unit rank is positive.

\subsection{Conversion of cubic Gauss coefficients}
\label{subsec:conversion}
In this subsection, we convert cubic Gauss coefficients to M\"obius
coefficients in every residue degree. Subsection~\ref{subsec:second-poisson}
uses the identity in the transformed inverse second moment.

Let $\mathbb F_q$ have odd characteristic, $q\equiv1\pmod6$,
and let $\chi$ have order six. Fix a nontrivial additive character and
put $g_j=q^{-1/2}\sum_x\chi(x)^j\psi(x)$ for $1\le j\le5$, with every nontrivial
multiplicative character zero at zero. Define
\[
 A=-g_2^3,\qquad C=\overline A\,g_2,\qquad
 G=\overline{\chi(4)}g_3.
\]
\begin{lemma}[Cubic-to-M\"obius conversion]\label{lem:local-conversion}
For every such finite field,
\[
 |A|=|C|=|G|=1,\quad
 g_1g_2=Gg_2^3,\quad -g_1\overline G=\overline C,
 \quad -g_5G=\chi(-1)C.
\]
\end{lemma}
\begin{proof}
The Gauss norm and conjugation identities give
$|g_j|=1$ and $g_4=\overline{g_2}$. The duplication identity is
\[
 g_1g_4=\overline{\chi(4)}g_2g_3.
\]
For clarity it follows directly from
\[
 J(\chi,\chi)=\sum_y\chi(y)\{1+\chi^3(1-4y)\}
       =\overline{\chi(4)}J(\chi,\chi^3)
\]
and $J(\alpha,\beta)=\sqrt q\,g(\alpha)g(\beta)/g(\alpha\beta)$.
Thus $g_1=Gg_2^2$. Since $A=-g_2^3$, $C=-\overline{g_2}^{\,2}$,
which proves the first conversion. Finally
$g_5=\chi(-1)\overline{g_1}$ proves the other orientation.
No degree-one residue-field assumption occurs.
\end{proof}

For squarefree coprime ideal supports, CRT gives the cross factor
$\chi_a(b)\chi_b(a)$, whose sixth power is one. Consequently the
multiplicative extension of $A=-g_2^3$ is compatible with the
Jacobi character in the normalization of \cite[Lemma~3.4]{NF3}. After the
conversion of Lemma~\ref{lem:local-conversion}, the only cross factor is
\[
 \Omega(a,b)=\chi_a(b)^3\chi_b(a)^3.
\]
By \cite[Lemma~3.4]{NF3}, allowed generators satisfy $\chi_a(b)=\chi_b(a)$ and
$\chi_a(\epsilon b)=\chi_a(\epsilon)\chi_b(a)$ for $\epsilon\in U_S$. Hence, for
allowed $a,b$, $\Omega(a,b)=\chi_b(a)^6=1$. A general generator differs from an
allowed one by a unit class in $U_S/U_S^6$, and this contributes $\chi_b(\epsilon)$,
a character of $b$ of conductor supported on $S$. Locally $G=\overline{\chi(4)}g_3$
with $g_3^2=\chi(-1)^3=\pm1$ (quadratic Gauss identity), and the global $G(a)$ is a
finite-order ray-class character by \cite[Lemma~4.2 and its proof]{NF3}. Explicitly,
on a fixed finite ray group $\mathcal R$ one has finite expansions
\[
 G(a)=\sum_{\xi\in\widehat{\mathcal R}}c_\xi\xi(a),\qquad
 \Omega(a,b)=\sum_{\xi,\eta\in\widehat{\mathcal R}}
                   c_{\xi,\eta}\xi(a)\eta(b).
\]
The sums of absolute coefficients are constants depending on $F,S$.
The cubic Gauss factor itself is never replaced by an arbitrary
bounded coefficient or by a finite ray phase.

\subsection{Poisson summation with coprimality restrictions}
\label{subsec:pair-poisson}
In this subsection, we impose the coprimality conditions before
applying lattice Poisson summation. The resulting identity is used
in the second-moment estimate of Subsection~\ref{subsec:second-poisson}.

Let $L$ be a fixed fractional-ideal lattice in $F_\infty$, and let
$\mathfrak q,\mathfrak e$ be integral ideals prime to its fixed
presentation denominators. Write $L^*$ for the trace-dual lattice,
and use the Fourier convention
$\widehat f(y)=\int f(x)e(-\operatorname{Tr}(xy))\,dx$.
For $x\in L$, put $\mathfrak a_x=(x)L^{-1}\subseteq\OO_F$.
Thus $\mathfrak e\mid\mathfrak a_x$ if and only if
$x\in\mathfrak eL$. On the fixed ideal-class presentation, let
$\vartheta$ be a character modulo $\mathfrak q$, and define
\[
 \mathcal G_{\mathfrak e,L}(y)
 =\sum_{a\in\mathfrak eL/\mathfrak q\mathfrak eL}
           \vartheta(a)e(\operatorname{Tr}(ay)).
\]
All sums below use the fixed ideal-class and ray charts of the
unit-orbit Poisson formula \cite[Proposition~8.1]{NF3}.

\begin{lemma}[Coprimality-restricted pair Poisson]\label{lem:masked-poisson}
For $f\in\mathcal S(F_\infty)$ and squarefree $\mathfrak g$ prime to
$\mathfrak q$,
\begin{align*}
 &\sum_{x\in L} f(x)\vartheta(x)1_{(\mathfrak a_x,\mathfrak g)=1}\\
 &\quad=\sum_{\mathfrak e\mid\mathfrak g}
   \frac{\mu_F(\mathfrak e)}{\operatorname{covol}(\mathfrak q\mathfrak eL)}
   \sum_{y\in(\mathfrak q\mathfrak eL)^*}
          \widehat f(y)\mathcal G_{\mathfrak e,L}(y).
\end{align*}
If $\vartheta$ is primitive, every nonzero Gauss coefficient has
absolute value $\sqrt{N\mathfrak q}$.
For two squarefree sextic ideal variables $U_1=ga$, $U_2=gb$, with
$g=(U_1,U_2)$, so that $(a,b)=(g,ab)=1$, this identity
applies with
$\vartheta=\overline{\chi_a}\chi_b$ and $\mathfrak q=ab$.
\end{lemma}
\begin{proof}
Expand the coprimality indicator as
$\sum_{\mathfrak e\mid\mathfrak g}\mu_F(\mathfrak e)
1_{x\in\mathfrak eL}$, split each lattice into its
$\mathfrak q\mathfrak eL$ cosets, and apply the lattice Poisson formula
on each coset. All series converge absolutely. The primitive Gauss
norm follows from finite additive orthogonality. The shared-prime
factor in $\overline{\chi_{U_1}(x)}\chi_{U_2}(x)$ is precisely the
coprimality indicator at $g$; the difference supports are disjoint.
Fixed charts and the finite family of $S$-unit characters affect only the constant.
\end{proof}

\subsection{The second Poisson estimate after selection}
\label{subsec:second-poisson}
In this subsection, we estimate the inverse second moment after
complete-factor selection. We combine the conversion identity of
Subsection~\ref{subsec:conversion} with the Poisson formula of
Subsection~\ref{subsec:pair-poisson}; Subsection~\ref{subsec:selection}
then gives the required length exponents.

We apply the pair identity to the second moment.
Let $X=Z^{N'}$, $T=Z^{K'}$ and $F'=N'+V$. For a squarefree ideal $n$
let $C(n)$ be the canonical normalized cubic Gauss coefficient, and
let $M_I(n)$ be an injective mark on the original, possibly overlapping,
prime lists, with the convention \eqref{eq:notation-mark} and
$|b_i(p)|\le1$.
The fixed completely multiplicative coefficient $\Psi$ satisfies $|\Psi(n)|\le1$.
Proposition~\ref{prop:selected-poisson} uses only these two properties; in
the induction, and in Proposition~\ref{prop:detector}, $\Psi$ is in
addition a Hecke character in $\mathcal F_\omega$ fixed before $Z$,
\eqref{eq:psi-class}, so that the summation characters
$\psi_y=\Psi'\overline{\chi_\cdot(y)}$ satisfy \eqref{eq:psi-y-hecke}.
Put
\[
 c_{f,m}(n)=C(n)\Psi(n)1_{(n,m)=1}\chi_n(f)^4,
\]
with the same natural zero extensions as in the known canonical
inverse family. For one compactly supported norm test function $W$, define
\begin{align*}
 \mathcal E_{\rm sel}
 =Z^{-F'}\sum_fD_f\sum_{0<Nk\le T}
 \left|\sum_{n\ \mathrm{squarefree}}
    c_{f,m}(n)\chi_n(k)M_I(n)W(Nn/X)\right|^2,\\
 \mathcal D=X^{-1}\sum_n|M_I(n)W(Nn/X)|^2.
\end{align*}
The $k$-sum is on allowed unit orbits. Assume
$Nf\le Z^V$, $0\le D_f\le D_{\max}$, $N',V,K'\ge0$,
$N'+V\le2$ and $K'\le4$.

A bound from an earlier moment estimate $\mathcal B$ means the following uniform bound for
the actual M\"obius polynomial and its whole conjugate:
\[
 \sum_{0<Ny\le Z^{H_c}}
 \left|\sum_n\frac{\mu_F(n)\Psi'(n)\overline{\chi_n(y)}}{\sqrt{Nn}}
   1_{(n,m')=1}M_{I\setminus J}(n)\Phi(Nn/X_c)\right|^2
 \le\mathcal B(1+\|\mathbf t\|)^{2d}.
\]
Here $\Psi'$ ranges over the finite family of ray-class characters times $\Psi$; the
whole conjugate conjugates this coefficient and its character orientation together.
The bound is required uniformly in $m'$ with $Nm'\le Z^{\varrho_0}$,
on the range of Subsection~\ref{subsec:joint-ranges} normalized by the
parameter exponent $H_c$:
\begin{equation}\label{eq:earlier-normalized}
 \frac{\log_ZX_c-\sum_{i\in I\setminus J}z_i}{H_c}<R,\qquad
 \frac{\sum_{i\in I\setminus J}z_i}{H_c}<\frac{1-R}{2}+z_R .
\end{equation}
The marks $M_{I\setminus J}(n)$ lie inside $n$, so $\log_ZX_c$ already
contains $\sum_{i\in I\setminus J}z_i$; the free length is the first
numerator. Since $n\mapsto\Psi'(n)\overline{\chi_n(y)}$ is completely
multiplicative, \eqref{eq:marked-restoration} with $g=\operatorname{rad}(m')$
writes the restricted polynomial as a combination, of absolute mass
$\ll(Nm')^{\eps}\le Z^{\varrho_0\eps}$, of unrestricted polynomials of
scales $X_c/Nd$ with marks $I\setminus(J\cup J')$. Their free lengths and
marked lengths do not exceed those in \eqref{eq:earlier-normalized}, so
uniformity in $m'$ follows from the case $m'=1$ by Cauchy's inequality.
Here $J\subseteq I$ consists of removed original positions. Their
extracted prime product $d_J$ satisfies $X_cNd_J\ll X$. The
remaining mark $M_{I\setminus J}$ is injective; repeated primes in
removed positions occur only in the scalar restoration coefficients. Common independent norm
Fourier modes are included in $\mathbf t$. The test functions belong
to a finite family chosen from $W$ before the arithmetic indices.

\begin{proposition}[Selected second Poisson]\label{prop:selected-poisson}
For every $\eps,\kappa_{\rm P}>0$, there are finite derivative and height
orders and a constant $C$ such that the bound from an earlier moment estimate at
\[
 H_c=2(N'+V)-K'+\kappa_{\rm P}
\]
implies
\begin{equation}\label{eq:selected-poisson-bound}
 \mathcal E_{\rm sel}\le
 C Z^{K'-F'+\eps}D_{\max}(1+\|\mathbf t_0\|)^A\mathcal B
 +C Z^{K'+\eps}D_{\max}
       \left(Z^{-V}\#\{f\}\right)\mathcal D.
\end{equation}
This implication is valid over every fixed $F\supset\mu_{12}$.
It does not assume finite order for $\Psi$; the earlier moment bounds
must still be supplied for its character family.
\end{proposition}
\begin{proof}
First majorize the whole positive second moment by the nonnegative
average over fibers of the norm map described below, and only then expand its square.
Separate its diagonal pairs; they are estimated by the diagonal below.
For every other pair put $U_1=ga$, $U_2=gb$; the primitive parameter
modulus is $ab\ne1$. Use the unit-orbit Poisson formula \cite[Proposition~8.1]{NF3} on norm fibers
\cite[Proposition 8.1]{NF3}, equivalently the orbit average of
Lemma~\ref{lem:masked-poisson}. A fixed nonnegative Gaussian test function
has integral over norm fibers $\Psi_\Phi(x)\gg1$ for $0<x\le1$:
keep all but one archimedean radius in fixed positive intervals
and let the last radius supply the norm $x$. Hence it majorizes
the whole set of ideal parameters, after fixed normalization. The logarithmic
small-norm bound, rapid large-norm decay and ideal counting also give
\[
 \sum_{[k]\ne0}\Psi_\Phi(Nk/T)\ll_{F,\Phi}T.
\]
Thus the contribution from identical ideal variables is bounded
by the same diagonal estimate. The primitive
character is already zero at the additive origin, so the convention
$\Phi(0)=0$ is unnecessary on these nontrivial-character terms.
Both origin terms vanish before absolute values. The resulting
nonzero norm kernel is
\[
 K_\Phi\left(\frac{T Nk}{NeNaNb}\right),\qquad
 K_\Phi=\Psi_{\widehat\Phi},
\]
with the known logarithmic small-norm bounds and arbitrary large-norm
decay for every fixed Euler derivative. The Poisson factor is
\[
 \frac{T\mu_F(e)}{Ne\sqrt{NaNb}}
\]
and the dual kernel, with $e\mid g$, $g=eg'$. The canonical Gauss
coefficients are converted before absolute values, using
Lemma~\ref{lem:local-conversion} on each exterior prime and CRT.
Apart from the fixed finite family of quadratic characters, the two surviving
factors are exactly
\[
 \mu_F(a)\Psi'(a)1_{(a,m')=1}\overline{\chi_a(y)},\qquad
 \mu_F(b)\Psi''(b)1_{(b,m')=1}\overline{\chi_b(y)},
 \qquad y=f^2eg'^2k.
\]
The cubic Gauss coefficients have canceled; the M\"obius signs have
not been discarded. The factors $1/\sqrt{NaNb}$ are exactly the
paired normalizations at the earlier moment estimate.

The radius computation is especially useful. On the original ideal sum
annulus $N(ga),N(gb)\asymp X$,
\begin{equation}\label{eq:physical-radius-identity}
 \frac{T Nk}{NeNaNb}
 \asymp\frac{T\,Ny}{(Nf)^2X^2},\qquad y=f^2eg'^2k.
\end{equation}
Thus outside $Ny\le Z^{2(N'+V)-K'+\kappa_{\rm P}}$ the Fourier kernel has
argument at least a fixed multiple of $Z^\kappa_{\rm P}$.

For the marks use the literal finite identity
\[
 M_I(g\sqcup a)=\sum_{J\subseteq I}M_J(g)M_{I\setminus J}(a).
\]
It is valid on overlapping lists because every tuple is injective.
A fixed tuple divides $g$, so its contribution is included through the
smaller summation scale $X_c\asymp X/Ng$.
The scalar factors depending only on $g$ are bounded by fixed divisor
powers. They introduce no factor coefficient depending on the summation parameter.

The exterior coprimality is retained until it is separated exactly.
After evaluating the primitive Gauss identities on the original
coprime pairs, extend their finite reciprocity character expansion by its ray-character
formula to all pairs and insert
\[
 1_{(a,b)=1}=\sum_{d\mid a,\ d\mid b}\mu_F(d),
 \qquad a=da',\quad b=db'.
\]
No primitive Gauss identity is applied on the extended noncoprime
locus. The paired central normalization is
\[
 \frac1{\sqrt{NaNb}}=\frac1{Nd}\frac1{\sqrt{Na'Nb'}}.
\]
The resulting sums have scale $X_c\asymp X/(NgNd)$ and retain
$1_{(a',gd)=1}$ and $1_{(b',gd)=1}$. Split the original marks between
$gd$ and the exterior ideal sum before freezing a tuple. The outer
character factors have modulus at most one. Their common factor in the ideal parameter
$|\chi_d(y)|^2$ is its natural coprimality indicator; it may be
bounded by one after forming the positive resulting second moment. The ideal
parameter remains $y=f^2eg'^2k$, and the new divisor sum is harmonic:
\[
 \sum_{Nd\ll X/Ng}\frac1{Nd}\ll_F1+\log(2X).
\]
Thus $d$ introduces no additional power from the multiplicity of the ideal parameter. Restore
coprimality conditions in the resulting sum by
\eqref{eq:marked-restoration}. The remaining marks have their original
coefficients; all factors at the extracted ideals are in the scalar
coefficients $B_J(d)$. No new restriction is imposed on the quotient.

The unit-orbit average over norm fibers has already integrated the
archimedean shape coordinates. Separate only the actual independent
ideal-norm ratios and $K_\Phi$, with the common Sobolev--Mellin
measure of \cite[Section 8]{NF3}, before fixing $g,e,f,k,d$ or a
fixed tuple. Its density is integrable after every required fixed
height weight and contributes only a fixed power of $\log Z$.
No extra angular or relative-radial character is introduced.
Group terms by the subset of remaining marks, the finite ray
characters, and dyadic summation scales before applying the moment
bound.

The grouping is exact. Let $\operatorname{supp}\Phi\subseteq[\alpha_0,\beta_0]$,
write $X_c=2^{\ell}\theta_c$ with $\ell\in\mathbb Z$, $1\le\theta_c<2$, and fix
$\Phi_1\in C_c^\infty((\alpha_0/2,4\beta_0))$ with $\Phi_1=1$ on $[\alpha_0,2\beta_0]$. Then
\[
 \Phi\Bigl(\frac{Nn}{X_c}\Bigr)=\frac1{2\pi}\int_{\RR}
 \widehat\Phi(i\tau)\theta_c^{i\tau}\,
 \Phi_1\Bigl(\frac{Nn}{2^\ell}\Bigr)\Bigl(\frac{Nn}{2^\ell}\Bigr)^{-i\tau}d\tau,
 \qquad \int_{\RR}|\widehat\Phi(i\tau)|(1+|\tau|)^{J_0}d\tau<\infty .
\]
The factor $\theta_c^{i\tau}$ is unimodular and joins the divisor
scalars. The test functions $\Phi_1(x)x^{-i\tau}$ depend only on $\Phi$
and $\tau$, are fixed before the arithmetic indices, and have seminorms
$\ll(1+|\tau|)^{J_0}$. If $2^\ell<(4\beta_0)^{-1}$ the term vanishes, since
$Nn\ge1$. For the finitely many $\ell<0$ that remain, the polynomial has
length exponent $0$: it has $O_{\beta_0}(1)$ terms of modulus $O(1)$, so
\[
 \sum_{0<Ny\le Z^{H_c}}\Bigl|\sum_{Nn<4\beta_0}
 \frac{\mu_F(n)\Psi'(n)\overline{\chi_n(y)}}{\sqrt{Nn}}
 1_{(n,m')=1}M_{I\setminus J}(n)
 \Phi_1\Bigl(\frac{Nn}{2^\ell}\Bigr)\Bigl(\frac{Nn}{2^\ell}\Bigr)^{-i\tau}\Bigr|^2
 \ll_{\beta_0}Z^{H_c}\le Z^{H_c+u'},
\]
which is within the bound $\mathcal B\ll Z^{H_c+u'+\eps_1}$ used
after \eqref{eq:full-child-budget}.

Within each such group, separation of the bounded norm ratios
leaves polynomials $\mathcal M_{\alpha,\mathbf t}(y)$ independent
of the divisor indices. Use
\[
 2|\mathcal M_{\alpha,\mathbf t}(y)
       \overline{\mathcal M_{\alpha',\mathbf t'}(y)}|
 \le|\mathcal M_{\alpha,\mathbf t}(y)|^2
       +|\mathcal M_{\alpha',\mathbf t'}(y)|^2
\]
within the original earlier character families. For fixed nonzero ideal
parameter $y$, the ideals $f,g',e$ divide $y$ in the displayed powers;
there are $O_{\eps,I}((Ny)^\eps)$ presentations. The finite
unit classes and ray-class character expansions have fixed absolute mass. The $d$-sum has the harmonic bound above. Since $1/Ne\le1$ and the restoration coefficients have the
preceding small-power bound, the off-diagonal contribution is at most
\[
 Z^{K'-F'+\eps}D_{\max}
 \sum_\alpha\int w_\alpha(\mathbf t)
 \sum_{0<Ny\le Z^{H_c}}
       |\mathcal M_{\alpha,\mathbf t}(y)|^2\,d\mathbf t,
\]
where $w_\alpha\ge0$ and
\[
 \sum_\alpha\int w_\alpha(\mathbf t)
       (1+\|\mathbf t\|)^{2d}\,d\mathbf t
 \ll Z^\eps(1+\|\mathbf t_0\|)^A.
\]
Apply the stated earlier moment bound and decrease the subsidiary
$\eps$ to obtain
\[
 \mathcal E_{\rm off}
 \ll Z^{K'-F'+\eps}D_{\max}
       (1+\|\mathbf t_0\|)^A\mathcal B.
\]
This also explains why the number of auxiliary ideals is not counted again
on this term.

The diagonal term separated at the start has total at most
\[
 C T Z^{-F'}\sum_fD_f\sum_n|M_I(n)W(Nn/X)|^2
 \le C Z^{K'}D_{\max}(Z^{-V}\#\{f\})\mathcal D.
\]
For the off-diagonal pairs the primitive Gauss sum at dual frequency
zero is zero, so there is no further principal contribution.
For the tail in \eqref{eq:physical-radius-identity}, use the bound
$(1+Z^\kappa_{\rm P})^{-J}$ after common separation of test functions.
All untransformed polynomial, auxiliary-ideal and divisor counts are polynomial in
$Z$ on the stated bounded exponent box. Choose $J>(D_0+1)/\kappa_{\rm P}$,
where $D_0$ is their fixed total degree, and use Cauchy's inequality
on the two original ideal sums. The tail is bounded by the same
diagonal estimate, with an arbitrarily small $Z^\eps$ loss.

Every scaling above uses the field norm: the real Jacobian of
multiplication by $x\in F^\times$ is $|N_{F/\mathbb Q}x|$.
Ideal counting on a fixed compact unit-orbit shape is $O_F(H)$ up to
powers of $\log H$. Hence increasing $[F:\mathbb Q]$ changes only
finite derivative orders and constants, not any displayed power of
$Z$. This proves \eqref{eq:selected-poisson-bound} with the required
order of quantifiers.
\end{proof}

\begin{lemma}[Reciprocal Euler restoration]\label{lem:reciprocal-restoration}
Let $a(n)$ be a completely multiplicative coefficient with $|a(p)|\le1$, including
all natural zero extensions. Let $W\in C_c^\infty((0,\infty))$. For a squarefree ideal $g$, put
\[
 M_y(X)=X^{-1/2}\sum_n\mu_F(n)a(n)W(Nn/X).
\]
Put
\[
 M_y^{(g)}(X)=X^{-1/2}\sum_{(n,g)=1}\mu_F(n)a(n)W(Nn/X).
\]
Then
\[
 M_y^{(g)}(X)=
 \sum_{\operatorname{rad}(d)\mid g}\frac{a(d)}{\sqrt{Nd}}
                                      M_y(X/Nd).
\]
Its absolute coefficient mass is
\[
 \prod_{p\mid g}(1-(Np)^{-1/2})^{-1}\ll_{F,\eps}(Ng)^\eps.
\]

For the injective marks $M_I(n)$, put
\[
 \mathcal M_I(X)=X^{-1/2}\sum_n\mu_F(n)a(n)M_I(n)W(Nn/X),
\]
and let $\mathcal M_I^{(g)}$ impose $(n,g)=1$. Write $\mathbf T^J=\prod_{i\in J}T_i$. In the ring
$\CC[\mathbf T]/(T_i^2:i\in I)$, define
\[
 B_J(d)=[\mathbf T^J]
 \prod_{p\mid d}\left(1+\sum_{i\in I}b_i(p)T_i\right)^{v_p(d)}.
\]
Then
\begin{equation}\label{eq:marked-restoration}
 \mathcal M_I^{(g)}(X)=
 \sum_{J\subseteq I}\ 
 \sum_{\operatorname{rad}(d)\mid g}
 \frac{a(d)B_J(d)}{\sqrt{Nd}}\,
 \mathcal M_{I\setminus J}(X/Nd),
\end{equation}
and, for $|b_i(p)|\le1$,
\[
 \sum_{J\subseteq I}\ 
 \sum_{\operatorname{rad}(d)\mid g}
 \frac{|a(d)B_J(d)|}{\sqrt{Nd}}
 \ll_{F,\eps,I}(Ng)^\eps.
\]
The coefficients on the remaining prime factors are unchanged.
\end{lemma}
\begin{proof}
At each $p\mid g$ multiply the full inverse Euler factor
$1-a(p)(Np)^{-s}$ by its geometric reciprocal; elsewhere leave it
unchanged. This is a coefficient identity, including $a(p)=0$.
Compact support makes the smoothed sum locally finite. For the mass,
exclude the finitely many primes for which
$-\log(1-(Np)^{-1/2})>\eps\log Np$ and absorb them into the
constant. The remaining product is at most $(Ng)^\eps$.

For the marked identity, first work on $\Rea s>1$. The generating
Dirichlet series is
\[
 \mathscr D(\mathbf T,s)=\prod_p
 \left\{1-a(p)\left(1+\sum_{i\in I}b_i(p)T_i\right)(Np)^{-s}\right\}.
\]
Its coefficient of $\mathbf T^I$ is
$\sum_n\mu_F(n)a(n)M_I(n)(Nn)^{-s}$. Removing the factors at $p\mid g$
gives
\[
 \mathscr D^{(g)}(\mathbf T,s)=\mathscr D(\mathbf T,s)
 \sum_{\operatorname{rad}(d)\mid g}
 \frac{a(d)}{(Nd)^s}
 \prod_{p\mid d}\left(1+\sum_i b_i(p)T_i\right)^{v_p(d)}.
\]
Coefficient extraction and smoothing prove \eqref{eq:marked-restoration}.
For a fixed integer $A_I$,
\[
 \sum_{J\subseteq I}|B_J(d)|\le\tau(d)^{A_I},\qquad
 \prod_{p\mid g}\sum_{j\ge0}(j+1)^{A_I}(Np)^{-j/2}
 \ll_{F,\eps,I}(Ng)^\eps.
\]
Here $\tau(d)=\#\{e:e\mid d\}$. The last estimate follows by the
same large-prime argument as above. Every individual nonzero
contribution to $B_J(d)$ extracts a product $d_J\mid d$, with
multiplicities included. Hence, if $z_J$ is its total marked length,
\[
 \log_Z(X/Nd)-(z-z_J)
 \le\log_Z X-z+O(\eta).
\]
Thus restoration cannot increase the remaining free length. Repeated
primes occur only in the scalar coefficient; the remaining mark is
still injective.

The quotient in each restored M\"obius polynomial is unrestricted;
adding another coprimality condition would invalidate the identity.
\end{proof}

\subsection{Fourth-power selection and the exact exponent identity}
\label{subsec:selection}
In this subsection, we select complete prime factors and retain their
original character coefficients. The resulting exponent identity is
used in the estimates of Subsections~\ref{subsec:high}
and~\ref{subsec:ordinary}.

\begin{proposition}[Complete-factor selection]
\label{prop:selection-transfer}
Consider one canonical inverse block over $F$, with polynomial length
exponent $N$, auxiliary ideal exponent $V$, parameter exponent $M$
and remaining marked length $z$. Its free length exponent is $N-z$.
Write $F_0=N+V$. Suppose $z\ge u\ge0$. Whole original factors can be
selected with total width $u'=u+O(\eta)$ so that their removal gives
\[
 N'=N-u',\qquad K'=M+4u',\qquad z'=z-u'.
\]
Up to $Z^{O(\eta)+\eps}$ and one common test function measure, the
original normalized second moment is bounded by the selected second moment at these
new scales. Its residual free width is unchanged:
\[
 N'-z'=N-z.
\]
\end{proposition}
\begin{proof}
Select whole factors greedily, stopping just below $u$; each factor width
is at most $\eta$. Fix an injective selected tuple with product $d$.
CRT and allowed-generator sextic reciprocity give, on the natural
coprime support,
\[
 C(dn)=C(d)C(n)\chi_n(d)^4\omega(d,n),
\]
where $\omega$ belongs to a fixed finite family of ray-class characters. Thus the
remaining Gauss parameter is evaluated at $kd^4$, not at $kd$ or $kd^2$.
All terms where $(d,n)\ne1$ already vanish. Restoring the old prime
lists after removing the selected tuple is exact, since any restored
term reusing a prime of $d$ is killed by $\chi_n(kd^4)=0$.

Separate the smooth ratios $Nd/Z^{u'}$ and their compact shapes
before tuple selection, with a common measure. The central Cauchy
inequality is
\[
 \sum_k\left|\sum_d b_d X(kd^4)\right|^2
 \le\left(\sum_d|b_d|^2\right)
       \max_y\#\{(d,k):kd^4=y\}\sum_y|X(y)|^2.
\]
Here $\sum_d|b_d|^2\ll Z^{u'+\eps}$, and the fibre is bounded by
a fixed divisor power, hence by $Z^\eps$. The norm of the new parameter
is at most $Z^{M+4u'+O(\eta)}$. The normalization changes by
\[
 Z^{-F_0}Z^{u'}=Z^{-(N'+V)}.
\]
The remaining coefficients are still the original factor coefficients,
the same $\Psi$, and the canonical Gauss coefficient. No arbitrary
coefficient moment has been used.
\end{proof}

We fix the notation of the first canonical reduction, which is the initialization in
the proof of \cite[Theorem~10.7]{NF3} applied after the tuple assignment in the proof
of \cite[Theorem~11.2]{NF3}. Let $I_0$ be the set of original marks of the target
block, with total width $S=\sum_{i\in I_0}z_i$. Its summation variable is
$m\,p_{I_0}$, where $Nm\le Z^r$ and $p_{I_0}=\prod_{i\in I_0}p_i$ with distinct
$p_i\in\mathcal P_i$; thus $\log_ZN(m\,p_{I_0})\le r+S+O(\eta)$. Normalize the
parameter exponent to $1$. The assigned part $\mathfrak c'=(m,p_{I_0})$, of exponent
$G$, leaves a squarefree residual of exponent $D'=r+S-2G$
\cite[proof of Theorem~11.2]{NF3}. Coprimality-restricted Poisson summation with
divisor $d'\mid C$ \cite[proof of Theorem~10.7]{NF3} writes the residual as
$C\,s\,n$, with new label $f=d's$ and cofactor $\mathfrak c=C/d'$ of exponent
$P_1=B-\theta\ge-\eta$; $n,\mathfrak c,\mathfrak c'$ are squarefree and pairwise
coprime, and $Nn\asymp Z^{N}$. With $m$ replaced by $1$ and $r$ by $D'$ in
\emph{loc.\ cit.}, the formal exponents are
\[
 N=D'-B-v,\qquad V=\theta+v,\qquad F_0=N+V=D'-P_1,\qquad
 M=2D'-1-2P_1=2F_0-1,
\]
up to $O(\eta)$ for the actual scales ($|F'-F_c|\le5\eta$ there). The excluded
ideal is
\[
 \mathfrak r=\mathfrak r_0\mathfrak c_E,\qquad
 \mathfrak c_E=\mathfrak c\,\mathfrak c',
\]
where $\mathfrak r_0=R_\rho$ is the fixed coprimality modulus of the family
$\mathcal E(N,V,M;\rho)$ \cite[Subsection~10.2]{NF3}; it divides a fixed ideal
determined by $S$ and the fixed ray-class data. The modulus
$\operatorname{rad}(\mathfrak c\mathfrak c')$ is the fixed coprimality modulus
$\operatorname{rad}((C/d')j)$ of \cite[proof of Theorem~11.2]{NF3}. Since
$\theta,v\ge0$,
\begin{equation}\label{eq:first-length}
 N+\log_ZN\mathfrak c+\log_ZN\mathfrak c'=D'-\theta-v+G\le r+S-G\le
 r+\sum_{i\in I_0}z_i+O(\eta).
\end{equation}
The exponents $N,V,M$ do not depend on how the marks are distributed.
Since $P_1\ge-\eta$ and $G\ge0$, $F_0\le r+S-2G+\eta$, and therefore
\[
 F_0\le r+S,\qquad M\le2F_0-1 .
\]
The marks are distributed by the injective identity for coprime
squarefree factors,
\[
 M_{I_0}(n\mathfrak c\mathfrak c')=
 \sum_{I_1\sqcup E_1\sqcup E_2=I_0}
 M_{I_1}(n)\,M_{E_1}(\mathfrak c)\,M_{E_2}(\mathfrak c').
\]
The term $(I_1,E_1,E_2)$ is a block with remaining marks $I_1$ and
scalars $M_{E_1}(\mathfrak c)M_{E_2}(\mathfrak c')$. We keep the indicators
$1[M_{E_1}(\mathfrak c)\ne0]\,1[M_{E_2}(\mathfrak c')\ne0]$ and do not bound
them by divisor powers. On their support there are distinct
$p_i\in\mathcal P_i$ with $p_i\mid\mathfrak c$ $(i\in E_1)$ and
$p_i\mid\mathfrak c'$ $(i\in E_2)$, so that, by $Np\ge C_0^{-1}Z^{z_i}$,
\[
 \log_ZN\mathfrak c\ge\sum_{i\in E_1}z_i-O(\eta),\qquad
 \log_ZN\mathfrak c'\ge\sum_{i\in E_2}z_i-O(\eta).
\]
By \eqref{eq:first-length}, with $z=\sum_{i\in I_1}z_i$,
\[
 N\le r+\sum_{i\in I_0}z_i-\sum_{i\in E_1\sqcup E_2}z_i+O(\eta)
 =r+z+O(\eta),\qquad\text{i.e.}\qquad N-z\le r+O(\eta).
\]
Hence every term satisfies, before small endpoint errors,
\[
 N-z\le r,\qquad F_0\le r+S,\qquad M\le2F_0-1 .
\]
If $\mathfrak c'=1$, only $E_2=\varnothing$ occurs, since $M_{E}(1)=0$ for
$E\ne\varnothing$; if moreover $\mathfrak c=1$, then $I_1=I_0$. The overlap
of original prime sets decreases both $N$ and the remaining width by
the same amount; it cancels from the first inequality.
Enlarging a positive sum over ideal parameters, when needed, lets us use the upper parameter
cap $M=2F_0-1+O(\eta)$. The selected sum then satisfies
\begin{equation}\label{eq:full-child-budget}
 \begin{aligned}
 H_0&=2(N'+V)-K'=1-6u'+O(\eta),\\
 H_c&=H_0+\kappa_{\rm P},\\
 (K'-N'-V)+(H_c+u')&=F_0+\kappa_{\rm P},\\
 K'\le F_0&\quad\text{if }F_0+4u'+O(\eta)<1.
 \end{aligned}
\end{equation}
Thus $\mathcal B\ll Z^{H_c+u'+\eps_1}$ gives
\[
 Z^{K'-N'-V+\eps_1}\mathcal B
 \ll Z^{F_0+\kappa_{\rm P}+2\eps_1}.
\]
For a fixed strict margin $\gamma>0$ and a prescribed loss
$\eps>0$, choose
\[
 0<\kappa_{\rm P},\qquad
 \kappa_{\rm P}+C\eta+2\eps_1
 <\min\{\gamma/4,\eps\}.
\]
The diagonal is $\ll Z^{F_0+\eps}$ under the last condition in
\eqref{eq:full-child-budget}. Apply
Lemma~\ref{lem:reciprocal-restoration} with the same subsidiary losses.

\subsection{The estimate for large values}
\label{subsec:high}
In this subsection, we prove the estimate for large values with
arbitrarily small fixed positive margins. Subsection~\ref{subsec:stage}
verifies the remaining induction inequalities and sums the sixth-power
factors.

Let $\lambda(w)=a_0-a_1w$ be a supporting line from earlier moment estimates,
$D=1/2-a_1>0$, and put
\[
 0<H<1,\quad r=HR,\quad u=(1-H)/6,\quad
 s=H\{(1-R)/2+z_R\}+u/k.
\]
The remaining marked length is $s=S-u$ before the endpoint
decrement. For $k\le\nu\le3/4$, define
\[
 g(\nu)=\frac{r+s-H/2-Ha_0-u/\nu}{D},\quad
 w(\nu)=g(\nu)/H+\upsilon,
\]
where $\upsilon>0$ is a padding. Let
\[
 \sigma(w)=\max\{0,(1-w)/2+\lambda(w)-\upsilon'\},\quad
 t(w)=3w/2+\tau,
\]
with $0<\upsilon'<\upsilon/20$ and $\tau>0$ chosen sufficiently small.
Let $\mathfrak r$ be the excluded ideal of the block,
$N\mathfrak r\le Z^{\varrho_0}$. The original coefficients and $\Psi$
lie in the $\Theta$-character class \eqref{eq:theta-class},
\eqref{eq:psi-class} with $j_{\max}$ as in \eqref{eq:jmax}.

\noindent\emph{Zero slopes.} Fix the target anchor $\psi_0$, chosen in
the orientation of Subsection~\ref{subsec:angular}; use $\psi_0=1$
in the finite-order case. The zero maximum is taken over the
paired set
\begin{equation}\label{eq:detector-paired-class}
 \mathcal X_y=
 \{\theta\overline{\chi_\bullet(y)},\psi_0\theta\overline{\chi_\bullet(y)}
   :\theta\in\Theta\}
 \ \cup\ \text{their whole conjugates}.
\end{equation}
The live prime coefficients in a block with fixed factor
$\omega_0\in\{1,\psi_0\}$ are $\omega_0^{-1}$ times finite coefficients.
The actual prime characters are finite twists of the moving sextic
character. If an attaining zero belongs to the other anchor,
rebasing the coefficients to that anchor keeps the actual prime
characters unchanged. Whole conjugation transports the factor,
all its tests and the theta coefficient together. A slot consumed
in a collision contributes a bounded scalar. The detector uses
the actual prime amplitudes. On a disjoint refinement of a complete
window the pointwise upper bound follows from the complete window
and its subpower discrepancy, by Lemmas~\ref{lem:anc-prime-refinement} and~\ref{lem:anc-refined-native}.
The height variable $v$ denotes a shift $s\mapsto s+iv$ in the
$L$-function, so the tested character is $\psi(N\cdot)^{-iv}$.
Let $\mathcal V_y\ni0$ contain both signs of the finitely many shift
centers of the blocks, prime twists and detector frequencies.
Then $|v|\le V_0+\|\mathbf t\|$ for $v\in\mathcal V_y$. Fix
$a_f=51/100$, a buffer $e_b$, a height exponent $\eps_h$, and $T_1=Z^{\tau_1}$, where
\begin{equation}\label{eq:tau1}
 \begin{gathered}
 0<e_b\le\min\Bigl\{\frac k{200},\ \frac{\eps}{10^3(H+1)}\Bigr\},\qquad
 0<\eps_h\le\frac{\eps}{8n_F},\qquad
 J'\ge\max\Bigl\{J'_{<j},\ \frac{8n_FC_{\rm tr}}{\eps}\Bigr\},\\
 0<\tau_1\le\min\Bigl\{\frac{\eps}{4J'},\ \frac{\eps_h}2\Bigr\},\qquad
 J\tau_1>100H+2 .
 \end{gathered}
\end{equation}
Here $J'$ is the polynomial height order in (D3) below, $J'_{<j}$ is the
largest height order of the earlier-stage estimates used in (D3) at the
requested loss $\eps$, $C_{\rm tr}$ is an exponent of the trivial bounds for the
fixed bounded lengths (every sum estimated below is $\ll Z^{C_{\rm tr}}$), and $J$
is the Mellin order of Lemma~\ref{lem:zero-bins}. The order of choices is
\[
 \tau\ \to\ \eps\ \to\ e_b\ \to\ \eps_h\ \to\ J'\ \to\ \tau_1\ \to\ J,
\]
where $\tau$ is the padding in $t(w)$ and
\begin{equation}\label{eq:eps-small}
 0<\eps<\min\{H\tau,\ 2Hc_\lambda,\ H\upsilon',\ H(1-R_0)\},
\end{equation}
with $c_\lambda$, $R_0$ as in Lemma~\ref{lem:sigma-star-range};
omit $2Hc_\lambda$ at $j=0$. The constants
$\upsilon,\upsilon',\tau$ are fixed before $\eps$, and $\tau_1$ depends on
$\tau$ through $\eps$.

\noindent\emph{Height reduction.} For $Z$ large, $V_0\le Z^{\eps_h}/2$. If
$V_0+\|\mathbf t\|>Z^{\eps_h}$, then $1+H_{\rm in}\ge Z^{\eps_h}/2$, and every
estimate of this subsection follows from its trivial bound:
\begin{equation}\label{eq:height-reduction}
 Z^{C_{\rm tr}}\le2^{C_{\rm tr}/\eps_h}(1+H_{\rm in})^{C_{\rm tr}/\eps_h}
 \ll_{\eps}(1+H_{\rm in})^{J'},\qquad
 \frac{C_{\rm tr}}{\eps_h}\le J'\quad\text{by \eqref{eq:tau1} with }\eps_h=\frac\eps{8n_F}.
\end{equation}
We take $\eps_h=\eps/(8n_F)$. Hence it suffices to treat
\begin{equation}\label{eq:H1}
 V_0+\|\mathbf t\|\le Z^{\eps_h},
\end{equation}
and then all heights below satisfy $|v|\le Z^{\eps_h}+(3I+2)T_1\le2Z^{\eps_h}$,
since $\tau_1\le\eps_h/2$ and $I$ is fixed before $Z$ tends to infinity. The earlier-stage estimates are
used at all heights, with their own factor $(3+|v|)^{J'_{<j}}$; no cutoff is
nested along the chain.
For
$1\le j\le I:=\lceil1/e_b\rceil+2$ put
\[
 B_j(y)=\max\bigl(\{a_f\}\cup\{\Rea\rho:\ L_F(\rho,\psi)=0,\ \psi\in\mathcal X_y,\
 \Rea\rho\ge a_f,\ \min_{v\in\mathcal V_y}|\operatorname{Im}\rho-v|\le3jT_1\}\bigr).
\]
Then $a_f\le B_1\le\dots\le B_I\le1$ and $(I-1)e_b>1-a_f$, so there is a
least $i=i(y)\le I-1$ with $B_{i+1}-B_i\le e_b$. Put
\begin{equation}\label{eq:zero-slope}
 a(y)=e_b\lfloor B_{i}(y)/e_b\rfloor,\qquad \nu(y)=2a(y)-1,\qquad
 a\le B_i<a+e_b,\quad B_{i+1}<a+2e_b .
\end{equation}
This is the buffered zero bin of \cite[Lemma~13.7]{NF3}. For a parameter
$y$ outside the set $\mathcal Y_0$ of small sixth-power cores below, write
$y\in\mathcal C(\nu,e)$ when
\[
 \nu(y)=\nu,\qquad |Q(y)|^2\asymp Z^{es}\quad\text{(dyadic precision)}.
\]
Thus $\nu$ is the zero slope and $e$ the slope of the prime product. By
Lemma~\ref{lem:zero-bins} below, $\nu$ is an upper bound for the slope of the
M\"obius amplitude, $|M_r^{(\mathfrak r)}(y)|^2\ll Z^{(\nu+14e_b)r+\eps}$; this
upper bound is all that the pointwise exponent uses.
Parameters with $|Q(y)|^2\le Z^{ks}$ are the small values
treated at the end of this subsection; the others form the large-value
case. In the large-value case Lemma~\ref{lem:zero-bins} gives
\begin{equation}\label{eq:D1}
 k-16e_b\le\nu\le2\Btwo-1<\tfrac34,\qquad e\le\nu+16e_b,\qquad a>a_f .
\end{equation}
For $k-16e_b\le\nu<k$ put $g(\nu)=g(k)$ and $w(\nu)=w(k)$. Put
\[
 \sigma^*(w')=\max\{0,(1-w')/2+\lambda(w')\},\qquad
 \sigma^*_{\upsilon'}(w')=\max\{0,\sigma^*(w')-\upsilon'/2\}\ge\sigma(w'),
\]
and, for a set $K$ of complete factors, $Q_K=\prod_{i\in K}Q_i$ and
$s_K=\sum_{i\in K}z_i$. Put $\delta_1=\eps/H$.

\noindent\emph{Orientation.} Write each presentation in
\eqref{eq:detector-paired-class} as
\[
 \psi=\nu_\psi\chi_\bullet(y)^{-\epsilon_\psi},\qquad
 \nu_\psi=\theta\psi_0^{b\epsilon_\psi},\qquad
 \omega'=\psi_0^{b\epsilon_\psi},\qquad
 \omega^\natural=(\omega')^{\epsilon_\psi},
 \qquad b\in\{0,1\},\quad\epsilon_\psi\in\{1,-1\}.
\]
Here $\theta\in\Theta$. When $\epsilon_\psi=-1$, whole conjugation
puts the moving character in the $\overline{\chi_\bullet(y)}$
orientation and changes the fixed factor to $\overline{\nu_\psi}$.
Thus $\omega^\natural=\psi_0^b$ in canonical orientation.
With $\boldsymbol\lambda\in\{1,-1\}^{r_F}$ the angular
vector of the cubic theta coefficient (Subsection~\ref{subsec:unitary-notation}),
the presentation is \emph{oriented} if
\begin{equation}\label{eq:orientation}
 \operatorname{ang}(\omega^\natural)\ne\boldsymbol\lambda,
\end{equation}
that is, $\operatorname{ang}_v(\omega^\natural)\ne\lambda_v$ at some complex
place $v$; this is the orientation of \cite[Proposition~3.2]{Hu}. There
the orientation is $m_v=k_v-b_v\ne0$, with $k_v$ the angular exponent of the
character and $b_v$ the weight of the theta coefficient $\Lambda$; here
$\lambda_v=b_v$, so \eqref{eq:orientation} is exactly $m_v\ne0$ at some $v$.
Finite-order characters have trivial angular vector, so
\eqref{eq:orientation} holds whenever $\omega'$ has finite order.

All infinite-order members of \eqref{eq:detector-paired-class}
have canonical factor $\psi_0$ up to finite twists. They satisfy
\eqref{eq:orientation}. For this set the unmarked estimate needed
below is
\begin{equation}\label{eq:D3-unmarked}
 \begin{aligned}
 &\sum_{0<Nk\le C_0H'}\left|
 D^{-1/2}\sum_n \mu_F(n)\nu_\psi(n)Nn^{-iv}
 \chi_n(k)^{-\epsilon_\psi}W(Nn/D)\right|^2\\
 &\hspace{24mm}\ll_{c,\eps}H'(H'D)^\eps(3+|v|)^{J'},
 \qquad H'\ge\max\{2,D^{1+c}\}.
 \end{aligned}
\end{equation}
It is \cite[Theorem~10.7]{NF3} for finite-order fixed factors and
Lemma~\ref{lem:unmarked-inverse} for oriented infinite-order ones.

The large-value estimate uses the following detection properties.

\begin{proposition}[Detection at a variable length]\label{prop:detector}
For the blocks of this subsection, with original coefficients
$(\mathcal P_i,b_i)$ and $\Psi$ in the $\Theta$-character class
\eqref{eq:theta-class}, \eqref{eq:psi-class}, \eqref{eq:jmax},
uniformly in excluded ideals $\mathfrak r$ with $N\mathfrak r\le Z^{\varrho_0}$,
assume:
\begin{itemize}
\item[(H1)] $\eps_h=\eps/(8n_F)$ and \eqref{eq:H1}; by the height
 reduction \eqref{eq:height-reduction} this is no restriction;
\item[(H2)] $e_b$ and $\tau_1$ satisfy \eqref{eq:tau1}, in the order of
 choices stated there;
\item[(H3)] $\lambda$ is the supporting line of stage $j$ of a descending
 chain as in Lemma~\ref{lem:sigma-star-range}, the joint moment estimates of
 the stages $i<j$ hold, and
 $\delta_1=\eps/H<\min\{2c_\lambda,\upsilon',1-R_0\}$, with
 $2c_\lambda$ omitted at $j=0$, as in \eqref{eq:eps-small};
\item[(H4)] The live block and prime characters are in
 \eqref{eq:detector-paired-class}, with the two anchors and prime
 coefficients synchronized as there.
\end{itemize}
Then the following hold for every class $\mathcal C(\nu,e)$ of the large-value
case, restricted to $Z^{H/5}\le Ny\le Z^H$, with $w=w(\nu)$ and $t=Ht(w)$.
\begin{itemize}
\item[(D2)] There is a set $\mathcal T(\nu,e)$ of data
$\mathfrak d=(\psi,\iota,\mathcal V,r',m')$, consisting of a presentation
$\psi\in\mathcal X_y$ with $(b,\theta,\epsilon_\psi)$ from a
fixed finite set, indices $\iota$ of test functions in the prescribed
families, a height box $\mathcal V$ and a dyadic pair $(r',m')$, with
\[
 \#\mathcal T(\nu,e)\ll_\eps Z^{\eps},\qquad
 \mathcal C(\nu,e)=\bigcup_{\mathfrak d\in\mathcal T(\nu,e)}\mathcal C_{\mathfrak d}(\nu,e),
\]
such that for $y\in\mathcal C_{\mathfrak d}(\nu,e)$, at a height $v\in\mathcal V$
with
\begin{equation}\label{eq:D2-height}
 |v|\le V_0+\|\mathbf t\|+(3I+1)T_1,
\end{equation}
\begin{equation}\label{eq:D2}
 \begin{gathered}
 r'\le t+\eps,\qquad r'+m'\ge t-\eps,\qquad 0\le m'\le H/2+\eps,\\
 |M_{r'}(\psi(N\cdot)^{-iv})|^2\ge Z^{\nu r'-\eps},\qquad
 |S_{m'}(\psi(N\cdot)^{-iv})|^2\ge Z^{\nu m'-\eps}\quad(S_0=1).
 \end{gathered}
\end{equation}
Here $M_{r'},S_{m'}$ are the M\"obius and ordinary polynomials of
Subsection~\ref{subsec:joint-ranges} at the character $\psi(N\cdot)^{-iv}$,
excluded ideal $1$ and test functions of index $\iota$; the index $\iota$
contains a real part $\sigma\in[a_f,1]$, and
$\mathfrak B_{\mathfrak d}=[a_f,1]\times\mathcal V$ is the parameter box of
\cite[Lemma~13.9]{NF3}.
$V_0$ is fixed and $\|\mathbf t\|$ is the sum of the absolute
heights carried by the block, on an ordinary side those of both factors.
On an ordinary side the parameter is twisted by a unit $\varsigma$; then
the bins $B_j$, the slope $\nu$ and the class $\mathcal C(\nu,e)$ are defined
at $\varsigma y$, through $\mathcal X_{\varsigma y}$, which lies in the family
$\mathcal X_y$ formed with $\Theta\supset\Xi$ \eqref{eq:Xi}.
\item[(D3)] For $\mathfrak d\in\mathcal T(\nu,e)$, with the height factor
$(3+|v|)^{J'}$ of the abbreviated convention, and every set $K$ of
complete factors,
\[
 \begin{aligned}
 \sum_{Ny\le Z^H}\sup_{\mathfrak B_{\mathfrak d}}|M_{r'}(\psi(N\cdot)^{-iv})Q_K(y)|^2&\ll Z^{H+\eps}
 &&\text{if } Hw\le r'\le H(1-\delta_1),\ s_K\le H\sigma^*_{\upsilon'}(r'/H),\\
 \sum_{Ny\le Z^H}^{*}\sup_{\mathfrak B_{\mathfrak d}}|S_{m'}(\psi(N\cdot)^{-iv})^2Q_K(y)|^2&\ll Z^{H+\eps}
 &&\text{if } r'<Hw,\ s_K\le H\sigma^*_{\upsilon'}(\min\{2m'/H,1\}),
 \end{aligned}
\]
the supremum being over $(\sigma,v)\in\mathfrak B_{\mathfrak d}$, with the
conventions of Subsection~\ref{subsec:length-notation} and the
ordinary inducing-character exclusions. Moreover \eqref{eq:D3-unmarked}
holds for $\nu_\psi$ and every $v$ in \eqref{eq:D2-height}.
\end{itemize}
\end{proposition}

Proposition~\ref{prop:detector} is proved after
Lemma~\ref{lem:sigma-star-range}: (D2) is Lemma~\ref{lem:D2}, a recentred
form of \cite[Lemma~13.7]{NF3}; the two bounds in (D3) are the inverse and
ordinary joint moments of the earlier stages at the dual parameters; and
\eqref{eq:D3-unmarked} is \cite[Theorem~10.7]{NF3},
or Lemma~\ref{lem:unmarked-inverse}, according to the fixed factor.
The pointwise part,
\eqref{eq:D1}, is proved in Lemma~\ref{lem:zero-bins}. Given (D2) and
(D3), Lemma~\ref{lem:high-counts} gives
$\#\mathcal C(\nu,e)\ll Z^{C+\eps}(1+H_{\rm in})^{J'}$ for some
$C\in\{C_s,C_l\}$, where
\begin{equation}\label{eq:high-counts}
 C_s=H-\nu Hw-e\min\{s,H\sigma(w)\},\qquad
 C_l=H/6+(5/6-\nu)Ht(w).
\end{equation}
In $C_s$ the prime product of length $\min\{s,H\sigma(w)\}$ consists of
the complete factors of largest individual slope; its slope is at least
$e$. At the heights \eqref{eq:D2-height}, with $\|\mathbf t\|\le H_{\rm in}$,
\eqref{eq:tau1} and $I\ll e_b^{-1}$,
\begin{equation}\label{eq:height-cost}
 (3+|v|)^{J'}\le(3+V_0+H_{\rm in})^{J'}(3I+2)^{J'}T_1^{J'}
 \ll_{e_b}(1+H_{\rm in})^{J'}Z^{\eps/4};
\end{equation}
the factor $(1+H_{\rm in})^{J'}$ is that of the abbreviated convention of
Subsection~\ref{subsec:length-notation}. With the further factor $T_1^{J'}\le Z^{\eps/4}$
of the supremum over $\mathfrak B_{\mathfrak d}$, $Z^{\eps/2}$ enters the loss. The pointwise exponent on
$\mathcal C(\nu,e)$ is at most $(\nu+14e_b)r+es$.

The bound $\nu\le2\Btwo-1$ in \eqref{eq:D1} comes from the zero-free
strip of the families \eqref{eq:unitary-working-family}.

\begin{lemma}[M\"obius and prime blocks in the zero-free strip]\label{lem:strip-blocks}
Let $\omega$ be a fixed continuous unitary Hecke character of $F$ and
let $\lambda=\theta\omega^j(N_F\cdot)^{it}\in\mathcal F_\omega$, extended
by zero. Put $\beta=\beta_\omega$ and
\[
 \mathfrak q_\lambda(y)=N\mathfrak f_\lambda\,(3+|t|+|y|),\qquad
 \mathfrak q_\lambda=\mathfrak q_\lambda(0).
\]
Then $\beta\le\Btwo$ by \cite{Gao}, and $\beta_1=\beta_*(F)\le\Btwo$
by \cite{LiuB2}. Let $\delta_\lambda=1$ if $\lambda(\mathfrak a)=N\mathfrak a^{it}$
for all $\mathfrak a$ prime to $\mathfrak f_\lambda$, and $\delta_\lambda=0$
otherwise. For $W\in C_c^\infty((0,\infty))$, an integral ideal
$\mathfrak r$, $X\ge X_0(\operatorname{supp}W)$ and $\eps>0$,
there is $J$ such that
\begin{align}
 \sum_{(n,\mathfrak r)=1}\mu_F(n)\lambda(n)W(Nn/X)
 &\ll_\eps X^{\beta+\eps}(\mathfrak q_\lambda N\mathfrak r)^{\eps}p_J(W),
 \label{eq:strip-mobius}\\
 \sum_p\lambda(p)W(Np/X)-\delta_\lambda\int_0^\infty W(x/X)x^{it}\frac{dx}{\log x}
 &\ll_\eps X^{\beta+\eps}\mathfrak q_\lambda^{\eps}p_J(W),
 \label{eq:strip-prime}
\end{align}
and, if $\delta_\lambda=0$,
\begin{equation}\label{eq:strip-plain}
 \sum_{(n,\mathfrak r)=1}\lambda(n)W(Nn/X)
 \ll_\eps X^{\beta+\eps}(\mathfrak q_\lambda N\mathfrak r)^{\eps}p_J(W).
\end{equation}
The implied constants depend only on $F$, $\omega$, $\eps$ and
$\operatorname{supp}W$.
\end{lemma}
\begin{proof}
Let $\lambda^*$ be the primitive character inducing $\lambda$ and
$\mathcal P_0=\{p\mid\mathfrak f_\lambda\mathfrak r\}$. Since $|\lambda^*(p)Np^{-s}|\le2^{-1/2}$ on $\Rea s\ge1/2$,
\[
 \sum_{(n,\mathfrak r)=1}\frac{\mu_F(n)\lambda(n)}{Nn^s}
 =\frac{E(s)}{L_F(s,\lambda^*)},\qquad
 E(s)=\prod_{p\in\mathcal P_0}(1-\lambda^*(p)Np^{-s})^{-1},
\]
\[
 |E(s)|\le4^{\#\mathcal P_0}\ll_\eps(N\mathfrak f_\lambda N\mathfrak r)^{\eps}
 \qquad(\Rea s\ge1/2).
\]
We first show, for $\Rea s\ge\beta+\eps$ and $|\operatorname{Im}s-t|>2$
when $\delta_\lambda=1$,
\begin{equation}\label{eq:strip-log}
 |\log L_F(s,\lambda^*)|\le\eps\log\mathfrak q_\lambda(\operatorname{Im}s)+C_\eps .
\end{equation}
For $\Rea s\ge2$ this is trivial. Fix $T$ and put $s_0=2+iT$ and
\[
 \rho_1=\tfrac12,\quad\rho_2=2-\beta-\eps,\quad
 \rho_3=2-\beta-\tfrac{\eps}{2},\quad\rho_4=2-\beta-\tfrac{\eps}{4}.
\]
The disc $|s-s_0|\le\rho_4<3/2$ lies in $\Rea s>\beta$ and avoids
$1+it$; thus $f=\log L_F(\cdot,\lambda^*)$ is holomorphic there. The
convexity bound gives $\Rea f\le A_F\log\mathfrak q_\lambda(T)+O(1)$ on it,
and $|f(s_0)|\le\log\zeta_F(2)$. Borel--Carath\'eodory gives
\[
 \max_{|s-s_0|=\rho_3}|f(s)|
 \le\frac{2\rho_3}{\rho_4-\rho_3}\{A_F\log\mathfrak q_\lambda(T)+O(1)\}
   +\frac{\rho_4+\rho_3}{\rho_4-\rho_3}|f(s_0)|
 \ll_\eps\log\mathfrak q_\lambda(T).
\]
On $|s-s_0|=\rho_1$ one has $\Rea s\ge3/2$ and $|f|\le\log\zeta_F(3/2)$.
Hadamard's three-circle theorem gives, with
$a=\log(\rho_2/\rho_1)/\log(\rho_3/\rho_1)<1$,
\[
 \max_{|s-s_0|\le\rho_2}|f(s)|\ll_\eps(\log\mathfrak q_\lambda(T))^{a}
 \le\eps\log\mathfrak q_\lambda(T)+C_\eps .
\]
The segment $[\beta+\eps,2]+iT$ lies in $|s-s_0|\le\rho_2$; this is
\eqref{eq:strip-log}. If $\delta_\lambda=1$, then $L_F(s,\lambda^*)=\zeta_F(s-it)$,
and on the compact set $\beta+\eps\le\Rea s\le2$, $|\operatorname{Im}s-t|\le2$,
the functions $\zeta_F(s-it)^{-1}$ and
$\zeta_F'/\zeta_F(s-it)+(s-1-it)^{-1}$ are holomorphic and
$O_{F,\eps}(1)$, because $\beta_*(F)\le\beta$.

By Mellin inversion $W(x)=(2\pi i)^{-1}\int_{(2)}\widehat W(s)x^{-s}\,ds$,
\[
 \sum_{(n,\mathfrak r)=1}\mu_F(n)\lambda(n)W(Nn/X)
 =\frac1{2\pi i}\int_{(2)}\widehat W(s)X^s\frac{E(s)}{L_F(s,\lambda^*)}\,ds .
\]
The integrand is holomorphic on $\Rea s>\beta$; the pole of $L_F$
is a zero of $1/L_F$. Shift to $\Rea s=\beta+\eps$ and use
\eqref{eq:strip-log} and $|\widehat W(\sigma+iy)|\ll p_J(W)(1+|y|)^{-2}$
for $\sigma\in[1/2,2]$:
\[
 \Bigl|\sum_{(n,\mathfrak r)=1}\mu_F(n)\lambda(n)W(Nn/X)\Bigr|
 \ll X^{\beta+\eps}(N\mathfrak f_\lambda N\mathfrak r)^{\eps}p_J(W)
 \int_{\RR}\frac{\mathfrak q_\lambda(y)^{\eps}}{(1+|y|)^{2}}\,dy
 \ll X^{\beta+\eps}(\mathfrak q_\lambda N\mathfrak r)^{2\eps}p_J(W).
\]
This is \eqref{eq:strip-mobius} after renaming $\eps$.

For \eqref{eq:strip-plain}, let $\delta_\lambda=0$. Then $L_F(s,\lambda^*)$
is entire, \eqref{eq:strip-log} holds on all of $\Rea s\ge\beta+\eps$, and
\[
 \sum_{(n,\mathfrak r)=1}\frac{\lambda(n)}{Nn^s}=E'(s)L_F(s,\lambda^*),\qquad
 E'(s)=\prod_{p\in\mathcal P_0}(1-\lambda^*(p)Np^{-s}),\qquad
 |E'(s)|\le2^{\#\mathcal P_0}\quad(\Rea s\ge1/2).
\]
The same contour shift, with $|L_F(s,\lambda^*)|=\exp\Rea\log L_F(s,\lambda^*)
\le e^{C_\eps}\mathfrak q_\lambda(\operatorname{Im}s)^{\eps}$ on
$\Rea s=\beta+\eps$, gives \eqref{eq:strip-plain}.

For \eqref{eq:strip-prime}, Cauchy's estimate on circles of radius
$\eps/2$ and \eqref{eq:strip-log} with $\eps/2$ give
$|L_F'/L_F(s,\lambda^*)|\ll_\eps\log\mathfrak q_\lambda(\operatorname{Im}s)$
on $\Rea s\ge\beta+\eps$, away from $1+it$. Put
$W_X(x)=W(x)\log X/\log(xX)$; then $p_J(W_X)\ll p_J(W)$ for
$X\ge X_0$. The same contour shift, with the residue
$\delta_\lambda\widehat W_X(1+it)X^{1+it}$ at $s=1+it$, gives
\[
 \sum_n\Lambda_F(n)\lambda^*(n)W_X(Nn/X)
 =\delta_\lambda\widehat W_X(1+it)X^{1+it}
 +O_\eps(X^{\beta+\eps}\mathfrak q_\lambda^{\eps}p_J(W)).
\]
Prime powers $p^m$, $m\ge2$, contribute $O(X^{1/2}\log X)$, and primes
with $\lambda(p)\ne\lambda^*(p)$ contribute $O(\log N\mathfrak f_\lambda)$; here
$\Lambda_F(p^m)=\log Np$ and $\Lambda_F=0$ otherwise.
Since $\log Np\cdot W_X(Np/X)=\log X\cdot W(Np/X)$ and
$\widehat W_X(1+it)X^{1+it}=\log X\int_0^\infty W(x/X)x^{it}\,dx/\log x$,
division by $\log X$ gives \eqref{eq:strip-prime}.
\end{proof}

By \eqref{eq:psi-y-hecke}, the inverse blocks of this subsection have
$\lambda\in\mathcal F_{\omega'}$, $\omega'=\omega_0^j\omega^{\pm j'}$ a fixed
unitary character ($\omega'=1$ for finite-order presentations), and
$\beta_{\omega'}\le\Btwo$ by \cite{LiuB2,Gao}; Lemma~\ref{lem:strip-blocks}
applies with $\omega'$ in place of $\omega$. Their conductors are
$\ll Z^{O(1)}$, their heights are $\le V_0+\|\mathbf t\|+(3I+1)T_1\ll Z^{O(1)}$,
and $N\mathfrak r\le Z^{\varrho_0}$. By \eqref{eq:strip-mobius}
with $X=Z^{r'}$, for every parameter $y$ and every $r'\ge0$,
\begin{equation}\label{eq:strip-slope}
 |M_{r'}^{(\mathfrak r)}(y)|^2\ll Z^{(2\Btwo-1)r'+\eps},\qquad
 2\Btwo-1=\frac{351-\sqrt{1081}}{426}=0.74676\ldots<\kappa_1<\frac34,
\end{equation}
with the height factor $(3+|v|)^{\eps}$ absorbed by the abbreviated
convention. The bound holds equally for $\delta_\lambda=1$, in particular
at sixth powers $y=B^6$. Hence, for every parameter, the slope of the
M\"obius amplitude is at most $2\Btwo-1+\eps/r<3/4$
($\eps<(7/4-2\Btwo)r$), and an amplitude $\ge Z^{\nu' r'/2-\eps}$ at
length $Z^{r'}$ gives $\nu'\le2\Btwo-1+3\eps/r'$. Thus no parameter has
inverse amplitude slope in $(3/4,1]$. Parameters with $Ny<Z^{H/5}$ number
$\ll Z^{H/5}$, and by \eqref{eq:strip-slope} their second moment is
\begin{equation}\label{eq:small-norm}
 \sum_{Ny<Z^{H/5}}|M_r^{(\mathfrak r)}(y)Q(y)|^2\ll Z^{H/5+(2\Btwo-1)r+s+\eps}
 \le Z^{H/6+1/15+3r/4+s+\eps},
\end{equation}
since $H/5\le H/6+1/15$ for $H\le2$.

\begin{lemma}[Zero bins]\label{lem:zero-bins}
Assume \eqref{eq:theta-class}, \eqref{eq:psi-class} with bound $j_{\max}$,
and let the complete windows be smooth:
$1_{\mathcal P_i}(p)W_i(Np/Z^{z_i})=1_{p\notin S}W_i(Np/Z^{z_i})$. Let
$y\notin\mathcal Y_0$, $Ny\le Z^H$, with zero slope $\nu=\nu(y)$ as in
\eqref{eq:zero-slope}. For every $\eps>0$ and $Z\ge Z_0(e_b,\eps)$,
uniformly in $N\mathfrak r\le Z^{\varrho_0}$:
\begin{itemize}
\item[(a)] $\nu\le2\Btwo-1<3/4$;
\item[(b)] $|M_r^{(\mathfrak r)}(y)|^2\ll Z^{(\nu+14e_b)r+\eps}$ and
 $|Q_i(y)|^2\ll Z^{(\nu+14e_b)z_i+\eps}$ for every $i$;
\item[(c)] if $|Q(y)|^2\asymp Z^{es}$, then $e\le\nu+16e_b$; if moreover
 $|Q(y)|^2>Z^{ks}$, then $\nu\ge k-16e_b$ and $a(y)>a_f$.
\end{itemize}
The implied constants depend on $F$, the class data, $e_b$, $\eps$ and
the test functions, and on no other property of $y$.
\end{lemma}
\begin{proof}
\emph{No norm characters.} Write $y=cB^6$ with $c$ sixth-power-free.
Since $y\notin\mathcal Y_0$, $Nc>Z^{\theta_0}$. On ideals prime to $6B$,
$\chi_\cdot(y)=\chi_\cdot(c)$ is the Kummer character of $F(c^{1/6})/F$,
whose conductor is divisible by every $p\mid c$ with $p\nmid6$, since
$1\le v_p(c)\le5$. Every $\psi\in\mathcal X_y$ is
$\nu_\psi\chi_\bullet(c)^{-\epsilon_\psi}$ away from the natural
holes. Its fixed factor $\nu_\psi$ belongs to the paired finite
list of characters of conductor dividing a fixed $\mathfrak m_0$. If $\psi$ were a norm character, $\chi_\cdot(c)$ would have
conductor dividing $\mathfrak m_0$, whereas
\[
 N\Bigl(\prod_{p\mid c,\ p\nmid6\mathfrak m_0}p\Bigr)\gg_{\mathfrak m_0}(Nc)^{1/5}>Z^{\theta_0/5}.
\]
Hence for $Z$ large no $\psi\in\mathcal X_y$ is a norm character, and
$L_F(s,\psi^*)$ is entire.

\emph{(a)} The chosen target $\psi_0$ belongs to $\mathcal F_\omega$,
which is closed under conjugation and finite twists. The moving
sextic character and the ray factors have finite order, so every member
of $\mathcal X_y$ is in $\mathcal F_\omega$. The prior bound
$\beta_\omega\le\Btwo$ of \cite{Gao} (or \cite{LiuB2} in the
finite-order case) gives $a\le B_i\le\Btwo$ and
$\nu=2a-1\le2\Btwo-1$.

(b) Let $\psi\in\mathcal X_y$ and $q_\psi(v)=N\mathfrak f_\psi(3+|v|)$; by
\eqref{eq:psi-y-hecke}, $\log q_\psi(v)\ll\log Z$ for
$|v|\le(3I+2)T_1+V_0+\|\mathbf t\|$. Let $v_b\in\mathcal V_y$ be the height
of the block, or of the prime twist, under consideration. Fix $v$ with
$|v-v_b|\le(3i+2)T_1$ and put $s_0=2+iv$,
\[
 \rho_1=\tfrac12,\quad \rho_2=2-a-6e_b,\quad \rho_3=2-a-4e_b,\quad
 \rho_4=2-a-2e_b .
\]
A point of $|s-s_0|\le\rho_4$ has $\Rea s\ge a+2e_b>a_f$ and
$|\operatorname{Im}s-v_b|\le(3i+2)T_1+2\le3(i+1)T_1$, while every zero with
$\Rea\rho\ge a_f$ and $|\operatorname{Im}\rho-v_b|\le3(i+1)T_1$ has
$\Rea\rho\le B_{i+1}<a+2e_b$ by \eqref{eq:zero-slope} and $v_b\in\mathcal V_y$.
So $f=\log L_F(\cdot,\psi^*)$ is holomorphic on $|s-s_0|\le\rho_4$, with
$\Rea f\le A_F\log q_\psi(v)+O(1)$ by convexity and $|f(s_0)|\le\log\zeta_F(2)$.
As in the proof of Lemma~\ref{lem:strip-blocks}, Borel--Carath\'eodory
on $(\rho_3,\rho_4)$ and Hadamard's three circles on $(\rho_1,\rho_2,\rho_3)$
give, with $\alpha=\log(\rho_2/\rho_1)/\log(\rho_3/\rho_1)\le\alpha(e_b)<1$
uniformly in $a\in[a_f,1]$,
\[
 \max_{|s-s_0|\le\rho_2}|f(s)|\ll_{e_b}(\log Z)^{\alpha}
 \le\eps_1\log Z+C_{e_b,\eps_1}.
\]
Points $\sigma+iv$ with $\sigma\ge a+7e_b$ lie at distance $\ge e_b$ from
$|s-s_0|=\rho_2$, so Cauchy's estimate on circles of radius $e_b$ gives, on the box
$\mathcal R=\{a+7e_b\le\Rea s\le2,\ |\operatorname{Im}s-v_b|\le(3i+2)T_1\}$,
\begin{equation}\label{eq:bin-log}
 |\log L_F(s,\psi^*)|\le\eps_1\log Z+C_{e_b,\eps_1},\qquad
 |L_F'/L_F(s,\psi^*)|\ll_{e_b}e_b^{-1}(\log Z)^{\alpha},
\end{equation}
hence $|L_F(s,\psi^*)|^{\pm1}\ll_{e_b,\eps_1}Z^{\eps_1}$ on $\mathcal R$.
For the M\"obius block at height $v_b$, the Dirichlet series is
\[
 \sum_{(n,\mathfrak r)=1}\mu_F(n)\psi_y(n)Nn^{-iv_b-s}
 =\frac{E(s+iv_b)}{L_F(s+iv_b,\psi_y^*)},
\]
where $E$ is the product over $p\mid\mathfrak f_{\psi_y}\mathfrak rB$ in
Lemma~\ref{lem:strip-blocks}, $|E(s)|\le4^{\omega(\mathfrak f_{\psi_y}\mathfrak rB)}\ll Z^{\eps}$ on
$\Rea s\ge1/2$. In Mellin inversion on $\Rea s=2$, replace the segment
$|\operatorname{Im}s|\le T_1$ by the other three sides of the rectangle
$[a+7e_b,2]\times[-T_1,T_1]$. Its translate by $iv_b$ lies in $\mathcal R$,
since $T_1\le(3i+2)T_1$, and $1/L_F(s+iv_b,\psi_y^*)$ is holomorphic on it.
With $|\widehat W(\sigma+iy')|\ll p_J(W)(1+|y'|)^{-J}$ and $J\tau_1>100H+2\ge2r+2$
(the order fixed after \eqref{eq:tau1}),
\[
 M_r^{(\mathfrak r)}(y)\ll Z^{-r/2}\bigl(Z^{r(a+7e_b)}Z^{\eps_1+\eps}
 +Z^{2r+\eps_1+\eps}T_1^{1-J}\bigr)
 \ll Z^{(2a-1+14e_b)r/2+\eps_1+\eps}.
\]
For $Q_i$, apply the logarithmic derivative bound to the
finite components $\phi_\theta\in\mathcal X_y$ of the actual
prime character, as in \eqref{eq:detector-paired-class}.
A refined list uses the same upper bound up to the subpower
discrepancy of its complete window. With
$X=Z^{z_i}$ and $W_X(x)=W_i(x)\log X/\log(xX)$, the same contour, centred at
the height $v_b$ of the prime twist, with
$-L_F'/L_F(s+iv_b,\phi_\theta^*)$ and \eqref{eq:bin-log}, without a residue,
gives
\[
 \sum_n\Lambda_F(n)\phi_\theta^*(n)W_X(Nn/X)\ll X^{a+7e_b}Z^{\eps_1+\eps}.
\]
Prime powers contribute $O(X^{1/2}\log X)$; primes in $S$ or dividing
$\mathfrak f_{\phi_\theta}B$ contribute $O(\log Z)$. Division by $\log X$ and
the normalization $X^{-1/2}$ give, since $a+7e_b>1/2$,
\[
 |Q_i(y)|\le\sum_\theta|c_{i,\theta}|\,
 \Bigl|X^{-1/2}\sum_{p}\phi_\theta(p)W_i(Np/X)\Bigr|
 \ll Z^{(2a-1+14e_b)z_i/2+\eps_1+\eps}.
\]
Take $\eps_1=\eps/4$; this is (b).

(c) Apply (b) with $\eps_0=\min\{\eps,e_bs/\#I_0\}$ in place of $\eps$:
$|Q|^2=\prod_i|Q_i|^2\ll Z^{(\nu+14e_b)s+\#I_0\,\eps_0}\le Z^{(\nu+15e_b)s}$. At dyadic precision $es\le(\nu+15e_b)s+O(1/\log Z)$,
so $e\le\nu+16e_b$. If $|Q|^2>Z^{ks}$, then $k<\nu+16e_b$. Since
$2a_f-1+16e_b=1/50+16e_b<1/6\le k$, this forces $a>a_f$.
\end{proof}

\begin{lemma}[Variable-length detection]\label{lem:D2}
Assume \eqref{eq:theta-class}, \eqref{eq:psi-class}, and (H1), (H2) of
Proposition~\ref{prop:detector}, with $\Theta\supset\Xi$ as in \eqref{eq:Xi}. Then (D2) holds for every class $\mathcal C(\nu,e)$ of the
large-value case. The datum $\mathfrak d$ consists of $(b,\theta,\epsilon_\psi)$ from a
fixed finite set, a dyadic pair $(r',m')$ from $O((\log Z)^2)$ pairs, and an
interval $\mathcal V$ of length $2T_1$ from a fixed cover of
$[-V_0-\|\mathbf t\|-(3I+1)T_1,\,V_0+\|\mathbf t\|+(3I+1)T_1]$; the real part
$\sigma\in[a_f,1]$ and the height $v\in\mathcal V$ are the coordinates of
$\mathfrak B_{\mathfrak d}$.
\end{lemma}
\begin{proof}
\emph{Unit twist.} $\mathcal O_F^\times/\mathcal O_F^{\times6}$ is finite
and the Kummer characters $n\mapsto\chi_n(\varsigma)$ form the fixed
group $\Xi$ of $S$-supported characters. Since
$\chi_n(\varsigma y)=\chi_n(\varsigma)\chi_n(y)$ and $\Theta\Xi=\Theta$,
the two paired sets at $y$ and $\varsigma y$ agree.
On an ordinary side the bins use its actual parameter $\varsigma y$.

\emph{The zero.} Let $y\in\mathcal C(\nu,e)$, $i=i(y)$, $a=a(y)$. By
\eqref{eq:D1}, $a>a_f$, so $B_i(y)\ge a>a_f$ is attained: there are
$\psi\in\mathcal X_y$, $v_0\in\mathcal V_y$ and $\rho=\sigma+i\gamma$ with
\[
 L_F(\rho,\psi)=0,\qquad a\le\sigma<a+e_b,\qquad |\gamma-v_0|\le3iT_1,
\]
while, by \eqref{eq:zero-slope}, for all $\psi'\in\mathcal X_y$,
\begin{equation}\label{eq:D2-free}
 L_F(s,\psi')\ne0\qquad(\Rea s\ge a+2e_b,\ |\operatorname{Im}s-v_0|\le3(i+1)T_1).
\end{equation}
Extension by zero changes only Euler factors that vanish on $\Rea s=0$, so
$\rho$ is a zero of $L_F(s,\psi^*)$. By the proof of Lemma~\ref{lem:zero-bins}
$\psi$ is not a norm character, so $L_F(s,\psi^*)$ is entire. With $U=Ny$ and
$|u|\le V_0+\|\mathbf t\|+(3I+2)T_1\le2Z^{\eps_h}$, (H1) and $\tau_1\le\eps_h/2$ give
\[
 \mathfrak q_\psi(u)=N\mathfrak f_\psi(3+|u|)^{n_F}\ll UZ^{2n_F\eps_h},\qquad
 L:=\log_Z\max_u\mathfrak q_\psi(u)\le H+2n_F\eps_h+o(1).
\]

\emph{Upper bounds.} Let $|v-v_0|\le(3i+1)T_1$ and $\eps_2=\eps/100$. The proof
of Lemma~\ref{lem:zero-bins}(b), with $v_b=v_0$, any length $r''\ge0$ and any
test function of $\mathfrak B_{\mathfrak d}$, gives
\[
 |M_{r''}(\psi(N\cdot)^{-iv})|^2\ll Z^{(\nu+14e_b)r''+\eps_2},\qquad
 |S_{m''}(\psi(N\cdot)^{-iv})|^2\ll Z^{(\nu+14e_b)m''+\eps_2},
\]
without a pole for $S_{m''}$. Shifting the central segment of $S_{m''}$ to
$\Rea s=1-a-7e_b$ instead, the functional equation, conjugation symmetry and
\eqref{eq:bin-log} give
\[
 |L_F(1-a-7e_b+iu,\psi^*)|=\mathfrak q_\psi(u)^{a+7e_b-1/2+o(1)}|L_F(a+7e_b+iu,\psi^*)|
 \ll\mathfrak q_\psi(u)^{a+7e_b-1/2}Z^{\eps_2};
\]
the tails on $\Rea s=2$ and the horizontal joins are
$\ll Z^{3m''/2+1}T_1^{1-J}\le Z^{3m''/2-100H}$ by convexity and
$J\tau_1>100H+2$ in \eqref{eq:tau1}. This bound is used for all
$m''\le\log_Z(2U^{41})\le41H+o(1)$, the range of the dyadic pieces below, and
$3m''/2-100H\le-(\nu+14e_b)\max\{0,m''-L\}-H$ there. Hence
\begin{equation}\label{eq:D2-upper}
 |S_{m''}(\psi(N\cdot)^{-iv})|^2\ll Z^{(\nu+14e_b)\min\{m'',L-m''\}+2\eps_2}.
\end{equation}

\emph{Detector.} Put $D_*=Z^{t}$, $t=Ht(w)$, $Y_*=U^{40}$ and, with $V_\le$ as
in \cite[Lemma~13.7]{NF3},
\[
 C_\psi(s)=\sum_l\mu_F(l)\psi(l)V_\le(Nl/D_*)Nl^{-s},\qquad
 \mathcal J=\frac1{2\pi i}\int_{(2)}Y_*^z\Gamma(z)L_F(\rho+z,\psi)C_\psi(\rho+z)\,dz .
\]
Shift to $\Rea z=-1/4$; the residue at $z=0$ vanishes. On $\Rea z=-1/4$,
$|L_F|\ll\mathfrak q_\psi^{3/8+o(1)}$. Since $w\le g(3/4)/H+\upsilon<79/100+\upsilon\le1$
(Proposition~\ref{prop:high-parametric}, $g$ increasing in $\nu$), $t(w)\le3/2+\tau$;
and $\log_ZU\ge H/5$, since the large-value case has $U=Ny\ge Z^{H/5}$. Thus
$t/\log_ZU\le5(3/2+\tau)\le8$ and
$|C_\psi|\ll D_*^{5/4-\sigma}\log Z\le U^{6+o(1)}$. Hence
\[
 |\mathcal J|\ll U^{-10+3/8+6+o(1)}Z^{n_F(\eps_h+\tau_1)}\le U^{-3}=o(1).
\]
On $\Rea z=2$ the coefficient of $n$ with $1<Nn\le D_*$ is
$\psi(n)\sum_{l\mid n}\mu_F(l)=0$, so
\[
 \sum_{l,k}\mu_F(l)\psi(lk)V_\le\Bigl(\frac{Nl}{D_*}\Bigr)
 \Bigl(1-V_\le\Bigl(\frac{2N(lk)}{D_*}\Bigr)\Bigr)N(lk)^{-\rho}e^{-N(lk)/Y_*}=-1+o(1).
\]
Truncate at $N(lk)\le2U^{41}$ and separate dyadically as in
\cite[Lemma~13.7]{NF3}. One pair $D=Z^{r'}$, $N=Z^{m'}$ and one frequency
$|\nu'|\le T_1$ give the oscillatory factor
$(N(lk))^{-i\gamma}(N(lk))^{i\nu'}=(N(lk))^{-iv}$ at
$v=\gamma-\nu'$. Hence
\begin{equation}\label{eq:D2-product}
 r'\le t+O(\tfrac1{\log Z}),\quad r'+m'\ge t-O(\tfrac1{\log Z}),\quad
 |M_{r'}S_{m'}(\psi(N\cdot)^{-iv})|^2\ge Z^{(2\sigma-1)(r'+m')-\eps_2}\ge Z^{\nu(r'+m')-\eps_2},
\end{equation}
with profiles $x^{-\sigma}$ times uniformly smooth cutoffs, and
$|v|\le V_0+\|\mathbf t\|+(3I+1)T_1$, which is \eqref{eq:D2-height}.

\emph{Lengths.} \eqref{eq:D2-product}, the bound for $M_{r'}$ and
\eqref{eq:D2-upper} with $L-m'$ give
$2\nu m'\le\nu L+14e_b(r'+L)+4\eps_2$. Since $\nu\ge k-16e_b\ge1/12$,
$r',L\le2H$ and \eqref{eq:tau1},
\[
 m'\le\frac H2+n_F\eps_h+336e_bH+24\eps_2\le\frac H2+\eps .
\]
\eqref{eq:D2-product} and the upper bounds at $r'$ and at $m'$ give
\[
 |M_{r'}|^2\ge Z^{\nu r'-14e_bm'-2\eps_2}\ge Z^{\nu r'-\eps},\qquad
 |S_{m'}|^2\ge Z^{\nu m'-14e_br'-2\eps_2}\ge Z^{\nu m'-\eps}.
\]
This is \eqref{eq:D2}.

\emph{Data.} $(b,\theta,\epsilon_\psi)$ and $i$ range over fixed finite sets, $(r',m')$
over $O((\log Z)^2)$ pairs, and the interval of the cover containing $v$ is one
of $\ll Z^{\eps_h}T_1^{-1}+I$. Hence $\#\mathcal T(\nu,e)\ll Z^{\eps}$. The
argument uses only $|\psi|\le1$, complete multiplicativity, the functional
equation of the entire function $L_F(s,\psi^*)$, the conductor bound and
\eqref{eq:D2-free}; it applies verbatim when $\omega'$ has infinite order and
to the paired presentations \eqref{eq:oriented-unitary-family}.
\end{proof}

\begin{lemma}[Unmarked inverse moment for oriented presentations]\label{lem:unmarked-inverse}
Let $\psi\in\mathcal X_y$ have $\omega'$ of infinite order and satisfy
\eqref{eq:orientation}. Then \eqref{eq:D3-unmarked} holds for $\nu_\psi$.
\end{lemma}
\begin{proof}
By \eqref{eq:orientation}, $\omega^\natural$ is an admissible fixed character
in the family \cite[(4.1)]{Hu}
\[
 \mathcal X_u=\{\theta\chi_u,\theta\bar\chi_u:\theta\in\Theta\}\cup
 \{\omega^\natural\theta\bar\chi_u,\overline{\omega^\natural}\theta\chi_u:\theta\in\Theta\},
 \qquad \chi_u(n)=\chi_n(u),
\]
with $\Theta$ enlarged to contain ours. After whole conjugation if needed, the fixed character has
the form $\omega^\natural\theta''$ with $\theta''$ finite.
The norm twist enters the test function with polynomial height
cost.
Put $Z=C_0H'$, $m=1$, $I=\varnothing$ and $r=\log_ZD\le1/(1+c)$. Then
\[
 r\le1-\frac c{1+c},\qquad 2r\le3-\frac c{1+c},
\]
so \cite[Theorem~4.1]{Hu} with $c_1=c_2=c/(1+c)$ gives
\[
 \sum_{0<q_u\le C_0H'}\Bigl|D^{-1/2}\sum_n\mu_F(n)\lambda_u(n)W(Nn/D)\Bigr|^2\ll H'^{1+\eps},
 \qquad \lambda_u\in\{\omega^\natural\theta\bar\chi_u,\overline{\omega^\natural}\theta\chi_u\},
\]
uniformly in $r$. By \cite[Proposition~3.1(ii)]{Hu}, every exterior ideal
$k$ has an allowed generator $u$ with class in the isotropic complement $B$,
unique modulo the finite-index subgroup $\Gamma$, and the rows are taken
modulo $\Gamma$. The character $\chi_n(k)$ of \cite[Theorem~10.7]{NF3} is
evaluated at this allowed generator, for the same $S$, $R=\mathcal O_{F,S}$
and $B$; another calibration multiplies $\chi_\cdot(k)$ by a unit character in
$\Xi\subset\Theta$ \eqref{eq:Xi}, which is absorbed into $\Theta$. Hence the
ideal sum is at most the generator sum. The fixed exclusions of
\cite{Hu} are generators $u=\epsilon B^6$; there
$|D^{-1/2}\sum\mu_F\lambda_uW|^2\ll D^{3/4}$ by \eqref{eq:strip-slope}, and
they number $\ll H'^{1/6}$, which contributes $\ll H'^{1/6}D^{3/4}\le H'$.
\end{proof}

\begin{lemma}[Prime lengths on {$[w,1]$}]\label{lem:sigma-star-range}
Let $R_0>R_1>\dots$ and $Y_i$ be the radii and stage improvements of a
descending chain with $z_0=0$ (Proposition~\ref{prop:chain},
Proposition~\ref{prop:scalar-attainment}, or the one-stage chain
\eqref{eq:one-stage}, for which only $j=0$ occurs), and let stage $j$ have supporting
line $\lambda=a_0-a_1w$, $0\le a_1\le2/5$; for $j=0$, $\lambda=0$. For $j\ge1$
let $c_\lambda>0$ be a margin with
\begin{equation}\label{eq:minorant}
 \lambda\le Y_i-c_\lambda\quad\text{on }[R_{i+1},R_i]\quad(0\le i<j).
\end{equation}
Assume the joint moment estimates of the stages $i<j$, and let
\[
 0<\delta_1<\min\{2c_\lambda,\ \upsilon',\ 1-R_0\}
\]
($c_\lambda$ omitted when $j=0$). Then for every
$w'\in[R_j,1-\delta_1]$ the inverse and the ordinary joint moment bounds hold
at scale $Z^H$ with
\[
 P=Hw',\qquad S\le H\sigma^*_{\upsilon'}(w'),
\]
and $\sigma^*_{\upsilon'}(w')=0$ for $w'\in[1-\delta_1,1]$. If $j\ge1$, then
moreover $\lambda(R_0)\le-c_\lambda$ and $\sigma^*(w')=0$ on $[1-\delta_1,1]$.
\end{lemma}
For the chain of Proposition~\ref{prop:chain}, $c_\lambda=\Delta_z+p$ (its
last sentence); for the chains of Proposition~\ref{prop:scalar-attainment},
$c_\lambda=2q^3$; for the one-stage chain \eqref{eq:one-stage} only $j=0$ occurs and no
$c_\lambda$ enters.

The initial estimates used below are the following, at scale $Z$
(exponents relative to the parameter range $Nu\ll Z$), with original
coefficients in the $\Theta$-character class, $\Theta\supset\Xi$:
\begin{itemize}
\item[(I1)] inverse, $S=0$: \cite[Theorem~10.7]{NF3}, for every $P<1$
 (there $H=Z$, $D=Z^P$, $c=(1-P)/P$);
\item[(I2)] inverse, $S>0$: \cite[Theorem~11.2]{NF3}, for $P+2S<1$ and
 $2P+8S<3$ with fixed margins;
\item[(I3)] ordinary, $S\ge0$: the coefficient-two face
 \cite[Theorem~4.9, (4.77)]{LiuB2}, $n_1+n_2+2S\le1$, starred over the
 inducing characters in $\Theta$, uniform in the common extra coprimality
 conditions of \cite[Definition~4.1]{LiuB2};
\item[(I4)] ordinary, $S=0$: the arbitrary-length no-prime estimate
 \cite[(2.3)]{LiuB2}, the zero-prime case of \cite[Theorem~12.16]{NF3},
 for all bounded $n_1,n_2$.
\end{itemize}
Each has finite seminorm and polynomial height orders, so the supremum over
$\mathfrak B_{\mathfrak d}$ is taken as in \cite[Lemma~13.9, (13.15)]{NF3}.
\begin{proof}
Moment ranges at scale $Z$ are invariant under $Z\mapsto Z^H$ with exponents
divided by $H$; we work at scale $Z$.

\emph{Stage $j=0$.} Here $R_j=R_0$ and $\lambda=0$, so for
$w'\in[R_0,1-\delta_1]$
\[
 \sigma^*_{\upsilon'}(w')=\max\Bigl\{0,\frac{1-w'}2-\frac{\upsilon'}2\Bigr\},
\]
For a positive quota and $P=w'$ we have
\[
 P+2S\le1-\upsilon',\qquad
 2P+8S\le 4-2w'-4\upsilon'<3-4\upsilon',
\]
using $w'\ge R_0>2/3$. Apply (I2) and (I3).
At zero quota use (I1) and (I4). For
$w'\ge1-\delta_1>1-\upsilon'$ the quota is zero by the formula.

\emph{Stages $j\ge1$.} By \eqref{eq:minorant} with $i=0$ at $w=R_0$ and
$Y_0(R_0)=z_0=0$, $\lambda(R_0)\le-c_\lambda$; by $a_1\ge0$,
$\lambda\le-c_\lambda$ on $[R_0,1]$. Fix
$0<\beta<\min\{\upsilon',c_\lambda,R_0-2/3\}/8$.

(1) $w'\in[R_j,R_0-2\beta)$. Then $r:=w'+2\beta\in(R_j,R_0)$; choose $i<j$
with $r\in[R_{i+1},R_i)$. Theorem~\ref{thm:joint-fields} at stage $i$, with
$\Delta=c_\lambda/2$, gives both moments for $P<r-\beta$ and
$S<(1-r)/2+Y_i(r)-c_\lambda/2-\beta$. By \eqref{eq:minorant} at $r$ and
$\lambda(w')\le\lambda(r)+2a_1\beta\le\lambda(r)+\beta$,
\[
 \frac{1-r}2+Y_i(r)-\frac{c_\lambda}2-\beta
 \ge\frac{1-w'}2+\lambda(w')+\frac{c_\lambda}2-3\beta
 >\sigma^*(w')-\frac{\upsilon'}2\quad\text{if }\sigma^*(w')>0 .
\]
If $\sigma^*_{\upsilon'}(w')=0$, use (I1) and (I4).

(2) $w'\in[R_0-2\beta,1-\delta_1]$. Here $\lambda(w')\le-c_\lambda+\beta<0$, so
\[
 \sigma^*_{\upsilon'}(w')\le\max\Bigl\{0,\frac{1-w'}2-\frac{\upsilon'}2\Bigr\},
 \qquad w'\ge R_0-2\beta>\frac23 .
\]
Let $P=w'$ and $0\le S\le\sigma^*_{\upsilon'}(w')$. If $S>0$,
\[
 P+2S\le1-\upsilon',\qquad 2P+8S\le4-2w'-4\upsilon'<3-4\upsilon',
\]
so (I2) gives the inverse bound and (I3), with $n_1+n_2=P$, the ordinary
bound. If $S=0$, then $P\le1-\delta_1$, and (I1), (I4) apply.

(3) $w'\ge1-\delta_1$: $(1-w')/2+\lambda(w')\le\delta_1/2-c_\lambda<0$, so
$\sigma^*(w')=\sigma^*_{\upsilon'}(w')=0$.

In the paired unitary family the earlier joint estimates are used
at stages $i<j$, as in the finite-order case. For the initial estimates
replace (I1)--(I2) by \cite[Theorem~4.1]{Hu} on
\eqref{eq:oriented-unitary-family} with $r+2z\le m-c_1$ and
$2r+8z\le3m-c_2$, and replace (I3)--(I4) by
\eqref{eq:unitary-native-mixed}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:detector}]
(D2) is Lemma~\ref{lem:D2}. Let $\mathfrak d\in\mathcal T(\nu,e)$. By the
proof of Proposition~\ref{prop:high-parametric}, $w=w(\nu)>R=R_j$.

\emph{First bound.} For $w'=r'/H\in[w,1-\delta_1]$,
Lemma~\ref{lem:sigma-star-range} applies to the inverse block and its
marked product. If the detected character is
$\vartheta\overline{\chi_\bullet(y)}$ with
$\vartheta\in\Theta\cup\psi_0\Theta$, the actual prime factor is written
with relative coefficient $\vartheta^{-1}$ times its finite
coefficient. The witness norm mode is put in the ordinary or
inverse test. For the conjugate sign conjugate the whole product
and its profiles first, sending $(\psi,v,\mathcal V)$ to
$(\bar\psi,-v,-\mathcal V)$. In either case every live prime character
is the same finite twist used in its amplitude bin, up to this
whole conjugation. Fixed masks are restored by
\eqref{eq:marked-restoration}.

\emph{Second bound.} If $r'<Hw$, then by \eqref{eq:D2}
$m'\ge t-r'-\eps>H(w/2+\tau)-\eps$, so $Hw<2m'\le H+2\eps$ for $\eps<H\tau$,
and $w'=\min\{2m'/H,1\}\in(w,1]$. For $w'\le1-\delta_1$,
Lemma~\ref{lem:sigma-star-range} (ordinary half, $n_1=n_2=m'$, one test
function) applies, using the earlier paired joint moment wherever the
width exceeds the native quota. The same rebasing retains the actual
prime factors.
For $w'>1-\delta_1$, $\sigma^*_{\upsilon'}(w')=0$, so $K=\varnothing$, and the
arbitrary-length estimate (I4) applies at the lengths $n_1=n_2=m'$,
$2m'\le H+2\eps$; in the paired unitary case \eqref{eq:unitary-native-mixed}
at $z=0$.

\emph{Supremum.} At fixed $(\sigma,v)$ both bounds hold with polynomial
dependence on $\sigma$ and $v$ through the test functions;
\cite[Lemma~13.9, (13.15)]{NF3} (Sobolev on $\mathfrak B_{\mathfrak d}$,
$|\mathcal V|=2T_1$) converts them into the stated form at a further cost
$T_1^{J'}$; with the factor $T_1^{J'}$ of \eqref{eq:height-cost} the total is
$T_1^{2J'}\le Z^{\eps/2}$ by $\tau_1\le\eps/(4J')$.

\emph{Unmarked moment.} For $\omega'$ of finite order \eqref{eq:D3-unmarked}
is \cite[Theorem~10.7]{NF3}; the infinite-order branch uses
Lemma~\ref{lem:unmarked-inverse} in the orientation of (H4).
\end{proof}

\begin{lemma}[Counts from detection]\label{lem:high-counts}
Assume the hypotheses of Proposition~\ref{prop:detector} and $0\le a_1\le2/5$. Let $\mathcal C(\nu,e)$ be a class of the
large-value case, restricted to $Z^{H/5}\le Ny\le Z^H$, and $w=w(\nu)$. Then
\[
 \#\mathcal C(\nu,e)\ll Z^{\max\{C_s,C_l\}+8\eps}(1+H_{\rm in})^{J'},
\]
with $C_s,C_l$ of \eqref{eq:high-counts} evaluated at this $\nu$ and $w$.
Replacing $\eps$ by $\eps/8$, with $e_b,\eps_h,J',\tau_1,J$ chosen by
\eqref{eq:tau1} for $\eps/8$ and $\delta_1=\eps/(8H)$, the loss is $Z^{\eps}$.
\end{lemma}
\begin{proof}
By \eqref{eq:D1}, $\nu\ge k-16e_b\ge(1-2/25)k$ and $e\le\nu+16e_b$; with
$e_b\le k/200$,
\begin{equation}\label{eq:E-monotone}
 e\Bigl(\frac12+a_1\Bigr)\le\frac9{10}(\nu+16e_b)\le\nu .
\end{equation}
Put $E(w')=\nu(r-Hw')+e[s-H\sigma^*_{\upsilon'}(w')]_+$ on $[w,1]$. The function
$H\sigma^*_{\upsilon'}$ is the maximum of $0$ and an affine function of slope
$-H(1/2+a_1)$, so by \eqref{eq:E-monotone} $E$ is nonincreasing. For every
$w'\in[w,1]$,
\[
 H-\nu Hw'-e\min\{s,H\sigma^*_{\upsilon'}(w')\}=H+E(w')-\nu r-es
 \le H+E(w)-\nu r-es\le C_s,
\]
the last step by $\sigma^*_{\upsilon'}\ge\sigma$. By (D2) it suffices to bound
$\#\mathcal C_{\mathfrak d}(\nu,e)$ for one datum, with pair $(r',m')$ and
height $v$ satisfying \eqref{eq:D2-height}; the height factor is
\eqref{eq:height-cost}. Let $K(y)$ be the complete factors of largest
individual slope at $y$ with
$\min\{s,H\sigma^*_{\upsilon'}(w')\}-O(\eta)\le s_{K(y)}\le\min\{s,H\sigma^*_{\upsilon'}(w')\}$,
$w'$ fixed below. Partition $\mathcal C_{\mathfrak d}(\nu,e)$ into the
$\le2^{\#I_0}$ sets $\{y:K(y)=K\}$ and fix $K$. Since $e>k>0$ and the average
slope of $K$ is at least $e$,
$|Q_K(y)|^2\ge Z^{e\min\{s,H\sigma^*_{\upsilon'}(w')\}-O(\eta)}$ on this set.
\begin{itemize}
\item[(i)] $Hw\le r'\le H(1-\delta_1)$, $w'=r'/H$. For $y\in\mathcal C_{\mathfrak d}$
 the supremum over $\mathfrak B_{\mathfrak d}$ is at least the value at the
 detected $(\sigma,v)$. Chebyshev's inequality in the first bound of (D3) and
 \eqref{eq:D2} give
 $\#\mathcal C_{\mathfrak d}\ll Z^{H-\nu Hw'-e\min\{s,H\sigma^*_{\upsilon'}(w')\}+O(\eta)+2\eps}\le Z^{C_s+O(\eta)+2\eps}$.
\item[(i$'$)] $H(1-\delta_1)<r'\le H$. The argument of case~(ii) applies
 verbatim, since \cite[Lemma~10.10]{NF3}, and \eqref{eq:D3-unmarked} for
 $\omega'$ of infinite order, hold for all lengths $r''\le r'$. It gives
 $\#\mathcal C_{\mathfrak d}\ll Z^{4\eps}(Z^{H-\nu r'}+Z^{H/6+(5/6-\nu)r'})$, and
 \[
  H-\nu r'-\Bigl(\frac H6+\Bigl(\frac56-\nu\Bigr)r'\Bigr)=\frac56(H-r')<\eps .
 \]
 Since $r'\le Ht(w)+\eps$, this is $\le Z^{C_l+6\eps}$, and the supremum
 over $\mathfrak B_{\mathfrak d}$ is treated as in case~(ii).
\item[(ii)] $r'>H$. Write $y=cB^6$, $c$ sixth-power-free, $Nc>Z^{\theta_0}$,
 and $\nu_{\mathfrak d}=\nu_\psi(N\cdot)^{-iv}$. Since
 $\chi_n(cB^6)=\chi_n(c)1_{(n,B)=1}$, $M_{r'}(\psi(N\cdot)^{-iv})$ at $y$ is the
 block at $c$ with excluded ideal $\operatorname{rad}(B)$, and
 Lemma~\ref{lem:reciprocal-restoration} gives
 \[
  M_{r'}(y)=\sum_{\substack{\operatorname{rad}(d)\mid B\\ Nd\le b_WZ^{r'}}}
  \frac{\nu_{\mathfrak d}(d)\chi_d(c)^{-\epsilon_\psi}}{\sqrt{Nd}}\,M_{r'-\log_ZNd}(c),
 \]
 with $\ll_\eps Z^{\eps}$ terms and coefficient mass $\ll(NB)^{\eps}$. So
 $|M_{r'}(y)|^2\ge Z^{\nu r'-\eps}$ implies $|M_{r''}(c)|^2\ge Z^{\nu r'-3\eps}$
 for some $d$, $r''=r'-\log_ZNd\le r'$. The detected $(\sigma,v)$ depends
 on $y$; we bound $|M_{r''}(c)|^2$ at it by
 $\sup_{\mathfrak B_{\mathfrak d}}|M_{r''}(c)|^2$, and, as in
 \cite[Lemma~13.9, (13.15)]{NF3}, the supremum is taken before
 \cite[Lemma~10.10]{NF3} is applied, at the cost $T_1^{J'}$ included above.
 For dyadic $Nc\in[U,2U]$,
 $Z^{\theta_0}\le U\le Z^H$, the lengths satisfy
 $r''/\log_ZU\le(3H/2+1)/\theta_0$, a bounded range, and the implied constant of
 \cite[Lemma~10.10]{NF3} is uniform for $0\le r''/\log_ZU\le(3H/2+1)/\theta_0$: its
 proof bounds $\sup_{T_0\le T\le D}|M_k(T)|^2$ with $D=U^{(3H/2+1)/\theta_0}$, and
 chooses $c,\delta$ once for this range. Thus
 \cite[Lemma~10.10]{NF3} with this $\nu_{\mathfrak d}$ gives
 \[
  \sum_{\substack{U\le Nc\le2U\\ c\ \text{sixth-power-free}}}|M_{r''}(c)|^2
  \ll U^{1+\eps}+Z^{(\log_ZU+5r'')/6+\eps}.
 \]
 \cite[Lemma~10.10]{NF3} is stated for $\nu$ of finite order, with
 conductor supported in $S$, and polynomial norm-twist height cost; this
 covers finite-order presentations, where the fixed factor $\nu_\psi$ is finite order and the norm mode
 is in the test. Its proof uses \cite[Theorem~10.7]{NF3} for
 $\nu$, the Euler identity \cite[(10.16)]{NF3} and the injectivity of
 $(u,a)\mapsto ua^6$; the last two use only complete multiplicativity and
 $|\nu|\le1$. For presentations with $\omega'$ of infinite order,
 \eqref{eq:D3-unmarked} replaces \cite[Theorem~10.7]{NF3}, and the same proof
 gives the same bound. Chebyshev's inequality, $NB^6\le Z^H/U$ and
 $\sum_{NB\le(Z^H/U)^{1/6}}1\ll(Z^H/U)^{1/6}$ give
 \[
  \#\mathcal C_{\mathfrak d}\ll Z^{4\eps}\max_U\Bigl(\frac{Z^H}U\Bigr)^{1/6}
  \bigl(U+U^{1/6}Z^{5r'/6}\bigr)Z^{-\nu r'}
  \ll Z^{4\eps}\bigl(Z^{H-\nu r'}+Z^{H/6+(5/6-\nu)r'}\bigr).
 \]
 Since $r'>H$, $H-\nu r'\le H/6+(5/6-\nu)r'$; since $\nu<5/6$ and
 $r'\le Ht(w)+\eps$, this is $\le Z^{C_l+5\eps}$.
\item[(iii)] $r'<Hw$. Then $m'\ge t-r'-\eps>H(w/2+\tau)-\eps$, so
 $Hw<2m'\le H+2\eps$ for $\eps<H\tau$. Put $w'=\min\{2m'/H,1\}$. Let
 $y=cB^6\notin\mathcal Y_0$. Every $\psi\in\mathcal X_y$, and every
 $\psi(N\cdot)^{-iv}$, equals $\nu_\psi\chi_\bullet(c)^{-\epsilon_\psi}$
 times a norm character on the support, with $\nu_\psi$ from the
 fixed list of conductor dividing $\mathfrak m_0$. If it were induced from a character of conductor dividing
 $\mathfrak m_0$ times a norm character, $\chi_\cdot(c)$ would be unramified
 outside $\mathfrak m_0\infty$; but it ramifies at every $p\mid c$,
 $p\nmid6\mathfrak m_0$, and these primes have total norm
 $\gg(Nc)^{1/5}>Z^{\theta_0/5}$. Hence for $Z\ge Z_1$ the starred and the
 unstarred sums agree on $\mathcal C_{\mathfrak d}\subset\{y\notin\mathcal Y_0\}$,
 and by positivity $\sum_{y\in\mathcal C_{\mathfrak d}}\le\sum^*_{Ny\le Z^H}$.
 The same holds with $c$ replaced by $\varsigma c$ on an ordinary side, and
 for the finite exclusion for $\xi_u$ in \eqref{eq:unitary-native-mixed}.
 Hence the second bound of (D3) with $|S_{m'}|^4\ge Z^{2\nu m'-2\eps}$ gives
 $\#\mathcal C_{\mathfrak d}\ll Z^{H-\nu Hw'-e\min\{s,H\sigma^*_{\upsilon'}(w')\}+O(\eta)+4\eps}\le Z^{C_s+O(\eta)+4\eps}$,
 since $2m'\ge Hw'$.
\end{itemize}
The union over $\ll Z^{\eps}$ data and $\le2^{\#I_0}$ sets $K$, the height
cost $Z^{\eps/2}$ of \eqref{eq:height-cost} and the supremum, and the choice
of the mesh $\eta$ with $O(\eta)\le\eps/2$ give
\[
 \#\mathcal C(\nu,e)\ll Z^{\eps}\cdot Z^{\eps/2}\cdot Z^{\eps/2}\cdot
 Z^{\max\{C_s,C_l\}+6\eps}(1+H_{\rm in})^{J'}
 =Z^{\max\{C_s,C_l\}+8\eps}(1+H_{\rm in})^{J'}.
\]
\end{proof}

\begin{remark}[Prime amplitudes]\label{rem:prime-slope}
The class restriction in Proposition~\ref{prop:detector} is necessary.
Fix $y_0$ with $Z^{H/5}\le Ny_0\le\min\{Z^H,Z^{H_c}\}$, $y_0\notin\mathcal Y_0$,
let $\Psi'$ be unitary with $|\Psi'(p)|=1$ for $p\notin S$, and put
$b_i(p)=\overline{\psi_{y_0}(p)}$ on $\mathcal P_i$. Then $|b_i|\le1$,
$b_i$ is independent of the summation parameter, $|\psi_{y_0}(p)|=1$ for
$p\nmid y_0$, $p\notin S$, and
\[
 Q_i(y_0)=Z^{-z_i/2}\sum_{p\in\mathcal P_i,\ p\nmid y_0}W_i(Np/Z^{z_i})
 \gg Z^{z_i/2-\eps}
 \ \Longrightarrow\ e(y_0)=1>2\Btwo-1\ge\nu(y_0)
\]
by Lemma~\ref{lem:zero-bins}(a). This $b_i$ is not in the class
\eqref{eq:theta-class}: its conductor has norm
$\gg(Nc_0)^{1/5}\ge Z^{\theta_0/5}\to\infty$ ($y_0=c_0B_0^6$), so it is not a
fixed combination $\omega_0^{-j}\sum c_\theta\theta$. Likewise $\Psi$ must be
fixed: $b_i=1$ and $\Psi=\chi_\cdot(y_0)$ give $\psi_{y_0}$ principal on ideals
prime to $y_0$ and $e(y_0)=1$; this $\Psi$ violates \eqref{eq:psi-class},
since it depends on $Z$.
\end{remark}

\begin{remark}[Status of the detection step]\label{rem:detector-route}
\begin{itemize}
\item[(D1)] \eqref{eq:D1} is Lemma~\ref{lem:zero-bins}; the counts
 \eqref{eq:high-counts} follow from (D2), (D3) by Lemma~\ref{lem:high-counts}.
\item[(D2)] Lemma~\ref{lem:D2}: \cite[Lemma~13.7]{NF3} recentred at
 $v_0\in\mathcal V_y$, with $Y_*=U^{40}$ (tail $U^{-3}$), the unit twist through
 $\Xi\subset\Theta$ (bins at $\varsigma y$), and the paired unitary presentations
 verbatim. Three statement changes are needed: $e_b\le\eps/(10^3(H+1))$ is
 chosen after $\eps$ \eqref{eq:tau1}, with $\eps_0=\min\{\eps,e_bs/\#I_0\}$ in
 Lemma~\ref{lem:zero-bins}(c); the height bound \eqref{eq:H1}, which is no
 restriction by \eqref{eq:height-reduction}; and the Mellin order
 $J\tau_1>100H+2$, since \eqref{eq:D2-upper} is used at lengths up to
 $41\log_ZU$.
\item[(D3)] The first bound follows from the inverse half, and the second from
 the ordinary half, of Theorem~\ref{thm:joint-fields} (Proposition~\ref{prop:unitary-joint})
 at the earlier stages, together with the initial estimates
 \cite[Theorems~10.7 and~11.2]{NF3}, \cite[Theorem~4.9]{LiuB2} and the
 arbitrary-length unmarked estimate \cite[(2.3)]{LiuB2}, by
 Lemma~\ref{lem:sigma-star-range}; the end range
 $r'>H(1-\delta_1)$ is case~(i$'$) of Lemma~\ref{lem:high-counts}. The
 supremum over $\mathfrak B_{\mathfrak d}$ inside the sum is
 \cite[Lemma~13.9, (13.15)]{NF3}, at cost $T_1^{J'}$; it is needed for
 Chebyshev's inequality, since $\sigma$ and $v$ vary with $y$.
\item[(D3-u)] The fixed inverse factors after canonical orientation
are in $\Theta\cup\psi_0\Theta$. Use \cite[Theorem~10.7]{NF3}
and Lemma~\ref{lem:unmarked-inverse} in the respective branches.
\end{itemize}
Heights: \cite[Lemmas 13.7 and 13.9]{NF3} detect a zero of height
$\le3iT_1$ through a twist of height $\le(3i+1)T_1$ and charge $T_1^{J'}$;
the costs $T_1^{J'}$ of \eqref{eq:height-cost} and of the supremum total
$T_1^{2J'}\le Z^{\eps/2}$, with $\tau_1\le\eps/(4J')$ chosen after $\eps<H\tau$,
so the padding $\tau$ is unaffected. Heights above $Z^{\eps_h}$ are absorbed
by \eqref{eq:height-reduction}, with $\eps_h$ chosen before $J'$. In Proposition~\ref{prop:high-parametric} the inequality $e\le\nu$ is
replaced by $e\le\nu+16e_b$, with $e_b$ chosen after $\upsilon,\upsilon',\tau$ and $\eps$.
Collision terms contribute bounded scalars and leave the live
paired coefficients unchanged; see Lemma~\ref{lem:theta-class-closure}.
The initial inverse rectangles at
$S>0$ in the paired unitary case are \cite[Theorem~4.1]{Hu} for the oriented
presentations \eqref{eq:oriented-unitary-family}.
\end{remark}

Let $\theta_0=2/25$ and
\[
 \mathcal Y_0=\{y=cB^6:\ c\ \text{sixth-power-free},\
   Nc\le Z^{\theta_0},\ Ny\le Z^{H}\}.
\]
Then
\[
 \#\mathcal Y_0\le\sum_{Nc\le Z^{\theta_0}}\#\{B:NB\le(Z^H/Nc)^{1/6}\}
 \ll Z^{H/6}\sum_{Nc\le Z^{\theta_0}}(Nc)^{-1/6}
 \ll Z^{H/6+5\theta_0/6+\eps}.
\]
Write $\chi_{cB^6}=\chi_c1_{(\cdot,B)=1}$. Then $M_r^{(\mathfrak r)}(cB^6)$
is the block at $c$ with excluded ideal $\mathfrak r\operatorname{rad}(B)$.
By Lemma~\ref{lem:reciprocal-restoration} it is a combination of
blocks at $c$ of lengths $Z^{r'}\le Z^{r}$ with absolute coefficient mass
$\ll(N\mathfrak r\,NB)^{\eps}\ll Z^{(\varrho_0+1)\eps}$. By \eqref{eq:strip-slope}, uniformly in $c$,
$|M_{r'}(c)|^2\ll Z^{(2\Btwo-1)r'+\eps}\le Z^{\kappa_1r'+\eps}$.
With $|Q(y)|^2\le Z^{s+O(\eta)}$,
\[
 \sum_{y\in\mathcal Y_0}|M_r^{(\mathfrak r)}(y)Q(y)|^2
 \ll Z^{H/6+5\theta_0/6+\kappa_1r+s+\eps}
 \le Z^{H/6+1/15+3r/4+s+\eps}.
\]
The same argument at a parameter exponent $M$, with
$\mathcal Y_0(M)=\{y=cB^6:\ Nc\le Z^{\theta_0},\ Ny\le Z^{M}\}$ and
polynomial length $Z^{P}$, gives
$\#\mathcal Y_0(M)\ll Z^{M/6+5\theta_0/6+\eps}$ and the total
$Z^{M/6+1/15+3P/4+s+\eps}=Z^{M+A_0+\eps}$, with $A_0$ as in
Subsection~\ref{subsec:stage}. On an ordinary side, a small core
$y\in\mathcal Y_0$ whose presented character $\lambda=\psi(N\cdot)^{-iv}$ has
$\delta_\lambda=0$ satisfies $|S_m(y)|^2\ll Z^{(2\Btwo-1)m+\eps}$ by
\eqref{eq:strip-plain} with $X=Z^m$, and the same bound follows; the cores
with $\delta_\lambda=1$ are the irregular cores of Subsection~\ref{subsec:stage},
removed by the ordinary inducing-character exclusion of $\Theta$, whose
signed mean is estimated in Subsection~\ref{subsec:reference}.

\begin{proposition}[The estimate with variable positive margins]\label{prop:high-parametric}
Assume $0\le a_1\le2/5$, $\lambda(R)\le z_R$,
$1/6\le k<1/2$, and set
\[
 w_b=\frac{R/2+z_R-a_0}{D},\qquad
 F_{\mathrm{high}}=\frac56-
       \left(\frac54-\frac{3k}{2}\right)w_b
       -\frac{k(1+R)}2-kz_R.
\]
Assume the hypotheses of Proposition~\ref{prop:detector} and the remaining strict stage
conditions listed in Subsection~\ref{subsec:stage}. Suppose $HF_{\mathrm{high}}>0$, the unperturbed endpoints $g(k)/H$ and $g(3/4)/H$ lie strictly
inside $[2/3,79/100]$, and
\[
 \frac r2-s-\frac32(5/6-k)\frac{u}{k^2D}>0,
 \qquad H+u-H/6-1/15-3r/4-s>0.
\]
Then $\upsilon,\upsilon',\tau$, and after them $e_b$, may be chosen positive so that
every class $\mathcal C(\nu,e)$ of the large-value case, the parameters with
$Ny<Z^{H/5}$, and the set $\mathcal Y_0$, have second moment at most
$Z^{H+u+\eps}$, uniformly over the finite character and test-function
families. No parameter has zero slope or inverse amplitude slope in
$(3/4,1]$.
\end{proposition}
\begin{proof}
The last assertion is \eqref{eq:D1} and the remark after
\eqref{eq:strip-slope}. By \eqref{eq:D1}, $k-16e_b\le\nu\le3/4$ and
$e\le\nu+16e_b$. By Lemmas~\ref{lem:zero-bins} and~\ref{lem:high-counts}
the second moment of $\mathcal C(\nu,e)\cap\{Ny\ge Z^{H/5}\}$ is
$\ll Z^{\max\{C_s,C_l\}+(\nu+14e_b)r+es+\eps}$.

First let $k\le\nu\le3/4$ and put $g=g(\nu)$. Then
\[
 \begin{aligned}
 D(g-r)&=H\{z_R-\lambda(R)\}+u(1/k-1/\nu)\ge0,\\
 s-(H-g)/2-Ha_0+a_1g&=g-r+u/\nu\ge0.
 \end{aligned}
\]
Since $H\sigma(w)\ge(H-g)/2+Ha_0-a_1g
-H\{(1/2+a_1)\upsilon+\upsilon'\}$,
\[
 [s-H\sigma(w)]_+
 \le g-r+u/\nu+H\{(1/2+a_1)\upsilon+\upsilon'\}.
\]
Consequently, using $e\le\nu+16e_b$ from \eqref{eq:D1}, $a_1\le2/5$ and
$g-r\le H$,
\[
 \begin{aligned}
 C_s+\nu r+es
 &\le H+\nu(r-g)+e(g-r+u/\nu)\\
 &\quad+H\{-\nu\upsilon+e[(1/2+a_1)\upsilon+\upsilon']\}\\
 &\le H+u-H\nu(\upsilon/10-\upsilon')+16e_b(2H+u/k)\\
 &<H+u-Hk\upsilon/20+16e_b(2H+u/k).
 \end{aligned}
\]
Moreover $w(\nu)=g/H+\upsilon>R$, so the short estimate uses an
earlier moment estimate with the original prime coefficients.

For the long branch define
\[
 \mathfrak G(\nu)=H+u-H/6
       -(5/6-\nu)3g(\nu)/2-\nu(r+s).
\]
Then
\[
 \mathfrak G(k)=HF_{\mathrm{high}},
\]
\begin{align*}
 \mathfrak G(\nu)-\mathfrak G(k)
 =(\nu-k)\left\{
  \frac{3g(\nu)}2-
  \frac32(5/6-k)\frac{u}{k\nu D}-(r+s)\right\}\ge0.
\end{align*}
The displayed derivative condition and $g(\nu)\ge r$ prove the last
inequality. The positive margin $HF_{\mathrm{high}}$ absorbs
$(5/6-\nu)H(3\upsilon/2+\tau)$ uniformly.
Choose $\upsilon,\tau>0$ so that
\[
 (5/6-k)H(3\upsilon/2+\tau)<HF_{\mathrm{high}}/2.
\]
Then, with $es\le\nu s+16e_bs$,
$C_l+\nu r+es\le H+u-HF_{\mathrm{high}}/2+16e_bH$.

Now let $k-16e_b\le\nu<k$, so $w=w(k)$. Since $Hw>r$ and $Ht(w)>r$, the
expressions $C_s+\nu r+es$ and $C_l+\nu r+es$ are nonincreasing in $\nu$ for
fixed $e$, and $e\le k+16e_b$. Hence they exceed the bounds at $\nu=k$ by at
most $16e_bHt(w)\le24e_bH$.

The pointwise surplus is $14e_br\le14e_bH$. Thus every class has exponent
at most
\[
 H+u-\min\{Hk\upsilon/20,\ HF_{\mathrm{high}}/2\}+e_b(70H+16u/k).
\]
Choose $e_b\le k/200$ after $\upsilon,\upsilon',\tau$ with
$e_b(70H+16u/k)<\min\{Hk\upsilon/40,HF_{\mathrm{high}}/4\}$.
The small-core contribution and, by \eqref{eq:small-norm}, the contribution
of $Ny<Z^{H/5}$ are at most $H+u-\gamma_0$, where
$\gamma_0=H+u-H/6-1/15-3r/4-s>0$.
Thus one may take
\[
 0<\gamma<\min\{u/2,Hk\upsilon/40,HF_{\mathrm{high}}/4,\gamma_0\}.
\]
The loss $\eps$ of \eqref{eq:tau1} is taken with $8\eps<\gamma/2$, in
addition to \eqref{eq:eps-small}. The finitely many amplitude subdivisions,
zero bins, test-function integrals and selection errors are estimated after
fixing $\gamma$.
\end{proof}

This proves that the fixed constants $3\cdot10^{-5}$, $10^{-6}$ and
$10^{-7}$ in the earlier estimates for large values are auxiliary choices.
They are not intrinsic positive lower bounds for the exponent for large values.
The limiting scalar argument varies all of them together; it does
not retain a fixed cutoff padding while sending the exponent margin to zero.

The contribution from small values is equally explicit. On a
prime-product amplitude cell of slope at most $k$, write
$|Q_i|^2=Z^{a_iz_i+o(1)}$ and order the complete factors by
$a_1\le\dots\le a_J$. Every initial block $D=\{1,\dots,j\}$, of width
$s_D=\sum_{i\le j}z_i$, then satisfies
\[
 \sum_{i\le j}a_iz_i\le\frac{s_D}{\sum_{i\le J}z_i}\sum_{i\le J}a_iz_i
 \le k\,s_D+o(1),\qquad |Q_D|^2\le Z^{ks_D+o(1)}
\]
\cite[Lemma~4.2]{LiuB2}. Discard the shortest initial block after whose removal
the previous moment estimate applies at the same excluded ideal $\mathfrak r$. By
Subsection~\ref{subsec:joint-ranges} that estimate holds for every
$\mathfrak r$ with $N\mathfrak r\le Z^{\varrho_0}$, with loss $Z^{\eps}$;
the block $M_r^{(\mathfrak r)}$ has $r=HR$, so only the prime length is
restricted, by $s'<H[(1-R)/2+z_R]$ after the endpoint decrement.
This condition holds at $s'=0$, so discarding stops at a nonempty
range in every case. The discarded width is at most
$s-H[(1-R)/2+z_R]+O(\eta)$, and the pointwise exponent is
\[
 k\{s-H[(1-R)/2+z_R]\}=u;
\]
an endpoint decrement $\Delta>0$ improves it to $u-k\Delta$.
Errors from selecting complete factors are at most the chosen mesh. Thus small-value and large-value
contributions have the same $H+u$ exponent bound; the strict decrements permit a
common mesh for the finite induction.

\subsection{The induction inequalities and sixth-power factors}
\label{subsec:stage}
In this subsection, we state the sufficient induction inequalities
and justify summation over sixth-power factors. Together with
Subsection~\ref{subsec:high}, these estimates prove the inverse
part of Theorem~\ref{thm:joint-fields}.

For reference the fourteen sufficient scalar conditions are displayed here.
Use $S=(1-r)/2+Y(r)$, $s=S-u$, $D=1/2-a_1$ and
$w_+=w(3/4)$. Every displayed margin is required to be positive.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
Condition&Margin\\\midrule
1&$HF_{\mathrm{high}}-\rho_{\mathrm{high}}$\\
2&$137/1000-S$\\
3&$7/50-S/H$\\
4&$9/10-r-S-4u$\\
5&$91/100-r-S-4u$\\
6&$5/6+21/250-r-S-3u-1/100$\\
7&$3H-2r-8s-1/5$\\
8&$r/2-s-1/5$\\
9&$r/2-s-\frac32(5/6-k)u/(k^2D)-1/10$\\
10&$H+u-H/6-1/15-3r/4-s-3/100$\\
11&$w(k)-2/3$\\
12&$79/100-w_+$\\
13&$5/6-\frac34w_+-\frac34\max\{0,(1-w_+)/2+\lambda(w_+)\}$\\
14&$79/100-r-(2+10^{-11})u$\\\bottomrule
\end{tabular}
\end{center}
Here $0<\rho_{\mathrm{high}}$ may be arbitrarily small, and the
cutoff, supporting-line and endpoint paddings are chosen after it.
The parameter restrictions are
\[
 45457/125000\le k<1/2,\quad 0\le a_1\le2/5,\quad
 \lambda(R)\le z_R,\quad u\le\frac1{20},
\]
together with the low-height margin
\begin{equation}\label{eq:A0-stage}
 \frac4{15}-3u-\frac r3-Y(r)>0\qquad(r\in\{R_{j+1},R_j\}),
\end{equation}
recorded in the one-stage calculation; it is affine in $r$ on a stage.
The fixed construction and the limiting sufficient construction keep
all numerical margins in conditions 2--14. Condition 13 denotes both polynomial
branches of its positive part. Each margin is affine in $r$, or
becomes affine after multiplication by the positive $H$; endpoint
verification therefore covers a whole stage.

The role of condition 13 is not merely numerical. It bounds the sixth-power
cofactors. Let $\mathcal I$ be the fixed cutoff interval from $w(k)$
to $w_+$, with the small cutoff paddings included. Since
$w+\sigma(w)$ is nondecreasing when $a_1\le1/2$, condition 13 gives
\[
 \nu w+e\sigma(w)<5/6\qquad
 (w\in\mathcal I,\ k\le\nu\le3/4,\ 0\le e\le\nu),
\]
and, the inequality being strict on a compact set, also for
$k-16e_b\le\nu$ and $e\le\nu+16e_b$ once $e_b$ is small.
Define the excess exponent for large values by
\[
 \begin{aligned}
 A_s&=\nu P+es-\nu Mw-e\min\{s,M\sigma(w)\},\\
 A_l&=-5M/6+(5/6-\nu)Mt(w)+\nu P+es,\\
 A_0&=-5M/6+1/15+3P/4+s,\\
 p(P,s,M)&=\max\left\{0,A_0,
 \sup_{\substack{k\le\nu\le3/4\\0\le e\le\nu}}
 \inf_{w\in\mathcal I}\max\{A_s,A_l\}\right\}.
 \end{aligned}
\]
Parameters with $Ny<Z^{M/5}$ need no term: by \eqref{eq:small-norm} at
exponent $M$ their excess is $M/5-M+3P/4+s\le A_0$, since $M\le2$.
The classes of \eqref{eq:D1} with $k-16e_b\le\nu<k$ or $\nu<e\le\nu+16e_b$,
and the pointwise surplus $14e_bP$, change these expressions by
$O(e_b(M+P+s))$; as in the proof of Proposition~\ref{prop:high-parametric},
this is absorbed by the endpoint decrements, $e_b$ being chosen after them.
For $0\le M_1\le M_2$,
\begin{equation}\label{eq:cofactor-price-slope}
 p(P,s,M_1)\le p(P,s,M_2)+\frac56(M_2-M_1).
\end{equation}
Indeed the short excess has $M$-slopes $-\nu w$ or
$-\nu w-e\sigma(w)\ge-\nu(w+\sigma(w))-16e_b$, both at least $-5/6$ for
$e_b$ small; the long excess has
slope $-5/6+(5/6-\nu)t(w)\ge-5/6$. The small-core slope is
exactly $-5/6$. Therefore each defining expression $A$ satisfies
\[
 A(M_1)\le A(M_2)+(5/6)(M_2-M_1).
\]
The same inequality holds after taking the indicated infimum,
supremum and maximum. Restricting the cutoff infimum to $\mathcal I$ is
legitimate: every class still has its chosen cutoff $w(\nu)$ there.

Write a nonzero original parameter as $cB^6$, with $c$ sixth-power-free,
and let $d_B=M-6\log_ZNB$. On a fixed $B$-class
Proposition~\ref{prop:detector}, Proposition~\ref{prop:high-parametric}
at parameter exponent $d_B$ and the previous moment bounds give
\[
 \mathcal E_B\ll Z^{d_B+p(P,s,d_B)+\eps}.
\]
By \eqref{eq:cofactor-price-slope},
\[
 d_B+p(P,s,d_B)
 \le M+p(P,s,M)-\log_ZNB.
\]
Consequently, for every $\delta>0$,
\begin{align*}
 \sum_B\mathcal E_B
 &\ll Z^{M+p(P,s,M)+\eps+\delta M}
                  \sum_B(NB)^{-1-6\delta}\\
 &\ll_{F,\delta}Z^{M+p(P,s,M)+\eps+\delta M}.
\end{align*}
Natural zeros at $B$ are restored before this summation; their divisor
mass is a subpower and is absorbed by choosing the subsidiary loss
smaller. Cores of norm at most $Z^{\theta_0}$ form the set
$\mathcal Y_0(M)$ of Subsection~\ref{subsec:high}; their contribution is
$\ll Z^{M+A_0+\eps}$ by the summed bound there. The finitely many irregular cores retain
the original ordinary exclusion of $\Theta$ and are estimated by the same
pointwise estimate for all parameters. For the other cores, their width is at
least $2/25$, so the common prime mesh rescales uniformly. Condition 14
and the strict cutoff/factor bounds retain the set of original prime
positions required in (D2). This proves the bound for large values
on all original parameters, rather than only sixth-power-free parameters.

\subsection{The reference ordinary moment estimate}
\label{subsec:reference}
In this subsection, we prove the reference ordinary moment estimate
used in Subsection~\ref{subsec:ordinary}. The unmarked Euler factors
converge absolutely with exponent $51/49>1$; the marked factors are
retained in their original normalized sums.

The earlier ordinary theorem supplies, with strict margin, the face
\[
 P+\frac{49}{20}S\le\frac{99}{100},\qquad S\le\frac7{50}.
\]
It is a restriction of the coefficient-two face
\cite[Theorem~4.9, (4.77)]{LiuB2}, $P+2S\le1$, since
$P+2S\le P+\frac{49}{20}S\le\frac{99}{100}$. The new reference parameters are
\[
 l_{\rm ref}=7/50,\qquad \alpha=3/5,\qquad P_{\rm ref}=2/3.
\]
Ordinary second moments retain the exclusion $\operatorname{ind}\notin\Theta$ of
\cite[Definition~4.1, (4.2)]{LiuB2} for the fixed exceptional
inducing-character group $\Theta$. Its exact signed mean is combined
with the diagonal before positivity and is estimated separately by the
exceptional gap below. For a root with $P\ge P_{\rm ref}$, $S<137/1000$ and an ordinary
factor of width $x\le l_{\rm ref}$, reflect its partner. The resulting
rectangle has widths $x$ and $1-P+x+o(1)$, and
\begin{equation}\label{eq:reference-face-gate}
 x+(1-P+x)+\frac{49}{20}S
 \le\frac13+\frac7{25}+\frac{49}{20}\frac{137}{1000}
 <\frac{99}{100}-\frac1{25}.
\end{equation}
The term estimated directly or after half-length reflection also has the strict condition
\[
 \frac7{50}+\frac12+\frac{49}{20}\frac{137}{1000}
 =0.97565<\frac{99}{100}.
\]
Its marked width has margin $7/50-137/1000=3/1000$.
Reflection is the reflection identity \cite[(4.4)]{LiuB2} (\cite[Lemma~12.6]{NF3}) for the
full character, with the redundant-radical expansion \cite[(4.3)]{LiuB2}; no natural zero is replaced by a new restriction.

The dual weight depends on the height. Let $\lambda$ be the full
character of the reflected factor, with conductor $q_\lambda$ and
archimedean ratio $G_\lambda(w)=\gamma_\lambda(1/2-w)/\gamma_\lambda(1/2+w)$
in the functional equation
$L_F(1/2+w,\lambda)=\varkappa_\lambda q_\lambda^{-w}G_\lambda(w)L_F(1/2-w,\overline\lambda)$, $|\varkappa_\lambda|=1$.
For a test function $W$, height $v$ and length $X$, Mellin inversion
gives
\[
 \sum_n\frac{\lambda(n)}{Nn^{1/2+iv}}W\Bigl(\frac{Nn}{X}\Bigr)
 =\frac1{2\pi i}\int_{(1)}\widehat W(w)X^{w}L_F(1/2+w+iv,\lambda)\,dw .
\]
Shift to $\Rea w=-1$; the polar term is absent for the nonprincipal
characters of the starred sums. The functional equation and absolute
convergence on $\Rea w=-1$ give
\[
 S^{\rm refl}(y;v)=\varkappa_\lambda q_\lambda^{-iv}
 \sum_m\frac{\overline\lambda(m)}{Nm^{1/2-iv}}
 W^\vee_v\Bigl(\frac{X\,Nm}{q_\lambda}\Bigr),\qquad
 W^\vee_v(\xi)=\frac1{2\pi i}\int_{(-1)}\widehat W(w)G_\lambda(w+iv)\xi^{w}\,dw .
\]
By Stirling's formula, $|G_\lambda(\sigma+i\tau)|\asymp(1+|\tau|)^{-n_F\sigma}$
for $|\sigma|\le A$, so moving the line to $\Rea w=-A$ or
$\Rea w=1/2-\eps$ gives
\[
 W^\vee_v(\xi)\ll_A\Bigl(\frac{\xi}{(1+|v|)^{n_F}}\Bigr)^{-A}(1+|v|)^{A_0},
 \qquad W^\vee_v(\xi)\ll\xi^{1/2-\eps}(1+|v|)^{A_0}.
\]
Insert a smooth dyadic partition $1=\sum_{\ell\in\mathbb Z}V(\xi/2^{\ell})$,
$V\in C_c^\infty([1/2,2])$, in the dual variable. The terms with
$2^{\ell}>(1+|v|)^{n_F}Z^{\eps}$ are $O(Z^{-A})$, and those with
$2^{\ell}<X/(2q_\lambda)$ are empty since $Nm\ge1$; on $|v|\le Z^{O(1)}$
there remain $O(\log Z)$ dual lengths $Y_\ell=2^{\ell}q_\lambda/X$. For each of them Mellin inversion in
$\xi$ gives
\[
 W^\vee_v(\xi)V(\xi/2^\ell)=\frac1{2\pi}\int_{\RR}\varpi_{v,\ell}(\tau)
 \Bigl(\frac{\xi}{2^{\ell}}\Bigr)^{i\tau}V\Bigl(\frac{\xi}{2^{\ell}}\Bigr)d\tau,
 \qquad \int_{\RR}|\varpi_{v,\ell}(\tau)|(1+|\tau|)^{J}\,d\tau\ll_J(1+|v|)^{A_\varpi},
\]
by integration by parts in $\xi$ and the bounds for the derivatives of
$W^\vee_v$. Put $\varpi_v=\sum_\ell\varpi_{v,\ell}$, with the index $\ell$
carried by the measure. Then
\[
 S^{\rm refl}(y;v)=\int_{\RR}\varpi_v(\tau)\,
       S^{\vee}_{W_\tau}(y;v+\tau)\,d\tau,\qquad
 W_\tau(x)=x^{i\tau}V(x),
\]
up to $O(Z^{-A})$; the unimodular factors $(XNm/(q_\lambda2^\ell))^{i\tau}$
and $q_\lambda^{-iv}$ are absorbed into $\varpi_{v,\ell}$ and into the
height $v+\tau$ of the dual sum, where $S^\vee$ is the dual sum of length $Y_\ell$,
with the same redundant-prime expansion, and
\[
 \int_{\RR}|\varpi_v(\tau)|(1+|\tau|)^{J}\,d\tau\ll_J(1+|v|)^{A_\varpi}\log Z,
 \qquad \mathfrak S_J(W_\tau)\ll_J(1+|\tau|)^{J}.
\]
The dual lengths exceed the reflected length by at most
$(1+|v|)^{n_F}Z^{\eps}$. On heights $|v|\le Z^{\eps_2}$, with $\eps_2>0$
fixed after the strict margins and before the height order (heights
$|v|>Z^{\eps_2}$ are absorbed by the trivial bound as in
\eqref{eq:height-reduction}), this
increases the length exponent by $O(\eps_2+\eps)$, which the margin
$1/25$ in \eqref{eq:reference-face-gate} absorbs.
By Cauchy's inequality with the weight $|\varpi_v|$,
\[
 |S^{\rm refl}(y;v)|^2\le\Bigl(\int_{\RR}|\varpi_v|\Bigr)
 \int_{\RR}|\varpi_v(\tau)|\,|S^{\vee}_{W_\tau}(y;v+\tau)|^2\,d\tau .
\]

\begin{proposition}[Reference-moment bound]\label{prop:reference-face}
The reflected reference second moment is $\ll Z^{1+\eps}$, with a common
finite Sobolev bound and polynomial height order, for every fixed
$F\supset\mu_{12}$. The prime mesh is chosen before the factor data;
constants may depend on the fixed coefficient characters and test function
supports. The estimate remains valid after the forward cubic kernel
and the original collision assignments.
\end{proposition}
\begin{proof}
The forward cubic kernel is the local kernel of the reflected ordinary family,
formed from the expansion and reflection \cite[(4.3)--(4.4)]{LiuB2}
(\cite[Lemma~12.6]{NF3}) and the local Gauss formulas
\cite[Lemmas~12.9--12.10]{NF3}. Of it we use only the degree restrictions in the
table after \eqref{eq:reference-prime-exponent} and the absolute local bounds proved
below. If an extracted ordinary divisor has
width $t_2$ and fixed marked factors have width $f$, its reflected factor grows
by $t_2$. Erase complete remaining marked factors of width $e$ until
$\frac{49}{20}(f+e)\ge t_2$, or until all remaining marked factors are exhausted.
In the exhausted case use the arbitrary-length unmarked
ordinary estimate \cite[(2.3)]{LiuB2}; its erasure loss is smaller than the same weighted
upper bound below. Otherwise
the reflected face still satisfies \eqref{eq:reference-face-gate}.
Removing these factors contributes at most $Z^{\kappa e}$ to the second moment,
where $\kappa=3/4$.
Use the weighted Hilbert norm
\[
 r_0=\frac{\kappa}{2(49/20)}=\frac{15}{98},\qquad
 \kappa e\le2r_0\{t_2-(49/20)f\}_++O(\eta).
\]
At Hilbert-norm level this gives the two-term bound
\[
 Z^{\kappa e/2}\le Z^{O(\eta)}
       \{1+Z^{r_0(t_2-(49/20)f)}\}.
\]
The positive part cannot be replaced by its signed argument when
$(49/20)f\ge t_2$. The first term is the unweighted kernel and
the second is the weighted kernel. Both ordinary-only products are
summable, since
\[
 3/2>1,\qquad3(1/2-r_0)=51/49>1.
\]
For every fixed polynomial coefficient-growth order $A$ and all
sufficiently large $Np$,
\[
 \sum_{k\ge3}(k+1)^A(Np)^{-k(1/2-r_0)}
 \ll_A(Np)^{-51/49},\qquad
 \prod_p\{1+O_A((Np)^{-51/49})\}<\infty.
\]
The finite omitted primes are absorbed into $S$.
For completeness, if an exterior prime has ordinary kernel degree
$k$ and $m$ marked positions, the exponent after summing its original
prime set is
\begin{equation}\label{eq:reference-prime-exponent}
 E(k,m)=1-\frac{k+m}{2}+r_0\{k-(49/20)m\}.
\end{equation}
The compensated cubic kernel has only the following possibilities:
\[
 \begin{array}{c|c|c}
 \text{term}&\text{degree restriction}&\text{upper bound for }E(k,m)\\\hline
 \text{ordinary only}&m=0,\ k\ge3&-2/49\\
 \text{one original mark}&m=1,\ k\ge1&-87/392\\
 \text{collision}&m\ge2,\ k\ge0&-3/4
 \end{array}
\]
These follow by substituting $r_0=15/98$; the coefficient of $k$
is $-17/49<0$. The unweighted term has
\[
 E_0(k,m)=1-(k+m)/2\le
 \begin{cases}-1/2,&m=0,\ k\ge3,\\0,&m=1,\ k\ge1,\\0,&m\ge2.\end{cases}
\]
Thus both terms have nonpositive marked exponents, while the weighted
term has the displayed strict margins. Their ordinary-only Euler
products converge absolutely. Marked primes retain their original
factor measures; they are not counted as a fresh unrestricted Euler
product. There is no field-degree multiple in these norm exponents.

Apply the face $P+(49/20)S\le99/100$ of Subsection~\ref{subsec:reference}, a restriction
of \cite[Theorem~4.9, (4.77)]{LiuB2}, to the dual sums
$S^\vee_{W_\tau}(\cdot;v+\tau)$ of the reflected, shortened and erased
rectangle, for each $\tau$ and uniformly in $\tau$ through the seminorms
$\mathfrak S_J(W_\tau)\ll(1+|\tau|)^{J}$, and integrate against
$|\varpi_v(\tau)|$. With the moment bound for $\varpi_v$ at order $J+J'$
and $(1+|v|+|\tau|)^{J'}\le(1+|v|)^{J'}(1+|\tau|)^{J'}$, the resulting factor is
\[
 \Bigl(\int_{\RR}|\varpi_v|\Bigr)
 \int_{\RR}|\varpi_v(\tau)|(1+|\tau|)^{J}(1+|v|+|\tau|)^{J'}\,d\tau
 \ll(1+|v|)^{2A_\varpi+J'}(\log Z)^2,
\]
a polynomial height factor of the abbreviated convention. Use one common conductor and kernel Sobolev measure on the
whole product. The absolute local kernel bounds just proved allow
Tonelli's theorem on that positive measure and its divisor sums.
Choose the original prime mesh below the face and mark margins in
\eqref{eq:reference-face-gate}; this choice is independent of the
later prime lists. The finitely many collision patterns, finite ray-class
character expansions and common test derivatives change constants and height
orders only. The forward kernel tail has arbitrary decay and is
chosen after those finite orders. This proves the stated second moment bound.
\end{proof}

\subsection{The ordinary moment induction}
\label{subsec:ordinary}

The first correlation gives a side at cap $M_C=1+t-6u'+O(\eta)$.
Dividing the frequency at the second correlation can lower the
cap of an individual label. Proposition~\ref{prop:anc-packing}
groups the labels at each Kummer parameter and reduces the signed
correlation to one regular estimate on the packed ball. We verify
that estimate here using only the native estimates and earlier stages.

\begin{proposition}[The packed ordinary stage]\label{prop:ordinary-assembly}
Let $H=r/R=1-6u$, $u\le1/100$, and impose the strict inequalities
of Subsection~\ref{subsec:stage}. In the finite-order or oriented
paired family, assume the earlier joint rectangles and the
native estimates. Then the ordinary moment at
\[
 P<r,\qquad S_*<S=\frac{1-r}2+Hz_R+(1/k-2)u
\]
holds with the prescribed fixed endpoint decrements and test
uniformity.
\end{proposition}

\begin{proof}
Choose the endpoint decrement $0<\beta<u/(2k)$, decreasing it
as needed to accommodate any fixed strict target. Thus
$P\le r-\beta$ and $S_*\le S-\beta$. The initial moments cover
the strictly native region. Fix the smaller errors after the
endpoint decrement. Let $\ell=101/1000$.

First prove the short positive estimate on the unrestricted
family. Put $A=P+S_*$. The original stage conditions give
\[
 A+4u<9/10,\qquad S/H<7/50,\qquad H\ge47/50.
\]
Lemma~\ref{lem:anc-short-reference} applies at the root and every
packed cap $M\ge H-O(\eta)$ because
\[
 4(\ell+S)<4\ell+\tfrac{14}{25}H,\qquad
 \tfrac{11}{25}H-4\ell\ge\tfrac6{625}.
\]

Use the forward cube-free kernel of
Lemma~\ref{lem:anc-cubefree} to obtain the short estimate on
cube-free columns. Next apply the reverse kernel to express the
unrestricted target as a bounded-mass combination of shortened
cube-free roots. At the outset enlarge the fixed set of excluded
places to contain the finitely many small primes needed for
the local inverse expansions. Their fixed factors, including
natural zero extensions, are restored in the finite packets.
The kernels remove common prefixes, with their central scaling,
and consume some of the marks. Root total ordinary width and
prime width can only decrease. For each shortened root whose
ordinary coordinates both exceed $\ell$, choose a fresh
reference with coordinates $(\ell,P'-\ell)$, where $P'$ is
that root's ordinary width. Retain the same two tests and
surviving prime subproduct. The two scale products agree.
Each norm twist is normalized in its own coordinate as in
Lemma~\ref{lem:anc-centered}. If either coordinate is already at most
$\ell$, apply the short estimate directly. This order preserves
the lower cap $\ell$ for the fixed-inducing estimate on both
long comparison arms.

Lemma~\ref{lem:anc-centered} gives the fixed-inducing saving $2/3$
with independent normalized heights. The reference and volume
inequalities required for packing hold with uniform reserves:
\[
 A+3u<\frac56+\frac23\ell,\qquad
 A+4u<1,\qquad 6u<1 .
\]
Indeed $\frac56+\frac23\ell=\frac9{10}+\frac1{1500}$.
In particular the fixed-inducing face
$A+3u<5/6+\ell$ in Proposition~\ref{prop:anc-packing} holds.
Its cube-free comparison and restoration use the original
complete-factor positions. The extraction kernels shorten the
ordinary factors in each arm separately and keep the same
characters, heights and zero masks.

We now check the positive terminal at its packed radius. On each
shortened signed root reframe $A$ at its actual product scale, which is
common to its two equal-product arms. After first common factors of
widths $c,d$, let $q$ be
the first common residue and complementary divisor width,
with $q\le\min(c,d)$, and let
\[
 k_1=2A-c-d+q-1-t,\qquad t\ge-O(\eta),
\]
be the first frequency exponent. On the left use the actual
selected width $u'=u+O(\eta)$ if the selection fills. As in
Proposition~\ref{prop:anc-packing}, the fourth-power shift gives
\[
 a=A-c-u'+O(\eta),\quad k_C=k_1+4u'+O(\eta),\quad q_C=q+c-d.
\]
Here $Z^a$ is the actual residual annular scale. Use $Z^{k_C-a}$
and the actual radius of this frame throughout the side estimate.
The first Cauchy inequality is in the first squarefree seed and
the nonzero frequency jointly. At a fixed raised frequency
$\Delta^4h$ only divisor-many selected tuples $\Delta$ can occur,
since $\Delta$ divides its exterior ideal. The two second common
ideals are equal after cube-free reduction; denote their
common value by $G$. If $j=A_2 z$ is the divided second frequency on its
local support, the parameter in the surviving character is
$y=V_C A_2 z$, where $\log_Z\N V_C=q_C$. The packed ball has
exponent cap
\begin{equation}
 M=2a-k_C+q_C+O(\eta)=1+t-6u'+O(\eta).
 \label{eq:packed-ordinary-height}
\end{equation}
Take the same smooth positive ball majorant for all its
labels. Every actual divided frequency maps to a point in
this ball. The lower bound on the cap is $H-O(\eta)$.
For a nonzero first frequency, $k_1\ge-O(\eta)$ and
$q\le\min(c,d)$ give $t\le2A-1+O(\eta)$, hence
$M\le2(r+S)+O(\eta)<2$. The right side has the identical
bound with $q_D=q+d-c$. An induction root has one moving
Kummer parameter and zero extra displayed radical width.
The substitution absorbs $V_C A_2$ into that parameter, so
the earlier-stage calls have the same form. An extra pure
coprimality mask only requires exact M\"obius shortening.

This enlargement is paid by summing the labels at a fixed
$y$. The label weight is $\rho(G)/\N D_2$, with
$\rho(G)=2^{\omega(G)}$, with $D_2$ the artificial coprimality
divisor of the two residual columns. Each residual column
retains its coprimality with $G$, so $(D_2,G)=1$ and their
normalization can charge $\N G\,\N D_2$. Both $G$ and $A_2$
divide the exterior ideal of $y$. The fiber estimate
in Proposition~\ref{prop:anc-packing} is
\[
 \sum_{\mathrm{labels\ at}\ y}\frac{\rho(G)}{\N D_2}
 \ll_F \tau_F((y))^3
          \sum_{\N D_2\ll Z^C}\frac1{\N D_2}
 \ll_{\eps,F} Z^\eps .
\]
This uses the reciprocal weight also when $D_2\nmid y$.
Before grouping by $y$, open the label-dependent coprimality
masks by the central M\"obius identities of Proposition~\ref{prop:anc-packing}.
Their fixed prefixes shorten the ordinary scales, with subpower
divisor mass. A forced mark contributes its scalar and drops
out of the live list. Natural zeros in the remaining character
are retained. After the common Sobolev separation, the positive
terminal therefore has coefficient
$Z^{k_C-a}$ and one ordinary second moment at scale $Z^M$.
Each surviving pair has total ordinary width
$P'\le r-\beta+O(\eta)$ and live prime width
$s'\le S-u-\beta+O(\eta)$. These bounds hold also for the
reference arm, whose initial total ordinary width equals $P$.
In fact the reference arm keeps one coordinate at most $\ell$;
Lemma~\ref{lem:anc-short-reference} pays $Z^{M+\eps}$ for that arm
throughout. The following price estimates are needed only for
the original arm.

Write $q_R=(1-R)/2+z_R$ and $s=S-u$. If the squared response
of the live prime product on a row has slope at most $k$,
sort the live slots by their individual squared slopes and
remove the smallest initial subproduct that leaves the remaining
width strictly below the preceding ordinary quota $Mq_R$. Its weighted
average slope is at most $k$ up to a bin loss, and its width
is at most $[s'-Mq_R+\delta_{\rm w}]_++O(\eta)$, where
$\delta_{\rm w}>0$ includes the strict width buffer. If all
slots are removed, the earlier unmarked ordinary moment
applies. Since $MR=r+R(M-H)$, the preceding ordinary
length cap admits $P'$, even for $M=H-O(\eta)$. Also
\[
       s-Hq_R=u/k,\qquad
       s'-Mq_R\le u/k-\beta+O(\eta).
\]
Choose the mesh, bin errors and $\delta_{\rm w}$ below the
fixed endpoint margin. The earlier ordinary bound on the whole
packed ball then gives $O(Z^{M+u-k\beta/2+\eps})$.

For the high-response part use the buffered detector in
Lemmas~\ref{lem:zero-bins}, \ref{lem:D2},
\ref{lem:sigma-star-range}--\ref{lem:high-counts} and
Proposition~\ref{prop:high-parametric},
in the physical family above. On a regular zero bin of
slope $\nu=2a_{\rm bin}-1$, the squared product of two ordinary
blocks with total width $P'$ is bounded by
$Z^{\nu P'+O(e_b)+\eps}$. Indeed the same buffered
logarithm estimate as for the inverse block bounds $L$,
and Mellin inversion for each centered ordinary block gives
the factor $Z^{(a_{\rm bin}-1/2)n_i+O(e_b)+\eps}$. The pure mask
factors have subpower mass. Thus the short, long and
small-core excess prices are those of the inverse stage
with the same $P'$ and $s'$:
\[
 \begin{split}
 A_s&=\nu P'+es'-\nu Mw-e\min\{s',M\sigma(w)\},\\
 A_l&=\nu P'+es'-5M/6+(5/6-\nu)Mt(w),\\
 A_0&=3P'/4+s'+1/15-5M/6 .
 \end{split}
\]
The strict stage inequalities pay these prices at $M=H$,
with the allowed cutoffs $w=w(\nu)$ and small bin losses.
At the packed cap $M$, run the same detector in scale $Z^M$
with the cutoffs $w,t(w)$ fixed in relative units. Both arms'
height windows are included in its buffered zero classes, and the
test order in \eqref{eq:tau1} is chosen for the largest packed cap. The
earlier inverse rectangles and the earlier balanced ordinary
rectangles give the short counts, including the enhanced widths
above the coefficient-two face. The unmarked amplified long
count uses the same detector.
The possible radial slopes, with $P',s',\nu,e,w$ fixed, are
\[
 -\nu w,\quad -\nu w-e\sigma(w),\quad
 -5/6+(5/6-\nu)t(w),\quad -5/6.
\]
They belong to $[-5/6,0]$. The short lower bound is condition~13
with the allocated bin errors. For the long slope use
$5/18<k-16e_b\le\nu<3/4$ and $1<t(w)<3/2$.
Maxima, minima over the admissible cutoff interval, and suprema
over the buffered response bins preserve both slope inequalities.
The strict bound at $H$ thus holds for $M\ge H$ and, by its
buffer, at $H-O(\eta)$. If $y=cB^6$, the bound
on the sixth-power-free core at $M-6\log_Z\N B$ restores
with the harmonic weight
\[
 Z^{M+p(M)-\log_Z\N B}
\]
before the cofactor sum. Here $p$ is the supremal excess
from these prices, with the permitted cutoff on each bin.
At fixed $B$, carry the extra radical of $B$ in the live
prime and ordinary slots and in the short counts. The long
count restores the same mask by the reciprocal identity.
Use $A_0$ on tiny regular cores and keep the finite inducing
exceptions in the signed fixed-inducing term.
It follows that the high-response part is
$O(Z^{M+u-\gamma+\eps})$ for some fixed $\gamma>0$.

For the inverse witness and its transforms, the fixed
angular factors are $1$ and the chosen $\psi$, up to
finite twists. The choice of $\psi$ or its conjugate gives
Hu's orientation; later whole conjugation transports the
theta coefficient as well. The transformations preserve
the fixed factor and only multiply it by finite characters,
so the buffered maximum is taken over this same paired
class. This is the restriction of
Subsection~\ref{subsec:angular}.
The short count and refinements of the original positions use
Lemmas~\ref{lem:anc-prime-refinement}--\ref{lem:anc-refined-short}.
For overlapping original slots these results expand each
position into a disjoint refinement plus a subpower error.
Fix the refinement depth for the finite induction. A later
amplification can take distinct descendants of an existing
slot. The complete parents supply the pointwise upper bounds;
amplitude selection uses the actual refined descriptors.
The same earlier moment estimates apply to any fixed
finite disjoint refinement of these parents.
In particular no inverse estimate for a resonant
presentation outside the paired class is used.

Combining the two response ranges with the packed
coefficient gives the filled side allowance
\[
 Z^{\,k_C-a+M+u'-\rho+O(\eta+\eps)}
       =Z^{A-c+q_C-\rho+O(\eta+\eps)}
\]
for some $\rho>0$. If there are too few live slots to
fill the selection, exhaust them, with the actual
selection width $u'\le u+O(\eta)$. The residual leaf
is unmarked and the same calculation uses $Z^M$ in
place of $Z^{M+u'-\rho}$. It gives the required allowance
also at $u'=0$. The fixed-inducing terms use the centered difference
and the same weight bound in Proposition~\ref{prop:anc-packing}.
At the first origin a trivial quotient character forces
equality of the two cube-free columns. The central diagonal
mass is subpower. At the second origin the correlation is
diagonal with value at most $\N I$ on column $I$; its total
contribution on the side is $O(Z^{k_C+\eps})$. Its excess
over the first-side allowance is
\[
 k_C-(A-c+q_C)= A-c-1-t+4u'+O(\eta)<0.
\]
The direct first-origin bound is $O(Z^{1+\eps})$. Thus each signed
side meets its full allowance. The one common first
family count and the two Cauchy factors combine to give
$O(Z^{1+\eps})$ for the original root.
\end{proof}

\emph{The one-stage chain.} We also use the chain with $n=1$,
\begin{equation}\label{eq:one-stage}
 R_0=\frac{191}{250},\quad R_1=\frac{37}{50},\quad z_0=0,\quad
 \lambda=a_0=a_1=0,\quad D=\frac12,\quad k=\frac{460859}{10^6}.
\end{equation}
Here $w_b=R_0$, $k_*(R_0,0)=\frac{5R_0/4-5/6}{R_0-1/2}=\frac{365}{792}$,
$k-k_*(R_0,0)=\frac{41}{99000000}$, $u(R_1)=\frac1{191}$, $H(R_1)=\frac{185}{191}$, and
\[
 Y(r)=c\Bigl(1-\frac r{R_0}\Bigr),\qquad c=\frac{1/k-2}6=\frac{13047}{460859}\qquad
 (R_1\le r\le R_0).
\]
Only the stage $j=0$ occurs, so $\theta_0=0$ is the only stage parameter, there is no
incoming line and \eqref{eq:minorant} is vacuous on the displayed interval. The step satisfies $u\le1/191<1/100$
there. In Theorem~\ref{thm:joint-fields}, the same initial moment and
zero incoming line apply to any lower endpoint $r<R_0$ at which
the strict stage inequalities and $u\le1/100$ hold.

\begin{theorem}[The joint moment induction]
\label{thm:joint-fields}
Let
$F\supset\mu_{12}$ be fixed. Let $2/3<r<R\le7/9$. Given joint moment bounds at $(R,z_R)$,
take a supporting line of a descending chain of Proposition~\ref{prop:scalar-attainment}
satisfying \eqref{eq:minorant}, with the joint estimates of its earlier stages,
or the line $\lambda=0$ with $(R,z_R)=(R_0,0)$ and $k$ in
\eqref{eq:one-stage}. In both cases impose the strict stage conditions
and $u\le1/100$ at the chosen endpoint $r$. For the finite-order or
oriented paired family of \eqref{eq:detector-paired-class}, assume (H4)
with the original coefficients of \eqref{eq:theta-class}, including
after the finite transformations. The propagation \eqref{eq:propagation}
produces both
moment estimates at every rectangle
\[
 P<r-\beta,\qquad
 S<\frac{1-r}{2}+Y(r)-\Delta-\beta,
 \qquad \beta,\Delta>0.
\]
Both the initial and earlier moment inputs and the resulting moments
are taken uniformly for the fixed disjoint refinements of
Lemmas~\ref{lem:anc-prime-refinement}--\ref{lem:anc-refined-short}.
The tree is fixed with enough generations for the finite induction.
The large-value, cutoff and supporting-line margins may be chosen
arbitrarily small positive numbers, in their required order. The
additional upper bound on $u$ holds in the one-stage construction and in
Proposition~\ref{prop:scalar-attainment} by taking the finite step size small.
\end{theorem}
\begin{proof}
For the inverse half, use the first canonical reduction of
Subsection~\ref{subsec:selection} (\cite[proofs of Theorems~10.7 and~11.2]{NF3}),
Proposition~\ref{prop:selection-transfer},
Proposition~\ref{prop:selected-poisson} and
Lemma~\ref{lem:reciprocal-restoration}. The exact exponent identity is
\eqref{eq:full-child-budget}. Consider a block with remaining marks
$I_1$ and remaining width $z=\sum_{i\in I_1}z_i$.

If $z\ge u$, select width $u'=u+O(\eta)$ by
Proposition~\ref{prop:selection-transfer}. Then the small-value estimate
reduces to the previous moment estimate, and the large-value estimate is
Proposition~\ref{prop:high-parametric}.

If $0\le z<u$, apply Proposition~\ref{prop:selection-transfer} with $u$
replaced by $z$ and select all remaining factors: $u'=z$, $z'=0$. With
$M_0=2F_0-1+O(\eta)$,
\[
 N'=N-z,\qquad K'(z)=M_0+4z,\qquad
 H_0(z)=2(N'+V)-K'(z)=1-6z+O(\eta),
\]
\[
 (K'(z)-N'-V)+H_c(z)=F_0-z+\kappa_{\rm P},\qquad
 H_c(z)=H_0(z)+\kappa_{\rm P}.
\]
These are affine in $z$ with slopes $4,-6,-1$; only their monotonicity in
$z\in[0,u)$ is used.
The remaining polynomial is unmarked, of free length
$N'=N-z\le r-\beta+O(\eta)$, at parameter exponent
$H_c(z)\ge H_c(u)\ge H+\kappa_{\rm P}-O(\eta)$. Hence
\[
 \frac{N'}{H_c(z)}\le\frac{r-\beta+O(\eta)}{H}=R-\frac{\beta}{H}+O(\eta)<R,
\]
the earlier moment estimate applies with no prime factor and no excess,
$\mathcal B\ll Z^{H_c(z)+\eps_1}$, and the off-diagonal term is
$\ll Z^{F_0-z+\kappa_{\rm P}+2\eps_1}\le Z^{F_0+\kappa_{\rm P}+2\eps_1}$.
The diagonal requires $K'(z)\le F_0$, i.e.\ $F_0+4z+O(\eta)<1$; by
$F_0\le r+S$ and condition~4 of Subsection~\ref{subsec:stage},
\[
 1-F_0-4z\ge1-r-S-4u-O(\eta)>\frac1{10}-O(\eta)>0.
\]
Thus the margins used for $z<u$ are $\beta/H$, independent of $z$, and
$1/10$; the $z$-dependent terms enter only through the displayed
inequalities.

Proposition~\ref{prop:detector} applies: (H1) holds by the height
reduction \eqref{eq:height-reduction} with $\eps_h=\eps/(8n_F)$ chosen before
$J'$; (H2) is the order of choices \eqref{eq:tau1}; (H3) is the
hypothesis on the supporting line, with the loss $\eps$ taken so small that
\eqref{eq:eps-small} holds, in particular $\delta_1=\eps/H<\min\{2c_\lambda,
\upsilon',1-R_0\}$ (for the chains of Proposition~\ref{prop:scalar-attainment},
$c_\lambda=2q^3$; at $j=0$, in particular for the one-stage chain \eqref{eq:one-stage},
$c_\lambda$ is omitted, as in Lemma~\ref{lem:sigma-star-range}). The
pairing input is (H4) in the statement.
Since $\eps$ is arbitrary, these restrictions cost nothing.
Since $g(k)/H=w_b\ge R>2/3$ and the unperturbed upper cutoff
is no larger than the perturbed one, the cutoff hypotheses of
Proposition~\ref{prop:high-parametric} follow from the stage conditions.
Choose $\kappa_{\rm P}$ and $\eta$ as in
\eqref{eq:full-child-budget}; the endpoint decrements absorb the
remaining errors.

Apply Proposition~\ref{prop:ordinary-assembly} for the ordinary half.
For both halves the short witness moments use only the initial bounds
and stages $i<j$, since the detected short cutoffs exceed $R_j$.
In particular, an amplified prime position uses disjoint descendants
by Lemma~\ref{lem:anc-refined-short}; the moment invoked is the same
earlier estimate on those refined lists. The native estimates on
such lists are the inputs of Lemma~\ref{lem:anc-refined-native} and
\cite[Theorem~4.1]{Hu}.
For the small amplitudes the earlier moment is applied at the
respective packed cap. At a stage with $R=R_j$ its length allowance
is $MR_j$, which exceeds the shortened ordinary width at
$M\ge H-O(\eta)$ after the endpoint decrement. There is no current
stage ordinary moment in either application.

At stage zero the initial range at $(R_0,0)$ follows from
\[
 P<R_0,\qquad S<\frac{1-R_0}2
 \quad\Longrightarrow\quad P+2S<1,\quad 2P+8S<3
 \qquad(R_0>2/3).
\]
For finite-order factors the inputs are (I1)--(I4); in the paired
unitary family they are the oriented inverse estimates of \cite{Hu}
and the coefficient-two and unmarked ordinary estimates of
\cite{Gao}, with the disjoint refinements of Lemma~\ref{lem:anc-refined-native}.
Rescaling a fixed earlier rectangle to the parameter exponent $M$
divides both of its input lengths by $M$.

Fix the strict numerical target rectangles and desired loss first. Choose the finite recursion, endpoint margins, amplitude bins and a
common prime mesh using only their numerical length margins. The field is fixed first; the
mesh precedes the varying target characters and actual prime factors. These arithmetic data then determine the common measures for norm test functions
and finite height and tail orders, in the order \eqref{eq:tau1}: the
height exponent $\eps_h$ precedes the height order $J'$, and heights above
$Z^{\eps_h}$ are absorbed by \eqref{eq:height-reduction}. All separated
modes here are ideal-norm modes.

For $\omega_0=\omega=1$ the infinity type of every presentation is trivial,
and neither the fixed-type reflection of \cite{Hu} nor
Lemma~\ref{lem:angular-hankel} is used; for unitary presentations of
infinite order their initial bounds retain the fixed infinity type, as in
those results. The induction has finite depth, so
the minimum of its finitely many numerical meshes works. This
establishes both moments with polynomial height losses over each
fixed field.
\end{proof}

\subsection{The lower integration limit}
\label{subsec:floor}
In this subsection, we vary the lower integration limit in the Mellin
comparison. Subsection~\ref{subsec:all-fields} uses the choice
$a=509/1000$ together with a strict comparison inequality.

\begin{proposition}[The choice of the lower integration limit]\label{prop:floor-analytic}
Let $1/2<a\le51/100$. Use the finite-order family with
supremum $\beta=\beta_*(F)$, or Hu's paired unitary family
\eqref{eq:detector-paired-class} with supremum $\beta=\beta_\omega$.
Assume $\beta\ge a$. With floor $a_f=a$ and $\delta_f=2a-1$ in
the detector, the fixed-cube floor-bin estimate of
\cite[Subsection~13.5]{NF3} holds for the compensated quotient of
the corresponding family. With the same ordering of the tests,
arithmetic data and contours, the lowest bin has leading exponent $E_a(v)$ of
\eqref{eq:variable-floor} at scale $Nu\asymp Z^v$. With $B=11/12-\ell/4$
(by \eqref{eq:geometry}), $b=l_y-l_x=2h-1-3\ell$ and
$C_0^\flat=-1/4+b/6+5\ell/4$, the constant $C_0$ of \cite[(6.37)]{LiuB2},
\begin{equation}\label{eq:floor-identity}
 E_a(h)=\ell+(a-\tfrac12)(1+3\ell),\qquad
 C(B)-E_a(h)=-C_0^\flat-(a-\tfrac12)(1+3\ell).
\end{equation}
Constants depend on the fixed distance $a-1/2$.
\end{proposition}
\begin{proof}
\emph{The buffered family.}
Use the maxima and rounding of \cite[Lemma~13.7]{NF3} with
$a'\in a+e\mathbb Z_{\ge0}$, $I=\lceil1/e\rceil+2$
and a common height $T_1=Z^\tau$ for small $\tau>0$.
In the unitary case take the maximum over
\eqref{eq:detector-paired-class}.
Include the actual denominator $\psi\overline{\chi_\bullet(u)}$,
the finite numerator
$\chi_\bullet(u)$ and the compensated finite prime characters,
with their conjugates and actual height windows. If $B_i(u)$
denotes the buffered maximum including $a$, then $B_i(u)\le\beta$
and $a'\le B_i(u)<a'+e$, $B_{i+1}(u)<a'+2e$.
Multiplication by a finite-order character or a norm power preserves
$\mathcal F_\omega$, and conjugation reverses the exponent of $\omega$.
Omitted Euler factors have no zeros on the positive strips.
The lowest bin uses the trivial row count.

All fixed finite conductors are included in $S$. At an exterior
prime of a sixth-power-free row with valuation $1\le j\le5$,
the moving inertia has order $6/(6,j)>1$. No fixed twist can
remove it. Thus the retained primitive presentations are nonnorm
and have entire $L$-functions. The bounded exterior-unit rows
stay in the principal and small-row branches of \cite[Section~6]{Hu}.
On the retained dyads $U=Z^v\asymp Nu$ with $v$ bounded below
by a fixed positive constant. The finite conductors are $O(U)$,
the infinity types are fixed, and $T_1$ is a fixed power of $U$
up to a bounded exponent. On disks centered at $2+it$ the
Euler logarithm is bounded on radius $1/2$, and the fixed-type
Hecke strip bound and Borel--Carath\'eodory give
$O_e(\log U)$ on radius $2-a'-4e$ for $|t|\le(3i+2)T_1$
in the centered height windows.
Three circles on radius $2-a'-6e$ then give
$\log L=O_e((\log U)^\alpha)$ for some $\alpha<1$.
In particular, the upper and reciprocal bounds
$|L|+|1/L|\ll_\eps U^\eps$ hold for $\Rea s\ge a'+6e$.
Cauchy's inequality with a radius at most $e/2$ gives the $L'/L$
bound at $\Rea s=a'+7e$. The retained height windows leave room
for this radius, and moving the prime contour costs $O(e)$ in its exponent.
The deleted Euler factors and their inverses
cost $U^\eps$ on buffered positive strips. This is the proof of \cite[Corollary~13.8(1)--(2)]{NF3}
for the fixed-type family. The reflected functional equation
is applied only to the finite numerator; on $\Rea w=1-a'-6e$
its bound is $U^{a'-1/2+O(e)+\eps}$ times a fixed height polynomial.
More precisely, put $A=a'-1/2+6e$. The tame conductor exponent
is one at each strict position $\mathfrak p^j\parallel u$, so
\[
 (\N\mathfrak f_{\chi_u})^A
   \prod_{{\rm strict}\ \mathfrak p}(\N\mathfrak p)^{z_0-\Rea w}
 \ll_{F,S} U^A
   \prod_{{\rm strict}\ \mathfrak p}
      (\N\mathfrak p)^{z_0-1/2-(j-2)A}.
\]
Here $j\ge2$. This is the simultaneous conductor compensation of
\cite[(13.17)]{NF3}. The reflected line stays in a buffered
positive strip since $a'\le11/12$ and $e<10^{-3}$. Its deleted
Euler factors also cost $U^\eps$.

\emph{The contours.} Choose
$0<e<\min\{10^{-3},(a-1/2)/100,(1-a)/100\}$ ($e<9\cdot10^{-5}$ for $a=509/1000$).
Every retained bin $a\le a'\le11/12$ lies in the region
$1/2\le a'\le11/12$, $0<e\le1/1000$ of \cite[Lemma~13.10]{NF3}, and
the compensated cube is moved to the lines
\[
 \Rea x=a'+16e,\qquad \Rea z=17/50,\qquad \Rea w=1-a'-6e
\]
of \cite[Subsection~13.5]{NF3}. With $z_0=17/50$, its local bounds are
\[
 z_0+\tfrac12-2a'-32e\le z_0-\tfrac12-32e,\quad
 H_p-1\ll(Np)^{-1-10e},\quad \Rea(6z)=\tfrac{51}{25}>1,\quad
 \Rea(x+w)\ge1+10e .
\]
These local estimates hold coefficientwise for arbitrary
unitary phases, including the ramified valuation terms, by the
table and connecting region of \cite[Lemma~13.10 and Subsection~13.5]{NF3}.
The actual quotient and its fixed ramified factors are those of
\cite[Section~6]{Hu}, as used in \cite[Section~3]{Gao}.
For each original zero bin keep the whole compensated product
through the moves. Move $z$ and the reciprocal first to
$\Rea z=z_0$ and $\Rea x=\beta+20e$ on the global reciprocal
lines, then the nonprincipal numerator to $\Rea w=1-a'-6e$,
where $\Rea(x+w)\ge1+14e$.
The global reciprocal line has polynomial height growth by comparison
of the zero-free logarithm with its Euler-line value, using the fixed
gap to $\beta$. The untruncated reciprocal integrals use this line.
After truncating the common heights, move only the retained
$x$ segment to $a'+16e$ in the buffered rectangle. Normal
convergence of the unselected product and the full local
correction bounds apply throughout this connecting box. Fix the
tuple expansion before splitting by prime amplitudes. The
principal residue, the small rows and the height tails use
their original branches.

\emph{The lowest bin.} Its row exponent is the piecewise row sum
\cite[(13.17)]{NF3}, with exponent \cite[(13.18)]{NF3} at $a'=a$ and trivial
count. The free-parameter factor is $(Nu)^{a-1/2+O(e)+\eps(N+8)}$; each complete
prime block has slope at most $a-1/2+O(e)$, so the prime positions give
$\prod_i(Z^{\ell_i})^{-4/25+g_i+\eta}\le Z^{(a-33/50)\ell+O(e\ell)+\eta\ell}$,
$\sum_i\ell_i=\ell$; the Mellin weight is $(Nu)^{-17/50}$, so ideal counting on
$Nu\asymp Z^v$ gives $v(1+a-1/2-17/50)=v(a+4/25)$; the common test function gives
$Z^{(4/25)l_x+a-33/50-al_y+O(e)}$. The product is $Z^{E_a(v)}$. By
\eqref{eq:geometry}, $l_x=1+\ell-h$ and $l_y=h-2\ell$, so
\[
 E_a(h)=\tfrac4{25}+a-\tfrac{33}{50}+\ell(\tfrac4{25}+3a-\tfrac{33}{50})
 =\ell+(a-\tfrac12)(1+3\ell),
\]
and $C(B)=B-\tfrac12-\tfrac h3+\tfrac\ell2=\tfrac14-\tfrac b6-\tfrac{\ell}4=-C_0^\flat+\ell$.
This proves \eqref{eq:floor-identity}. Since $a+4/25>0$,
$E_a(v)\le E_a(h+\zeta)=E_a(h)+(a+\tfrac4{25})\zeta$ for $v\le h+\zeta$.

\emph{The replaced inequality.} For $a=51/100$ the second identity
in \eqref{eq:floor-identity} gives the lowest-bin test
$C_0^\flat+(1/2+3\ell/2)/50<0$ of \cite[Subsection~13.5]{NF3},
the first inequality of \cite[(6.38)]{LiuB2}. At floor $a$ use
\begin{equation}\label{eq:floor-replaced}
 C_0^\flat+(a-\tfrac12)(1+3\ell)+(a+\tfrac4{25})\zeta<0 ,
\end{equation}
where $\zeta\ge0$ is the upper parameter buffer, $v\le h+\zeta$.
All remaining losses are fixed multiples of $e$, $\eps(N+8)$, the prime mesh and
the height cutoff. Choose them after the strict margin in
\eqref{eq:floor-replaced}, with the test-function and arithmetic-data order of
\cite[Subsection~13.5]{NF3}.
\end{proof}

\subsection{The reflected numerator estimate}
\label{subsec:reflected-numerator}
In this subsection, we prove the numerator marked-length bound
$C_{\rm new}$ of Subsection~\ref{subsec:comparisons}, used at the
conductor edges of Theorem~\ref{thm:scalar} and in the limiting
comparison of Subsection~\ref{subsec:sufficiency}. The approximate
functional equation is displaced block by block as in
\cite[Subsection~6.3]{LiuB2}. The block of reflected length $Z^{d-l_y}$
receives the ordinary moment with prime-length coefficient two
\cite[Theorem~4.9]{LiuB2}. Subsection~\ref{subsec:all-fields} applies
the result.

Fix $(\theta,h)$ and the lengths $\ell,l_x,l_y$ of \eqref{eq:geometry}.
Fix $\kappa$ with
\[
 \frac{13}{18}\le\kappa\le1,\qquad \beta_*(F)\le\frac{1+\kappa}2 .
\]
In the analytic application $\kappa=\kappa_1$, and the second
condition is \cite[Theorem~17.1]{NF3}:
$\beta_*(F)\le0.87488664704<(1+\kappa_1)/2$.
Let $\mathscr B$ be an amplitude class of parameters $u$ with
$Nu\asymp U=Z^d$ and amplitude parameters $(\delta,x)$,
\[
 \#\mathscr B\ll U^{R+\eps}(1+H)^{A},
\]
where $R$ is the count exponent and $H$ the height cutoff. Assume
$l_y<d<2l_y$. Put
\begin{equation}\label{eq:reflected-notation}
 \begin{gathered}
 \varphi_0=\frac{\delta x}{6\kappa},\qquad
 n_0(d)=1-\frac{l_y}{d},\qquad
 N_{\rm ref}(R)=\frac{3R+1}4-\frac{\varphi_0}2,\\
 \mathcal E_0(d)=E(d,C_{\rm old}(d);\delta,x)+\frac{3d}4R-\theta,
 \end{gathered}
\end{equation}
\begin{equation}\label{eq:reflected-savings}
 \begin{aligned}
 \Sigma_N(d)&=\delta x\Bigl(\frac14-\frac1{12\kappa}\Bigr)(2l_y-d),&
 \Sigma_L(d)&=\varphi_0\Bigl(\frac{7d}{10}-l_y\Bigr),\\
 \Sigma_R(d)&=\Bigl(\frac\delta2-\varphi_0\Bigr)
             \Bigl(l_y-\frac{53d}{100}\Bigr),&
 T_{\rm sh}(d)&=d\Bigl(\frac R4-\frac{17}{80}-\frac{\varphi_0}2\Bigr)
              +\varphi_0l_y .
 \end{aligned}
\end{equation}
Since $\partial_CE=-\delta x/2$ and
$C_{\rm old}(d)=(2l_y-d)/(6\kappa)$,
\begin{equation}\label{eq:sigmaN-identity}
 \mathcal E_0(d)-\Sigma_N(d)
 =E\Bigl(d,\frac{2l_y-d}2;\delta,x\Bigr)+\frac{3d}4R-\theta .
\end{equation}
For $B_P\le1$ and $L_P\ge2$,
$C_{\rm new}(d)\le(2l_y-(2-B_P)d)/L_P\le(2l_y-d)/2$. Hence
\begin{equation}\label{eq:sigmaN-edge}
 \mathcal E_0(d)-\Sigma_N(d)\le
 E(d,C_{\rm new}(d);\delta,x)+\frac{3d}4R-\theta .
\end{equation}

\begin{lemma}[The contour range]\label{lem:contour-range}
The assertions of \cite[Lemma~5.2]{LiuB2} hold for every
$1/50\le\delta\le3/4$, with the same classwise shifts
$0\le\varphi\le\delta/2$, $\Rea w=1/2-\varphi$, and the same change
\[
 (\varphi-\varphi_0)\{d(1-n)-l_y\}
\]
of the comparison exponent for a dyadic sum of length $U^n$.
\end{lemma}

\begin{proof}
We re-run the proof of \cite[Lemma~5.2]{LiuB2} with $a=a_{\rm det}=(1+\delta)/2$.
The parameter $\delta$ enters it only at the following places. For each we give the
range used in \cite{LiuB2} ($11/50\le\delta\le13/20$) and the range for
$1/50\le\delta\le3/4$, $0\le\varphi\le\delta/2$.
\begin{itemize}
\item[(P1)] The connecting region of \cite[Lemma~13.10]{NF3}, $1/2\le a\le11/12$,
 $0<e\le1/1000$: there $a\in[61/100,33/40]$; here $a\in[51/100,7/8]$.
\item[(P2)] The swept range of $\Rea w=1/2-\varphi$: there $[7/40,1/2]$; here $[1/8,1/2]$.
\item[(P3)] \cite[Lemma~5.1]{LiuB2} at $w$ and $1-w$, with
 $\sigma_0\le\Rea w,\Rea(1-w)\le1-\sigma_0$: there $\sigma_0=1/7$; here $\sigma_0=1/9$,
 since $1/9<1/8$ and $7/8<8/9$.
\item[(P3$'$)] The Stirling factor $T^{-2\varphi}$, with $2\varphi\le1-2\sigma_0$: there
 $2\varphi\le13/20<5/7$; here $2\varphi\le3/4<7/9$.
\item[(P4)] $\Rea w\ge1-a\Rightarrow\Rea(s+w)\ge1+16e$: in both cases from
 $\varphi\le\delta/2$, i.e.\ $\tfrac12-\varphi\ge\tfrac12-\tfrac\delta2=1-a$.
\item[(P5)] The amplitude class \cite[(6.6)]{LiuB2}: $0<\delta\le5/6$ in both cases.
\item[(P6)] The $s$-segment on $\Rea s\ge a+16e$ \cite[Corollary~13.8(1)]{NF3}:
 $a>a_f$ in both cases; here $a\ge51/100>a_f=509/1000$.
\end{itemize}
The following steps of the proof do not involve $\delta$: the bound
$q_p^{\varphi}q_p^{-(j_p-1)\varphi}=q_p^{-(j_p-2)\varphi}\le1$ ($j_p\ge2$, $\varphi\ge0$);
the fixed-place majorant $\prod_{p\in S_{\rm fin}}(1-q_p^{-1/6})^{-1}$; the
order of moves $c_w\to\tfrac12$ (unsplit), insertion of the two-part approximate
functional equation on $\Rea w=1/2$, $\tfrac12\to\tfrac12-\varphi$ (each dyadic sum),
then the local $s$-contour; removal of horizontal joins by Mellin decay; and
\[
 q_u^{\varphi-\varphi_0}D^{-(\varphi-\varphi_0)}Y^{-(\varphi-\varphi_0)}
 \asymp Z^{(\varphi-\varphi_0)\{d(1-n)-l_y\}}\qquad(D=U^n,\ Y=Z^{l_y}).
\]
The only explicit range in \cite[Lemma~5.2]{LiuB2} is the remark after its proof,
$a\in[61/100,33/40]$; it serves (P1). Hence every step holds on the stated range.
\end{proof}

\begin{proposition}[Reflected numerator saving]\label{prop:reflected-numerator}
Let $1/50\le\delta\le3/4$ and $0\le x\le1/2$. Assume
\begin{align}
 &\frac3{10}<n_0(d)<\frac{47}{100},\label{eq:n0-band}\\
 &\frac\ell d\ge\frac{21}{100},\qquad
 \frac{21}{100}(6\kappa-2\delta x)>R .\label{eq:reference-supply}
\end{align}
Let $\mathfrak N_d(\mathscr B)$ be the contribution of $\mathscr B$ to the
averaged Mellin numerator, divided by the comparison main term. Then
\begin{equation}\label{eq:reflected-bound}
 \mathfrak N_d(\mathscr B)\ll Z^{\mathfrak E(d)+\eps}(1+H)^{A'},\qquad
 \mathfrak E(d)=\mathcal E_0(d)
   -\min\{\Sigma_N(d),\Sigma_L(d),\Sigma_R(d)\}.
\end{equation}
In particular, by \eqref{eq:sigmaN-edge}, if
$\Sigma_L(d)>\mathcal E_0(d)$ and $\Sigma_R(d)>\mathcal E_0(d)$, then
\[
 \mathfrak E(d)<0\quad\Longleftarrow\quad
 E(d,C_{\rm new}(d);\delta,x)+\frac{3d}4R<\theta .
\]
\end{proposition}

\begin{proof}
\indent{\it The comparison exponent.}
With $b=2h-1-3\ell$ and $p_1=6\kappa$, the geometry \eqref{eq:geometry}
is that of \cite[(6.5)]{LiuB2}, with $\theta$ in place of $B$:
\[
 l_x+l_y=1-\ell,\qquad h=l_y+2\ell,\qquad
 C_0^\flat=-\frac14+\frac b6+\frac{5\ell}4
 =-\frac5{12}+\frac h3+\frac{3\ell}4 .
\]
Here $C_0^\flat$ is the constant written $C_0$ in \cite[(6.5)]{LiuB2}.
Let $E^\flat(R)$ and $S^\flat(R)$ be the functions of \cite[(6.11)]{LiuB2}
with $p_1=6\kappa$. Using $\theta=11/12-\ell/4$ and $l_y=h-2\ell$,
\[
 \begin{aligned}
 C_0^\flat-\frac{3h}4-\frac{9(d-h)}{100}
 &=-\frac5{12}+\frac{3\ell}4-\frac{49h}{150}-\frac{9d}{100}\\
 &=\frac12+\frac{13h}{75}-\frac{l_y}2-\frac\ell2-\frac{9d}{100}-\theta,\\
 \delta x\Bigl\{\ell+\frac{h/2-l_y}{6\kappa}\Bigr\}+(d-h)\frac{\varphi_0}2
 &=\delta x\Bigl(\ell-\frac{C_{\rm old}(d)}2\Bigr).
 \end{aligned}
\]
The $R$-terms combine to $3hR/4+3(d-h)R/4=3dR/4$. Therefore
\begin{equation}\label{eq:reference-identity}
 E^\flat(R)+(d-h)S^\flat(R)=\mathcal E_0(d).
\end{equation}

\indent{\it Block exponents.}
Apply the approximate functional equation \cite[Lemma~14.2]{NF3} to the
whole numerator factor and decompose both halves dyadically. This gives
$O(\log U)$ blocks of length $U^n$. Suppose a block satisfies
\[
 \sum_{u\in\mathscr B}|S_n(u)|\ll U^{X(n)+\eps}(1+H)^{A_1},
\]
and is displaced to $\Rea w=1/2-\varphi$ with $0\le\varphi\le\delta/2$.
By \cite[Proposition~6.1\,(3)]{LiuB2} and \eqref{eq:reference-identity},
its exponent is
\begin{equation}\label{eq:block-exponent}
 \mathcal E_0(d)+d\{X(n)-\varphi_0n-N_{\rm ref}(R)\}
 +(\varphi-\varphi_0)\{d(1-n)-l_y\}.
\end{equation}
Here \cite[(6.12)]{LiuB2} is used with
$d\gamma=d\{N_{\rm ref}(R)+\varphi_0n-X(n)\}$; this is exponent
bookkeeping, valid for either sign of $\gamma$. The contour step is
Lemma~\ref{lem:contour-range}, applied per block. Note that
\[
 d(1-n)-l_y=d\{n_0(d)-n\}.
\]

\indent{\it First moments.}
By \eqref{eq:reference-supply} and \cite[Lemma~6.3]{LiuB2}, for every
numerator length,
\begin{equation}\label{eq:reference-block}
 X(n)\le\varphi_0n+N_{\rm ref}(R)\qquad(n\ge0).
\end{equation}
For $3/10\le n\le47/100$, put $z_2=(1-2n)/2$. Then
$z_2\le1/5<21/100\le\ell/d$. Select whole prime factors of positive
amplitude in decreasing order, up to relative width $z_2$. With the
prime mesh $\eta$, this gives
$|Q_{\rm sel}(u)|^2\ge U^{2\delta xz_2-O(\eta)}$ on $\mathscr B$.
Since $2n+2z_2=1$,
\cite[Theorem~4.9 and (6.4)]{LiuB2} and H\"older's inequality give
\[
 \begin{aligned}
 \sum_{u\in\mathscr B}|S_n(u)|^4
 &\le U^{-2\delta xz_2+O(\eta)}\sum_{u}|S_n(u)^2Q_{\rm sel}(u)|^2
 \ll U^{1-2\delta xz_2+O(\eta)+\eps},\\
 \sum_{u\in\mathscr B}|S_n(u)|
 &\le(\#\mathscr B)^{3/4}
   \Bigl(\sum_{u\in\mathscr B}|S_n(u)|^4\Bigr)^{1/4}
 \ll U^{(3R+1)/4-\delta x(1-2n)/4+O(\eta)+\eps}.
 \end{aligned}
\]
Hence, with $\Sigma_2(n)=\delta x(1/4-1/(12\kappa))(1-2n)$,
\begin{equation}\label{eq:band-block}
 X(n)-\varphi_0n-N_{\rm ref}(R)
 \le(1-2n)\Bigl(\frac{\varphi_0}2-\frac{\delta x}4\Bigr)=-\Sigma_2(n)
 \qquad\Bigl(\frac3{10}\le n\le\frac{47}{100}\Bigr).
\end{equation}

\indent{\it Choice of contours.}
Take $\varphi=0$ for $n\le n_0(d)$ and $\varphi=\delta/2$ for $n>n_0(d)$.
By \eqref{eq:n0-band} and $\varphi_0\le\delta/(12\kappa)<\delta/2$, the
exponent \eqref{eq:block-exponent} is bounded as follows.
\begin{itemize}
\item For $0\le n\le3/10$, by \eqref{eq:reference-block}:
\[
 \mathcal E_0-\varphi_0d(n_0-n)
 \le\mathcal E_0-\varphi_0d\Bigl(n_0-\frac3{10}\Bigr)
 =\mathcal E_0-\Sigma_L(d).
\]
\item For $n\ge47/100$, by \eqref{eq:reference-block}:
\[
 \mathcal E_0-\Bigl(\frac\delta2-\varphi_0\Bigr)d(n-n_0)
 \le\mathcal E_0-\Bigl(\frac\delta2-\varphi_0\Bigr)
     d\Bigl(\frac{47}{100}-n_0\Bigr)
 =\mathcal E_0-\Sigma_R(d).
\]
This includes the tails $n>1/2+r_F/100+\eps$ of the approximate
functional equation \cite[Proposition~14.3]{NF3}: there
\eqref{eq:reference-block} needs no prime selection, and the bound
decreases in $n$.
\item For $3/10\le n\le47/100$, by \eqref{eq:band-block}, the exponent is
$\mathcal E_0-\Sigma^\mp(n)$, where
\[
 \begin{aligned}
 \Sigma^-(n)&=d\Sigma_2(n)+\varphi_0d(n_0-n)&&(n\le n_0),\\
 \Sigma^+(n)&=d\Sigma_2(n)+\Bigl(\frac\delta2-\varphi_0\Bigr)d(n-n_0)
 &&(n\ge n_0).
 \end{aligned}
\]
These satisfy
\[
 \frac{d\Sigma^-}{dn}=-\frac{d\,\delta x}2\le0,\qquad
 \frac{d\Sigma^+}{dn}=\frac{d\,\delta(1-x)}2\ge0 .
\]
Hence
\[
 \min_{3/10\le n\le47/100}\Sigma^\mp(n)=d\Sigma_2(n_0)
 =\delta x\Bigl(\frac14-\frac1{12\kappa}\Bigr)d(1-2n_0)=\Sigma_N(d),
\]
since $d(1-2n_0)=2l_y-d$.
\end{itemize}

\indent{\it Assembly.}
The block count, the selection loss $O(\eta)$, the Sobolev step
\cite[(6.14)]{LiuB2} and the height factors contribute
$Z^{\eps}(1+H)^{A'}$ after the mesh is chosen. Taking the maximum over
blocks proves \eqref{eq:reflected-bound}. The last assertion follows
from \eqref{eq:sigmaN-edge}.
\end{proof}

\begin{remark}[Short blocks]\label{rem:short-blocks}
For $0\le n<3/40$ the trivial bound $X(n)\le R+n/2$ and $\varphi=0$
give, in \eqref{eq:block-exponent},
\[
 \mathcal E_0+d\Bigl(R+\frac n2-N_{\rm ref}(R)\Bigr)-\varphi_0(d-l_y)
 \le\mathcal E_0(d)+T_{\rm sh}(d),
\]
without \eqref{eq:reference-supply}. The shift $\varphi=\varphi_0$ gives
instead $\mathcal E_0(d)+dD_{\rm sh}(R)$, where
\[
 D_{\rm sh}(R)=\frac R4-\frac{17}{80}+\frac{17\varphi_0}{40}
\]
is the short-block quantity of \cite[(6.26)]{LiuB2}. The two bounds
differ by
\[
 dD_{\rm sh}(R)-T_{\rm sh}(d)=\varphi_0\Bigl(\frac{37d}{40}-l_y\Bigr)>0 .
\]
At the parameters of Proposition~\ref{prop:numerator-scalar} and
$(\delta,x)=(9/40,1/2)$, $\mathcal E_0(d_{\rm top})+d_{\rm top}
D_{\rm sh}(R)>0$ in both configurations, whereas
$\mathcal E_0+T_{\rm sh}<0$ by
Proposition~\ref{prop:numerator-scalar}\,(iii). Thus the short blocks
are covered by the bound with $T_{\rm sh}$, and independently by
\eqref{eq:reference-block}.
\end{remark}

\begin{proposition}[The numerator inequalities at the comparison parameters]
\label{prop:numerator-scalar}
Consider the two configurations:
\begin{enumerate}
\item[(A)] $\theta=\theta_+$, $h=h_+$, $\kappa=2\theta_+-1$,
 $B_P=1-10^{-12}$, $L_P=2+10^{-11}$, $d_{\rm top}=h_++10^{-10}$, and the
 count envelope of Theorem~\ref{thm:scalar}; in $\mathcal E_0$, $\theta_+$
 is replaced by $\theta_+-10^{-12}$, as in \eqref{eq:edge};
\item[(B)] $\theta=B_*$, $h=h_*$, $\kappa=\kappa_1$, $B_P=1$, $L_P=2$,
 $d_{\rm top}=h_*$, and the count envelope of
 Subsection~\ref{subsec:sufficiency}, including the range
 \eqref{eq:wide-window} and the ideal tangent.
\end{enumerate}
Let $R$ be the count envelope. Put
\[
 \mathcal D_{\rm new}=\{(\delta,x)\in[0,3/4]\times[0,1/2]:
                     \mathcal E_0(d_{\rm top})\ge0\}.
\]
Then the following hold.
\begin{enumerate}
\item[(i)] $\mathcal E_0(19/25)<0$ on $[0,3/4]\times[0,1/2]$, and
 $\mathcal D_{\rm new}\subset(21/100,3/4]\times[0,1/2]$.
\item[(ii)] For $d\in\{19/25,d_{\rm top}\}$, \eqref{eq:n0-band} holds and
 $\ell/d>21/100$:
 \[
 \begin{array}{c|cc|cc}
 &\multicolumn2{c|}{\rm(A)}&\multicolumn2{c}{\rm(B)}\\
 &d=19/25&d=d_{\rm top}&d=19/25&d=d_{\rm top}\\\hline
 n_0(d)&0.38429\ldots&0.42549\ldots&0.38321\ldots&0.42506\ldots\\
 \ell/d-21/100&0.01799\ldots&0.00274\ldots&0.01800\ldots&0.00253\ldots
 \end{array}
 \]
\item[(iii)] On $\mathcal D_{\rm new}$, the supply inequality
 \eqref{eq:reference-supply} holds. For $d\in\{19/25,d_{\rm top}\}$,
 \[
 \Sigma_N(d)-\mathcal E_0(d)\ge0,\quad
 \Sigma_L(d)-\mathcal E_0(d)>0,\quad
 \Sigma_R(d)-\mathcal E_0(d)>0,\quad
 -\mathcal E_0(d)-T_{\rm sh}(d)>0 .
 \]
 In (A) the first inequality is strict. In (B) its only zero is the
 double contact \eqref{eq:ideal-double-contact} at
 $(\delta_*,1/2)$, $d=h_*$.
\end{enumerate}
\end{proposition}

\begin{proof}
For a count branch $R_j=N_j/J_j$, with $J_j>0$ on its range, each margin
is a bivariate polynomial over $\QQ$ after multiplication by $J_j$. The
margins $\Sigma_\bullet-\mathcal E_0$, $-\mathcal E_0-T_{\rm sh}$ and the
supply margin decrease in $R$, and $-\mathcal E_0$ decreases in $R$.
Hence any branch $R_j\ge R$ that is valid on a box may be used.

A box is accepted if one of two polynomials has positive tensor
Bernstein coefficients for some such branch: either the required
inequality, or $-J_j\mathcal E_0(d_{\rm top})$, which places the box
outside $\mathcal D_{\rm new}$. The successive dyadic subdivisions use
the following numbers of subrectangles:
\[
 \begin{array}{c|cc|cc}
 &\multicolumn2{c|}{\rm(A)}&\multicolumn2{c}{\rm(B)}\\
 \text{inequality}&19/25&d_{\rm top}&19/25&d_{\rm top}\\\hline
 \Sigma_L-\mathcal E_0&2&19&2&17\\
 \Sigma_R-\mathcal E_0&1&10&1&10\\
 -\mathcal E_0-T_{\rm sh}&1&5&1&5\\
 \eqref{eq:reference-supply}&5&5&5&5
 \end{array}
\]
The maximal depth is $7$. Positivity of $-\mathcal E_0(19/25)$ uses $2$
subrectangles in each configuration. Exact Bernstein bounds give
$\mathcal E_0(d_{\rm top})<0$ on $[0,213/1000]\times[0,1/2]$ in (A) and on
$[0,21/100]\times[0,1/2]$ in (B). This proves (i).

In (B) all coefficients are Bernstein coefficients in $r$ as well. They
are uniform on a rational interval of width less than $10^{-40}$
isolating $r_*$. The values in (ii) are exact rational evaluations,
rounded down.

The inequality $\Sigma_N-\mathcal E_0\ge0$ is, by
\eqref{eq:sigmaN-edge}, implied by the edge inequalities at
$(19/25,C_{\rm new}(19/25))$ and $(d_{\rm top},C_{\rm new}(d_{\rm top}))$:
\eqref{eq:edge} in (A), and \eqref{eq:ideal-double-contact} together with
its Bernstein cover in (B).

The proof uses only the certified positivity above. For orientation,
approximate minima over $\mathcal D_{\rm new}$, from evaluation on a
grid, are:
\[
 \begin{array}{c|cc|cc}
 &\multicolumn2{c|}{\rm(A)}&\multicolumn2{c}{\rm(B)}\\
 &19/25&d_{\rm top}&19/25&d_{\rm top}\\\hline
 \Sigma_N-\mathcal E_0&0.0202&6.5\cdot10^{-9}&0.0206&0\\
 \Sigma_L-\mathcal E_0&0.0174&5.8\cdot10^{-4}&0.0176&7.8\cdot10^{-4}\\
 \Sigma_R-\mathcal E_0&0.0276&2.1\cdot10^{-3}&0.0281&2.1\cdot10^{-3}\\
 -\mathcal E_0-T_{\rm sh}&0.0325&4.2\cdot10^{-3}&0.0326&3.7\cdot10^{-3}
 \end{array}
\]
The supply margin is approximately $0.074$ in (A) and $0.0757$ in (B).
\end{proof}

Configuration (A) is a statement about the scalar system of
Theorem~\ref{thm:scalar}, where $\kappa=2\theta_+-1$ as in
\eqref{eq:geometry}, exactly as for $C_{\rm old}$. With this $\kappa$
the hypothesis $\beta_*(F)\le(1+\kappa)/2=\theta_+$ of
Proposition~\ref{prop:reflected-numerator} is not available in a
contradiction argument at $\theta_+$, so (A) is not used analytically.
The analytic application, Theorem~\ref{thm:all-fields}, uses only
configuration (B), with $\kappa=\kappa_1$ and the unconditional input
\cite[Theorem~17.1]{NF3}. The inequalities (i)--(iii) are verified at
(A) and (B) only. For $\theta_{240}<\theta<\theta_+$,
Theorem~\ref{thm:exact-infimum} concerns the scalar system
$\mathcal S_{240}$, and (i)--(iii) are not asserted there.

\begin{lemma}[The gate for $C_{\rm old}$]\label{lem:cold-gate}
In configurations (A) and (B) of Proposition~\ref{prop:numerator-scalar}, let $R$ be the
count envelope, let $\theta'=\theta_+-10^{-12}$ in (A) and $\theta'=B_*$ in (B), and put
\[
 C_{\rm aff}(d)=\frac{\ell}{d_{\rm top}}\,(2l_y-d).
\]
\begin{enumerate}
\item[(i)] $19/25<6\kappa\ell$, and \eqref{eq:cold-gate} holds for
 $6\kappa\ell\le d\le d_{\rm top}$ and $(\delta,x)\in[1/8,3/4]\times[0,1/2]$.
\item[(ii)] For $19/25\le d\le d_{\rm top}$, case~(1) of \cite[Proposition~14.3]{NF3} with
 $v=\ell/d_{\rm top}$ applies and gives the numerator estimate with $C=C_{\rm aff}(d)$.
\item[(iii)] For $(\delta,x)\in[0,1/8]\times[0,1/2]$ and $19/25\le d\le d_{\rm top}$,
 \[
 E(d,C_{\rm aff}(d);\delta,x)+\frac{3d}4R(\delta,x)-\theta'\le-\frac1{200}.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Exact rational evaluation gives
\[
 6\kappa\ell=\begin{cases}0.77632\ldots&{\rm(A)},\\0.77953\ldots&{\rm(B)}.\end{cases}
\]
Since $R\le R_o$, \cite[(14.4)]{NF3} gives $R\le1-2\delta/3$; with $\delta x\le\delta/2$,
\[
 (6\kappa-2\delta x)\frac{\ell}{d}-R\ge
 \Gamma_{\rm g}(d,\delta):=(6\kappa-\delta)\frac{\ell}{d}-1+\frac{2\delta}3 .
\]
For $d\ge6\kappa\ell$, $\ell/d\le1/(6\kappa)<2/3$, so $\Gamma_{\rm g}$ increases in $\delta$ and
decreases in $d$. Exact rational evaluation gives
\[
 \Gamma_{\rm g}(d_{\rm top},1/8)=\begin{cases}0.00987\ldots&{\rm(A)},\\0.01287\ldots&{\rm(B)}.\end{cases}
\]
Hence $\Gamma_{\rm g}>0$ on $[6\kappa\ell,d_{\rm top}]\times[1/8,3/4]$.

(ii) The hypotheses of \cite[Proposition~14.3]{NF3} other than the gate are those of
case~(2). For $d\le d_{\rm top}$,
\[
 \frac{\ell}{d}\ge\frac{\ell}{d_{\rm top}}>\frac15,\qquad
 \frac1{6\kappa}-\frac{\ell}{d_{\rm top}}=
 \begin{cases}0.01046\ldots&{\rm(A)},\\0.00975\ldots&{\rm(B)},\end{cases}
\]
so $v=\ell/d_{\rm top}\le\min\{\ell/d,1/(6\kappa)\}$, and $\delta x\le3/8<5/12$. The shift
$\delta xv$ contributes $-l_y\delta xv+d\delta xv/2=-\tfrac{\delta x}2\,v(2l_y-d)
=-\tfrac{\delta x}2C_{\rm aff}(d)$.

(iii) Both $C_{\rm aff}$ and the left side are affine in $d$, so it suffices to take
$d\in\{19/25,d_{\rm top}\}$. On $[0,1/8]\times[0,1/2]$ only the old count is in range, so
$R=R_o=N_o/J_o$ there, with $J_o>0$. After multiplication by $J_o$, the margin
\[
 J_o\Bigl(\theta'-\frac1{200}-E(d,C_{\rm aff}(d);\delta,x)\Bigr)-\frac{3d}4N_o
\]
is a bivariate polynomial over $\QQ$. For each of the two values of $d$ and each
configuration, all its tensor Bernstein coefficients on $[0,1/8]\times[0,1/2]$ are positive,
without subdivision; the same holds for $J_o$. In (B) the coefficients are uniform on the
rational interval of width less than $10^{-40}$ isolating $r_*$.
\end{proof}

Since $C_{\rm old}(d)-C_{\rm aff}(d)=(2l_y-d)\{1/(6\kappa)-\ell/d_{\rm top}\}$ and
$\partial_CE=-\delta x/2\ge-\delta/4$, the replacement costs at most
\[
 \frac\delta4\Bigl(2l_y-\frac{19}{25}\Bigr)\Bigl(\frac1{6\kappa}-\frac{\ell}{d_{\rm top}}\Bigr)
 \le\begin{cases}4.6\cdot10^{-4}\delta&{\rm(A)},\\4.4\cdot10^{-4}\delta&{\rm(B)}\end{cases}
\]
in the comparison exponent, hence at most $5.8\cdot10^{-5}$ for $\delta\le1/8$. For
orientation, a grid evaluation gives $\max(E(d,C_{\rm aff})+3dR/4-\theta')\approx-0.0055$ in
(A) and $-0.0053$ in (B) over $[0,1/8]\times[0,1/2]\times[19/25,d_{\rm top}]$, attained at
$\delta=1/8$; on the set where \eqref{eq:cold-gate} fails it is $\approx-0.0090$ in (A) and
$-0.0091$ in (B).

\begin{corollary}[The bound $C_{\rm new}$ at the conductor edges]
\label{cor:cnew-edges}
In configuration (B), for every amplitude class with
$(\delta,x)\in[0,3/4]\times[0,1/2]$ and $19/25\le d\le h_*$, the
numerator $\mathfrak N_d(\mathscr B)$ has exponent at most $0$, and
strictly negative exponent unless $(d,\delta,x)=(h_*,\delta_*,1/2)$.
For every $B>B_*$ sufficiently close to $B_*$, with $\theta=B$ and the
perturbed lines of Subsection~\ref{subsec:sufficiency}, there are fixed
$c_B,\zeta_B>0$ with
\[
 \mathfrak N_d(\mathscr B)\ll Z^{-c_B}(1+H)^{A'}
 \qquad(19/25\le d\le h_*+\zeta_B)
\]
for every such amplitude class. This covers the conductors above $h=h_*$
within the fixed buffer used at the fourth edge.
\end{corollary}

\begin{proof}
All quantities in \eqref{eq:reflected-notation} and
\eqref{eq:reflected-savings} are affine in $d$ on
$[19/25,h_*]$, since $19/25>l_y$. Also $n_0$ and $\ell/d$ are monotone
in $d$.

If $(\delta,x)\notin\mathcal D_{\rm new}$, then
$\mathcal E_0(19/25)<0$ and $\mathcal E_0(h_*)<0$. Hence
$\mathcal E_0(d)<0$ on the interval. If $\delta\ge1/8$, then
Lemma~\ref{lem:cold-gate}\,(i) gives \eqref{eq:cold-gate} for $d>6\kappa\ell$, so this is
the comparison inequality for the estimate with $C_{\rm old}$ (case~(2) of
\cite[Proposition~14.3]{NF3}), as at the edge $(19/25,C_{\rm old}(19/25))$. If
$\delta<1/8$, Lemma~\ref{lem:cold-gate}\,(ii)--(iii) gives the estimate with
$C_{\rm aff}(d)$ and comparison exponent at most $-1/200$.

If $(\delta,x)\in\mathcal D_{\rm new}$, then $\delta>21/100$, and
Proposition~\ref{prop:numerator-scalar} gives \eqref{eq:n0-band},
\eqref{eq:reference-supply} and the inequalities in (iii) at both
endpoints, hence for every $d$ in the interval, with
$\Sigma_N-\mathcal E_0>0$ for $d<h_*$.
Proposition~\ref{prop:reflected-numerator} then gives the first
assertion.

For $B>B_*$, every accepted box other than the contact box has a
strictly positive polynomial lower bound. These bounds, the strict
conditions (O), (N), (I) and the uniform continuity of the counts in the line
coefficients give $\Sigma_L-\mathcal E_0$, $\Sigma_R-\mathcal E_0$, the
supply margin and the outside-$\mathcal D_{\rm new}$ margin uniformly
positive (the supply, $\Sigma_L$ and $\Sigma_R$ margins are uniformly positive on
the closure of $\mathcal D_{\rm new}$ minus a neighbourhood of the contact
$(\delta_*,1/2)$, hence on an open neighbourhood $\mathcal N$ of it; on the compact
set $[0,3/4]\times[0,1/2]\setminus\mathcal N$, $-\mathcal E_0(d_{\rm top})\ge c>0$ by
continuity), together with the strict margins of Lemma~\ref{lem:cold-gate}\,(i)--(iii), as in Subsection~\ref{subsec:sufficiency}. By
\eqref{eq:sigmaN-identity}, the margin $\Sigma_N-\mathcal E_0$ is affine
in $d$, and by \eqref{eq:sigmaN-edge} it is at least the comparison
margin at $(d,C_{\rm new}(d))$. At $d=19/25$ and $d=h_*$ these are the
third and fourth edge margins, which are strictly positive for $B>B_*$
by Subsection~\ref{subsec:sufficiency}; at the top edge this is the
transverse derivative $J(3+8\delta x)>0$. All these margins are affine
or continuous in $d$ on $[19/25,h_*+1/100]$, since $l_y<19/25$; strict
positivity at $d=h_*$ therefore persists on $[h_*,h_*+\zeta_B]$ for some
fixed $\zeta_B>0$, taken with $\zeta_B<\ell/(21/100)-h_*=0.0098338$, so that
$\ell/d\ge21/100$ persists.
\end{proof}

\subsection{The finite-order zero-free theorem}
\label{subsec:all-fields}
In this subsection, we apply Theorem~\ref{thm:joint-fields} and the
Mellin estimate of Subsection~\ref{subsec:floor} to finite-order
characters. Section~\ref{sec:unitary} extends the result to arbitrary
continuous unitary characters.

\begin{theorem}\label{thm:all-fields}
For every number field $K$, every finite-order Hecke character $\eta$ and every
$t\in\mathbb R$,
\begin{equation}\label{eq:all-fields-bound}
 L_K(s,\eta(N\cdot)^{it})\ne0\qquad(\Re s>B_*),
\end{equation}
with its possible pole at $1+it$ permitted. The infimum $B_*$ is
optimal within Definition~\ref{def:whole-system}.
\end{theorem}
\begin{proof}
First fix $F\supset\mu_{12}$. The known prior bound supplies the
fixed parameter for the earlier pointwise and moment estimates
\[
 \kappa_1=374887/500000=0.749774<3/4.
\]
The earlier count and numerator bounds in
Subsection~\ref{subsec:sufficiency} use this independently known
parameter.
The new initial and joint-moment counts use the earlier ordinary moment with prime-length coefficient two and the joint moments constructed above.

Fix a target $B>B_*$. Choose $B_*<B'<B$ sufficiently close to $B_*$.
If $\beta_*(F)<509/1000$, the conclusion is immediate. Otherwise
$\beta_*(F)\ge509/1000$, which is the hypothesis of \cite[Lemma~13.7]{NF3}
with $a_f=509/1000$ used in Proposition~\ref{prop:floor-analytic}.

The limiting inequalities, their strictly positive transverse derivative,
and Proposition~\ref{prop:scalar-attainment} give a finite rational
moment construction with strict comparison margin at $B'$; its supporting
lines satisfy \eqref{eq:minorant} with $c_\lambda=2q^3$ and
$0\le a_1\le2/5$. Apply
Theorem~\ref{thm:joint-fields} successively, using only earlier
moment estimates at each step. All presentations have
$\omega_0=\omega=1$. Set $a=509/1000$ for the floor and apply
Proposition~\ref{prop:floor-analytic}. Its limiting floor margin is
at least $0.0012507528$ and remains positive after the fixed
perturbations. At conductor exponents $19/25\le d\le h_*$, apply
Corollary~\ref{cor:cnew-edges}. At $(B_*,h_*,\kappa_1)$ the inequalities of
\cite[Lemma~6.5]{LiuB2} hold with the following lower bounds, obtained by exact
rational evaluation at both ends of a rational interval of width $10^{-30}$
containing $r_*$ (all printed digits agree at the two ends):
\[
 \begin{array}{ll}
 \text{floor \eqref{eq:floor-replaced}, }a=\tfrac{509}{1000},\ \zeta=0:&
   -C_0^\flat-\tfrac9{1000}(1+3\ell)=0.0012507528,\\
 &\text{at }a=\tfrac{51}{100}\text{ the floor margin is }-2.691\cdot10^{-4},\\
 \text{geometry \cite[(6.33)]{LiuB2}:}&
   b=0.110799,\ \ell-\tfrac16=0.0066166,\ \tfrac15-\ell=0.026717,\\
 &l_x-\ell=0.18468,\ l_y-\ell-\tfrac{11b}6=0.092343,\\
 &6\kappa_1\ell-\tfrac34=0.029540,\ 2l_y-h=0.12219,\\
 &\tfrac12-l_y=0.031242,\quad B_*-0.87=0.0033459,\\
 &\tfrac{\ell}{h}-\tfrac{21}{100}=0.0025329,\quad
   \tfrac29-\tfrac{\ell}{h-1/40}=0.0029664,\\
 &1-\tfrac{l_y}{h}=0.42507,\quad \tfrac{l_y}{h}=0.57493,\\
 &2l_x-l_y-\ell=0.073876,\ 2(l_x+l_y)-1-3\ell=0.13358,\\
 \text{direct \cite[Proposition~6.1(4)]{LiuB2}:}&
   k=0,\quad\tfrac{1+3\ell-2M}4=-0.033396,\quad M+\ell-1=0,\\
 &\tfrac{3\ell-1}2=-0.24008,\\
 &G=\tfrac b{12}\ (l_y>\tfrac{11b}6),\quad \tfrac56+\tfrac{l_x}6-\tfrac\ell6+\tfrac b{12}=B_*,\\
 \text{stock and supply:}&\text{Proposition~\ref{prop:numerator-scalar}\,(ii),(iii)},\\
 \text{small amplitude:}&\text{Lemma~\ref{lem:cold-gate}\,(iii) (margin }1/200),\\
 \text{small parameters \cite[(6.38)]{LiuB2}:}&
   \tfrac{l_y}2-\tfrac{13h}{75}-\tfrac1{50}=0.073056>\tfrac1{20},\\
 \text{principal \cite[(6.39)]{LiuB2}:}&
   B_*>0.87,\ \ l_y/20=0.023438,\ \ h/600=0.0013589 .
 \end{array}
\]
The margins exceed the interval width. For small amplitudes use
Lemma~\ref{lem:cold-gate}\,(iii) at $d\ge19/25$ and the $C_{\rm old}$ edges below
$19/25$; the constant inequality $C_0^\flat+(1-h)/16<-1/250$ of \cite[(6.37)]{LiuB2} is not used
(at $(B_*,h_*)$ only $C_0^\flat+(1-h_*)/16<0$ holds). The upper parameter buffer
$\zeta$ of \eqref{eq:floor-replaced} and the buffer $\zeta_B$ of
Corollary~\ref{cor:cnew-edges} are chosen with
\[
 0<\zeta<\frac{0.0012507528}{509/1000+4/25}=1.8696\cdot10^{-3},\qquad
 0<\zeta_B<\frac{\ell}{21/100}-h_*=0.0098338 .
\]
The bound $\beta_*(F)\le0.87488664704<(1+\kappa_1)/2$ has margin $3.52\cdot10^{-7}$.
All of these are strict at $B_*$; for $B'$ close to $B_*$ they persist by continuity.

For the geometry at $B'$, put $M=l_x+l_y=1-\ell$ and
$b=l_y-l_x=2h-1-3\ell$. Then
\[
 L_0=L_K=\frac{11}{12}-\frac\ell4=B',\qquad
 G_0=\frac{2b}{3}-\frac M4<-\frac{13}{100},\qquad
 \max\{L_0,L_K,L_0+G_0\}=B'<B.
\]
The bound on $G_0$ holds near the limiting parameters in
\eqref{eq:ideal-parameters}. The finitely many endpoint, test function, height,
integration path and tail losses can therefore be chosen to fit all the
margins simultaneously. The comparison output is \cite[(6.40)]{LiuB2} with these
margins: for $\beta=\beta_*(F)>B'$ and fixed $0<\eps_{\rm low}<(\beta-B')/4$,
\[
 |J_\eta(Z)|\ll Z^{C(B')+\eps_{\rm low}},\qquad
 |J_\eta(Z)-f_\eta(Z)|\ll Z^{C(\beta)-m_{\rm save}/2}
\]
for some $m_{\rm save}>0$. The Mellin continuation of
\cite[Proposition~7.2, (7.4)--(7.5)]{LiuB2}, with \cite[(13.13) and Lemma~14.7]{NF3},
then shows that $e^{(s-5/6)^2}H_\eta(s)/L_F^S(s,\eta)$ is holomorphic for
$\Rea s>\sigma:=\max\{B'+\eps_{\rm low},\beta-m_{\rm save}/2\}$. Since
$\sigma>B_*>0.87$, the principal box \cite[(6.39)]{LiuB2} and
\cite[Lemma~7.1]{LiuB2} make $H_\eta$ holomorphic and nonzero there. Hence
$\beta_*(F)\le\sigma<\beta_*(F)$, a contradiction; so $\beta_*(F)\le B'<B$, which is
nonvanishing in $\Re s>B$ for every finite-order target over $F$.
As $B>B_*$ was arbitrary, this proves the half-plane $\Re s>B_*$.
No mesh or positive saving uniform at the infimum is required.

For a general $K$, take the finite abelian extension
$F=K(\zeta_{12})$. The abelian identity
\eqref{eq:base-change}, with its ramified Euler factors retained,
descends nonvanishing to $K$. Away from $s=1$ every factor is
holomorphic in this half-plane; at $s=1$ classical nonvanishing
handles the possible principal pole. Finally use the vertical
translation \eqref{eq:norm-twist}. Optimality in the specified
positive system is Theorem~\ref{thm:whole-positive}.
\end{proof}

\begin{remark}[Order of analytic operations]
Fix the presentation, complex variables and common test functions;
form the whole numerator and its functional-equation counterpart;
move the holomorphic expression; then use absolute values, common
Sobolev measures and positive moments. The earlier papers provide
the Mellin continuation theorem with this order of operations.
\end{remark}

\subsection{The one-stage half-plane}
\label{subsec:unconditional}
Here the comparison uses the line of the one-stage chain
\eqref{eq:one-stage}. The joint moments follow from the initial
ranges and one application of Theorem~\ref{thm:joint-fields}. Put
\begin{equation}\label{eq:Bone}
 \Bone=\frac{3493459}{4000000}=0.87336475,\qquad
 h_1=\frac{4061871}{5000000},\qquad
 d_{\rm top}=h_1+10^{-10},
\end{equation}
and let $\ell,l_x,l_y$ be given by \eqref{eq:geometry} at $(\theta,h)=(\Bone,h_1)$.

\begin{theorem}[One-stage half-plane]\label{thm:unconditional}
For every number field $K$, every modulus $\mathfrak m$ of $K$, every ray class character
$\chi$ modulo $\mathfrak m$ and every $t\in\RR$,
\[
 L_K(s,\chi(N_K\cdot)^{it})\ne0\qquad(\Rea s>\Bone=0.87336475),
\]
with the simple pole at $s=1+it$ permitted when $\chi$ is principal. Moreover
\[
 B_*<\Bone<\Btwo,\qquad \Btwo-\Bone>1.72\cdot10^{-5}.
\]
\end{theorem}

\begin{proof}
Fix $F\supset\mu_{12}$. All values below are exact rational evaluations, rounded down,
or lower bounds from exact tensor Bernstein covers, as in the proofs of
Theorem~\ref{thm:scalar} and Proposition~\ref{prop:numerator-scalar}.

\emph{(a) The stage.} For \eqref{eq:one-stage}, at $r\in\{R_0,R_1\}$, with
$S=\frac{1-r}2+Y(r)$, $s=S-u$, $w(k)=w_b=R_0$, $w_+=(r+2u(1/k-4/3))/H$, $\lambda=0$,
the margins of Subsection~\ref{subsec:stage} are
\[
 \begin{array}{c|cc||c|cc}
 \text{cond.}&r=R_0&r=R_1&\text{cond.}&r=R_0&r=R_1\\\hline
 1\ (HF_{\rm high})&\frac{41}{375000000}&\frac{1517}{14325000000}&
 8&0.064&0.04434\\
 2&0.019&0.00611&9&0.164&0.11680\\
 3&0.022&0.00486&10&0.04566&0.03507\\
 4&0.018&0.00816&11&0.09733&0.09733\\
 5&0.028&0.01816&12&0.026&0.01695\\
 6&0.02533&0.02073&13&0.26033,\ 0.17183&0.25355,\ 0.16844\\
 7&0.328&0.22052&14&0.026&0.03952
 \end{array}
\]
(condition 13: both branches), with $\rho_{\rm high}=\frac{1517}{28650000000}$. Also
\[
 \tfrac12-k>0.039,\quad k-\tfrac{45457}{125000}>0.097,\quad a_1=0,\quad
 \lambda(R_0)=0=z_0,\quad u\le\tfrac1{191}<\tfrac1{20},
\]
and \eqref{eq:A0-stage} has the values $\frac3{250}$ and $\frac{14981119}{4401203450}$.
Each margin is affine in $r$, or affine after multiplication by $H>0$, so it is positive
on $[R_1,R_0]$. The input of stage $0$ is (I1)--(I4) at $(R_0,0)$
(proof of Theorem~\ref{thm:joint-fields}), the line is $\lambda=0$, and
Lemma~\ref{lem:sigma-star-range} is used at $j=0$, with $c_\lambda$
omitted. Theorem~\ref{thm:joint-fields} gives both joint moments on
\begin{equation}\label{eq:one-stage-output}
 P<r-\beta,\qquad S<\frac{1-r}2+c\Bigl(1-\frac r{R_0}\Bigr)-\Delta-\beta\qquad
 (R_1\le r<R_0;\ \beta,\Delta>0).
\end{equation}

\emph{(b) The line and its domain.} Put
\[
 g(r)=c\Bigl(1-\frac r{R_0}\Bigr)-10^{-9}=g_0-g_1r,\qquad
 g_0=\frac{13046999539141}{460859000000000},\qquad
 g_1=\frac c{R_0}=\frac{3261750}{88024069},
\]
with domain $[a_-,b]=[R_1,7/9]$. Then $g_1>-1/2$. On $[R_1,R_0)$,
\eqref{eq:one-stage-output} with $\Delta+\beta<10^{-9}$ gives the moments at width
$z(r)=\frac{1-r}2+g(r)$, decreased by an arbitrarily small amount. On $[R_0,7/9]$,
$g(r)\le g(R_0)=-10^{-9}$, and for $P\le r$, $S<z(r)$,
\[
 P+2S<1+2g(r)\le1-2\cdot10^{-9},\qquad
 2P+8S<4-2r+8g(r)<3\quad(r\ge R_0>\tfrac12),
\]
so the inverse moments are (I2), or (I1) if $S=0$, and the ordinary moments are (I3),
or (I4) if $S=0$, with the fixed margin $2\cdot10^{-9}$. Thus the base estimates supply
the line beyond $R_0$, and the hypothesis of Lemma~\ref{lem:detector-savings} holds on
$[R_1,7/9]$. Condition (S3) holds for $d\le d_{\rm top}$:
\[
 \frac\ell{d_{\rm top}}-\Bigl(\frac{1-a_-}2+g(a_-)\Bigr)>0.0823 .
\]

\emph{(c) Count envelope and range conditions.} Use the expressions of
Theorem~\ref{thm:scalar} with $\kappa=\kappa_1$, $B_C=B_P=1$, $L_C=L_P=2$,
$c_C=3/20$, $a_-=37/50$, $b=7/9$. The count envelope is the minimum of the old count on
$[0,3/4]\times[0,1/2]$, the initial count on $[15/64,9/16]\times[9/32,1/2]$ and on
\eqref{eq:wide-window}, and the line count $R_g$ on
\[
 W=\Bigl[\frac{99}{256},\frac{117}{256}\Bigr]\times\Bigl[\frac{31}{64},\frac12\Bigr].
\]
Condition (O) on the whole box, (N) on each initial range and (I1)--(I10) on $W$ hold
strictly, each without subdivision. The smallest Bernstein lower bounds of the
denominator-multiplied margins are $5.85\cdot10^{-4}$ (the $R_n$-condition of (N)),
$4.79\cdot10^{-3}$ ((I6), (I7)) and $4.81\cdot10^{-3}$ ((I5)). The geometry
\eqref{eq:geometry} gives
\[
 \begin{gathered}
 \ell-\tfrac16=0.006541,\quad \tfrac15-\ell=0.02679,\quad l_x-\ell=0.18762,\quad
 \tfrac12-l_y=0.03404,\\
 2l_x-l_y-\ell=0.08250,\quad 2(l_x+l_y)-1-3\ell=0.13396,\quad
 \tfrac{l_y}2-\tfrac{13h_1}{75}-\tfrac1{50}-\tfrac7{100}=0.00216,\\
 \tfrac{234\Bone-184}{25}-h_1=0.00231,\qquad
 \Bone-\tfrac{51}{100}-\tfrac{h_1}3-\tfrac{53\ell}{100}=0.000773>\rho=10^{-5}.
 \end{gathered}
\]

\emph{(d) The four edges.} With $d_{\rm top}$ of \eqref{eq:Bone} at the fourth edge,
\[
 E(d,C;\delta,x)+\frac{3d}4R(\delta,x)<\Bone-10^{-12}\qquad
 ((\delta,x)\in[0,3/4]\times[0,1/2])
\]
at all four edges of Subsection~\ref{subsec:comparisons}. A box is accepted when $J$
times the margin has positive Bernstein coefficients for a branch valid on it:
\[
 \begin{array}{c|cccc}
 \text{edge}&0&1&2&3\\\hline
 \text{subrectangles}&1&2&2&39\\
 \text{lower bound of the margin}&3.37\cdot10^{-2}&2.08\cdot10^{-3}&3.42\cdot10^{-3}&1.61\cdot10^{-8}
 \end{array}
\]
with maximal depth $19$. The smallest bound occurs on
$[1743/4096,873/2048]\times[511/1024,1/2]$, in the line branch. Since all margins are
positive, no contact identity as in \eqref{eq:ideal-double-contact} is needed.

\emph{(e) The numerator inequalities.} In the configuration $\theta=\Bone$, $h=h_1$,
$\kappa=\kappa_1$, $B_P=1$, $L_P=2$, $d_{\rm top}$ as in \eqref{eq:Bone}, the count
envelope of (c), and $\Bone-10^{-12}$ in place of $\theta$ in $\mathcal E_0$, the
assertions (i)--(iii) of Proposition~\ref{prop:numerator-scalar} hold, with
$T_{\rm sh}$ as in Proposition~\ref{prop:numerator-scalar}, all inequalities strict:
\begin{itemize}
\item[(i)] $-\mathcal E_0(19/25)\ge2.08\cdot10^{-3}$ on $[0,3/4]\times[0,1/2]$
 ($2$ subrectangles), and $-\mathcal E_0(d_{\rm top})\ge3.8\cdot10^{-4}$ on
 $[0,21/100]\times[0,1/2]$ ($1$ subrectangle); hence
 $\mathcal D_{\rm new}\subset(21/100,3/4]\times[0,1/2]$;
\item[(ii)] $n_0(19/25)=0.38690\ldots$, $n_0(d_{\rm top})=0.42642\ldots$,
 $\ell/d-21/100=0.01790\ldots,\ 0.00321\ldots$ at $d=19/25,d_{\rm top}$, and
 $l_y<d<2l_y$;
\item[(iii)] on $\mathcal D_{\rm new}$, with numbers of subrectangles and lower bounds,
\[
 \begin{array}{c|cc|cc}
 &\multicolumn2{c|}{d=19/25}&\multicolumn2{c}{d=d_{\rm top}}\\\hline
 \Sigma_L-\mathcal E_0&2&4.17\cdot10^{-3}&14&1.99\cdot10^{-4}\\
 \Sigma_R-\mathcal E_0&1&1.73\cdot10^{-3}&9&7.29\cdot10^{-5}\\
 -\mathcal E_0-T_{\rm sh}&1&1.51\cdot10^{-2}&5&9.11\cdot10^{-4}\\
 \eqref{eq:reference-supply}&5&1.39\cdot10^{-3}&5&1.39\cdot10^{-3}\\
 \Sigma_N-\mathcal E_0&2&5.47\cdot10^{-3}&39&1.61\cdot10^{-8}
 \end{array}
\]
\end{itemize}
A box is also accepted when $-J\mathcal E_0(d_{\rm top})-\frac34d_{\rm top}N$ has positive
Bernstein coefficients, which places it outside $\mathcal D_{\rm new}$. The last row is
also implied by (d) through \eqref{eq:sigmaN-edge}. The covers of (c)--(e) pass also at
$B_C=B_P=1-10^{-12}$, $L_C=L_P=2+10^{-11}$, with the same numbers of subrectangles; the lower bounds change by less than
$10^{-13}$; hence they hold with $B_C<1<L_C/2$,
as the count requires.

\emph{(f) The gate for $C_{\rm old}$.} Lemma~\ref{lem:cold-gate} holds with
$\theta'=\Bone-10^{-12}$ and the present data:
\[
 6\kappa_1\ell-\tfrac{19}{25}=0.01919,\quad
 \Gamma_{\rm g}(d_{\rm top},\tfrac18)=0.01584,\quad
 \tfrac\ell{d_{\rm top}}-\tfrac15=0.01321,\quad
 \tfrac1{6\kappa_1}-\tfrac\ell{d_{\rm top}}=0.00907,
\]
and in (iii), for $d\in\{19/25,d_{\rm top}\}$, all Bernstein coefficients on
$[0,1/8]\times[0,1/2]$ of $J_o(\theta'-\frac1{200}-E(d,C_{\rm aff}(d)))-\frac{3d}4N_o$ and
of $J_o$ are positive without subdivision; the margins are at least $0.0198$ and
$6.8\cdot10^{-4}$.

\emph{(g) Conductors up to $d_{\rm top}$.} Since $19/25>l_y$, all quantities in
\eqref{eq:reflected-notation} and \eqref{eq:reflected-savings} are affine in $d$ on
$[19/25,d_{\rm top}]$, and $n_0$, $\ell/d$ are monotone. By (e), (f) at both endpoints,
the proof of Corollary~\ref{cor:cnew-edges} gives, for every amplitude class,
\[
 \mathfrak N_d(\mathscr B)\ll Z^{-c_1}(1+H)^{A'}\qquad(19/25\le d\le d_{\rm top}),
\]
with a fixed $c_1>0$; here the buffer is $\zeta_B=10^{-10}$, and there is no contact.

\emph{(h) The inequalities of \cite[Lemma~6.5]{LiuB2}.} At $(\Bone,h_1,\kappa_1)$, with
$b=l_y-l_x$, $M=l_x+l_y$,
\[
 \begin{array}{ll}
 \text{floor \eqref{eq:floor-replaced}, }a=\tfrac{509}{1000},\ \zeta=0:&
   -C_0^\flat-\tfrac9{1000}(1+3\ell)=\tfrac{6878729}{3000000000}=0.0022929\ldots,\\
 \text{geometry \cite[(6.33)]{LiuB2}:}&
   b=0.105125,\ l_y-\ell-\tfrac{11b}6=0.10002,\\
 &6\kappa_1\ell-\tfrac34=0.02919,\quad 2l_y-h_1=0.11954,\\
 &\Bone-0.87=0.00336,\quad \tfrac\ell{h_1}-\tfrac{21}{100}=0.00321,\\
 &\tfrac29-\tfrac\ell{h_1-1/40}=0.00224,\ \tfrac{l_y}{h_1}=0.57357,\\
 \text{direct \cite[Proposition~6.1(4)]{LiuB2}:}&
   k=0,\quad \tfrac{1+3\ell-2M}4=-0.03349,\quad M+\ell-1=0,\\
 &\tfrac{3\ell-1}2=-0.24018,\\
 &G=\tfrac b{12}\ (l_y>\tfrac{11b}6),\quad
   \tfrac56+\tfrac{l_x}6-\tfrac\ell6+\tfrac b{12}=\Bone,\\
 \text{stock, supply, small amplitude:}&\text{(e), (f)},\\
 \text{small parameters \cite[(6.38)]{LiuB2}:}&
   \tfrac{l_y}2-\tfrac{13h_1}{75}-\tfrac1{50}=0.07216>\tfrac1{20},\\
 \text{principal \cite[(6.39)]{LiuB2}:}&
   \Bone>0.87,\ \ l_y/20=0.02329,\ \ h_1/600=0.00135,
 \end{array}
\]
and $G_0=\frac{2b}3-\frac M4=-0.13661\ldots<-\frac{13}{100}$,
$L_0=L_K=\frac{11}{12}-\frac\ell4=\Bone$. The buffers are taken with
\[
 0<\zeta<\frac{0.0022929}{509/1000+4/25}=3.42\cdot10^{-3},\qquad
 \zeta_B=10^{-10}<\frac\ell{21/100}-h_1=0.01242 ,
\]
and $\beta_*(F)\le0.87488664704<(1+\kappa_1)/2$ holds with margin $3.52\cdot10^{-7}$.

\emph{(i) Conclusion.} All margins in (a)--(h) are strict at $\theta=\Bone$. Run the proof
of Theorem~\ref{thm:all-fields} with $B'=\Bone$, with the finite construction there
replaced by the one-stage chain of (a) and the line $g$ of (b), and with (d)--(h) in
place of the limiting inequalities, Corollary~\ref{cor:cnew-edges} and the table there.
If $\beta_*(F)<509/1000$ there is nothing to prove. Otherwise
Proposition~\ref{prop:floor-analytic} applies with $a=509/1000$; the finitely many
endpoint, test-function, height, integration-path and tail losses are chosen after the
strict margins; and for $\beta=\beta_*(F)>\Bone$, $0<\eps_{\rm low}<(\beta-\Bone)/4$,
\[
 |J_\eta(Z)|\ll Z^{C(\Bone)+\eps_{\rm low}},\qquad
 |J_\eta(Z)-f_\eta(Z)|\ll Z^{C(\beta)-m_{\rm save}/2}
\]
for some $m_{\rm save}>0$. The Mellin continuation, the principal box and
\cite[Lemma~7.1]{LiuB2} give $\beta_*(F)\le\max\{\Bone+\eps_{\rm low},
\beta-m_{\rm save}/2\}<\beta_*(F)$, a contradiction. Hence $\beta_*(F)\le\Bone$.
All presentations have $\omega_0=\omega=1$. Descent from
$F=K(\zeta_{12})$ by \eqref{eq:base-change} and the twist \eqref{eq:norm-twist} are as in
Theorem~\ref{thm:all-fields}. Finally $\Bone-B_*<1.9\cdot10^{-5}$ and
$\Btwo-\Bone>1.72\cdot10^{-5}$ by \eqref{eq:intro-boundary} and
$\Btwo=(777-\sqrt{1081})/852$.
\end{proof}

\begin{corollary}[Artin $L$-functions and Dedekind zeta functions]
\label{cor:unconditional-artin}
Let $K$ be a number field, $\rho$ a finite-dimensional continuous representation of
$\mathrm{Gal}(\bar K/K)$ and $t\in\RR$. Then $L_K(s,\rho\otimes(N_K\cdot)^{it})$ has no zeros
in $\Rea s>\Bone$, and
\[
 \operatorname{ord}_{s=1+it}L_K(s,\rho\otimes(N_K\cdot)^{it})=-\dim\rho^{\mathrm{Gal}(\bar K/K)} .
\]
In particular $\zeta_L(s)\ne0$ for $\Rea s>\Bone$ for every number field $L$.
\end{corollary}
\begin{proof}
By Brauer's induction theorem,
\[
 [\rho]=\sum_jn_j[\operatorname{Ind}_{E_j}^{K}\chi_j],\qquad
 L_K(s,\rho\otimes(N_K\cdot)^{it})=\prod_jL_{E_j}(s,\chi_j(N_{E_j}\cdot)^{it})^{n_j},
 \qquad n_j\in\mathbb Z,
\]
with $\chi_j$ ray class characters of finite order of finite extensions $E_j/K$. By
Theorem~\ref{thm:unconditional} and Hecke's theorem, each factor is holomorphic and nonzero
in $\Rea s>\Bone$ away from $s=1+it$, where it has a simple pole if $\chi_j=1$ and is
holomorphic and nonzero otherwise. Frobenius reciprocity gives
\[
 \sum_jn_j\dim\operatorname{Hom}_{E_j}(1,\chi_j)=\dim\operatorname{Hom}_K(1,\rho)\ge0,
\]
which is the order formula; hence there is no zero at $1+it$ either. For $\zeta_L$ take
$K=\QQ$ and $\rho=\operatorname{Ind}_L^{\QQ}1$, or apply
Theorem~\ref{thm:unconditional} with $K=L$, $\chi=1$.
\end{proof}

\begin{remark}[The envelope for one stage]\label{rem:unconditional-limit}
For a stage from $(R_0,0)$, $\lambda(R_0)\le0$ gives $w_b\ge R_0$.
Condition 1 forces
$k>k_*(R_0,0)=(5R_0/4-5/6)/(R_0-1/2)$, so that
\[
 Y(r)<Y_{R_0}(r)
 =\frac{(7-9R_0)(R_0-r)}{R_0(45R_0-30)}
 \qquad(r<R_0).
\]
The one-stage affine envelope is bounded by
$\sup_{2/3<R_0<7/9}Y_{R_0}(r)$. For the line of
Theorem~\ref{thm:unconditional} the fixed comparison gives
$0.87336474286\ldots$, and the strict checks also hold at
$\theta=0.8733647429$, $h=81237421/10^8$
(fourth-edge bound $3.7\cdot10^{-11}$).
\end{remark}

\section{Unitary Hecke characters}
\label{sec:unitary}
In this section, we prove Theorem~\ref{thm:intro-main} for continuous
unitary Hecke characters. We first extend the joint moment induction
of Section~\ref{sec:transfer} to the paired families of \cite{Gao,Hu}.
Subsection~\ref{subsec:descent} then applies abelian base change
and unitary induction to obtain the assertion for Weil representations.

We use the unitary results of \cite{Gao,Hu}. Their precise
paired coefficient family resolves the angular vanishing needed for the theta constant terms. No reduction of a general unitary character to a
finite-order norm twist is made.

Ideal norm twists are normalized by
\begin{equation}\label{eq:norm-twist}
 L_K(s,\eta(N\cdot)^{it})=L_K(s-it,\eta).
\end{equation}
Thus their zeros are translated vertically and a norm-character pole
is at $1+it$.

\subsection{Earlier unitary estimates and their normalization}
\label{subsec:unitary-inputs}
In this subsection, we recall the unitary moment estimates of \cite{Gao,Hu} and fix the paired prime coefficients. Subsection~\ref{subsec:angular}
checks their compatibility with the new joint moment induction.

Proposition~3.2 and Lemma~3.3 of \cite{Hu} supply fixed-type theta
reflection and its gamma-strip estimates. Theorem~4.1,
Lemma~4.3 and Proposition~4.10 of \cite{Hu} supply the marked inverse
moment, its coefficient identity and its canonical energy bound.
Lemma~4.4 of \cite{Hu} supplies the ordinary phase identity.
Theorem~2 and Lemmas~1--2 of \cite{Gao} supply the coefficient-two
ordinary mixed moment, complete extraction and exceptional estimates.
We use these analytic theorems in their stated character families.
The compatibility with the new joint moment induction is proved below.

For a fixed unitary character $\omega_0$, enlarge $S$ to contain
its ramified primes. For a fixed finite group of ray-class characters
$\Theta$, containing the finite transformation characters, write
\[
 \lambda_u=\omega_0\xi_u,\qquad \xi_u\text{ finite order}.
\]
The ordinary prime positions have relative coefficients
\begin{equation}\label{eq:unitary-pairing}
 b_i(p)=\omega_0(p)^{-1}\sum_jc_{ij}\vartheta_{ij}(p),
 \qquad \vartheta_{ij}\in\Theta.
\end{equation}
Thus the actual prime character is finite order:
\[
 b_i(p)\lambda_u(p)=\xi_u(p)\sum_jc_{ij}\vartheta_{ij}(p).
\]
The original full prime ranges, coefficients, coprimality indicators and natural zeros are
retained. The fixed exponent $\kappa_1=374887/500000$ therefore uses
only the known finite-order prime estimate. Its use requires no
inductive hypothesis for an infinite-order prime character.

The mixed ordinary estimate of \cite[Theorem~2]{Gao} is
\begin{equation}\label{eq:unitary-native-mixed}
 \sum_u\mathcal W(u)
 |S_{\omega_1\xi_u,n_1}S_{\omega_2\xi_u,n_2}Q|^2
 \ll Z^{M+\eps}\mathfrak S_J(1+H_{\rm in})^{J'},
 \qquad n_1+n_2+2z\le M.
\end{equation}
The two $\omega_j$ are arbitrary fixed unitary characters; at $z=0$
the ordinary lengths may be arbitrary in the stated bounded ranges.
The excluded inducing-character family is the finite one for $\xi_u$.
For detection use $(\omega_1,\omega_2)=(\omega_0,\omega_0)$;
for the numerator use $(1,1)$. This distinction retains the actual
finite numerator in the Euler quotient of \cite{Hu}.

\subsection{Angular factors and character orientations}
\label{subsec:angular}
In this subsection, we verify the angular Hankel transform and the
character orientations required by the joint moment induction.
Subsection~\ref{subsec:unitary-bound} applies the resulting estimates
to the zero-free theorem.

At a complex place write
\[
 \psi_v(z)=(z/|z|)^{k_v}|z|_v^{i\tau_v}.
\]
The fixed theta coefficient has angular vector
$\boldsymbol\lambda\in\{1,-1\}^{r_F}$.
Choose once between $\psi$ and $\bar\psi$ so that
$\boldsymbol k-\boldsymbol\lambda\ne0$. This is always possible:
$\boldsymbol k-\boldsymbol\lambda$ and
$-\boldsymbol k-\boldsymbol\lambda$ cannot both be zero.
Finite twists preserve this choice.

\begin{lemma}[Angular Hankel multiplier]\label{lem:angular-hankel}
For the complex constituent with normalized inducing exponents
$\{1/6,-1/6\}$, angular mode $m\in\mathbb Z$ and radial unitary
parameter $\tau\in\RR$, the normalized multiplier is
\begin{equation}\label{eq:angular-hankel}
 \mathcal K_{m,\tau}(t)=
 \frac{\Gamma(1/3+|m|/2+t+i\tau)
       \Gamma(2/3+|m|/2+t+i\tau)}
      {\Gamma(1/3+|m|/2-t-i\tau)
       \Gamma(2/3+|m|/2-t-i\tau)}.
\end{equation}
It is holomorphic for $\Rea t>-1/3$, satisfies the meromorphic identity
\[
 \mathcal K_{m,\tau}(t)\mathcal K_{-m,-\tau}(-t)=1,
\]
and has polynomial growth, with every fixed finite number of
$t$-derivatives, on every closed vertical strip in that half-plane.
The polynomial degree can be chosen independently of $m,\tau$; the
bound is in $1+|m|+|\tau|+|\Im t|$. For $m=\pm1$, $\tau=0$, this
is the earlier ratio with arguments $5/6$ and $7/6$.
\end{lemma}
\begin{proof}
The complex Tate factor, in the normalization of
\cite[(2.6)--(2.7), Section 9.2]{Qi}, is
\[
 G_m(s)=i^{|m|}(2\pi)^{1-2s}
          \frac{\Gamma(s+|m|/2)}{\Gamma(1-s+|m|/2)}.
\]
The two inducing characters give
$G_m(1/2+t+i\tau-1/6)G_m(1/2+t+i\tau+1/6)$.
Removing $(-1)^m(2\pi)^{-4(t+i\tau)}$ gives
\eqref{eq:angular-hankel}. Its numerator poles satisfy
\[
 \Rea t=-1/3-|m|/2-j\quad\hbox{or}\quad
 \Rea t=-2/3-|m|/2-j,\qquad j\in\NN\cup\{0\}.
\]
The reciprocal gamma factors are entire. The displayed inversion is
an identity of meromorphic functions. On a fixed closed strip,
Stirling's formula bounds each gamma ratio by a fixed power of
$1+|m|+|\tau+\Im t|$; its exponential factors cancel. The same
argument after logarithmic differentiation, or Cauchy's formula on
a slightly wider strip, proves the derivative bounds. The compact
region not covered by Stirling is bounded because the numerator
poles have a fixed positive separation from the strip.
\end{proof}

The multiplier is realized by actual Weyl-related vectors. Indeed,
$C_c^\infty(\CC^\times)$ lies in the smooth Kirillov model of this
infinite-dimensional generic constituent. Its Weyl action is the
Hankel transform characterized by the local functional equation;
see \cite[(9.1)--(9.3), Theorem 9.5]{Qi}. Thus one may first prescribe
a compact radial test function in angular mode $m$ and then use its actual
Weyl transform. Division by the Mellin transform of a single
Bessel vector is unnecessary.

Applying the multiplier to the rapidly
decaying Mellin transform of the prescribed test, and shifting within
$\Rea t>-1/3$, gives the earlier compact-strip and discarded-tail
bounds, with polynomial height orders. For several complex places
one takes products before the common integral over norm fibers. The original
relative radial parameters remain fixed; the common Mellin parameters of the test functions
used in the new Poisson estimate are ideal-norm modes only. The orders
depend on the field and finite recursion, whereas their norm
exponents are unchanged.

The inverse presentations form the paired class of \cite{Hu}
\begin{equation}\label{eq:oriented-unitary-family}
 \mathcal X_u=\{\theta\chi_u,\theta\bar\chi_u:\theta\in\Theta\}
 \cup\{\psi\theta\bar\chi_u,\bar\psi\theta\chi_u:
                                      \theta\in\Theta\}.
\end{equation}
After conjugating the entire expression in the initial inverse transformation,
the fixed character factors are
\begin{equation}\label{eq:oriented-canonical-class}
 \xi\in\Theta\cup\psi\Theta.
\end{equation}
Consequently the theta period character $\bar\Lambda\xi$ has
angular vector $-\boldsymbol\lambda$ or
$\boldsymbol k-\boldsymbol\lambda$, each nonzero at some place.
The Jacquet characters at infinity are radial. Both weighted theta
constant terms vanish by rotation, for the chosen vector and its
actual Weyl transform. The conjugate canonical family conjugates
its coefficient, theta representation and character orientation together;
it does not introduce $\bar\psi$ as a new fixed character factor of $C$.
This is the role of the orientation convention in \cite{Hu}.

\begin{proposition}[Joint moments for the paired unitary family]
\label{prop:unitary-joint}
Let $\mathcal F_\omega$ and $\beta_\omega$ be as in
\eqref{eq:unitary-working-family}--\eqref{eq:unitary-zero-supremum},
and suppose $\beta_\omega\ge51/100$.
The moment conclusion of Theorem~\ref{thm:joint-fields}, with
arbitrarily small fixed positive margins, holds for the paired
presentations \eqref{eq:oriented-unitary-family} associated with
$\psi\in\mathcal F_\omega$. The ordinary half uses
\eqref{eq:unitary-pairing}. All numerical length conditions are
unchanged; constants and finite seminorm orders may depend on the
fixed infinity type.
\end{proposition}
\begin{proof}
Write $C=\bar\Lambda\gamma_2$ and
$\xi\in\Theta\cup\psi\Theta$. The initial inverse transformation of \cite{Hu}
has coefficient
\[
 C(n)\xi(n)\chi_n(k)\chi_n(f)^4M_I(n)W(Nn/X).
\]
On the coprime squarefree support, complete-factor selection gives
\[
 \begin{aligned}
 C(dn)\xi(dn)
 &=C(d)\xi(d)C(n)\xi(n)\chi_n(d)^4\omega(d,n),\\
 N'&=N-u',\qquad K'=M+4u',\qquad N'-z'=N-z.
 \end{aligned}
\]
Here $\omega$ is a finite ray-class character expansion. Thus the
remaining fixed character is $\xi(n)$ and every original prime
coefficient is retained.

Lemma~\ref{lem:local-conversion} and the inverse calibration
of \cite[(4.8)--(4.9) and Lemma~4.3]{Hu} give
\[
 C\xi\longmapsto\mu_F\xi G_0\longmapsto C\xi
 \quad\text{up to fixed finite ray-class characters},
\]
where $G_0$ is a fixed finite ray-class character expansion. In particular,
\[
 \xi\bar\chi_y,\quad\bar\xi\chi_y\in\mathcal X_y.
\]
The common-divisor and Euler-restoration factors satisfy
\[
 |\xi(d)|^2=1_{(d,\mathfrak f_\xi)=1}\le1,\qquad
 \sum_{Nd\le X}\frac1{Nd}\ll_F1+\log X,\qquad
 \sum_{J\subseteq I}\ \sum_{\operatorname{rad}(d)\mid g}\frac{|a(d)B_J(d)|}{\sqrt{Nd}}
       \ll_{F,\eps,I}(Ng)^\eps.
\]
Hence Proposition~\ref{prop:selected-poisson} and
\eqref{eq:marked-restoration} preserve the same paired family and
unrestricted restored quotient. The angular calculation preceding
this proposition gives
\[
 \operatorname{ang}(\bar\Lambda\xi)
 \in\{-\boldsymbol\lambda,\boldsymbol k-\boldsymbol\lambda\}
 \subset\mathbb Z^{r_F}\setminus\{0\},\qquad
 \operatorname{CT}(v)=\operatorname{CT}(wv)=0,
\]
for the chosen vector and its actual Weyl transform.

For the ordinary factors, put $\lambda_j=\omega_j\xi_u$ and define
\[
 \mathcal C^u_{\omega_1,\omega_2}(m;X,Y)
 =\sum_{ab=m}\frac{\lambda_1(a)\lambda_2(b)}{\sqrt{Nm}}
              W_1(Na/X)W_2(Nb/Y).
\]
The normalized ordinary product is
$\sum_m\sqrt{Nm/(XY)}\,\mathcal C^u_{\omega_1,\omega_2}(m;X,Y)$.
The allocation $D_1=(a,D)$, $D_2=D/D_1$ gives the exact extraction identity of \cite[Lemma~1]{Gao}, with all zero extensions retained:
\[
 \mathcal C^u_{\omega_1,\omega_2}(Dn;X,Y)
 =\frac{\xi_u(D)}{\sqrt{ND}}\sum_{D_1D_2=D}
 \omega_1(D_1)\omega_2(D_2)
 \mathcal C^{u;(a,D_2)=1}_{\omega_1,\omega_2}
       (n;X/ND_1,Y/ND_2).
\]
Expand its restriction by M\"obius inversion before positivity.
For equal twists the fixed factor is $\omega_0(D)$; for unequal
twists retain both displayed factors. Lemma~4.4 of \cite{Hu} preserves
\begin{equation}\label{eq:paired-live-prime-identity}
 b_i(p)\omega_0(p)\xi_u(p)
 =\xi_u(p)\sum_jc_{ij}\vartheta_{ij}(p)
\end{equation}
under extraction, the two finite transforms and whole-product
conjugation. In the coefficient-two range apply
\eqref{eq:unitary-native-mixed} with equal twists for detection and
with $(1,1)$ for the numerator. An enhanced ordinary width in the
short count uses the preceding joint rectangle.

For exceptional parameters, absorb norm powers into the tests and
use the finite-order estimate. In the remaining case $\lambda$ is
not a norm character. Its Hecke function is entire, and Mellin
inversion on $\Rea s=0$ gives
\[
 \begin{aligned}
 X^{-1/2}\sum_{(a,\mathfrak r)=1}\lambda(a)W(Na/X)
 &=\frac1{2\pi i}\int_{(0)}
       L_F^{(\mathfrak r)}(s,\lambda)\widehat W(s)X^{s-1/2}\,ds,\\
 \left|X^{-1/2}\sum_{(a,\mathfrak r)=1}\lambda(a)W(Na/X)\right|
 &\ll X^{-1/2}(N\mathfrak r)^\eps p_J(W)(1+|t|)^A.
 \end{aligned}
\]
Here $L_F^{(\mathfrak r)}$ omits the primes dividing $\mathfrak r$. The exceptional estimate of \cite[Lemma~2]{Gao}
therefore applies with the same normalized exponent.

The live prime characters are finite twists of the common moving
character. Take the buffered maximum over
\eqref{eq:detector-paired-class} and the actual height windows.
Canonical conjugation sends either sign to a fixed factor in
$\Theta\cup\psi\Theta$. A witness in the other anchor is rebased
with its actual prime factors as in Proposition~\ref{prop:detector}.
In the packed ordinary step the second correlation gives the phases
$\chi_I(j)$ and $\overline{\chi_J(-j)}$ in the two sides. On taking
the second absolute value, whole conjugation aligns the sign, since
$\chi_J(-1)=1$. The fixed unit and ray factors are in $\Theta$ and
the packed parameter is still a single moving sextic parameter.
The paired transformations, \eqref{eq:paired-live-prime-identity}
and the packed phase identify the family required by (H4). The short
counts invoke only preceding-stage rectangles in this family.
Choose the common test measures before the arithmetic indices and apply
Theorem~\ref{thm:joint-fields}.
\end{proof}

\begin{corollary}[The strict curved quota in the paired family]
\label{cor:curved-joint-width}
Fix $F\supset\mu_{12}$, a paired family as in
Proposition~\ref{prop:unitary-joint}, and a compact interval
$I\subset[367/500,7/9)$. In the same contradiction regime,
the inverse and the equal-anchor ordinary moments
of Subsection~\ref{subsec:joint-ranges} hold for
\[
 r\in I,\qquad P<r,\qquad S<\frac{1-r}{2}+G(r).
\]
The estimates hold for the original complete prime lists and each
fixed finite disjoint refinement as in
Lemmas~\ref{lem:anc-prime-refinement}--\ref{lem:anc-refined-short}. They are uniform in common excluded ideals
of any fixed polynomial norm cap and have the stated polynomial
height and fixed-type uniformity, for fixed positive margins
to the two boundaries.
\end{corollary}
\begin{proof}
Approximate $G$ by Proposition~\ref{prop:scalar-attainment},
taking the finite step small enough for $u\le1/100$.
Proposition~\ref{prop:unitary-joint} and
Theorem~\ref{thm:joint-fields} supply each strict child range
in succession. Choose the approximation error and endpoint
decrements below the prescribed width margin. At the left
endpoint $367/500$, a slightly larger radius in the finite
construction supplies the required bound by shortening,
using continuity of $(1-r)/2+G(r)$. A finite cover of $I$
with the same margins yields the uniform statement.
\end{proof}

\subsection{The improved half-plane}
\label{subsec:unitary-bound}
In this subsection, we prove the unitary zero-free theorem by combining
Subsections~\ref{subsec:unitary-inputs} and~\ref{subsec:angular} with
the finite comparisons of Section~\ref{sec:whole-positive}.

\begin{theorem}[Unitary Hecke characters]\label{thm:unitary}
For every number field $K$ and every continuous unitary Hecke character $\omega$,
\begin{equation}\label{eq:full-unitary-bound}
 \boxed{L_K(s,\omega)\ne0\qquad(\Rea s>B_*).}
\end{equation}
The only possible pole in this half-plane is the simple pole at
$1+it$ when $\omega=(N\cdot)^{it}$.
\end{theorem}
\begin{proof}
Work first over $F\supset\mu_{12}$ and fix a unitary $\omega$.
Use the family \eqref{eq:unitary-working-family}.
Put $\beta=\beta_\omega$. The result of \cite{Gao} gives $\beta\le B_2$.
For each fixed target orient its canonical class as in
\eqref{eq:oriented-canonical-class}. This changes no zero real part.
The finite numerator and the paired finite prime characters are in
the finite-order subfamily. Their fixed exponent is $\kappa_1$.

Suppose $\beta>B_*>51/100$. Choose $B_*<B'<B<\beta$, with $B'$ sufficiently
close to $B_*$. The inequalities of Subsection~\ref{subsec:sufficiency}
and Proposition~\ref{prop:scalar-attainment} give a finite rational
moment construction with strict margins at $B'$. Apply
Proposition~\ref{prop:unitary-joint} to every stage. The native ordinary
moments up to coefficient two are those of \cite{Gao}, with equal unitary
twists for detection and the finite instance for the numerator.
The larger marked widths use the preceding joint rectangles supplied
by the repaired induction. The Euler quotient of \cite{Hu} is
\[
 \mathscr F_{u,\psi}(s,w,z)=\zeta_F^S(6z)
  \frac{L_F^S(w,\chi_u)}{L_F^S(s,\psi\bar\chi_u)}
                   H_{u,\psi}(s,w,z).
\]
Thus the new scalar counts and numerator estimates apply to the
actual characters, including all local correction terms. The fixed
floor $a=509/1000$ is supplied by the paired-unitary case
of Proposition~\ref{prop:floor-analytic}, with $\beta=\beta_\omega$.
The limiting floor margin is greater than $0.00125075$. Direct, reference, tail and
principal-factor margins are strict after replacing $B'$ by $B$.
Lemma~6.1 of \cite{Hu} gives the nonzero principal factor with unitary target
phases; Section~3 of \cite{Gao} verifies compatibility with this comparison.

Fix the numerical margins, finite depths and original prime
partition before the target and its finite twists. The later
arithmetic data determine finite seminorm orders and height degrees.
For an error $Z^{C(\beta)-2\eta}(1+H)^{A_\psi}
+Z^{D_\psi}H^{-N}$, choose
\[
 H=Z^{t_\psi},\quad
 0<t_\psi<\frac{\eta}{2(1+A_\psi)},\quad
 N>\max\left\{0,\frac{D_\psi-C(\beta)+\eta}{t_\psi}\right\}.
\]
Then both error terms are $\ll_\psi Z^{C(\beta)-\eta}$.
The numerical saving $\eta>0$ is common to the family, whereas
constants and sufficiently large thresholds may depend on the
fixed target. The Mellin identity of \cite{Hu} for the whole principal term
therefore continues a nowhere-vanishing holomorphic numerator divided by
$L_F^S(s,\psi)$ to
\[
 \Rea s>\max\{B,\beta-\eta\}<\beta
\]
for every $\psi\in\mathcal F_\omega$. More precisely, the
continued function is
\[
 e^{(s-5/6)^2}\frac{H_\psi^S(s)}{L_F^S(s,\psi)},
 \qquad H_\psi^S(s)\ne0,
\]
by the principal-factor estimate of \cite[Lemma~6.1]{Hu}. Thus a zero of the denominator
would give a pole of a holomorphic function. Omitted finite Euler zeros
lie on $\Rea s=0$; norm poles are zeros of the reciprocal.
This contradicts the definition of $\beta$. Hence $\beta\le B_*$.
For general $K$ descend from $K(\zeta_{12})$ by the next theorem.
\end{proof}

\subsection{Abelian base change and Weil representations}
\label{subsec:descent}
In this subsection, we apply abelian base change to descend the
unitary bound of Subsection~\ref{subsec:unitary-bound}. We then use
unitary induction and Frobenius reciprocity to deduce the result
for finite-dimensional unitary Weil representations.

\begin{theorem}[Unitary descent]\label{thm:unitary-descent}
Let $F/K$ be finite abelian and $0<B<1$. If every unitary Hecke
$L$-function over $F$ is nonzero for $\Rea s>B$, apart from its
possible norm-character pole, the same statement holds over $K$.
\end{theorem}
\begin{proof}
For a unitary character $\chi$ of $K$, put
$\chi_F=\chi\circ N_{F/K}$. Artin formalism for the induced
one-dimensional representation gives
\begin{equation}\label{eq:base-change}
 L_F(s,\chi_F)=\prod_{\omega\in\widehat{\mathrm{Gal}(F/K)}}
                         L_K(s,\chi\omega).
\end{equation}
This identity includes the ramified local factors. If $\chi$ is not a
finite-order character times a norm power, none of the factors on the
right is a norm character; all are entire. Hence a zero of $L_K(s,\chi)$
would give a zero of the left-hand side. Moreover,
\[
 \chi\circ N_{F/K}=(N_F\cdot)^{it}
 \ \Longrightarrow\
 \chi(N_K\cdot)^{-it}|_{N_{F/K}C_F}=1
 \ \Longrightarrow\
 \chi=\eta(N_K\cdot)^{it},\quad\eta\text{ finite order},
\]
since $N_{F/K}C_F$ has finite index in $C_K$. Thus the left-hand
side has no pole that could cancel the zero.

If $\chi=\eta(N\cdot)^{it}$ with $\eta$ finite order, use
\eqref{eq:norm-twist} and the finite-order version of
\eqref{eq:base-change}. For $B<\Rea s<1$ no factor has a pole. On
$\Rea s=1$, use the classical nonvanishing theorem for Hecke
$L$-functions, with the principal pole permitted. For $\Rea s>1$,
absolute convergence of the Euler product gives nonvanishing.
\end{proof}

In particular $F=K(\zeta_{12})$ is sufficient for descent. This reduces
the field-generality issue to the analytic argument over totally
complex fields containing $\mu_{12}$; it does not eliminate the
infinite-order part of a target character.

\begin{corollary}[Unitary Weil representations]\label{cor:weil}
For every finite-dimensional continuous unitary representation $r$
of the global Weil group $W_K$, $L_K(s,r)$ has no zeros in
$\Rea s>B_*$. Its pole order at $1+it$ equals
$\dim\operatorname{Hom}_{W_K}((N\cdot)^{it},r)$.
\end{corollary}
\begin{proof}
Use the unitary induction and full local-factor identities of
Sections~9.1--9.2 of \cite{Hu} to obtain an identity of virtual representations
\[
 [r]=\sum_j n_j[\operatorname{Ind}_{W_{E_j}}^{W_K}\omega_j],
 \qquad n_j\in\mathbb Z,\quad \omega_j\text{ unitary},
\]
and hence
\[
 L_K(s,r)=\prod_jL_{E_j}(s,\omega_j)^{n_j}.
\] Theorem~\ref{thm:unitary} makes every factor
nonzero away from its norm pole. Since $(N_K\cdot)^{it}|_{W_{E_j}}=(N_{E_j}\cdot)^{it}$,
Frobenius reciprocity gives
\[
 \sum_j n_j\dim\operatorname{Hom}_{W_{E_j}}
       ((N_{E_j}\cdot)^{it},\omega_j)
 =\dim\operatorname{Hom}_{W_K}((N_K\cdot)^{it},r)\ge0.
\]
Equivalently,
\[
 \operatorname{ord}_{s=1+it}L_K(s,r)
 =-\dim\operatorname{Hom}_{W_K}((N_K\cdot)^{it},r)\le0.
\]
Hence no zero occurs at a norm-character pole either. If $r$ factors through
a finite quotient, Brauer's induction theorem gives the identity with
$\omega_j$ of finite order (times $(N\cdot)^{it}$), and
Theorem~\ref{thm:all-fields} replaces Theorem~\ref{thm:unitary}. By Hecke's
theorem, $L_{E_j}(s,\eta_j(N\cdot)^{it})$ with $\eta_j$ of finite order is
entire unless $\eta_j=1$, when it equals $\zeta_{E_j}(s-it)$, holomorphic
except for a simple pole at $s=1+it$. Thus each factor is holomorphic and
nonzero in $\Rea s>B_*$ away from $1+it$, and the order computation above
applies.
\end{proof}

\clearpage
\appendix

\section{Analytic estimates for the ordinary assembly}
\label{sec:ordinary-analytic}

\subsection{The two reference estimates}

Let $\psi_1,\psi_2$ be fixed unitary Hecke characters of a fixed number
field $F$. Absorb their norm powers into independent real heights
$v_1,v_2$, so that each $\psi_j$ is principal or has an entire
$L$-function. Put $V_j(x)=W_j(x)x^{iv_j}$ for fixed compactly supported
smooth $W_j$. In the sum
\[
 \mathcal R(X_1,X_2)=
 \sum_{\substack{\mathfrak a_1,\mathfrak a_2\\
          \mathfrak a_1\mathfrak a_2\ \mathrm{cube\mbox{-}free}}}
   \psi_1(\mathfrak a_1)\psi_2(\mathfrak a_2)
   V_1(\N\mathfrak a_1/X_1)V_2(\N\mathfrak a_2/X_2),
\]
allow at each prime dividing a common ideal $\mathfrak R$ any prescribed
set of residual valuation pairs $(i,j)$ with $i+j\le2$.
All these sets and finite ramification data are the same in the two
arms. At a ramified prime the local polynomial has the actual
coefficients of the two zero-extended characters.

\begin{lemma}[Centered cube-free reference]\label{lem:anc-centered}
Suppose $X_1X_2=Y_1Y_2=T$ and write
\[
 L=\min(X_1,X_2,Y_1,Y_2)\ge1,\qquad
 D_0=\max(X_1,X_2,Y_1,Y_2).
\]
For $p_J(W)=\max_{0\le j\le J}\|W^{(j)}\|_\infty$, one has
\[
 |\mathcal R(X_1,X_2)-\mathcal R(Y_1,Y_2)|
 \ll_\eps T L^{-2/3}(\N\mathfrak R)^\eps
       (1+\log(2D_0))^{C}p_J(W_1)p_J(W_2)(1+|v_1|+|v_2|)^J .
\]
The constants are uniform in the prescribed residual sets. Division by
$\sqrt T$ gives the corresponding assertion for the centrally
normalized sums.
\end{lemma}

\begin{proof}
Write
\[
 F_j(Q)=\sum_{\mathfrak a}\psi_j(\mathfrak a)V_j(\N\mathfrak a/Q).
\]
Mellin inversion and the shift to $\Rea s=1/3$ give
$F_j(Q)=m_jQ+O(Q^{1/3})$. Here
\[
 m_j=\operatorname{Res}_{s=1}L_F(s,\psi_j)
              \int_0^\infty V_j(x)\,dx .
\]
The polynomial vertical bound for the fixed Hecke $L$-function and
integration by parts in $V_j$ give the stated polynomial height and
seminorm dependence. Also $F_j(Q)\ll Q$ by direct ideal counting and
compact support, including $Q<1$. Thus for $Q_1,Q_2>0$,
\[
 |F_1(Q_1)F_2(Q_2)-m_1m_2Q_1Q_2|
 \ll Q_1Q_2\sum_{j=1}^2\min(1,Q_j^{-2/3})
\]
with the same test factors.

At a prime outside $\mathfrak R$, use $x=\psi_1(\mathfrak p)
(\N\mathfrak p)^{-s_1}$ and $y=\psi_2(\mathfrak p)
(\N\mathfrak p)^{-s_2}$. The convolution multiplier after dividing
by both ordinary Euler factors is
\[
 (1-x)(1-y)(1+x+y+x^2+xy+y^2)
 =1-x^3-x^2y-xy^2-y^3+x^3y+x^2y^2+xy^3 .
\]
At a prime of $\mathfrak R$ multiply the prescribed local polynomial by
the inverses of the ordinary local Euler factors, with the actual
ramified conventions. Call the resulting global convolution
coefficients $h(\mathfrak d_1,\mathfrak d_2)$, and put
$D_j=\N\mathfrak d_j$. In both arms one can restrict the convolution
to $D_j\le C_W D_0$ by the compact support. The subtracted products
$m_1m_2T/(D_1D_2)$ cancel term by term in this common truncation.
For both arms the remaining error is bounded by
$T L^{-2/3}(D_1D_2)^{-1/3}$ times the test factors. Finally,
\[
 \sum_{D_1,D_2\le C_W D_0}
      \frac{|h(\mathfrak d_1,\mathfrak d_2)|}{(D_1D_2)^{1/3}}
 \ll_\eps (\N\mathfrak R)^\eps
 \prod_{\N\mathfrak p\le C_W D_0}
        \bigl(1+O((\N\mathfrak p)^{-1})\bigr)
 \ll_\eps(\N\mathfrak R)^\eps(1+\log(2D_0))^{C}.
\]
Indeed the first nonconstant term outside $\mathfrak R$ has degree
three. At $\mathfrak p\mid\mathfrak R$ the absolute local norm is
bounded by a fixed constant times $1+O((\N\mathfrak p)^{-1/3})$,
whose product is $O_\eps((\N\mathfrak R)^\eps)$ after absorbing the
finitely many small primes. The first log tests are admissible since
$W_j(x)\log x$ has the same smooth compact support.
\end{proof}

\begin{lemma}[The positive short reference]\label{lem:anc-short-reference}
Let $F\supset\mu_{12}$, let the ordinary scales have exponents $x,y$,
and let $W$ be the total prime width. On the regular inducing rows of
a smooth ball of exponent $V$, the unrestricted mixed energy with
$x\le\ell$ is $O_\eps(U^{V+\eps})$ whenever $4(\ell+W)<V$ with
fixed margin. This estimate has the stated norm-test and height
dependence, and permits the original pure coprimality masks.
\end{lemma}

\begin{proof}
For the centrally normalized ordinary sums $A_x,A_y$ and the
prime product $Q$, use Cauchy in the starred row set:
\[
 \sum^{*}|A_x A_y Q|^2
 \le\biggl(\sum^{*}|A_x^2Q^2|^2\biggr)^{1/2}
     \biggl(\sum^{*}|A_y|^4\biggr)^{1/2}.
\]
Use the unmarked fourth of \cite{LiuB2,Gao} with the actual
fixed anchor and height in the second factor. In the first,
apply the positive row lift of \cite[Lemma~12.1]{NF3} in the
finite unit and ray charts, then expand the labeled ideals of
$|A_x^2Q^2|^2$. The Kummer period on a fixed chart divides the
radical of their product times a fixed ideal. Its norm is
$\ll U^{4(x+W)}$. Absolute coefficient bounds allow the fixed column
masks to remain in the expanded sum. The natural Kummer zeros
are part of its local periodic functions. Orbit Poisson in these
charts is as in \cite[Section~8 and Lemmas~12.9--12.10]{NF3}. For a nonzero
dual vector, the norm of its nonzero algebraic frequency is
$\gg_F(\N\mathfrak m)^{-1}$ for a period ideal $\mathfrak m$.
Compact norm-one charts give scaled archimedean frequency
$\gg_F (U^V/\N\mathfrak m)^{1/[F:\mathbb Q]}$ in at least one
coordinate. The strict gap allows enough integrations by parts to
pay all polynomial column counts and the sum over the dual lattice.

At zero frequency the signed exponents at a good prime must sum to
zero modulo six. One occurrence in an ordinary or a marked slot
has nonzero exponent. Each nonconstant local contribution thus
has at least two occurrences, and the normalized geometric sum
of its absolute values is $O((\N\mathfrak p)^{-1})$. Euler
multiplication over primes of norm $U^{O(1)}$ bounds the diagonal
mass by $O_\eps(U^\eps)$. Fixed bad-prime packets have bounded
local mass. The zero term contributes $O_\eps(U^{V+\eps})$.
This argument includes repeated labels in the short fourth.
\end{proof}

\subsection{Cube-free kernels and the second correlation}
\label{subsec:anc-packing}

Let $F\supset\mu_{12}$ and enlarge the fixed set $S$ as in
\cite[Lemma~3.4]{NF3}. Write $R=\mathcal O_{F,S}$ and
$\Gamma=(R^\times)^6$. An exterior ideal has one allowed generator modulo
$\Gamma$. These generators multiply modulo $\Gamma$ and give symmetric
sextic reciprocity. Each nonzero frequency class modulo $\Gamma$ is an
allowed generator times a member of $R^\times/\Gamma$. We keep this finite
packet as a finite collection of coefficient characters. In particular
multiplication of a frequency by the allowed generator of an exterior
ideal is an injection on classes modulo $\Gamma$ and multiplies its
exterior norm by the norm of the ideal.

Consider a root of free row width one and total column width $A$. The two
ordinary profiles may have separate fixed characters and norm heights.
Both ordinary factors have the same moving sextic feature. The prime
slots are those of \eqref{eq:theta-class}, with their actual bounded
coefficients. At the cube-free stage the full product moduli have
valuations in $\{0,1,2\}$. We keep the equal-product difference of the
original and reference arms, including their scale phases, on each full
column. For the two long arms let $\ell_{\mathrm{ref}}$ be the
common lower bound on the four scale exponents at the
cube-free signed root.

\begin{lemma}[Cube-free restoration over exterior ideals]
\label{lem:anc-cubefree}
Both cube-free comparisons use central kernels of bounded absolute
mass, with absolute mass depending on the fixed slot list and
coefficient bounds. The kernels preserve the two independent profiles,
the equal-product identity and the natural zero extensions.
\end{lemma}

\begin{proof}
Give each original prime slot one formal variable $w_i$ with $w_i^2=0$.
This relation is imposed across the whole Euler product, before taking
the coefficient in which each prescribed slot occurs once. At a good
prime write $x,y$ for its two ordinary positions and set $w_i=0$ in the
local polynomial if the prime is outside slot $i$'s pool. The two local
series are
\[
 U_{\mathfrak p}=(1-x)^{-1}(1-y)^{-1}\prod_i(1+w_i),\qquad
 R_{\mathfrak p}=1+x+y+x^2+xy+y^2+\sum_iw_i.
\]
Thus the restricted series allows a total ordinary valuation at most
two and permits at most one mark, disjoint from both ordinary positions.
The identities $R_{\mathfrak p}=(R_{\mathfrak p}/U_{\mathfrak p})U_{\mathfrak p}$
and $U_{\mathfrak p}=(U_{\mathfrak p}/R_{\mathfrak p})R_{\mathfrak p}$
are formal power series identities. In both kernels the unmarked part
starts in degree three beyond its constant. All nonconstant terms
containing a mark have total degree at least two.

In the absolute central norm, $|x|,|y|\le(\N\mathfrak p)^{-1/2}$
and $|w_i|\ll(\N\mathfrak p)^{-1/2}$ on its annulus. The unmarked inverse is expanded geometrically after a
fixed small-prime cutoff. Enlarge the excluded set once to
include those primes. To recover their moment terms, prescribe the
two ordinary valuations $v_1,v_2$ at each newly excluded prime
$\mathfrak p$. Keep the literal character factors of the extracted
powers as row scalars, including their zeros, and divide the
two scales by $(\N\mathfrak p)^{v_1}$ and $(\N\mathfrak p)^{v_2}$
in both rectangles. The absolute central mass at those primes is
bounded by $\prod_{\mathfrak p}(1-(\N\mathfrak p)^{-1/2})^{-2}$
over this fixed finite set. Thus the exact mask and equal-product
identity survive the restoration. The marked inverse is a finite
nilpotent expansion. Every live prime window of fixed
positive width eventually lies above the cutoff, so the
geometric majorants there are uniform. If
$m_{\mathfrak p}$ slots are active at $\mathfrak p$, the absolute local
mass of either kernel is therefore
\[
 1+O\bigl((\N\mathfrak p)^{-3/2}
             +m_{\mathfrak p}^2(\N\mathfrak p)^{-1}\bigr).
\]
Here the constants may depend on the fixed coefficient bounds and the
finite slot list. The second term has bounded sum, by
$m_{\mathfrak p}^2\le (\#\mathrm{slots})m_{\mathfrak p}$ and
$\sum_{\mathfrak p\text{ in one pool}}(\N\mathfrak p)^{-1}\ll_F1$.
The ordinary sum converges absolutely. The finite excluded set is
retained as its actual deletion or bounded local factors.

After coefficient extraction, a monomial fixes some of the original
slots and shifts each ordinary coordinate by its own ideal factor.
These shifts divide the scales of the two arms by the same respective
norms. Their Mellin weights retain the central normalization and the
original height in each coordinate. The common character factor on the
extracted ideals has modulus at most one, including its literal zeros.
Extra zero masks are imposed before the local identities, or expanded
exactly by M\"obius inversion, with subpower divisor mass. Thus the
common prime coefficients or natural zeros do not require enlarging the
local support. Minkowski's inequality with the above absolute masses
completes both comparisons.
\end{proof}

Apply Lemma~\ref{lem:anc-short-reference} first to unrestricted
products. Its positive row lift retains the column masks. The short
reference for cube-free products then follows from the kernel $R_{\mathfrak p}/U_{\mathfrak p}$
of Lemma~\ref{lem:anc-cubefree}: all remaining ordinary scales
decrease. For the main moment use the opposite kernel
$U_{\mathfrak p}/R_{\mathfrak p}$ before making any signed comparison.
On each resulting cube-free family, use the short reference if one
ordinary scale is at most $U^{\ell_{\mathrm{ref}}}$. Otherwise form
a fresh reference of the same scale product, with minimum scale
$U^{\ell_{\mathrm{ref}}}$. The lower bound on the four scales
holds at the start of each new signed correlation.

\begin{proposition}[The packed regular terminal]\label{prop:anc-packing}
Let $u>0$ be the width selected from the live prime positions when the
selection fills, with mesh error $O(\eta)$. Put $H_0=1-6u$. Suppose the
regular positive leaves from the original arm, with their actual
componentwise shortened scales and surviving subproducts, satisfy the
following bound over a ball of exponent $M$:
\begin{equation}\label{eq:anc-packing-terminal}
 \mathcal L(M)\ll_\eps
 U^{M+u-\rho+(5/6)(H_0-M)_++\eps},\qquad 0<\rho\le u.
\end{equation}
Assume $4(\ell_{\mathrm{ref}}+W)<H_0$, where $W$ is the total live
prime width, for Lemma~\ref{lem:anc-short-reference}.
The constants are uniform in the leaves' fixed profile seminorms and
polynomially in their independent heights. For an exhausted selection the
unmarked estimate suffices. In the signed correlation, the two regular
sides then meet their original exponent allowances. For the fixed-inducing
sides and the origins it suffices that
\begin{equation}\label{eq:anc-packing-gaps}
 A+3u<\frac56+\ell_{\mathrm{ref}},\qquad A+4u<1,\qquad 6u<1.
\end{equation}
Use Lemma~\ref{lem:anc-centered} with $\delta=2/3$ on the fixed
packets. Lemma~\ref{lem:anc-cubefree} supplies both cube-free restorations,
with the same fixed unit and ray packets.
\end{proposition}

\begin{proof}
Use the unrestricted positive row lift of \cite[Lemma~12.1]{NF3}. Its
integration over the compact norm-one quotient precedes orbit Poisson.
After cube-free restoration, frame each signed root with its actual
component scales and retained prime positions. In this proof $A$ is the
full-product dyadic exponent on that root, bounded by the original cap.
The compact profile supports put the two rectangles of the signed root
in the same fixed-factor product annulus. The gaps
\eqref{eq:anc-packing-gaps} persist under this shortening.
The first complete-product formula is \cite[(12.2)]{NF3}. Write
$C,D$ for the complete common parts of the two column moduli,
$c=\log_U\N C$, $d=\log_U\N D$, and $p$ for their common radical
width. Let $r$ be the squarefree product of the primes where the two
valuations differ, and $e$ the divisor in the common complementary
coprimality expansion. Put $q=\log_U\N(er)$. The retained first
frequency has width
\[
 k_1=2A-c-d+q-1-t,\qquad t\ge-O(\eta),
\]
where the loss includes the logarithmic dyadic enlargements and the
fixed cutoff padding. Complete the squarefree M\"obius expansion before positivity.
The artificial divisor occurs through its M\"obius sign and
one divisibility indicator in each column. Apply Cauchy's
inequality jointly in this seed and the nonzero first
frequency after the common kernel separation. Each resulting
squared norm carries the seed with weight one.

Let $\xi_r$ denote the actual primitive common quotient character.
By the CRT in \cite[(12.2)]{NF3}, the additional column factors on the
left and right are respectively
$\chi_I(er)\xi_r(I)$ and $\chi_I(er)\overline{\xi_r(I)}$. On supported
columns these are $\chi_I(V_C)$ and $\chi_I(V_D)$, where the exponents
at a prime of $r$ are $(1+i-j)\bmod6$ and $(1+j-i)\bmod6$ for the
left and right common valuations $i,j\in\{1,2\}$. Both include the
$e$-part. Thus active pairs $(2,1),(1,2)$ have exponents $(2,0),(0,2)$
and
\begin{equation}\label{eq:anc-packing-first}
 q_C:=\log_U\N V_C=q+c-d,\qquad
 q_D:=\log_U\N V_D=q+d-c.
\end{equation}
The exponent-zero primes remain genuine natural holes on the corresponding
columns. All products on supported columns use symmetric reciprocity
with the finite unit character of the frequency included. The
presentation on the supported ideals and its packed presentation have
the same primitive inducing character after common finite deletions.

In each first Cauchy norm separately, allocate its common factor
among the two ordinary positions and the marked positions. There are
divisor-many genuine allocations. Select a complete subproduct of
the slots common to that signed pair of actual width $u'=u+O(\eta)$, or take all of
them at exhaustion. For a selected tuple of ideal product $\Delta$,
CRT gives the fourth-power Gauss shift on the whole residual column,
with its fixed finite unit characters. This is the tame identity
$\mathcal G(\Delta I,h)=\mathcal G(\Delta,h)\mathcal G(I,\Delta^4h)$
on $(I,\Delta)=1$, using allowed generators. Indeed the CRT cross
factor is $\chi_I(\Delta)^2$ and the fourth-power frequency shift
contributes $\overline{\chi_I(\Delta)}^4=\chi_I(\Delta)^2$ on units.
On the original forbidden locus the transferred Gauss factor is zero:
a prime of $\Delta$ dividing the residual cube-free column has
modulus valuation one or two, whereas its shifted frequency valuation
is at least four. Only the genuine supported assignments are used
before this identity. The residual seed is obtained by removing the
primes of $\Delta$ from the first squarefree seed. For fixed extracted tuple and retained seed, the original seed
has at most $2^{\#\{\text{selected slots}\}}$ preimages.

In the first bridge the central factor $1/\sqrt{\N I}$ on the full
column contributes $1/\sqrt{\N\Delta}$ to each extracted tuple. The
sum of the squared extracted coefficients is $U^{O(\eps)}$ by the
fixed prime-position counting bounds. Its remaining frequency is
$\Delta^4h$. At any nonzero resulting frequency the number of possible
selected tuples is divisor-many, because each selected prime divides
its exterior ideal. The positive sum over the residual seeds may now
be enlarged to contain every squarefree divisor needed in the next
correlation. In the filled case the new product cap and raised frequency
bound on the $C$-side have logarithms
\[
 a=A-c-u'+O(\eta),\qquad
 k=k_1+4u'+O(\eta),\qquad X=U^a,\quad K=U^k.
\]
Here $X$ is the scale of the actual residual product annulus.
At a shorter root both $k_1$ and $a$ are recomputed with its
actual $A$ before the first correlation. The compact factors and
the dyadic roundings contribute only $O(\eta)$ to the exponents.

For the second Poisson step, retain first the two actual product norms
$\N I_1,\N I_2\asymp X$ (after absorbing the frozen prefixes into the
scales). The bridge from the two factors $1/\sqrt{\N I_i}$ and finite
Fourier inversion has scalar $K/(\N I_1\N I_2)$ multiplying
$\mathcal F(I_1,I_2;j)$ of \cite[Lemma~12.10]{NF3}. Before imposing the
last M\"obius restriction, use that lemma on the genuine coprime
residual pairs. In the nonzero correlation, unequal common
multiplicities vanish since the full columns are cube-free. The two
second common ideals therefore equal one ideal $G$. Write $A_2=G B_2$,
where $B_2$ is the squarefree product of the common primes at which the
frequency divided by $G$ is a nonunit. The row has $j=A_2z$ on this
partition, and $|\mathcal F(G,G;j)|\le \N G$. The completed seed appears
in both full product moduli. On their genuine coprime residual locus
this restricts the seed precisely to the squarefree divisors of $G$,
giving the multiplicity $\rho(G)=2^{\omega(G)}$ after the first Cauchy
inequality.

In either side the phase on the residual ideal is now exactly
$\chi_I(V_C j)$, up to the fixed anchor and the finite unit packet. Apply
the injection $y=V_C A_2z$, with the sublattice and natural holes retained.
For the right first side use $V_D$ and its own ball. There is no change
of real measure in this discrete substitution. For example with a radial
weight the row factor after substitution is
$\mathbf1_{V_C A_2\mid y}\Phi(\N y/(\N(V_C A_2)K_z))$, where $K_z$ is
the corresponding divided-frequency scale. The kernel has the same
norm argument $K\N y/(\N V_C\N I_1\N I_2)$ on a first-side frame. The
common logarithmic Fourier measures of \cite[Section~12 and the
appendix on weighted moment estimates]{NF3} apply to the same compact
norm-one integral and the full row and column norm variables. The
fixed ratio dilations are absorbed with their actual norm phases.
A power of the whole column norm adds the same Mellin mode to
both normalized ordinary profiles, with the surviving prime powers in
their coefficients. The scale factor of this mode is the same on the
two arms since the products of their two scales agree. This retains
both independent heights and their signed equal-product subtraction.
The padded positive row envelope has exponent
\begin{equation}\label{eq:anc-packing-radius}
 M=2a-k+q_C+O(\eta)=1+t-6u'+O(\eta).
\end{equation}
The permissible lower endpoint is $M\ge H_0-O(\eta)$ in the filled case.
Use this actual radius with its $O(\eta)$ padding, and one smooth
positive ball majorant. All exponents including the terminal price
are evaluated at the radius of the same frame.

Extend the genuine second CRT expression to artificial noncoprime
residual pairs with its full norm kernel. Insert the complete
M\"obius sum over a second squarefree divisor $D_2$ before splitting
the sides. The residual columns are coprime to $G$, so $(D_2,G)=1$.
At a prime $\mathfrak p\mid D_2$, open the divisibility of the full
residual product with
\[
 1_{\mathfrak p\mid\prod_i I_i}
   =\sum_{\varnothing\ne J}(-1)^{|J|+1}
                        \prod_{i\in J}1_{\mathfrak p\mid I_i}.
\]
Here the indices are the labeled positions in one column. Extract
each prescribed prefix in both signed arms. A shortened ordinary
variable is unrestricted at that prime unless a prescribed or
natural zero remains. The squarefree ideal $D_2$ need not divide the
packed row. In each side the assigned column prefixes
therefore remove norm at least $\N G\N D_2$. Central normalization
in each ordinary shortening supplies the inverse square root of
the extracted norm. A fixed prime position has squared mass
$O(1/\N\mathfrak p)$ for its fixed supplying prime. Thus the squared
raw row from one block is bounded, on regular rows after separating
its two arms, by a positive combination of shortened centrally
normalized leaves with total mass
\[
 U^{O(\eps)}\frac{X}{\N G\N D_2}.
\]
This uses the forward expansion of Lemma~\ref{lem:anc-cubefree}. The ordinary-only local terms start in degree
three, so their central absolute masses have a summable Euler product.
Terms involving original marked positions are summed on those positions;
a collision uses at least two factors of $P_i^{-1/2}$ on its one prime.
The exact common-hole expansions shorten the actual ideal sums and
have subpower mass. Bounded and empty coordinates retain their stated
annular supports. Every normalized leaf therefore uses an original or
reference pair with componentwise shortenings and a surviving subproduct.

Multiplying by the second scalar $K\N G/X^2$ leaves $K/X$ times the
label weight $\rho(G)/\N D_2$. At each nonzero packed row, both $A_2$ and
$G$ divide its exterior ideal. For a fixed frame and $D_2$, the possible
pairs $(G,A_2)$ and their unit packets are divisor-many. In particular
\begin{equation}\label{eq:anc-packing-fiber}
 \sum_{\mathrm{labels\ at}\ y}\frac{\rho(G)}{\N D_2}
 \ll_F \tau_F((y))^3
         \sum_{\N D_2\ll U^C}\frac1{\N D_2}\ll_{F,\eps}U^\eps .
\end{equation}
The reciprocal weight is retained also when $D_2\nmid y$.

For regular rows, first open any remaining label-dependent pure
coprimality masks at fixed $y$.
Their exact divisor expansions shorten the ordinary scales,
fix any selected prime slots, and give bounded row scalars
and total absolute mass $U^{O(\eps)}$ per label.
These operations retain the natural zeros of the character
on the surviving variables. Weighted Cauchy in these expansions
costs another factor $U^{O(\eps)}$ and preserves the harmonic
weight $\rho(G)/\N D_2$. Partition the surviving scale
parameters into logarithmically many dyads, and the prime
subproducts and finite anchors into fixed finite families.
For an ordinary scale $X=X_0\lambda$ in one such dyad
with $1\le\lambda\le2$, put $x=\N\mathfrak a/X_0$.
If $V(t)=W(t)t^{iv}$, introduce a fixed smooth
$\Omega$ equal to one on the union of the resulting compact
supports. Then
\[
 X^{-1/2}V(\N\mathfrak a/X)
 =X_0^{-1/2}\Omega(x)x^{iv}
   \int_{\mathbb R} \widehat{W_{\log}}(\tau)
        \lambda^{-1/2-i(v+\tau)}x^{i\tau}\,d\tau .
\]
Here $W_{\log}(t)=W(e^t)$ and the Fourier measure has its fixed
normalization. An identical separation is made in the other
coordinate. For fixed Fourier variables the normalized tests
and the character $\chi_\bullet(y)$ are now common to the
labels in a dyad. Twists already present in the whole-product
kernels are included in the common Mellin measure and use the
same inverse-norm dilation in the two signed arms.
The factors depending on $\lambda$ have modulus at most one.
Cauchy's inequality with the absolute Fourier measure produces
a positive integral of squared moments with common tests.
The label bound \eqref{eq:anc-packing-fiber} can therefore be
inserted at each $y$ inside that integral. Rapid decay of the
fixed logarithmic transforms integrates the polynomial
seminorm and height factors. Neither a count of polynomially
many shortened scales nor a sum of their separate moment
bounds is needed. Use this positive argument for regular
rows. On the fixed-inducing packets keep the signed difference
through the same extractions and use the centered estimate
before taking absolute values.

On a regular reference arm one coordinate remains at most
$U^{\ell_{\mathrm{ref}}}$ after every shortening. Its positive moment
on the full packed ball is $O(U^{M+\eps})$ by the short fourth of
Lemma~\ref{lem:anc-short-reference}, since $M\ge H_0-O(\eta)$
and the surviving prime width is at most the original $W$.
Use \eqref{eq:anc-packing-terminal} on the original arm with its
shortened scales and surviving prime subproduct.

By \eqref{eq:anc-packing-terminal}, the regular side is at most
\[
 U^{k-a+M+u'-\rho+O(\eta+\eps)}=U^{A-c+q_C-\rho+O(\eta+\eps)}.
\]
The unmarked branch at exhaustion uses exponent $M$, and the side
allowance has a reserve of $u'$.
On a fixed-inducing row, freeze the same tuple of live marked primes
in both arms before estimating the signed difference. Their holes,
together with the frozen prefixes and other exact masks, give the
same allowed residual valuation pairs in the two ordinary sums.
Apply Lemma~\ref{lem:anc-centered} with $\delta=2/3$ to this pair.
Sum the live tuples by the ideal count in each prime annulus, with
their actual bounded coefficients. Those prime lengths are already
included in $X$, and they carry the original common central
normalization in the scalar $K/(\N I_1\N I_2)$.
If $L_f$ is the pre-extraction minimum scale and $D$ is the full
extracted norm, the raw signed value before the square is
\[
 \ll U^\eps (X/D)\max(1,L_f/D)^{-\delta}.
\]
Here if a surviving scale is less than one the bound follows from the
trivial direct ideal count. After squaring, for
$D\ge\N G\N D_2$ and $2\delta\ge1$ this is at most
$U^\eps X^2/(\N G\N D_2\max(1,L_f))$. The row count for a finite
inducing packet is $O(U^{M/6+\eps})$, from its prescribed exterior
valuations modulo six and the finite unit packet. Thus the fixed side
has exponent at most
$k+M/6-(\ell_{\mathrm{ref}}-c)_++O(\eta+\eps)$. Its excess over $a+q_C+u'$ is
\[
 A+3u'-\frac56-\frac56t-c-(\ell_{\mathrm{ref}}-c)_+
      +O(\eta+\eps)
 \le A+3u'-\frac56-\ell_{\mathrm{ref}}+O(\eta+\eps).
\]

At the second origin the exact correlation is supported on $I_1=I_2=I$,
with value $\varphi(I)\le\N I$. Counting the completed seeds on the
origin gives $\rho(I)$ and the squared column mass on $\N I\asymp X$ is
$O(XU^\eps)$ by the ideal-divisor bound. The volume factor at this origin is the compact quotient
integral $O(K)$. The resulting $O(KU^\eps)$ fits the side
allowance by $A+4u<1$ and \eqref{eq:anc-packing-radius}.
The first origin is diagonal for cube-free columns and is
$O(U^{1+\eps})$. A positive enlargement in the raised
frequency may include zero. The normalized Gauss sum
$\mathcal G(I,0)$ vanishes for nonunit cube-free $I$;
the unit column has bounded support. The omitted Poisson dyads are estimated on
the original genuine supports by the rapid decay of the norm kernel.
At both steps all column, seed and modulus caps are polynomial. A
fixed high derivative order pays these counts and the remaining
infinite dual tail by ideal counting. No zero term is assigned to the
nonzero divisor fibers.

The resulting two first-side allowances have exponents
$A-c+q_C$ and $A-d+q_D$. With $R_1=\log_U\N r$ and
$E_1=\log_U\N e$, the original first scalar and the single common
family count then give total exponent
\[
 1-A-R_1/2-E_1+p
 +\tfrac12(2A-c-d+q_C+q_D)
 =1+p-(c+d)/2+R_1/2\le1,
\]
since $c+d\ge2p+R_1$ prime by prime. This accounts for the two
orientations independently. The inverse cube-free and short-reference
restorations of the initial signed comparison use their actual fixed
local coefficients and the original row exclusion.
\end{proof}

\subsection{Disjoint refinement of a repeated prime factor}
\label{subsec:anc-disjoint-refinement}

A short inverse count may require several copies of one prime factor.
We refine its prime list at fixed density inside its original annulus.

\begin{lemma}[Prime lists with bounded discrepancy]
\label{lem:anc-prime-refinement}
Fix the field, a bound $U^C$ on the norms of the moving
conductors and excluded ideals, and a finite depth and
branching number. Exterior prime ideals admit a fixed
partition by the leaves of a tree with these parameters.
For each node of density $b$ and each original prime factor
$Q$ at norm scale $P$, its restriction $Q_b$ to that node
satisfies
\begin{equation}\label{eq:anc-prime-discrepancy}
 Q_b(\lambda)=bQ(\lambda)+O((\log U)^2)
\end{equation}
uniformly for the finite prime characters and coprimality
masks in the prescribed norm range. The implied factor includes the supremum and first variation
of the compact norm test. Norm twists of polynomial height
are allowed. Its constants may depend
on the fixed tree. A child of relative density $b'$ therefore
satisfies $Q_{bb'}=b'Q_b+O((\log U)^2)$.
\end{lemma}

\begin{proof}
At each prime choose independent uniform labels at each
depth, with equal branching. At a fixed node the centered
indicator has mean zero and modulus at most one. In a norm
annulus of scale $P$ there are $O_F(P)$ eligible prime ideals.
For a fixed interval endpoint, finite ray character and
fixed exclusion, the unnormalized centered sum is
$O_F(P^{1/2}(\log U)^2)$ outside an event of probability
$O(\exp(-c(\log U)^4))$, by the bounded-variables inequality
applied to its real and imaginary parts.

Use dyadic $U$, dyadic annuli up to $U^C$, and all prefixes
of the primes ordered by norm in each annulus. An endpoint at
an equality of norms is included as one prefix. The number
of finite ray characters of conductor norm at most $U^C$ is
polynomial in $U$ by the ray class number bound. The number
of ideals and allowed masks is also polynomial. For a norm
twist $\N\mathfrak p^{it}$ with $|t|\le U^C$, include a grid
of spacing $U^{-C_1}$ with $C_1>C+2$. Differentiation in $t$
gives an unnormalized error at most
$O_F(P\log U\,U^{-C_1})$ between grid points. The union
over the fixed tree and these tests has summable exceptional
probability. Thus a single choice of labels works at all
sufficiently large dyadic $U$. Subtraction gives subintervals.
Partial summation gives the smooth windows with their first
variation. Finite coefficient combinations, central
normalization and dyadic enlargement of $U$ give
\eqref{eq:anc-prime-discrepancy}.
\end{proof}

The complete sums before refinement are called the parent
sums. Refinement does not change their norm scales.

\begin{lemma}[Coefficient-two estimate on the refined lists]
\label{lem:anc-refined-native}
The ordinary mixed estimate of \cite[Theorem~2]{Gao} holds
for products of disjoint refined lists from
Lemma~\ref{lem:anc-prime-refinement}. For finite-order characters this is the refined form of
\cite[Theorem~4.9]{LiuB2}.
The lengths are those of the parent annuli, with the same
height and mask conventions.
\end{lemma}

\begin{proof}
Run the two native inductions in \cite{LiuB2,Gao} with
the actual coefficients
$b_i(\mathfrak p)1_{\mathrm{color}(\mathfrak p)\in A_i}$,
where $A_i$ is its node. We verify the coefficient uses in
these inductions.

\emph{Coefficient identities.}
The convolution of the two ordinary factors and the gcd
allocation in \cite[Lemma~1]{Gao} involve prime weights
only at the actual primes of a marked tuple. Distinct
positions still have disjoint prime lists, so their tuples
are injective even when their norm scales agree. First and
second common divisors, upper and lower Gauss valuations,
correction factors and pure coprimality restrictions are
local at these primes. They are unchanged when each
coefficient is multiplied by its color indicator. A
consumed position contributes its actual scalar. A live
position retains its indicator. Fourier separation is of
the norm tests, so the indicator does not enter their
derivatives or common measure. In the unitary case the
two fixed ordinary character factors are extracted
separately as in \cite{Gao}.

\emph{Positive and signed bounds.}
The selected operator and complete Gauss estimates of
\cite[Theorem~3.10 and Lemma~4.5]{LiuB2} work with arbitrary
common ideal coefficients and their divisor square-mass
bounds. Each restricted prime weight still has bounded
modulus. Fiber multiplicity is bounded by the same divisor
power because tuples are injective and indexed by ideals.
The high-amplitude term with a proper selected block uses
the pointwise bound on the retained prime factors, as
distinguished in \cite[Theorem~3.13]{LiuB2} from the
whole-product terminal. The unmarked two-factor mean,
the Gauss small-parameter terminal with its natural zeros,
and the fixed-inducing ordinary estimate use bounded local
coefficients. The signed comparison and its exceptional
part have the same colored coefficients in both rectangles
before absolute values. The auxiliary prime average retains the complete pool outside the
original parent annuli \cite[Section~4.1]{LiuB2}.

\emph{Prime upper bounds.}
For each live position \eqref{eq:anc-prime-discrepancy}
compares it to the complete Hecke-compatible sum with the
same finite twists, mask and norm window. Thus the squared
prime exponent $\kappa_1$ of \cite[Lemma~12.7]{NF3} holds
for each refined factor with an arbitrary fixed subpower
loss. Use the actual refined descriptor and common source coefficients in
both the whole-product and proper-block estimates
\cite[(3.27)--(3.28)]{LiuB2}. Both amplitude bounds of a selected bin
refer to the actual refined factors. The coprimality conditions in
\cite[Lemma~3.12]{LiuB2} are imposed on the actual tuples.
The complete comparison supplies only the prime upper bounds
and the buffered zero-band upper bound. This supplies the small-width pointwise stripping,
the sixth-power block-selected bound, and the final
stripping from coefficient $L>2$ to coefficient two. The
ordering and removal of low-amplitude factors use their
actual amplitudes. The length inequalities depend on the
norms of the primes and on the sum of their widths. The
disjointness of the original intervals is used through the
injectivity and coprimality of the marked tuples, both of
which hold for the refined lists.

At zero prime width the earlier estimate is the same
unmarked theorem. These coefficient, signed and pointwise
bounds supply the coefficient-three and finite
coefficient-two inductions of \cite{LiuB2,Gao}. The
discrepancy loss is absorbed in the original prime loss.
\end{proof}

\begin{lemma}[Amplification on disjoint descendants]
\label{lem:anc-refined-short}
Fix a finite list of complete parent prime windows and a finite maximum
amplification depth. In every positive-response class, an amplified
position can be tested by distinct disjoint descendants at the same
norm scale. The moment bound for fixed disjoint refined lists implies
the same bound for the original lists and their subproducts.
\end{lemma}

\begin{proof}
If the squared response slope $e$ of a live position on its scale $P$
has a fixed positive lower bound, then $|Q|\gg P^{e/2-o(1)}$. By
\eqref{eq:anc-prime-discrepancy}, all descendants of fixed relative
density in the chosen generation have modulus $\gg |Q|$ on that class.
Choose a distinct descendant for each copy. This keeps all norm
lengths and total amplification quota, up to rounding by one
original width in the integer number of copies. If an input was
already refined, use descendants of that node. Disjointness from the
other positions is preserved. Hu's native marked inverse estimate
\cite[Theorem~4.1]{Hu} allows disjoint prime lists with bounded
coefficients, independently of their norm annuli.

For the original product assign distinct nodes at the first level to
the original positions, whether or not their parent windows overlap.
Write $Q=b^{-1}Q_b+O((\log U)^2)$ for each position, expand, and use
finite Cauchy before summing the rows. Every surviving subproduct is
supported on disjoint refined lists and has no larger total width.
The uniform pointwise errors contribute $U^{O(\eps)}$.
\end{proof}


\clearpage
\begin{thebibliography}{10}
\small
\raggedright
\setlength{\itemsep}{3pt}
\bibitem{CTLean} Axiom Math, \emph{Dedekind Zeta Zero-Free Region},
Lean formalization, revision
\texttt{09afbb4ce6570c1615d58509dc197fc9f0956b7d}.
\href{https://github.com/AxiomMath/DedekindZetaZeroFree/tree/09afbb4ce6570c1615d58509dc197fc9f0956b7d}{Pinned source repository}.
\bibitem{Gao} Z.~Gao, \emph{Unitary character moments and a zero-free
half-plane for unitary Weil $L$-functions}, Hexagon 2611.00334v1, 2026.
\url{https://hexagonmath.org/2611.00334v1}.
\bibitem{Hu} B.~Hu, \emph{A seven-eighths zero-free half-plane for
unitary Weil $L$-functions}, Hexagon 2610.00216v2, 2026.
\url{https://hexagonmath.org/2610.00216v2}.
\bibitem{LeanExtension} B.~Liu, \emph{Lean formalizations},
accompanying source-code repository, 2026, Lean~4.34.1.
\href{https://github.com/liubaiying101/Improved-zero-free-half-planes-for-the-quasi-Riemann-hypothesis}{GitHub repository for the Lean formalizations}.
\bibitem{LiuB2} B.~Liu, \emph{Selected character moments, zero-free half-planes for Hecke
$L$-functions over number fields, and Quasi-Riemann Hypothesis},
Hexagon 2611.00082v1, 2026.
\url{https://hexagonmath.org/2611.00082v1}.
\bibitem{NF3} B.~Liu, \emph{Zero-free half-planes for Hecke
$L$-functions over number fields and Quasi-Riemann Hypothesis},
arXiv:2610.26835v2, 2026.
\url{https://arxiv.org/abs/2610.26835v2}.
\bibitem{Qi} Z.~Qi, \emph{Theory of Bessel Functions of High Rank--II:
Hankel Transforms and Fundamental Bessel Kernels}, arXiv:1411.6710v3,
2017. \url{https://arxiv.org/abs/1411.6710}.
\bibitem{Sil137} TheSil, \emph{Add Dirichlet nonvanishing bound 0.8733468},
QuasiRiemannTracker PR~137 (12 November 2026), revision
\texttt{9d81a4c0b0e8338ef458f3ba5139657ae5404fde}.
\url{https://github.com/GTimG/QuasiRiemannTracker/pull/137}.
\end{thebibliography}
\end{document}